\documentclass[11pt,a4paper]{article}
\usepackage[inner=25mm,outer=25mm,top=26mm,bottom=25mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,tabularx,longtable,calc,microtype}
\usepackage{xcolor,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{HTML}{193348}
\definecolor{teal}{HTML}{00645E}
\definecolor{wash}{HTML}{EFF5F4}
\definecolor{quiet}{HTML}{435766}
\usepackage[unicode,pdfencoding=auto,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Weak embeddings of orthomodular posets into orthomodular lattices},
pdfsubject={An incidence criterion for Harding--Wang Problem 9},
pdfauthor={Joaquim Reizi Higuchi},
pdfkeywords={orthomodular poset, weak embedding, orthomodular lattice, incidence criterion, Lean, projection lattice, two-valued state}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*}
\allowdisplaybreaks[1]
\newcommand{\runningtitle}{Weak embeddings of orthomodular posets}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -1ex minus -.2ex}{1.25ex plus .2ex}{\normalfont\large\bfseries\color{ink}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.5ex plus -1ex minus -.2ex}{.9ex plus .2ex}{\normalfont\normalsize\bfseries\color{ink}\raggedright}}
\makeatother
\newcommand{\division}[2]{%
  \clearpage\refstepcounter{part}%
  \renewcommand{\runningtitle}{\Roman{part}\quad #2}%
  \addcontentsline{toc}{part}{\Roman{part}\texorpdfstring{\enspace}{ }#1}%
  \noindent\textcolor{teal}{\sffamily\small\bfseries PART \Roman{part}}\par
  \nobreak\vspace{3pt}\noindent{\LARGE\bfseries\color{ink}#1\par}
  \nobreak\vspace{-2pt}\noindent\textcolor{teal}{\rule{\linewidth}{.6pt}}\par\nobreak\vspace{2pt}%
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\bb}{\mathbf{2}}
\newcommand{\hs}{\boxplus}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\NN}{\mathcal N}

\newcommand{\cH}{\mathcal H}
\newcommand{\cV}{\mathcal V}
\newcommand{\cT}{\mathcal T}
\newcommand{\sumk}{\sum_{k=1}^r}
\newcommand{\se}{\mathsf{s}}
\newcommand{\Om}{\Omega}
\newcommand{\Fact}{\operatorname{Fact}}

\newcommand{\LL}{\mathcal L}

\newcommand{\up}{\mathord{\uparrow}}

\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\Sas}{\Pi}
\newcommand{\eml}{\mathsf{E}}
\newcommand{\emf}{\mathsf{E}_{\rm fin}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\op}{\mathbin{\oplus}}

\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\ed}{\mathrel{\#}}
\newcommand{\TT}{\mathcal T}
\newcommand{\FF}{\mathcal F}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\ran}{\operatorname{ran}}
\newcommand{\W}{\mathcal W}
\newcommand{\V}{\mathcal V}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\Id}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\RR}{\mathbb R}

\newcommand{\Q}{\mathcal Q}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\begin{document}
\pagenumbering{roman}
\newgeometry{margin=24mm}
\begingroup
\definecolor{teal}{HTML}{00645E}
\definecolor{ink}{HTML}{193348}
\hypersetup{hidelinks}
\thispagestyle{empty}\setlength{\parindent}{0pt}\pdfbookmark[0]{Edition 1.2 and contents}{editionguide}
{\sffamily\bfseries\color{teal} HARDING--WANG PROBLEM 9 \hfill VERSION 1.2 \quad 27 DEC 2026}\par
{\color{teal}\rule{\linewidth}{.8pt}}\par\bigskip
{\sffamily\bfseries\color{ink}\LARGE\raggedright Weak embeddings of orthomodular posets into orthomodular lattices: An incidence criterion for Harding--Wang Problem 9\par}\medskip
{\sffamily\large Joaquim Reizi Higuchi}\par
{\small The Open University of Japan \quad ORCID 0009-0006-1392-3770}\par\bigskip
{\sffamily\bfseries\large\color{ink}Which completeness requirements change the answer?}\par\smallskip
For an arbitrary orthomodular lattice (OML) target the main text gives an incidence test. Requiring countable completeness already changes the answer for finite sources (C2). The distinction between countable completeness and completeness requires a different argument.\par\medskip
For computably presented countably infinite orthomodular posets, C5 proves lightface \(\Pi^1_2\)-completeness for countably complete hosts and \(\Sigma^1_2\)-hardness for complete hosts, both for weak embeddings and for order-reflecting weak embeddings. The general upper bound in the analytical hierarchy for complete hosts and the separation of the two targets on finite inputs remain open.\par\medskip
C6 constructs one computable, countably infinite simple OML generated by three elements using finitary terms. It embeds as a bounded ortholattice into a countably complete OML but has no weak embedding into a complete OML. Three generators are necessary. Existence without effectivity already follows from C4 and C5. C6 supplies decidable equality and a uniform reduction for all three embedding modes. For disjoint lightface \(\Sigma^1_2\) sets \(P,N\), the complete and countably complete predicates on the same sequence are \(P\) and the complement of \(N\), respectively.\par\bigskip
{\sffamily\bfseries\large\color{ink}Reading order}\par\medskip
\noindent Main text \dotfill 1--104\par
\noindent\quad Incidence criterion and examples \dotfill 4, 14\par
\noindent\quad Finite inputs and two-valued states \dotfill 30, 43\par
\noindent\quad Finite histories and generating blocks \dotfill 79, 93\par\medskip
\noindent C2\quad Finite obstruction and upper bounds \dotfill A1\par
\noindent C3\quad Analytic hardness on finite and countable inputs \dotfill S1\par
\noindent C4\quad Diagrams, generators and MacNeille tests \dotfill B1\par
\noindent C5\quad Countable completeness versus completeness \dotfill D1\par
\noindent C6\quad Computable separation with three generators \dotfill E1\par\medskip
Each supplement numbers its results locally. C4 translates the tests used in C5. C6 combines those translations with the constructions of C5. The conclusions of C5 and C6 update the earlier bounds and questions for countable inputs.\par\medskip
Version 1.2 retains the main text and C3 from \href{https://doi.org/10.5281/zenodo.25685758}{version 1.1} and adds C2, C4, C5 and C6. Lean verifies selected lemmas. The complexity and separation arguments require the written proofs.
\vfill
{\color{teal}\rule{\linewidth}{.4pt}}\par
{\small Joaquim Reizi Higuchi \hfill \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\clearpage
\endgroup
\restoregeometry
\pagenumbering{arabic}
\pagestyle{fancy}

\thispagestyle{plain}
\pdfbookmark[0]{Weak embeddings of orthomodular posets}{title}
\noindent{\sffamily\small\color{teal}\textbf{PREPRINT}\hfill 27 December 2026\quad $\cdot$\quad Main text of v1.0}\par
\noindent{\color{teal}\rule{\linewidth}{.7pt}}\par
\vspace{10pt}
{\raggedright\fontsize{22}{26}\selectfont\bfseries\color{ink}Weak embeddings of orthomodular posets\\
into orthomodular lattices\par}
\vspace{7pt}
\noindent{\large\color{teal}An incidence criterion for Harding--Wang Problem 9}\par
\vspace{15pt}
\noindent{\large\bfseries Joaquim Reizi Higuchi}\par
\noindent The Open University of Japan\quad\textcolor{quiet}{$\cdot$}\quad
\href{https://orcid.org/0009-0006-1392-3770}{ORCID 0009-0006-1392-3770}\par
\vspace{16pt}
\noindent\textbf{\color{ink}Abstract}\par\nobreak\vspace{3pt}
\noindent Which orthomodular posets admit an injective map into an orthomodular lattice preserving orthocomplements and finite orthogonal joins? We give a criterion for every set-sized source. Starting with its orthogonal triples of sum one, four rules derive comparisons between the original elements. A weak embedding exists exactly when the resulting relation on these elements is antisymmetric. We construct a single orthomodular lattice of polars realizing precisely the derived comparisons. The same criterion takes the form of a computable list of forbidden marked incidence patterns. A Lean formalization verifies the construction, the criterion in the original signature and the enumeration.

Already for finite sources of height three, weak embeddability into some OML is co-c.e.-complete. Requiring a finite OML gives a c.e.-complete problem. We also determine all weak morphisms from factor-pair posets and relate the criterion to the two-partition classification. A separate part studies two-valued states on the weak closure of three finite projective measurements on a nonzero real or complex Hilbert space. In arbitrary dimension the states determine order if the third measurement is binary or lies in the real span of the first two. With three outcomes in the third measurement, six operator products give a conditional selection theorem. An example shows why a prescribed selection can fail. General ternary point separation remains unresolved here.
\par\vspace{12pt}
\noindent\textbf{\color{ink}A guide to the results}\par\nobreak\vspace{4pt}
\begingroup\small
\renewcommand{\arraystretch}{1.22}
\noindent\begin{tabularx}{\linewidth}{@{}>{\color{teal}\sffamily\bfseries}p{.22\linewidth}X@{}}
\toprule
Original question & Theorem~\ref{th:main} gives the test. Lemmas~\ref{le:ol}--\ref{le:old} construct the target and prove preservation.\\
Certificates & Theorems~\ref{th:marked} and~\ref{th:stream} describe marked obstructions. Section~\ref{sec:formal} states which proofs Lean checks.\\
Finite inputs & Theorems~\ref{thm:red} and~\ref{thm:complex} explain why the list cannot be replaced by a computably bounded search.\\
Applications & Theorems~\ref{thm:all} and~\ref{actualP} address factor pairs and sources generated by two partitions.\\
Projection systems & Part~\ref{part:physical} asks when states distinguish concrete projections. None of its hypotheses enters the criterion.\\
\bottomrule
\end{tabularx}
\endgroup
\vfill
\noindent{\footnotesize\color{quiet}This revision supersedes \href{https://doi.org/10.5281/zenodo.25586223}{version 0.17} in the \href{https://doi.org/10.5281/zenodo.25551684}{same preprint series}. The earlier record remains available.}
\clearpage
\pdfbookmark[0]{Contents}{toc}
\begingroup
\small
\tableofcontents
\endgroup
\par\vspace{22pt}
\noindent{\large\bfseries\color{ink}Reading this revision}\par\nobreak\medskip
\noindent The original question concerns the existence of an injection into \emph{some} orthomodular lattice. Part~I is self-contained. Part~II gives examples of the forced order. Part~III proves the two computability classifications by a different construction. The last three parts concern weak representations by projections and the states of those projections.

\par\medskip
\begingroup\small
\renewcommand{\arraystretch}{1.3}
\noindent\begin{tabularx}{\linewidth}{@{}p{.24\linewidth}X@{}}
\toprule
\textbf{Version 0.17} & \textbf{Where the arguments now appear}\\
\midrule
Sections 1--15 & Part~II retains the explicit central construction, the two-partition envelope and the paired 20- and 22-element examples. The general criterion in Part~I also applies to sources with no specified generators.\\
Sections 16--31 & Section~\ref{qsec} retains the sharp three-dimensional bound. The binary theorem and its conditional strengthening in Sections~\ref{sec:bin}--\ref{sec:cond} remove a dimension restriction.\\
Sections 32--37 & Parts~\ref{part:finite} and~\ref{part:greechie} retain the arithmetic proof, finite histories and source classifications with their operator certificates.\\
Sections 38--45 & Section~\ref{sec:dependent} treats all third measurements in the old real span. Sections~\ref{v17-scalar-contact}--\ref{v17-acute} retain the finite-dimensional test, the change of frame and the vector obstruction.\\
\bottomrule
\end{tabularx}\par
\endgroup
\medskip\noindent The earlier version \cite{prev} remains the reference for the specialized examples and intermediate proofs streamlined here. Section~\ref{sec:scope} lists the open implications for projections and the scope of the accompanying files.

\division{The weak embedding criterion}{The weak embedding criterion}\label{part:main}
\section{The question and the four rules}\label{sec:input}
Harding and Wang ask \emph{When can an omp be embedded into an oml?} \cite[Problem~9 and the paragraph following it, p.~13]{HW}. Their maps preserve orthocomplementation and finite orthogonal joins and must be injective. The target ranges over all abstract orthomodular lattices. In particular the question differs from Problem~8, which prescribes a Hilbert projection lattice. Theorem~5.12 of \cite{HW} already supplies a finite negative instance.

\paragraph{Conventions.}
Let \(P\) be any set-sized orthomodular poset (OMP). It has bounds, an antitone involution \(a\mapsto a'\) with \(a\vee a'=1\), and a join \(a\op b\) when \(a\perp b\), meaning \(a\le b'\). For \(a\le b\) the orthomodular law gives \(b=a\op(b\wedge a')\). The indicated meet exists by complementation. An orthomodular lattice (OML) also has all binary meets and joins. We allow one-element structures. For a convention excluding them, a one-element source has to be excluded as well.

A \emph{weak morphism} preserves bounds, orthocomplementation, orthogonality and the sums of orthogonal pairs. A \emph{weak embedding} is an injective weak morphism. Preserving complements and orthogonal joins already forces the bounds by \(a\op a'=1\), and the orthomodular decomposition gives monotonicity. Finite orthogonal sums then follow by induction. Neither order reflection nor preservation of all existing joins is required.

The input for the test consists of the old labels and their triples
\[
    \TT(P)=\{(a,b,c):a\perp b,\ a\op b=c'\}.
\]
We allow repetitions, including \((0,0,1)\) and \((a,a',0)\). The triples can be permuted. For example, \(b\le a'\) implies \(a'=b\op(a'\wedge b')=b\op c\). The triples determine the complement. Indeed, \(0\) is the sole repeated entry in a triple with equal first two entries. With this zero identified, \((a,b,0)\) is equivalent to \(b=a'\).

\paragraph{Addresses.}
Write \(X\) for all finite rooted ordered trees with old labels at leaves and four children and one bit at each internal node. Call these trees addresses. We identify each label with its one-leaf tree. For ordered pairs of addresses \(B=(b_0,b_1)\), \(D=(d_0,d_1)\) write
\[
         U(B,D)=\big(u_0(b_0,b_1,d_0,d_1),\,u_1(b_0,b_1,d_0,d_1)\big)
\]
for the two trees with these children and the indicated root bits. Repetitions are allowed. A relation between lists means every cross pair, with each conclusion read separately.

\par\smallskip
Take the least symmetric relation \(\ed\) on \(X\), allowing loops, satisfying these four rules. Here \(x,y\in X\) are arbitrary, and \(B,D\) range independently over ordered pairs of addresses.
\par\smallskip
\begingroup
\small
\renewcommand{\arraystretch}{1.35}
\noindent\begin{tabularx}{\linewidth}{@{}>{\color{teal}\bfseries\sffamily}lXl@{}}
\toprule
T & For \((a,b,c)\in\TT(P)\) put \(a\ed b\). &
 \(x\ed a,b,\ \ y\ed c\ \Longrightarrow\ x\ed y\)\\
N & Every loop gives all incident edges. & \(x\ed x\ \Longrightarrow\ x\ed y\)\\
C & For \(U=U(B,D)\) put \(U\ed B,D\) and \(U_0\ed U_1\). & \(x\ed B,D,\ \ y\ed U\ \Longrightarrow\ x\ed y\)\\
M & Use \(U=U(B,D)\) and \(V=U(B,U)\). & \(x\ed B,V\ \Longrightarrow\ x\ed D\)\\
\bottomrule
\end{tabularx}
\endgroup
\par\smallskip

The union of finite derivations gives the least relation, since every rule has finitely many premises. For \(p,q\in P\) form
\[
          p\preceq q\ \Longleftrightarrow\ p\ed q',
       \qquad C_p=\{q\in P:p\preceq q\},\qquad
          K_P=\{(p,q):p\preceq q,\ q\preceq p\}.
\]
All data defining \(K_P\) come from \(\TT(P)\). There is no choice of operations on an enlarged poset in the test.

\begin{theorem}[Intrinsic criterion]\label{th:main}
For every OMP \(P\), the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A weak embedding into an OML exists if and only if \(K_P=\Delta_P\), the equality relation. Equivalently, the \(C_p\) are pairwise distinct.
\item An order-reflecting weak embedding exists if and only if \(C_p=\up p\) for all \(p\).
\item The relation \(\preceq\) is the order pulled back along one explicit weak morphism. It is contained in the order pulled back along every weak morphism into any OML.
\end{enumerate}
\end{theorem}

The distinction between (a) and (b) is witnessed in Section~\ref{sec:kite}. Theorem~\ref{th:patterns} gives an alternative using only old incidence patterns, with no addresses at the application stage. The list of patterns is infinite. The criterion does not assume an algorithm can recognize every positive input in finite time.

\subsection{What the criterion computes}\label{sec:comparison}
For a failed comparison, the lattice constructed below will supply a single witness in which it fails. In the other direction the input to a proof of \(p\preceq q\) is only a finite list of old triples. In particular the obstruction test can be made completely independent of the target. If \(F_n=(s_n,t_n,R_n)\) runs through the nonblank outputs of Section~\ref{sec:stream}, its condition is
\begin{equation}\label{eq:main-pattern}
   \forall n\ \ \forall g:\operatorname{labels}(R_n)\longrightarrow P,\qquad
      g[R_n]\subseteq\TT(P)\ \Longrightarrow\ g(s_n)=g(t_n).
\end{equation}
Here \(g[R_n]\) denotes coordinatewise image. No unknown lattice operations occur in a pattern or in its interpretation. A violation is a finite certificate. The height-three sources of Theorem~\ref{th:marked} give another presentation of the family.

\paragraph{Free extensions.}
For comparison, keep \(0,1,{}'\) total on \(P\), define the binary join only on orthogonal pairs and leave meet undefined. This is a partial algebra in the OML signature. Its homomorphisms into OMLs are exactly our weak morphisms. The general free-extension theorem for partial algebras in a variety \cite[Section~6.4, Proposition~6.14]{Free} therefore already gives equivalence with injectivity of the unit of the free extension. One could also enumerate ordinary equational proofs of identifications from a positive diagram. Thus the existence of some syntactic enumeration follows from general methods.

Here the rules specify which edges to add, how to realize all the comparisons at once, and how to compile proofs into actual OMPs of bounded incidence. In Section~\ref{sec:extension} we locate the free extension \emph{inside} the explicit host. It can be a proper subalgebra even for the two-element input.

\paragraph{Relation to the earlier version.}
Version 0.17 \cite{prev} gave concrete constructions and a classification for sources weakly generated by two finite partitions. It left the general question open. The proof in Sections~\ref{sec:input}--\ref{sec:host} uses neither that classification nor any representation by projections. Part~\ref{part:applications} shows how the two-partition result identifies the derived order using only states in its range of applicability. Part~\ref{part:decisions} addresses the algorithmic limits of \eqref{eq:main-pattern}. The state problem in Part~\ref{part:physical} concerns sources with a given physical realization. The distinction matters even for finite posets.

\section{Soundness and the lattice of polars}\label{sec:host}
\subsection{Why every target respects the rules}
Let \(f:P\to L\) be any weak morphism to an OML. In this proof only, give each address a value \(\nu(x)\in L\). Start with \(f\) on the old labels. For a pair \(B\) write
\[
     w_B=\nu(b_0)'\wedge\nu(b_1)' .
\]
At \(U=U(B,D)\) give the two nodes any orthogonal values with sum \(w_B\wedge w_D\). Taking that element and zero always works, and is the choice made in the formalization.

\begin{lemma}\label{le:sound}
If \(x\ed y\), then \(\nu(x)\perp\nu(y)\).
\end{lemma}
\begin{proof}
Use induction on derivations. Orthogonality is symmetric. For T, the triple has orthogonal images of sum one. If the premises hold, then
\(\nu(x)\le(\nu(a)\vee\nu(b))'=\nu(c)\) and \(\nu(y)\le\nu(c)'\). The initial edge is also valid. N holds since only zero is orthogonal to itself. In C the initial edges hold by construction, and the inference places the two values below \(w_B\wedge w_D\) and its complement.

For M put \(w=w_B,\ t=w\wedge w_D\). The assigned join for \(U\) is \(t\), so that for \(V\) it is \(w\wedge t'\). Thus
\[
              \nu(x)\le w\wedge(w\wedge t')'=t\le w_D .
\]
Here \(t\le w\) gives the middle equality by the dual orthomodular law. This verifies all the rules.
\end{proof}

It follows that \(p\preceq q\) implies \(f(p)\le f(q)\). In particular every pair in \(K_P\) has equal images. The nontrivial converse requires a host in which every underived comparison actually fails.

\subsection{Constructing the lattice}
For \(A\subseteq X\) put \(A^\perp=\{x:x\ed a\text{ for all }a\in A\}\), using this notation also for singletons and lists. Symmetry gives \(A\subseteq A^{\perp\perp}\), hence \(A^{\perp\perp\perp}=A^\perp\) by antitonicity and the same inclusion for \(A^\perp\). Define
\[
                  \LL_P=\{B^\perp:B\in X^2\}
\]
with inclusion as order. We prove the required properties for this specific family of polars.

\begin{lemma}\label{le:ol}
The family \(\LL_P\) is an ortholattice with meet given by intersection and orthocomplement by polarity.
\end{lemma}
\begin{proof}
For \(U=U(B,D)\), the edges of C give \(U\subseteq B^\perp\cap D^\perp\), and the inference gives \(B^\perp\cap D^\perp\subseteq U^{\perp\perp}\). The intersection is itself a polar, that of the concatenation. Consequently
\begin{equation}\label{eq:cover}
               B^\perp\cap D^\perp=U^{\perp\perp},\qquad
               (B^\perp\cap D^\perp)^\perp=U^\perp .
\end{equation}
Setting \(D=B\) shows closure under polarity. The first equality now gives closure under binary intersection. The required join is
\(Y\vee Z=(Y^\perp\cap Z^\perp)^\perp\), least by antitonicity and double-polar closure. The top \(X\) is the polar of \((0,0)\) by T and N. Its polar \(X^\perp\) is the bottom. By N it consists exactly of looped addresses. An address lying in both \(Y\) and \(Y^\perp\) has a loop, so \(Y\cap Y^\perp=X^\perp\), and dually \(Y\vee Y^\perp=X\).
\end{proof}

\begin{lemma}\label{le:om}
The lattice \(\LL_P\) is orthomodular.
\end{lemma}
\begin{proof}
Take \(Y=D^\perp\subseteq W=B^\perp\). With \(U,V\) as in M, formula \eqref{eq:cover} twice gives
\[
               U^\perp=Y^\perp,\qquad V^\perp=(W\cap Y^\perp)^\perp .
\]
Now M is exactly the inclusion \(W\cap(W\cap Y^\perp)^\perp\subseteq Y\). The reverse inclusion follows from \(Y\subseteq W\) and \(W\cap Y^\perp\subseteq Y^\perp\). Thus
\(W\wedge(W^\perp\vee Y)=Y\), the dual orthomodular law. Applying this to the complementary pair of comparable elements proves the ordinary orthomodular law.
\end{proof}

\begin{lemma}\label{le:old}
Define \(j(x)=x^{\perp\perp}\) for each address. The restriction \(e=j|_P\) is a weak morphism, and
\[
                  e(p)\le e(q)\quad\Longleftrightarrow\quad p\preceq q .
\]
\end{lemma}
\begin{proof}
The repeated pair \((x,x)\) represents \(x^\perp\), so \(j(x)\in\LL_P\). For \(Y\in\LL_P\) we have \(j(x)\subseteq Y\) exactly when \(x\in Y\), by double-polar closure. Thus \(j(x)\perp j(y)\) precisely when \(x\ed y\). In particular all old orthogonal pairs have orthogonal images, and \(e(0)\) is bottom.

For \((a,b,c)\in\TT(P)\) the three old pair edges give \(j(c)\subseteq a^\perp\cap b^\perp\). Conversely if \(x\ed a,b\), every \(y\ed c\) satisfies \(x\ed y\) by T. Hence
\[
                 j(c)=a^\perp\cap b^\perp=(j(a)\vee j(b))^\perp .
\]
Use \((a,0,a')\) to obtain preservation of orthocomplements and then of the top. Substituting \(c=(a\op b)'\) gives \(e(a\op b)=e(a)\vee e(b)\) in the host. For each finite pairwise orthogonal family its partial join is below the complement of the next member, so binary preservation iterates. Finally \(e(p)\le e(q)\) is equivalent to \(e(p)\perp e(q')\), which is exactly \(p\ed q'\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Lemmas~\ref{le:sound} and \ref{le:old} give (c). Thus \(\preceq\) is a preorder extending the original order, and \(K_P\) is exactly the equality kernel of \(e\). If it is diagonal then \(e\) is injective. If it contains a pair of distinct elements then Lemma~\ref{le:sound} rules out every weak embedding. A preorder has equal principal upsets at two points exactly when they are mutually comparable in both directions. This proves (a). For (b), reflection by any witness forces \(p\preceq q\Rightarrow p\le q\). Conversely if this implication holds then \(e\) reflects order, and hence is injective.
\end{proof}

The construction of \(e\) needs no choice principle. The witness \(\LL_P\) has at most \(\max(|P|,\aleph_0)\) elements for well-orderable \(P\), since it is an image of pairs of finite trees. The single-element case is included. Taking the entire lattice of arbitrary double polars instead would require a separate orthomodularity argument.

\subsection{The free extension inside the host}\label{sec:extension}
\begin{proposition}\label{th:extension}
Every weak morphism \(f:P\to L\) extends along \(e\) to a bounded OML homomorphism \(h:\LL_P\to L\). Extensions correspond bijectively to the choices of orthogonal values in the proof of Lemma~\ref{le:sound}. If \(L\) is nontrivial, there are at least two extensions. The sub-OML generated by \(e[P]\) is a retract of \(\LL_P\), and on that sub-OML the extension is unique.
\end{proposition}
\begin{proof}
Fix a valuation \(\nu\) as in Lemma~\ref{le:sound}. Define \(h(B^\perp)=w_B\). If \(B^\perp\subseteq D^\perp\), both addresses in \(U(B,B)\) belong to \(D^\perp\). Their values are below \(w_D\) by soundness. The join of those values is \(w_B\), giving \(w_B\le w_D\). This proves well-definedness and monotonicity.

Apply \eqref{eq:cover} with \(D=B\). The polar of \(B^\perp\) is represented by \(U(B,B)\), whose assigned join is \(w_B\). It follows that \(h\) preserves complements. With \(B,D\) arbitrary the same identity gives
\[
  h\big((B^\perp\cap D^\perp)^\perp\big)
       =w_{U(B,D)}=(w_B\wedge w_D)' .
\]
Hence \(h\) preserves meets and, by duality, joins. The top is represented by \((0,0)\), so both bounds are preserved. The repeated pair \((x,x)\) represents \(j(x)^\perp\), whence \(h(j(x))=\nu(x)\). Thus \(he=f\), and generation gives uniqueness on the indicated subalgebra.

Conversely, from any extension \(h\) recover \(\nu(x)=h(j(x))\). The points of \(U(B,D)\) are orthogonal by C. Their join is \(B^\perp\cap D^\perp\) by \eqref{eq:cover}. Since
\(B^\perp=j(b_0)^\perp\cap j(b_1)^\perp\),
applying \(h\) gives the required split and recovers \(h(B^\perp)=w_B\). Thus the two constructions are inverse.

Use the rules \((t,0)\) everywhere or \((0,t)\) everywhere for the prescribed join \(t\). At \(U(B,B)\) for \(B=(0,0)\) these give \((1,0)\) and \((0,1)\), distinct when \(L\) is nontrivial. Finally apply the first rule to \(f=e\) in \(\LL_P\). Induction over the addresses puts all the assigned values in the generated subalgebra. Hence all \(w_B\) lie there as well. The resulting endomorphism fixes that subalgebra pointwise.
\end{proof}
In particular the indicated subalgebra has the universal property of the free extension. The construction of the test never requires a word-problem oracle for this algebra.

\section{Finite marked obstructions}\label{sec:obstr}
\subsection{Using just old incidences}
A finite pattern is a finite set of symbols, a list of triples (repetitions allowed) and two marked symbols. An occurrence in \(P\) maps the symbols to old labels so as to carry each triple into \(\TT(P)\). Only the marks need to be distinguished. We now construct pattern families without testing any unknown lattice.

For \(h\ge0\) set \(m_h=(6^{h+1}-1)/5\). Form a finite list \(\FF_h\) as follows.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Use all triple systems, represented by subsets of ordered triples on at most \(6m_h+6\) symbols. Require symbols named \(s,t,\ol s,\ol t,o,i\) and the triples
\[
                      (o,o,i),\qquad(s,\ol s,o),\qquad(t,\ol t,o).
\]
The six designations need not be distinct in the pattern.
\item Use just the triples in the system for T. Work on addresses of depth at most \(8m_h\) over these symbols. Include the system with marks \(s,t\) if \(s\ed\ol t,\ t\ed\ol s\) both have derivations of height at most \(h\). Initial edges have height zero. Reversal of an edge is free. All addresses displayed in used rule instances, including intermediate constructors, must be within the bound.
\end{enumerate}

\begin{theorem}[Complete obstruction family]\label{th:patterns}
An OMP \(P\) admits a weak embedding into an OML if and only if no member of \(\bigcup_{h\ge0}\FF_h\) occurs in \(P\) with its two marks distinct in the image.
\end{theorem}
\begin{proof}
An occurrence sends \(o,i\) to \(0,1\) and the barred symbols to the complements of their partners. Substitution into trees and derivations preserves all rules. Thus distinct images of the marks give an off-diagonal pair of \(K_P\).

Conversely a pair \(s\ne t\) in \(K_P\) gives two derivations of some common height bound \(h\). Each proof tree has at most \(m_h\) nodes since each rule has at most six premises. Keep the old symbols of triples cited in these nodes and the six designated entries (identifying coincident names as needed). Each node cites at most one triple. This uses at most \(6m_h+6\) symbols. For the old initial edges choose a witnessing third entry. Add the three required triples.

Mark a constructed address whenever it is explicitly specified as a constructor output in a rule used in either proof. Include the intermediate pair \(U\) as well as \(V\) in M. An arbitrary argument substituted for a variable needs no mark solely on that account. At most \(8m_h\) different constructed addresses are marked. Recursively replace every unmarked constructed address by the old \(s\), and also every omitted old label by \(s\). At marked constructors apply the substitution to all four arguments and keep the bit. Every used instance remains an instance because all explicitly required constructors were marked. Shared arguments are changed consistently. No premise requires distinctness. The depth after substitution is at most the number of marked addresses, since depth strictly decreases down an original branch. These finite derivations are therefore tested in step (2). The retained old symbols give the required occurrence.
\end{proof}

If only subdiagrams with injective occurrences are desired, take all quotients of each finite pattern by equivalence relations keeping the two marks distinct. Use the images of its triples. An occurrence with distinct marks factors through its image, proving the same criterion for injective occurrences of this modified list. Such a partial incidence diagram need not itself be an OMP.

\subsection{Finite OMPs of bounded incidence}\label{sec:signed-diagram}
We give a second presentation of the obstruction family. Its members are actual finite OMPs. Here the maps to \(P\) may identify unmarked elements.

For triples on distinct atom labels within each triple, join two labels by an edge when they are in a common triple. Suppose that each edge has exactly one common neighbor of its endpoints, the listed third point. The signed poset has bounds, the labels as atoms and their formal duals as coatoms, with \(a<b'\) exactly on edges. It is an OMP. An edge \(ab\) in \(abc\) gives \(a\op b=c'\) because the only proper common upper bound is \(c'\). Dually \(a'\wedge b'=c\) and \(a\op c=b'\), verifying orthomodularity. The other orthogonal pairs involve zero or complementary elements. Any assignment of the triples as orthogonal unit partitions in an OMP therefore extends by complements and bounds to a weak morphism. In particular assignments may have coincident values.

\begin{lemma}\label{le:eq}
The six triples
\[
            abc,\quad def,\quad adg,\quad beh,\quad cfy,\quad ghx
\]
define a signed OMP. In every assignment to an OML the terminal values satisfy \(x=y\). Every common value in an arbitrary OMP extends to an assignment.
\end{lemma}
\begin{proof}
The two groups of triples \((abc,def,ghx)\) and \((adg,beh,cfy)\) are each internally disjoint. Opposite groups meet in a single letter except that \(x,y\) are separate terminals. A triangle using more than one triple would require three pairwise intersecting triples with three different intersection letters. This is impossible in the bipartite incidence of the two groups. Neither terminal shares a neighbor with the other.

In the OML put \(u=a\vee e\), so \(b,d\le u'\). Whenever \(p,r\le u\) and \(q,s\le u'\), we have
\[
               (p\vee q)\wedge(r\vee s)=(p\wedge r)\vee(q\wedge s).
\]
Indeed \(v\mapsto u\vee v\) is an interval isomorphism \([0,u']\to[u,1]\) with inverse \(w\mapsto u'\wedge w\), by orthomodularity and its dual. Write \(A=p\wedge r,\ B=q\wedge s\). The left side lies below \(u\vee B\) and \(u'\vee A\) by that isomorphism and its counterpart for \(u'\). Their meet is \(A\vee B\), since the two upper bounds are obtained from \(A\vee B\) by adjoining respectively \(u\wedge A'\) and \(u'\wedge B'\), orthogonal members of \([0,(A\vee B)']\). Use the same isomorphism at \(A\vee B\). The reverse bound is immediate.

Consequently
\[
\begin{split}
  y&=c'\wedge f'=(a\vee b)\wedge(d\vee e)\\
   &=(a\wedge e)\vee(b\wedge d)=(a\vee d)\wedge(b\vee e)=g'\wedge h'=x.
\end{split}
\]
For the extension of \(x=y=t\) use \(a=t,\ e=1,\ c=g=t'\), and \(b=d=f=h=0\).
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1.36cm,y=.8cm,every node/.style={font=\small}]
\foreach \y in {1,2}{\draw[ink,line width=.9pt] (-.28,\y)--(2.29,\y);}
\foreach \x in {0,1}{\draw[teal,line width=.9pt] (\x,-.28)--(\x,2.28);}
\draw[ink,line width=.9pt] (-.28,0)--(1.75,0);
\draw[teal,line width=.9pt] (2,.35)--(2,2.28);
\foreach \i/\j/\t in {0/2/a,1/2/b,2/2/c,0/1/d,1/1/e,2/1/f,0/0/g,1/0/h}{
 \node[fill=white,inner sep=2.6pt] at (\i,\j) {\(\t\)};}
\node[draw=ink,circle,fill=white,inner sep=1.8pt] at (1.76,0) {\(x\)};
\node[draw=teal,circle,fill=white,inner sep=1.8pt] at (2,.38) {\(y\)};
\node[anchor=west,align=left,text width=8cm] at (2.9,1) {Each row and each column is a triple of sum one. The two terminals at the last corner are different source atoms. The lattice laws force their images to coincide.};
\end{tikzpicture}
\end{center}
This gives a nonembeddable OMP with ten atoms, six triples and twenty-two elements. Its maximum number of blocks at one atom is two. The same forced equality is the six-slot example in \cite[Section~15]{prev}. The labels there are obtained by taking \((a,b,c)=(a_1,a_2,a_3)\), \((d,e,f)=(b_1,b_2,b_3)\), \((g,h,y)=(d_1,d_2,d_3)\). Here the extension for each common value lets us connect repeated occurrences.

\begin{theorem}\label{th:marked}
One can compute a sequence of two-marked finite height-three OMPs, with three atoms per maximal Boolean block and at most three blocks at each atom, such that \(P\) admits a weak embedding into an OML exactly when every weak morphism from any member of the sequence into \(P\) identifies its two marks.
\end{theorem}
\begin{proof}
In Theorem~\ref{th:patterns} discard patterns with \(s=t\), which cannot distinguish their marks, and discard unused symbols in the other patterns. Make every entry of every triple a separate atom, even if two entries name the same symbol. Make a disjoint triple on each set of three occurrences. For each symbol, list its occurrences and between each successive pair attach a fresh copy of Lemma~\ref{le:eq} with those occurrences as \(x,y\). Mark any one occurrence of each of \(s,t\). The number of triples at an occurrence is at most three, and at a private letter at most two. Each occurrence belongs to its own original triple.

These triples have the unique-triangle property. Private letters of distinct copies are never adjacent. A triangle using a private letter and two nonprivate ones is impossible because no private letter sees both terminals. All remaining triangles either lie within one copy or are disjoint occurrence triples. Each edge occurs only once. The signed poset is thus an OMP as above, of height three with all maximal blocks ternary.

If a pattern occurs with distinct marks in \(P\), use its values on all occurrences. The extension part of Lemma~\ref{le:eq} gives a weak morphism of this signed OMP to \(P\) distinguishing its marks. Conversely, if \(P\) has a weak embedding, compose a proposed morphism with it. In the OML every occurrence chain has a single value. The values then satisfy the original pattern, whose two finite derivations force the two marked values equal by the soundness proof. That proof only needs the given unit triples. The bounding and complementary triples give the intended meanings of the six designated entries. Injectivity in the target gives equality of the marks already in \(P\).
\end{proof}

The two marks keep track of the required identification. An equality between private or unmarked letters may hold already in \(P\). Thus the mere existence of a weak morphism from a nonembeddable OMP does not suffice.

\section{Forced comparison and the two kites}\label{sec:kite}
A small example separates parts (a) and (b) of Theorem~\ref{th:main}. Use the signed diagram on
\[
              abp,\quad acq,\quad bdr,\quad ces,\quad deh,\quad fpu,\quad frw,\quad fsx .
\]
It is a shortened part of Harding's kite \cite[Lemmas 7.5--7.6]{H96}. Checking the pairs gives precisely the listed triangles and one triangle per edge. Here \(f,b\) are distinct atoms. Take \(B=(p,r)\), \(D=(b',b')\), \(U=U(B,D)\), \(V=U(B,U)\). Start with the initial edges of T and C. For each of the two entries \(v\) of \(V\), do the following.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Since \(b\ed p,r,b'\) and \(v\ed U\), rule C gives \(b\ed v\).
\item Since \(v\ed b,p\) and \(c\ed a\), use \(bpa\) to get \(v\ed c\). From \(v\ed b,r\) and \(e\ed d\) use \(brd\) to get \(v\ed e\).
\item Use \(v\ed c,e\) and \(f\ed s\) in \(ces\) to get \(v\ed f\).
\item Both entries now give \(f\ed V\). Together with \(f\ed p,r\), rule M gives \(f\ed b'\).
\end{enumerate}
Every weak morphism to an OML sends \(f\) below \(b\). No order-reflecting weak embedding exists.

\paragraph{A six-point representation.}
The same computation works when the ninth triple \(fqz\) is restored with \(z\) fresh. The resulting diagram is the single kite in \cite[Figure~1, p.~1859]{H96}. In the order \(a,b,c,d,e,f\) of that figure, its named points are \(f,a,b,c,d,e\) here. Both diagrams have a weak embedding into the Boolean algebra on six points. Read each column of the table as the subset of rows in which its entry is one.
\begin{center}
\small
\begin{tabular}{@{}r*{14}{c}@{\hskip 10pt}c@{}}
\toprule
 &$a$&$b$&$c$&$d$&$e$&$f$&$h$&$p$&$q$&$r$&$s$&$u$&$w$&$x$&\textcolor{teal}{\(z\)}\\
\midrule
1&0&0&0&0&0&0&1&1&1&1&1&0&0&0&0\\
2&0&0&1&1&0&0&0&1&0&0&0&0&1&1&1\\
3&0&1&0&0&1&0&0&0&1&0&0&1&1&1&0\\
4&0&1&1&0&0&0&1&0&0&0&0&1&1&1&1\\
5&0&1&1&0&0&1&1&0&0&0&0&0&0&0&0\\
6&1&0&0&0&1&0&0&0&0&1&0&1&0&1&1\\
\bottomrule
\end{tabular}
\end{center}
Each row selects one point in every triple. The fifteen columns, their complements and the two constants are all different. Deleting the last column gives the shorter example. In both representations \(f\) is the singleton \(\{5\}\) and \(b\) is \(\{3,4,5\}\). The extra comparison is strict.

\paragraph{The double kite.}
Take two copies of the full diagram with \(f\) common. Join the two copies of \(b\) in a new triple with a fresh point. This gives 30 atoms and 19 triples. An edge involving the fresh atom has its unique triangle in the new triple. The two copies of \(b\) have no common neighbor in the union since neither is adjacent to \(f\). No new triangle arises. In every target the two upper bounds for the image of \(f\) are orthogonal, so \(f\) maps to zero. This is the obstruction in \cite[Theorem~5.12]{HW} and \cite[Figure~2 and Lemma~7.6]{H96}. Harding's Theorem~7.7 joins three double kites, even ruling out a weak morphism to a nontrivial OML. The observation about Figure~1 alone at the end of \cite[Section~7]{H96} needs the distinction between the two conventions. The table above gives an injection preserving the specified joins on that single kite, while the forced comparison excludes order reflection. The script \texttt{check\_diagrams.py} checks the triangle conditions and the signatures.

\section{An executable stream with a formal proof}\label{sec:stream}

Here is a second enumeration of the obstructions. It has a short formal proof of coverage and also accepts a certificate directly. In particular the proof of the old-pattern characterization can be checked independently of the numerical bounds of Section~\ref{sec:obstr}.

An instruction instantiates one conclusion of one of the rules in Section~\ref{sec:input}, or reverses an edge. Its data are concrete natural-number labels and finite addresses over them. An old seed declares its entire witnessing triple. Each instruction specifies a list of antecedent edges, one output edge and either one or zero required old triples. In a valid transcript each antecedent occurs among the preceding outputs. The implementation stores the most recent instruction first.

A certificate consists of \(s,t,\ol s,\ol t,o,i\in\mathbb N\) and two transcripts. Accept when they are valid and contain respectively the output edges \(s\ed\ol t\) and \(t\ed\ol s\). Print just \(s,t\) and the list of required old triples together with \((o,o,i),(s,\ol s,o),(t,\ol t,o)\). Let \(F_n\) be this output for the \(n\)-th certificate, with a blank for a failed check. Blanks impose no restriction.

\begin{theorem}[Verified stream]\label{th:stream}
For every OMP \(P\),
\[
 \begin{split}
 P\text{ weakly embeds into an OML}
 \quad\Longleftrightarrow\quad
 &\text{for every nonblank } F_n=(s,t,R) \text{ and every } g,\\[-2pt]
 &g[R]\subseteq\TT(P)\quad\Longrightarrow\quad g(s)=g(t).
 \end{split}
\]
It suffices to test \(g\) injective on the labels used in \(R\). In fact, for every \(a,b\in P\), membership of \((a,b)\) in \(K_P\) is equivalent to an injective occurrence of some printed pattern with marked images \(a,b\). Equal marks are allowed in this last assertion.
\end{theorem}
\begin{proof}
Given an occurrence, relabel every address in the transcripts by \(g\), extended arbitrarily to unused symbols. Each required triple holds. Induction along the transcripts gives the derived edges. The three designated triples recover zero and the two complements. Thus the two marked images lie in \(K_P\).

Conversely, take two finite derivations witnessing \((a,b)\in K_P\). Replace each old seed by one citing a particular witnessing triple. Concatenate the transcripts of the premises before the instruction for each conclusion. This gives a transcript for each derivation, valid after any uniform relabeling. Name the finitely many old labels in the required triples and the six designated entries by distinct natural numbers. All other old labels in addresses may receive the same default number. The inverse on named labels gives an occurrence, injective on the printed symbols, with the desired images. The characterization follows from Theorem~\ref{th:main}.
\end{proof}

\paragraph{A total indexing.}
Walk along the antidiagonals of \(\mathbb N^2\), starting at \((0,0)\), moving from \((x+1,y)\) to \((x,y+1)\), and from \((0,y)\) to \((y+1,0)\). Induction on \(x+y\) and then on \(y\) shows coverage. With this pairing one can list products and finite lists, using the first coordinate for the list length. To code addresses by finite words, use \(n+2\) for leaf \(n\), and \(0,1\) for the internal bits, in prefix order. Reading the word backwards with a stack decodes every legal address. Defaults on other words do not affect coverage. Finite products, the finite set of instruction types and two finite lists now give the promised total enumeration. Its order is chosen for proof simplicity. Indices can grow very rapidly.

\paragraph{Finite input.}
Given a complete point list, decidable equality and the exact triple table, test the nonblank \(F_n\) at stage \(n\) by enumerating assignments on its used symbols. Reject when some assignment preserves every triple and distinguishes the marks. Every stage terminates. The embedding condition is that no stage rejects.

\subsection{A certificate for the six triples}
For the triples of Lemma~\ref{le:eq} we show the calculation of \(y\ed g\). It uses both applications of rule M shown below. Put
\[
 A=(a,a),\; E=(a,e),\; H=U(A,E),\; B=U(A,H),
 \; D=(g,g),\; J=U(B,D),\; V=U(B,J).
\]
For \(r\) in \(B\), the initial edges give \(r\ed a,H\). Both \(b,d\) are adjacent to \(a,e\). Thus C for \(H\) gives \(b,d\ed r\). From \(r\ed a,b\) and \(y\ed c\), T gives \(r\ed y\). We have proved \(y\ed B\), and also \(a,d\ed B\).

For \(v\) in \(V\), we have \(v\ed B,J\). From \(a,d\ed B,D\), rule C for \(J\) gives \(v\ed a,d\). Now \(v\ed A,B\), so M on \(A,E\) gives \(v\ed e\). The triple \(def\), together with \(y\ed f\), gives \(v\ed y\). Finally \(y\ed B,V\) implies \(y\ed g\) by M on \(B,D\).

Swapping \(a,b\) and \(d,e\) and interchanging \(g,h\) gives \(y\ed h\). From \(ghx\) we get \(y\ed x'\). Reading the rectangle by columns instead of rows gives \(x\ed y'\). The checked transcripts have 100 instructions each, counting edge reversals. The 55 triple requests including the three designated triples reduce to the six given triples and those three up to permutation and repetition. The kernel checks both acceptance and the containment of all requests in the permutations of those nine triples. The conclusion holds in every target universe.

\section{Formal statements and reproducibility}\label{sec:formal}
The source \texttt{Problem9.lean} uses Lean 4.19.0 with its default initial environment. Its companion modules use only the preceding files. There is no Mathlib dependency. The following names are relative to the namespace \texttt{Problem9}.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Content\\
\midrule
\texttt{OMP.standard} & The orthogonal difference yields the usual required meet.\\
\texttt{OML.asOMP}, \texttt{OMP.withMeets} & The lattice and poset definitions agree.\\
\texttt{Weak.finite} & Preservation of all finite pairwise orthogonal sums.\\
\texttt{Edge}, \texttt{Separated} & The input rules and diagonal condition.\\
\texttt{Sound.necessary} & Necessity for targets in any universe.\\
\texttt{Host.lattice}, \texttt{Host.weak} & Actual lattice operations, OM law and old operations.\\
\texttt{Host.comparison} & One morphism realizes exactly the derived order.\\
\texttt{problem9} & The weak embedding equivalence.\\
\texttt{forced\_iff}, \texttt{order\_reflecting} & Forced comparisons and the stronger embedding test.\\
\bottomrule
\end{tabular}
\end{center}
The witness has the same universe level as the input. A derivation is an inductive proof of an edge. In the T seed the code uses \(a\perp b\) directly, equivalent to the existence of a third entry of a triple, by the OMP sum axiom. The kernel's axiom report for \texttt{problem9} lists only \texttt{propext} and \texttt{Quot.sound}.

\paragraph{Additional checked statements.}
The tests in \texttt{Patterns.lean} and \texttt{Stream.lean} give Theorem~\ref{th:stream}. The file \texttt{Literal.lean} takes as input only the original preservation of complements and the least-upper-bound assertion for every old finite pairwise orthogonal list. It proves equivalence with \texttt{Weak} and the following results. The left side is the existence of an injective map with exactly those two preservation requirements.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Right side\\
\midrule
\texttt{original} & \(K_P=\Delta_P\).\\
\texttt{original\_stream} & Every printed pattern forces its marks equal.\\
\texttt{original\_injective} & The same, testing only injective occurrences.\\
\texttt{original\_finite} & Every stage returns false on an accurate finite table.\\
\bottomrule
\end{tabular}
\end{center}
The finite input contract is a complete list of points, a default point, decidable equality and an exact table of ordered triples. In the namespace \texttt{Problem9.Patterns.Stream}, the function \texttt{reject} uses those data without invoking the poset axioms. The proof of correctness uses the precondition \texttt{Accurate}. It does not test an arbitrary input for the OMP axioms.

The theorem \texttt{necessary\_anywhere} accepts any target universe. The file \texttt{Rectangle.lean} checks the six-triple calculation of Section~\ref{sec:stream} using kernel reduction and proves equality of the images in every target. A supplied certificate can be checked directly. The declarations \texttt{original}, \texttt{original\_finite} and the rectangle equality use only \texttt{propext} and \texttt{Quot.sound}. In \texttt{original\_stream} and \texttt{original\_injective}, classical decidable equality for renaming a finite list over arbitrary \(P\) adds \texttt{Classical.choice}. The corresponding versions with supplied decidable equality in \texttt{Patterns.lean} avoid this axiom.

The existential semidecision statement \texttt{Patterns.Stream.semidecide} also uses classical logic. The universal stage statement \texttt{original\_finite} needs only the two axioms reported above. The finite enumeration is designed to make coverage easy to verify. There is no claim of an efficient search.

The file \texttt{Extension.lean} proves Proposition~\ref{th:extension} in the namespace \texttt{Extension}. The results \texttt{Split.hom}, \texttt{Hom.valuation} and \texttt{recovered} relate splits to homomorphisms. The declarations \texttt{different}, \texttt{retraction} and \texttt{universal} in the same namespace give nonuniqueness, the retraction and the free extension. This implementation uses \texttt{Classical.choice} to select a representing pair for an element of the host in defining a homomorphism. The criterion and the construction of the host do not require that selection.

Run \texttt{python3 lean/recheck.py --verbose} from the reproducibility archive with Lean 4.19.0 available. It compiles the six modules in dependency order in an empty directory, treats warnings as errors and compares the axiom and evaluation reports with the recorded output. In particular it rechecks both 100-step certificates, including reversals, and the list of requests. No compiled objects are supplied or needed.

The mathematical proofs outside these six modules include the depth bounds in Section~\ref{sec:obstr}, conversion to OMPs of bounded incidence, and Parts~\ref{part:applications}--\ref{part:greechie}. The formalized six-triple equality concerns all assignments into targets. The check that the signed diagram is an OMP and the count of two-valued states are separate.

\division{Computing the forced order in examples}{Applications to sources}\label{part:applications}
We now compute the effect of the criterion in three settings. A cover gives a construction from local lattices. Two generating partitions make two-valued states sufficient to read the entire forced order. Factor pairs illustrate how all weak morphisms can collapse through a small Boolean algebra even for a large source. The cover and two-partition results here revise \cite[Sections~1--3 and 9--15]{prev}. The factor-pair calculation and its relation to the forced order are additions.

\section{Gluing along a finite Boolean boundary}\label{sec:glue}
Two elements of an OML \emph{commute} when they belong to a common Boolean subalgebra. Equivalently, one splits as the orthogonal join of its meets with the other element and its complement. We use the standard commutant decomposition, the Foulis--Holland distributivity theorem and the Boolean calculus for a finite commuting family \cite{kal}. An element commuting with every element of an OML is \emph{central}. A two-valued state on an OMP is a map to \(\bb=\{0,1\}\) taking \(1\) to one and additive on orthogonal sums. It is exactly a weak morphism to \(\bb\).

Fix a nontrivial OMP $P$ covered by a finite family of sub-OMPs $P_i$. Use its actual order, complements and partial sums. Impose the following conditions.
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item Every orthogonal pair in $P$ has its sum computed within a single $P_i$ containing its operands.
\item Each $P_i$ has a finite Boolean subalgebra $B_i$, and $P_i\cap P_j\subseteq B_i\cap B_j$ for $i\ne j$.
\item Each $b\in B_i$ is compatible with every $p\in P_i$ \emph{in $P_i$}, meaning that they admit a common orthogonal decomposition there.
\item On the set $B=\bigcup_iB_i$ there is a family $\Omega$ of assignments to $\bb=\{0,1\}$ that restrict to Boolean homomorphisms on each $B_i$, agree on repeated labels, and separate distinct elements of $B$.
\end{enumerate}
The $B_i$ need not form a single Boolean subalgebra of $P$. In (d) no state on all of $P$ is required. It follows that each atom of each $B_i$ is selected by at least one assignment, since it is distinguished from zero. Write $\beta_i(w)$ for the unique $B_i$ atom selected by $w$. For two boundary labels let $[b]=\{w:w(b)=1\}$. In a separate refinement we require $[b]\subseteq[c]$ to imply $b\le_P c$. In (d) we require only injectivity of this encoding.
\subsection{Construction of the lattice}
\begin{theorem}\label{central}
Under (a)--(d), $P$ weakly embeds into an OML if and only if every $P_i$ does. Given finite local target OMLs, a finite target suffices. If the local weak embeddings reflect order and $[b]\subseteq[c]$ implies $b\le_P c$ for boundary labels, the global weak embedding can be chosen to reflect order.
\end{theorem}
\begin{proof}
Necessity of local representability is restriction. For sufficiency choose embeddings $f_i:P_i\longrightarrow N_i$ and replace $N_i$ by the sub-OML generated by $f_i(P_i)$. The image of each $b\in B_i$ is central there. Indeed a common orthogonal decomposition in the source maps to such a decomposition in the target. In an OML the elements commuting with one fixed $c$ form a sub-OML, since they are precisely the orthogonal sums of a part below $c$ and a part below $c'$, with coordinate operations and relative complements in the two intervals. Here the commutant contains all generators. Write
\[
 N_{i,\beta}=[0,f_i(\beta)],\qquad
 N_i\simeq\prod_{\beta\in\operatorname{At}(B_i)}N_{i,\beta}.
\]
This is the usual decomposition over a finite central partition. Each coordinate map takes $x$ to $x\wedge f_i(\beta)$. The coordinate with a nonzero atom is nontrivial, even when it is only $\bb$.
   
For $w\in\Omega$ form an OML
\[
 M_w=\mathop{\hs}_{i} N_{i,\beta_i(w)}.
\]
The horizontal sum identifies all zeros and all units. Besides these bounds, elements from different summands are incomparable, with meet $0$ and join $1$. Complements and all local operations are retained. The orthomodular law holds since every comparison not involving a bound lies inside a single summand. Map a label $p\in P_i$ to its $f_i$-image in the $\beta_i(w)$ coordinate and then to the $i$th summand of $M_w$. A boundary label has exactly the bound determined by $w$, so (b),(d) give well-definedness. The coordinate maps and inclusions preserve orthogonal sums and complements, and (a) gives a morphism on $P$. Combine the morphisms into a single map
\[
 P\longrightarrow\prod_{w\in\Omega}M_w. \tag{G}\label{eq:glue}
\]

All local labels are separated because every atom coordinate of $f_i$ occurs in at least one factor. Boundary labels are separated by (d). Suppose now that $p$ and $q$ are unequal, have no common piece, and $p\in P_i\setminus B_i$. Some coordinate of $f_i(p)$ is neither zero nor one. Otherwise $f_i(p)$ is the join of whole $B_i$ atoms, hence equals $f_i(b)$ for a boundary $b\in B_i$, contrary to injectivity. Select a $w$ giving such an interior coordinate. The other label, coming from a different summand in $M_w$, cannot equal it. This proves \eqref{eq:glue} injective.
   
For finite targets choose a finite separating $\Omega$ (there are only finitely many assignments to the finite union $B$). In terms of the generated local targets the actual number of elements of the displayed target is
\[
 \prod_{w\in\Omega}\left(2+\sum_i\bigl(|N_{i,\beta_i(w)}|-2\bigr)\right).
\]
This bound need not be minimal.
   
For the last assertion, let $U_i(p)$ be the union of $B_i$ atoms on which $f_i(p)$ has a nonzero coordinate and $L_i(p)$ the union on which it has unit coordinate. Local reflection gives $L_i(p)\le_P p\le_P U_i(p)$. A comparison in \eqref{eq:glue} of two labels in a common piece holds in each of its atom coordinates, so implies a source comparison. For labels having no common piece, $p\in P_i,q\in P_j$, a comparison in \eqref{eq:glue} implies in every $M_w$ that the left coordinate is zero or the right one is one because these coordinates are in different horizontal summands. It follows that $[U_i(p)]\subseteq[L_j(q)]$. The boundary assumption and transitivity give $p\le_P q$.
\end{proof}
\paragraph{What follows from classical amalgamation.}
Bruns and Harding's strong Boolean amalgamation theorem for OMLs \cite[Theorem~5, Sec.~7]{bh} already implies bare existence under (a), (b) and (d), without (c). See also \cite[Theorem~3.17]{HW}. Start with $K=2^{\Omega}$ containing the injectively labelled boundaries $b\mapsto[b]$. At step $i$, amalgamate the current OML and a renamed copy of $N_i$ over the two copies of $B_i$. The restriction of $f_i$ to $B_i$ is a Boolean embedding since it preserves disjoint sums and complements. Strong amalgamation makes the two image algebras intersect \emph{exactly} in $B_i$. In particular, a new private label cannot collide with an earlier label, including any previously installed boundary because its local injectivity excludes every $B_i$ label. The maps agree on all repeated labels by (b), and (a) proves global orthogonal additivity. If the local targets are finite, take finite $\Omega$. The construction in \cite[Sec.~7]{bh} for a finite common Boolean algebra embeds both factors in an OML of ideals of their union poset, hence gives finite amalgams of finite inputs. This also accounts for finite existence.

To see how this proof yields order reflection, observe that in the union poset every comparison across the two factors goes through the common Boolean algebra \cite[Secs.~2,~7]{bh}, and its order is preserved in the ideal embedding. For labels in two different attached bags, apply this once at the later attachment and once at the earlier one, observing that $K$ belongs to every previous stage. A cross comparison therefore factors through $b_i\in B_i,b_j\in B_j$ with $[b_i]\subseteq[b_j]$ in $K$. Comparisons with a boundary label need at most one such step. Local and boundary reflection give the source comparison. These observations attribute the general existence and order mechanism to the earlier construction. The explicit central formula \eqref{eq:glue} specifies the actual factors and their elementary cardinality without successive ideal completions. No optimality or first existence result is claimed.

\paragraph{Why the interface matters.} The factors of \eqref{eq:glue} need not have any two-valued states, and need not be Hilbert representable. Classical assignments are used only to synchronize \emph{central} coordinates. Without (c) the central decomposition can fail. Without (d) a coordinate of a faithful local map could be lost. The construction is not a free amalgamation property of the variety of OMLs and does not claim that every central boundary must be classical in every target.
\subsection{A nonlattice source separating the two target questions}
\begin{corollary}
There is a finite nonlattice OMP with a two-piece cover satisfying (a)--(d), sharing a four-element central Boolean interface, that weakly embeds in a finite OML but not in any real or complex Hilbert projection lattice.
\end{corollary}
\begin{proof}
For a simple triangle-free cubic graph, form the signed edge poset with bounds $0,1$, one atom $e$ and a coatom $e'$ per edge, with nontrivial interior orders $e<f'$ exactly when $e\ne f$ are incident. Adjacent edges in a star have the third edge of that star as their unique common neighbor because any other would give a triangle. The join of the two atoms is the third coatom, giving orthogonal sums and the orthomodular law for interior comparisons. The poset is an OMP. If there are no four-cycles, distinct nonincident edges have at most one common neighbor, so all atom pairs also have joins because their least common upper bound is either the unique proper coatom or $1$. Duality and the mixed comparisons then give a lattice.

Construct $X$ from two copies of the Heawood graph (the incidence graph of the Fano plane, cubic and of girth six). Remove one edge from each copy and reconnect the four endpoints across the copies with two edges preserving the bipartition. The copies minus their deleted edges remain connected, since every edge lies on a cycle. A crossing cycle must use both cross edges, and in each copy it uses an internal path of length at least five by the original girth. Thus $X$, the signed edge table of the new graph, is a finite OML. In any weak Hilbert model the three edge projections at a vertex sum to $I$. Sum the row equations over the left vertices of the first copy and subtract the sum over its right vertices. Internal edges cancel, the two shores have equal size, and the two distinct cross-edge projections must be equal. No injective Hilbert model exists. The equality is forced by weak preservation alone.

Let $Y$ be the signed edge OMP of $K_{3,3}$. Opposite edges of a four-cycle have two distinct common proper coatoms and no join. But its six perfect matchings yield a weak Boolean embedding because any two different edges are distinguished by a matching selecting one and not the other (avoid an undesired edge in completing a permutation). The equal mixture selects each edge with probability $1/3$, so atoms, coatoms and bounds are distinguished across types. Map each label to its incidence set of matchings, using complements for coatoms.
   
Now take $P=(X\hs Y)\times\bb$, using the horizontal sum of OMPs at their bounds. That sum is again an OMP, since proper elements in different summands are incomparable and not orthogonal, and all other orthogonal joins and decompositions remain local. Its two product pieces $X\times\bb$ and $Y\times\bb$ have common central interface $\bb\times\bb$, with its two atom assignments. All orthogonal pairs occur in one bag. Both pieces have finite OML targets. A missing join in $Y$ persists in $P$ with second coordinate zero, since no element from another summand gives a new proper upper bound there. Theorem~\ref{central} gives the finite OML embedding. Conversely a weak Hilbert embedding of $P$ would restrict on $X\times\{0\}$ to a faithful model on the range of the image of $(1,0)$ because all images lie under that projection and relative complements are preserved by orthogonal additivity. This contradicts the equality of the two cross edges.
\end{proof}

\section{Two partitions and their support}\label{sec:masks}
A \emph{unit partition} is a finite labelled orthogonal family with join one. Zero parts are allowed. Weak generation always uses only complements, bounds and the orthogonal sums available in the indicated structure. The \emph{horizontal sum} of Boolean algebras with two atoms in each of two summands will be denoted by \(\mathrm{MO}_2\). It has six elements. We write \(2^E\) for the Boolean algebra of subsets of \(E\). For a set of assignments specified by OML equations, its presented OML means the term algebra modulo the OML identities and the specified relations. Its use in this part concerns the structure of a universal envelope.

\subsection{Squares and central sectors}
Let $E\subseteq I\times J$ be a nonempty finite bipartite mask. An assignment in a bounded OML is two orthogonal unit partitions $(a_i),(b_j)$, with $a_i\perp b_j$ off $E$. Zero grades and extra orthogonalities on $E$ are allowed. Isolated vertices carry zero. The concrete OMP $P(E)\subseteq2^E$ is generated by the row and column stars using complement and disjoint union. Indeed $X\subseteq Y$ gives the internal difference $Y\setminus X=(X\cup Y')'$. Every disjoint union of two of its events is retained.
\begin{theorem}\label{sq}
Across all OML assignments, the simultaneous noncommutation sets are exactly the unions of edge sets of squares (four-cycles) contained in $E$. Every such set occurs in a finite OML, even for an order-reflecting weak representation of $P(E)$.
\end{theorem}
\begin{proof}
First suppose the edge $(i,j)$ lies in no permitted square. Set $a=a_i$, $b=b_j$, let $u$ be the join of the other row neighbors of $j$, and $v$ the join of the other column neighbors of $i$. The absence of a square gives $u\perp v$. Also $a\perp u$, $b\perp v$, $b\le a\vee u$, $a\le b\vee v$. Write $e=a\wedge b=b\wedge u'$, the latter equality following from $(a\vee u)\wedge u'=a$. Since $v$ commutes with $u'$ and $b$, Foulis--Holland distributivity yields $a\le(b\vee v)\wedge u'=e\vee v$. Orthomodularity gives $a=e\vee(a\wedge e')$ with $a\wedge e'\le v\le b'$, so $a$ commutes with $b$.

Every $e_{ij}=a_i\wedge b_j$ is below its two incident grades and orthogonal to all other grades. Hence it is central in the \emph{generated} OML. Their sum $e$ is central, the pairs all commute on $[0,e]$, and all pairwise cross meets vanish on $[0,e']$. On this latter factor, commuting is equivalent to orthogonality. Thus if $F$ is the actual noncommutation set, use $F$ itself as the permitted mask on $[0,e']$ because the first paragraph proves every edge of $F$ lies in a square of $F$. The zero interval contributes nothing.

Conversely for each square $Q$ in a square cover of $F$, take a six-element $\mathrm{MO}_2$ with one complementary pair for the two row grades and its other complementary pair for the two column grades. All other grades vanish, so exactly the four pairs in $Q$ fail to commute. This assignment is defined on every event of $P(E)$ because restriction to $Q$ sends stars to the two proper row and two proper column subsets or to bounds. These six subsets are closed under complement and disjoint union, and form $\mathrm{MO}_2$ as a partial structure. Combine the restrictions in a product with the inclusion $P(E)\hookrightarrow 2^E$. Noncommutations take the union, and the last coordinate reflects the whole source order. An empty cover needs only the latter coordinate.
\end{proof}
If $E$ is empty, a unital model must be trivial, since each row is orthogonal to the entire column partition. All subsequent statements concern $E\ne\varnothing$.

Let the \emph{square classes} of $E$ be its edge classes under the equivalence generated by placing each square's four edges together. Classes may share vertices. Let $J_i(C)=\{j:(i,j)\in C\}$, define $I_j(C)$ dually, and write $B_T=\bigvee_{j\in T}b_j$, $A_S=\bigvee_{i\in S}a_i$. We work in the OML generated by the two partitions, with no multiplication of projections.
\begin{theorem}\label{centmask}
In the generated OML the square classes give a central partition
\[
 p_C=\bigvee_i(a_i\wedge B_{J_i(C)})=\bigvee_j(b_j\wedge A_{I_j(C)}).
\]
In its $C$-factor every cross pair outside $C$ is orthogonal. If $U(E)$ is the OML presented by the mask assignments, then $U(E)\cong\prod_C U(C)$, each $C$ regarded on its incident vertices.
\end{theorem}
\begin{proof}
Merge all columns of $J_i(C)\ne\varnothing$ into one grade, preserving all other labelled columns separately. The new edge at $i$ cannot lie in a square since a second row $h$ adjacent to that merged column must meet an original neighbor $j\in J_i(C)$, and a second column $l\notin J_i(C)$ at both $i,h$ would give the original square on $i,h$ and $j,l$. Thus $a_i$ commutes with $B_{J_i(C)}$ by the first paragraph of Theorem~\ref{sq}. The empty case is immediate. For fixed $i$ these column sums are orthogonal, and their join dominates $a_i$. Hence in their common Boolean context $a_i$ splits into $a_{iC}=a_i\wedge B_{J_i(C)}$. Dually $b_j$ splits into $b_{jD}=b_j\wedge A_{I_j(D)}$. For $C\ne D$, $a_{iC}\perp b_{jD}$. Indeed, if $(i,j)\notin C$ use $a_{iC}\perp b_j$. Otherwise $(i,j)\notin D$ gives $b_{jD}\perp a_i$. The row and column class sums are both unit partitions and orthogonal across different indices. Their same-index sums therefore coincide. Each commutes with every generator by the respective common refinement, proving centrality in the generated OML. The orthogonality claim follows from the same row-piece formula.

Take the coordinate assignments in $\prod_C U(C)$ with zero at nonincident indices. Each class term $p_C$ is the corresponding coordinate unit, by the splitting formula. These terms isolate each coordinate generator, so the tuples generate the full finite product. Any mask assignment defines homomorphisms $U(C)\to[0,p_C]$ in the generated target. Their product, followed by the inverse central decomposition, factors that assignment. Generation gives uniqueness.
\end{proof}

\subsection{The universal OML envelope for every two-partition mask}
A universal envelope of an OMP $P$ is an OML with a weak map out of $P$ such that every weak map into an OML factors uniquely through an OML homomorphism. The presentations in the preceding subsection concern two named partitions. The issue here is that the actual source $P(E)$ may have further named equalities and disjoint unions. We show that these impose no new relations in an OML target.
\begin{theorem}\label{pot}
An event $X\subseteq E$ belongs to $P(E)$ exactly when there are integer potentials $f_i,g_j$ satisfying
\[
  1_X(i,j)=f_i+g_j\qquad ((i,j)\in E).
\]
Equivalently the alternating sum of $1_X$ along every cycle vanishes. Every mask assignment in an arbitrary OML extends uniquely to a weak morphism on $P(E)$. Hence $U(E)$ is its universal envelope, with injective, order-reflecting canonical map.
\end{theorem}
\begin{proof}
Stars have integral potentials, and complementation and disjoint unions preserve them by subtraction from one and addition. Conversely group rows and columns by their potential values $t,s$. The observed groups form a simple bipartite graph with $t+s\in\{0,1\}$, a subgraph of the doubly infinite path with $R_t$ adjacent to $C_{-t},C_{1-t}$. Each grouped star is a disjoint union of original stars. Peel a leaf in this finite forest, recover its edge-cell as its entire remaining star, and subtract that cell from the opposite star. These differences belong to the concrete OMP, so induction recovers each cell, and $X$ is the disjoint union of those labelled one. Equivalence to cycle balance follows by fixing a potential at one root of each component and propagating along a spanning tree. A nontree edge is consistent exactly when the alternating sum on its fundamental cycle vanishes.

For an assignment in an OML put $A_t=\bigvee_{f_i=t}a_i$ and $B_s=\bigvee_{g_j=s}b_j$. Unobserved pairs of these grouped grades are orthogonal. The grouped graph is square-free, hence all these grades commute by Theorem~\ref{sq}. In their common Boolean context define
\[
 Q(X;f,g)=\bigvee_{t+s=1} (A_t\wedge B_s).
\]
To see independence of potentials use the following observation. If distinct grouped row and column labels $p,q$ lie in $\mathbb Z^k$ with observed $p+q\in S$, where every nonzero ordered difference in $S-S$ has a unique ordered representation, there is no square. A square would repeat the nonzero difference $p_1-p_2$ using $p_1+q_1,p_2+q_1$ and $p_1+q_2,p_2+q_2$, with $q_1\ne q_2$.

Given a second representation $(h,k)$ of $X$, use row labels $(f_i,h_i)$, column labels $(g_j,k_j)$ and $S=\{(0,0),(1,1)\}$. The observation applies, so all these joint coarse grades commute. In this refinement each scalar formula is the sum of exactly the meet-cells marked $(1,1)$ because the scalar row or column grade is the join of the joint grades with the prescribed component, and unobserved cells are zero. Thus both formulas agree. The potentials $1-f,-g$ for $X'$ rename the same grades and exchange zero and one, hence $Q(X')=Q(X)'$.

For disjoint $X,Y$ use their respective potentials as the two coordinates instead. Now $S=\{(0,0),(1,0),(0,1)\}$ has six distinct nonzero ordered differences. In the resulting Boolean refinement, the cells selected by the first and second coordinates are disjoint. The sum-coordinate levels, obtained by joining the joint groups of each fixed total, yield the union of these two sets of cells, since $(f+h,g+k)$ are potentials of $X\cup Y$. Hence $Q(X)\perp Q(Y)$ and $Q(X\cup Y)=Q(X)\vee Q(Y)$. The maps on the stars are the original $a_i,b_j$ by choosing the vertex indicators and zero on the opposite shore. The unit maps to the unit. This proves existence. Uniqueness follows since the stars weakly generate the source.

Apply this construction in $U(E)$ itself to obtain $j:P(E)\to U(E)$. The ordinary set assignment gives a homomorphism $U(E)\to 2^E$ whose composite with $j$ is inclusion, so $j$ reflects order. Every weak map of $P(E)$ gives a mask assignment on the stars and therefore a homomorphism out of $U(E)$. Agreement on the weak source generators proves factorization, and the OML generators give uniqueness.
\end{proof}

\begin{corollary}
The universal envelope of $P(E)$ is $\prod_C U(C)$ for all masks. For each rectangular class $C=I_C\times J_C$ its factor is the coproduct $2^{I_C}*_{\mathrm{OML}}2^{J_C}$. In particular a square-free graph has envelope $2^E$. If the only classes are $s$ singleton edges and $t$ four-edge squares, its universal envelope has exactly $2^s96^t$ elements.
\end{corollary}
\begin{proof}
Use Theorems~\ref{centmask} and~\ref{pot}. On a rectangle the defining datum is just two Boolean homomorphisms, with no forbidden pairs, giving the coproduct by its universal property. Equivalently the traces of all source events lie in the row or column cylinders, since two nonempty cylinders of different orientations intersect. A singleton contributes the two-element algebra, while a $2\times2$ rectangle contributes the free OML on two generators, classically $2^4\times\mathrm{MO}_2$~\cite[p.~29]{hav}. The product counts its universal algebra. Smaller faithful targets may exist.
\end{proof}

\section{The size of the envelope}\label{sec:size-env}
\subsection{Classical factors and the square core}
The envelope can be studied beyond rectangular square classes. Each permitted edge $e=(i,j)$ contributes a central atom $c_e=a_i\wedge b_j$ in $U(E)$ because it survives the scalar model concentrated on $e$, and in the central interval below it all the restricted generators are bounds. Hence, writing $R(E)$ for the complementary interval,
\[
 U(E)\simeq 2^E\times R(E).
\]
Equivalently, $R(E)$ presents the mask together with the relations $a_i\wedge b_j=0$ for \emph{all} pairs. This is stronger than merely imposing those zero-meet relations off the mask, and does not replace the prescribed orthogonalities off the mask. We use a trivial factor for $R(\varnothing)$.

\paragraph{A two-vertex separator.}
Suppose removing a row $u$ and a column $v$ leaves disjoint parts indexed by $t$, with no edges between private vertices of different parts. Write $E_t$ for the mask induced on each part together with $u,v$, discarding originally isolated vertices if necessary. Then
\[
 R(E)\simeq\prod_t R(E_t).
\]
Indeed, in any residual assignment let $z_t$ be the join of all the private grades of part $t$, taking both rows and columns. They are orthogonal across parts. Each $z_t$ commutes with every private grade, hence also with $a_u,b_v$ since each is the complement of the sum of the other grades on its shore. The residual unit outside all $z_t$ is $a_u\wedge b_v=0$. On each $z_t$ the restricted labels give a residual assignment for $E_t$. Conversely insert the local universal assignments in their product and use zero for all grades of a foreign part. The term $z_t$ is the $t$-th coordinate unit, since its complement on that factor is the local seam meet, which vanishes. Thus the tuples generate the product, and the central splitting factors every assignment. This proof applies whether or not $(u,v)$ is an edge. Its classical cell, if present, is counted only once in $2^E$. Gluing two squares along a single edge gives a one-class, seven-edge example whose envelope has $2^7 6^2=4608$ elements.

\paragraph{The overlap calculation.}
For $\pi_h(w)=(w\vee h')\wedge h$ and $d\le h$ one has $w\perp d$ if and only if $\pi_h(w)\perp d$, since $w\vee h'=h'\vee\pi_h(w)$. Suppose $h,u,v$ are pairwise orthogonal, $x\le h\vee u$, $y\le h\vee v$, and $x\perp y$. Then
\[
 \pi_h(x)\perp\pi_h(y).
\]
Indeed inside the commutant of $h\vee v$ we have $\pi_h(y)=(y\vee v)\wedge h$. As $x\perp y,v$, it is perpendicular to this projection, and the equivalence proves the assertion.

\begin{theorem}[Square-core decomposition]\label{peel}
Let $E_*$ be the largest submask in which each edge belongs to at least two squares contained in that submask, and let $s(E)$ be the number of squares. Then
\[
 U(E)\simeq 2^E\times\mathrm{MO}_2^{s(E)-s(E_*)}\times R(E_*).
\]
In particular if $E_*=\varnothing$ the envelope has exactly $2^{|E|}6^{s(E)}$ elements.
\end{theorem}
\begin{proof}
An edge $e=(i,j)$ in no square commutes by Theorem~\ref{sq}. In $R(E)$ its meet is zero, hence its pair is orthogonal. Therefore $R(E)=R(E-e)$ canonically. Suppose next that $e$ belongs to just one square, with rows $i,h$ and columns $j,l$. Set $A=a_i$, $B=b_j$. Then
\[
 \pi_B(A)\le a_i\vee a_h,\qquad \pi_A(B)\le b_j\vee b_l.
\]
For instance, every $k\notin\{i,h\}$ incident to $j$ has no common column with $i$ other than $j$. Apply the overlap calculation to $a_i,a_k$ below their respective neighbor-column sums, with just the common grade $b_j$. It gives $\pi_B(A)\perp\pi_B(a_k)$, hence $\pi_B(A)\perp a_k$. For a row not incident to $j$ the claim is immediate from $\pi_B(A)\le B$. Complementing gives the first bound, and the second is its dual.

In the binary algebra generated by $A,B$ let $z$ be the complement of the join of their four minterms $A^{\epsilon}\wedge B^{\delta}$, with either variable taken directly or complemented. Each minterm commutes with both generators. In the $z$-component all four vanish, so the restrictions of $A,B$ have join $z$, and projecting one onto the other gives the latter. Indeed the complement of the required relative join is a vanishing minterm. It follows by cutting the two projection terms at $z$ that $z\le\pi_A(B)\vee\pi_B(A)$. The two bounds just proved therefore imply
\[
 z\le(a_i\vee a_h)\wedge(b_j\vee b_l).
\]
Now $z$ commutes with $A,B$ and with the two displayed upper bounds $a_i\vee a_h,b_j\vee b_l$ by comparability. It commutes also with $a_h=(a_i\vee a_h)\wedge A'$ and $b_l$ by closure of its commutant, and is perpendicular to every other generator. Thus $z$ is central in the \emph{whole} generated algebra.

On $z$ only the two binary partitions in the square can remain. The four minterms are zero. If the component is nontrivial the four proper events and bounds give exactly $\mathrm{MO}_2$, since all cross meets are zero and all cross joins are the unit. This component occurs in $R(E)$ when we concentrate the assignment on the square using the two different Boolean blocks of $\mathrm{MO}_2$. On $z'$ the pair $A,B$ commutes, and its cross meet is zero by the residual relations. Hence the complementary factor obeys the extra perpendicularity at $e$. Conversely every residual assignment of $E-e$ has $z=0$ and so factors through this complement. The restricted generators generate it. We obtain $R(E)\simeq\mathrm{MO}_2\times R(E-e)$.

Repeatedly delete edges lying in at most one surviving square. Every submask in which all edges lie in at least two squares survives every deletion, and the terminal mask itself has that property. This proves existence and independence of the largest $E_*$. Exactly one square is lost each time the nontrivial factor is removed. All other deletions lose none. This proves the formula.
\end{proof}

\subsection{A finite--infinite dichotomy for closed-neighborhood masks}
For a finite nonempty simple undirected graph $G=(V,H)$ take the two shores to be copies of $V$ and set $B_G=\{(i,i):i\in V\}\cup\{(i,j):\{i,j\}\in H\}$. Unlike an exact zero-pattern requirement on scalar unitaries~\cite{sev}, permitted positions may vanish in any particular model. We classify the size of the universal OML.
\begin{theorem}\label{girth}
The universal OML envelope of $P(B_G)$ is finite if and only if $G$ contains no triangle or four-cycle. In the finite case, for $n=|V|,m=|H|$, it is $2^{n+2m}\times\mathrm{MO}_2^m$. Otherwise it is countably infinite.
\end{theorem}
\begin{proof}
If $G$ has girth at least five (forests included), each off-diagonal permitted $(i,j)$ belongs precisely to the elementary square on sites $i,j$. To see this, any square through $(i,j)$ has another row $h$ and column $l$. If $h=j$, an additional common column other than $i,j$ gives a triangle and likewise if $l=i$. If both $h\ne j$ and $l\ne i$, equality $h=l$ would give a triangle and otherwise $i,j,h,l$ are four distinct vertices around a four-cycle. Thus there are exactly $m$ squares. Deleting one off-diagonal edge of each elementary square then eliminates all squares, and the core is empty. Theorem~\ref{peel} gives the stated product including isolated diagonal cells.

A triangle supplies a full $3\times3$ submask containing $K_{2,3}$. In a real three-space take its two rows as the line $(1,1,1)$ and its perpendicular plane, and its three columns as the coordinate lines. For a four-cycle the four sites allow every diagonal and both cyclic neighbors, containing $K_{4,4}$ minus one matching after relabelling the columns. Use coordinate lines as rows in $\mathbb R^4$, and as columns the lines spanned by the columns of
\[
 M=\begin{pmatrix}
 0&1&1&1\\1&0&-1&1\\1&1&0&-1\\1&-1&1&0
 \end{pmatrix},\qquad MM^{\mathsf T}=3I.
\]
The fourth column together with the first three coordinate rows gives the preceding projective frame in their three-space after reversing the sign of the third coordinate. Extra labels can be assigned zero.

Here is explicitly why the image is infinite. In the projective plane the coordinate points give the affine origin and the horizontal and vertical infinity points. From $(1,1,1)$ project horizontally to get $(0,1,1)$. The join of the origin and $(1,1,1)$ meets the infinity line in $(1,1,0)$. From each $(k,0,1)$ go along this unit-slope direction to the horizontal line $y=1$, and then vertically back to $y=0$. Intersections and lines are meets and joins of subspaces and the result is $(k+1,0,1)$. These are infinitely many different generated events. Finite generation in a finite signature gives the countable upper bound.
\end{proof}
For $G=C_n$, $n\ge5$, the mask is a single nonrectangular square class (the elementary squares share each site's diagonal edge). Nevertheless its bipartite graph is three-vertex-connected because each site has a two-vertex fiber, and adjacent fibers are joined crosswise. Deleting an entire fiber leaves a connected chain. If distinct fibers lose one vertex each, nonadjacent survivors connect the intervening intact runs, and adjacent survivors both attach to the intact run on the other side. Thus a two-vertex separator does not yield this finite case. In contrast, $C_4$ gives a single infinite-envelope class although no two rows or columns have three common neighbors. More generally, for rectangular square classes the only finite-envelope possibilities are singleton or $2\times2$ factors, since any larger nonsingleton rectangle contains $K_{2,3}$ or its transpose. None of these statements classifies the nonempty square cores of arbitrary masks, and an infinite envelope does not preclude a finite faithful target for the concrete source.

\section{Classification for two generating partitions}\label{sec:two}
\subsection{Central tiles in a product of square-free masks}
Let $E_1\subseteq I_1\times J_1$ and $E_2\subseteq I_2\times J_2$ be finite bipartite masks with no four-cycle. Index rows by $(u,b)\in I_1\times I_2$ and columns by $(v,d)\in J_1\times J_2$. An edge of $E$ must satisfy $uv\in E_1$ and $bd\in E_2$, but any further edges may be deleted. Use the notations $U(T)$ for the universal mask lattice and $R(T)$ for its residual factor, where all cross meets vanish. An empty tile contributes a trivial factor. Define
\[
 T^-_{ud}=\{(b,v):((u,b),(v,d))\in E\},
 \qquad T^+_{vb}=\{(u,d):((u,b),(v,d))\in E\}.
\]
\begin{theorem}\label{tiles}
For every such nonempty submask, including those with infinite envelopes,
\[
 U(E)\ \simeq\ \prod_{u,d}U(T^-_{ud})\ \times\ \prod_{v,b}R(T^+_{vb})
 \ \simeq\ 2^E\times\prod_{u,d}R(T^-_{ud})\times\prod_{v,b}R(T^+_{vb}).
\]
In particular $U(E)$ is finite exactly when every tile has finite envelope.
\end{theorem}
\begin{proof}
In any assignment write $A_u,D_b$ for the marginal partitions of the rows and $C_v,B_d$ for the marginal partitions of the columns. For example the original row at $(u,b)$ is $A_u\wedge D_b$. The OMLs $F=\langle A,B\rangle$ and $G=\langle C,D\rangle$ commute elementwise because $A,D$ and $B,C$ arise from the same partition, while $A,C$ and $B,D$ commute by the square-free mask criterion. Closure of commutants proves the assertion for the generated algebras. The $f_{ud}=A_u\wedge B_d$ are central in $F$ (each lies under one part in each partition and is orthogonal to all other parts), hence central in the full generated algebra. On $f_{ud}$ only rows with tag $u$ and columns with tag $d$ survive. Their residual labels $D_b,C_v$ give a model of $T^-_{ud}$.

Work relative to the central complement $\eta=(\bigvee f_{ud})'$, so $A_u\wedge B_d=0$ for every $u,d$. For distinct $v,w$ put $H=\pi_{C_w}\pi_{D_b}(C_v)$, where $\pi_p(x)=(p'\vee x)\wedge p$. Being in $G$, $H$ commutes with $F$. If $u$ is not adjacent to $v$, cut the defining term at $A_u$, which commutes with $G$. Cutting is a homomorphism on this commutant, and the initial argument becomes zero, so $H\perp A_u$. If $u$ is not adjacent to $w$, the same conclusion follows from $H\le C_w$. At most one $u$ remains since $E_1$ is square-free. On cutting $F$ at $H$, either all $A_u$ vanish or one becomes the relative unit. In the latter case the vanishing meets $A_u\wedge B_d$ make every $B_d$ vanish. As both families sum to the unit, $H=0$ in either case.

Thus $\pi_{D_b}(C_v)$ is perpendicular to every $C_w$, $w\ne v$, and is below $C_v$. Here $\pi_x(y)=0$ is equivalent to $y\le x'$. By the Sasaki compatibility criterion $\pi_x(y)\le y$ implies $x$ commutes with $y$ because the projection then equals $x\wedge y$, and $y\le x'\vee(x\wedge y)$ gives the orthogonal decomposition of $y$ at $x\wedge y$. Consequently $C_v$ and $D_b$ commute on $\eta$. Their meet cells $g_{vb}=\eta\wedge C_v\wedge D_b$ are central there, since $F$ commutes with $G$. On $g_{vb}$ only the rows tagged $b$ and the columns tagged $v$ survive. They form the residual assignment for $T^+_{vb}$.

Conversely, populate each minus factor by its local partition grades extended by zero off its row and column tags. There the chosen $f_{ud}$ is the unit, and all other displayed sectors vanish. On a plus factor put its residual grades into the selected tags and zero elsewhere. All $f_{ud}$ vanish since all local cross meets vanish. Only its selected $g_{vb}$ is the unit. These are $E$-assignments whose generators generate the entire displayed product because the individual factor units are recovered by the central terms and the coordinate generators are their cuts. Every other assignment factors uniquely by the sector argument. Finally the minus tiles contain every original edge exactly once, giving the classical factor in the second display.
\end{proof}
For example let the two masks be cycles of lengths $2p,2q$ with $p,q\ge3$ and take the full product. Each nonempty tile is a full $2\times2$ mask. There are $4pq$ edges and $pq$ tiles in each direction, so $U(E)\simeq2^{4pq}\times MO_2^{\,2pq}$. Every edge lies on two squares and survives the core reduction, illustrating that a nonempty core need not give an infinite envelope. No unrestricted finiteness criterion follows.

\subsection{Intrinsic supports and the two-partition classification}
For any two labelled finite unit partitions $(a_i)_{i\in I},(b_j)_{j\in J}$ of a nontrivial OML, set
\[
 E=\{(i,j):a_i\not\perp b_j\}.
\]
This \emph{intrinsic support} is nonempty. Its definition requires only orthogonality tests. Write $P(E)$ for the concrete OMP generated from the two star partitions by complement and disjoint union. Let $Q:P(E)\to L$ be the canonical map of Theorem~\ref{pot}.
\begin{theorem}\label{intrinsic}
The map $Q$ preserves and reflects orthogonality and order. Its image is exactly the closure of the two partitions under complement and all \emph{ambient} orthogonal sums.
\end{theorem}
\begin{proof}
Choose $X,Y\in P(E)$, with indicators $f_i+g_j$ and $h_i+k_j$ on $E$ from Theorem~\ref{pot}. Combine original rows with the same pair of values $(u,b)=(f_i,h_i)$ into $R_{ub}$. Similarly combine columns with $(v,d)=(g_j,k_j)$ into $S_{vd}$. Every pair of aggregate grades is orthogonal unless the corresponding tags occur on a common original edge. Their observed mask is contained in a product of square-free masks, since $u+v,b+d\in\{0,1\}$ there. Apply Theorem~\ref{tiles} to the \emph{aggregate} grades, with marginals $A,D,C,B$ as above. By Theorem~\ref{pot},
\[
 Q(X)=\bigvee_{u+v=1}(A_u\wedge C_v),\qquad
 Q(Y)=\bigvee_{b+d=1}(D_b\wedge B_d).
\]
Suppose $(i,j)\in X\cap Y$ with the displayed tags. Thus $u+v=b+d=1$. In a minus sector $f_{u_0d_0}$ in which both its row and column tags survive we must have $u=u_0,d=d_0$. Here $Q(X)$ restricts to the sum of the $C_v$ with $u_0+v=1$, and $Q(Y)$ to the sum of the $D_b$ with $b+d_0=1$. Hence $S_{vd}\le Q(X)$ and $R_{ub}\le Q(Y)$ after cutting. In a plus sector $g_{v_0b_0}$ with both tags surviving, $v=v_0,b=b_0$. The analogous inclusions are $R_{ub}\le Q(X)$ and $S_{vd}\le Q(Y)$. In every remaining sector at least one of these aggregate grades vanishes. If $Q(X)\perp Q(Y)$, the two aggregate grades would be perpendicular in all factors and hence globally. This forces $a_i\perp b_j$, contradicting the choice of the edge. No centrality with respect to individual fine grades was used.

Thus orthogonal images force $X\cap Y=\varnothing$. The converse is already known. Substitution of $Y'$ gives reflection of order and hence injectivity. All ambient orthogonal sums of two image elements now arise from disjoint unions in $P(E)$, so its image is closed under these sums and complement. As every source event is weakly built from the stars, this image is precisely the asserted closure.
\end{proof}

\begin{theorem}\label{actualP}
Let a nontrivial OMP $P$ be weakly generated, using its own defined sums, by two finite unit partitions with label sets $I,J$. No restriction on the original cross-orthogonality mask is needed. The following are equivalent.
\begin{enumerate}[label=(\roman*),nosep]
\item $P$ weakly embeds in some OML,
\item the two-valued states on $P$ separate unequal elements,
\item $P$ weakly embeds in a Boolean algebra on at most $|I||J|$ points,
\item $P$ weakly embeds in a finite-dimensional real (equivalently, complex) Hilbert subspace lattice.
\end{enumerate}
The order-reflecting versions are equivalent if (ii) is replaced by order determination. Let $S\subseteq I\times J$ be the pairs selected by two-valued states. When $S\ne\varnothing$, the universal OML envelope for weak maps from $P$ is $U(S)$. When $S$ is empty there is no nontrivial unital OML model. In particular a weakly embeddable source has at most $2^{|I||J|}$ elements, even without an a priori finiteness assumption on $P$.
\end{theorem}
\begin{proof}
A two-valued state selects one part from each partition and is determined by this pair by weak generation. Let $f:P\to L$ be any weak morphism to a nontrivial OML. Its image is contained in the ambient weak closure of the two image partitions. It need not fill that closure. By Theorem~\ref{intrinsic} the closure is order-isomorphic to $P(E_f)$, where $E_f$ is their intrinsic support. Composing $f$ with this inverse produces a weak map $w:P\to P(E_f)$ because orthogonal image pairs are disjoint in $P(E_f)$, and sums and complements are preserved. Evaluation at each edge $e\in E_f$ composed with $w$ gives a two-valued state on $P$ selecting $e$. Thus $E_f\subseteq S$. If two $f$-images differ an edge distinguishes them. If $f(p)\not\le f(q)$ an edge takes value one on $p$ and zero on $q$. This proves the necessity in both versions. Conversely the canonical evaluation into $2^S$ separates, or reflects order, respectively. The coordinate subspaces of the Hilbert space with basis $S$ give the corresponding weak model over either field. This proves the equivalences and cardinality bound.

For $S\ne\varnothing$ put $\mu(p)=\{e\in S:s_e(p)=1\}$. Evaluating source weak expressions shows that $\mu(p)\in P(S)$ because complements give set complement, and source sums are disjoint unions under all states. The composite $P\to P(S)\to U(S)$ therefore is weak. Any weak map $f$ into a nontrivial OML has $E_f\subseteq S$, so the defining mask equations of $U(S)$ are satisfied by its two image partitions. The induced homomorphism composes with the displayed map to $f$ by weak generation, and is unique since the partition grades generate $U(S)$ as a lattice with complement. The trivial target also factors uniquely. The canonical map of $P(S)$ into $U(S)$ is injective since it factors the original set realization. Thus the only source identifications made by the universal morphism are those made by all states. For empty $S$, a nontrivial target would give an edge of $E_f$ and hence a state, a contradiction.
\end{proof}

\paragraph{Relation to partition logic.}
The sufficiency of separating states for a set representation is classical. See Schaller--Svozil~\cite[Section~2, Theorem~2.4]{ss} and Dvure\v{c}enskij--Pulmannov\'a--Svozil~\cite[Thm.~6.2]{dps}. Partition-logical order in a pasting should not be equated with ambient inclusion without the stronger order-determination hypothesis. Svozil--Tkadlec~\cite[Defs.~2.2--2.3 and Sec.~3]{st} distinguish orthogeneration from generation as a lattice, and distinguish full from merely separating families of states. The content here is the converse from a weak embedding into an arbitrary OML \emph{under two finite generating partitions}, the intrinsic support of each particular model, and the universal factorization. For arbitrary generating families, Theorem~\ref{th:main} applies without a characterization by two-valued states.

\begin{corollary}[Reading off the forced order]\label{th:recover}
For any \(P\) as in Theorem~\ref{actualP} and all \(p,q\in P\),
\[
 p\preceq q \quad\Longleftrightarrow\quad
       s(p)\le s(q)\quad\text{for every two-valued state }s.
\]
\end{corollary}
\begin{proof}
One direction follows by soundness. If \(p\not\preceq q\), the host of Lemma~\ref{le:old} is nontrivial and \(e(p)\not\le e(q)\). The argument of Theorem~\ref{actualP} applied to this weak morphism supplies a two-valued state taking values \(1,0\) on \(p,q\). This includes the case in which \(e\) identifies other labels.
\end{proof}
The six triples of Lemma~\ref{le:eq} are generated by the partitions \(abc,def\). Here \(g=(a\op d)'\), \(h=(b\op e)'\), \(y=(c\op f)'\), \(x=(g\op h)'\). The six states have distinct signatures on every pair of labels except \(x,y\) and \(x',y'\). Indeed choose one of \(a,b,c\) and one of \(d,e,f\) in different positions. The remaining entries are forced. The nine columns for \(a,b,c,d,e,f,g,h,y\) are distinct two-element subsets of this six-element set. Thus we have computed the exact kernel, including its two nontrivial classes. This recovers the obstruction in \cite[Section~15]{prev} through the general criterion.

Removing \(ghx\) and the terminal \(x\) yields a 20-element source generated by the same two partitions, with the same immediate support mask. The signatures on its six states separate all 20 elements. In fact deleting any one state leaves distinct signatures for the nine atom labels, as their original sets all have size two. The remaining sets have size one or two and their complements have size three or four. Thus a Boolean algebra with 32 elements suffices. Any image generates a Boolean algebra because the support is square-free and the two generating partitions commute. Since that algebra must contain 20 distinct elements for a faithful map, 32 is the minimum size of any target. No such map can reflect order, since \(g,h\) are disjoint in all six states and \(g\not\le h'\) in the five-block source. Both sources have universal envelope of size 64. This is the contrast between the five-block source of \cite[Theorem~8.2]{prev} and the 22-element example. Neither assertion concerns a smallest possible obstruction.

\section{All weak morphisms from factor pairs}\label{sec:factor}
Harding and Wang introduce factor pairs in \cite[Definition~5.13 and Theorems~5.14--5.15, p.~14]{HW}. Their closing paragraph asks about both directions. Here we classify weak morphisms from \(\Fact(X)\) into OMLs. Whether every OML embeds as an OMP into some \(\Fact(X)\) is a separate question. We work in ZFC for the identification of arbitrary infinite sets with suitable cartesian powers.

For a nonempty set \(X\), a factor pair \((\alpha,\alpha')\) consists of equivalence relations with \(\alpha\cap\alpha'=\Delta_X\) and relational product \(\alpha\circ\alpha'=X^2\). The order is
\[
  (\alpha,\alpha')\le(\beta,\beta')
  \ \Longleftrightarrow\
  \alpha\subseteq\beta,\quad \beta'\subseteq\alpha',
  \quad\text{and the four relations permute pairwise}.
\]
The lower and upper bounds are \((\Delta_X,X^2)\) and its reverse.
Write \(\Fact(X)\) for this OMP. An axis of a chart \(X\cong U\times V\) is the pair with first relation equality of the \(V\)-coordinate, second relation equality of the \(U\)-coordinate. We call \(U\) the moving coordinate. Every pair arises in this way by taking the two quotient sets in the appropriate order. The chart is determined up to separate bijections of \(U,V\). Complement interchanges the relations. Orthogonal pairs are precisely axes of distinct coordinates of a common chart, allowing several coordinates to be grouped into one. Their sum moves those coordinates together. We use the common-refinement description of \cite[Theorem 3.5 and Remark 4.1]{H96}.

A weak morphism preserves the bounds, complements and finite orthogonal sums, including orthogonality of summands. It preserves order by orthomodularity. For a finite set let \(n=|X|\), write \(\nu_p=\nu_p(n)\) for each prime exponent and \(\Om(n)=\sum_p\nu_p\).

\begin{theorem}\label{thm:all}
Let \(L\) be any orthomodular lattice, allowing the one-element lattice.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(X\) is infinite, a weak morphism \(\Fact(X)\to L\) exists exactly when \(L\) is trivial.
\item If \(X\) is finite with \(\Om(n)\ge3\), set
\[
 \mathcal T=\{p:\nu_p=1\}\ \sqcup\
 \begin{cases}
 \{+,-\}&\nu_2=2,\\
 \varnothing&\nu_2\ne2.
 \end{cases}
\]
There is a surjective weak morphism \(\pi:\Fact(X)\to 2^{\mathcal T}\). Every weak morphism to \(L\) is uniquely the composite of \(\pi\) and a bounded ortholattice homomorphism \(2^{\mathcal T}\to L\). Equivalently these morphisms correspond to orthogonal families \((l_t)_{t\in\mathcal T}\) in \(L\) with sum \(1\), allowing zero entries.
\item If \(X\) is finite with \(\Om(n)\le2\), the source itself is an OML. For \(n=1\) the target must be trivial. For \(n>1\) any independent choice of an element of \(L\) for one member of each proper complementary pair determines a weak morphism.
\end{enumerate}
\end{theorem}
In (b), \(\mathcal T=\varnothing\) gives the one-element algebra. Taking \(L\) to have two elements gives exactly \(|\mathcal T|\) two-valued states. For \(n=p^3\) with \(p=2,3,5,7\), the absence of two-valued states already follows from the stronger uniqueness assertion for real states in \cite[Proposition~6.6]{HH}. Here the conclusion concerns morphisms to arbitrary OMLs. The existence question for real states is different and is settled by \cite[Theorem 3.4]{H01}. Part (c) follows from the height bound in \cite[Propositions 3.6 and 3.8--3.9]{HH} and the prime and singleton cases. Indeed a chain \(0<u<v<1\) would split the unit into three nonzero orthogonal parts, forcing three nontrivial factors. Thus any orthogonal pair of nonzero proper elements consists of complements.

\subsection{A coordinate shear}
Say \(P\sim Q\) if their images agree under every weak morphism to any OML. Permutations of \(X\) preserve this equivalence by transporting both relations. The key comparison is the same lattice calculation as in the shortened kite.

\begin{lemma}\label{lem:forcing}
In an OML assume
\begin{gather}
 a\perp b,\quad d\perp b,\quad a\perp c,\quad d\perp e,\quad c\perp e,
 \nonumber\\
 f\le a\oplus b,\qquad f\le b\oplus d,\qquad f\le c\oplus e.
 \label{eq:force8}
\end{gather}
Then \(f\le b\).
\end{lemma}
\begin{proof}
For fixed \(b\), the maps \(t\mapsto b\vee t\) and \(u\mapsto u\wedge b'\) give inverse order isomorphisms between \([0,b']\) and \([b,1]\). Indeed orthomodularity gives the identity on \([b,1]\), and its dual gives the other identity. Consequently
\[
             (a\vee b)\wedge(b\vee d)=b\vee(a\wedge d).
\]
Write \(m=a\wedge d\). We have \(m\le(c\vee e)'\), so \(f\le m'\) by the last comparison. Hence \(f\le (b\vee m)\wedge m'=b\), using the interval isomorphism with \(m\) and \(b\le m'\).
\end{proof}

\begin{lemma}\label{lem:shear}
Let \(X=B\times H\times V\), where \(V\) is an abelian group acting on \(H\) by permutations \(\rho(v)\). Let \(\tau:B\to V\) be arbitrary, and suppose the permutation
\[
                  T(b,h,v)=(b,\rho(\tau(b))h,v)
\]
has finite order. For each of the three coordinate axes \(P\), one has \(TP\sim P\).
\end{lemma}
\begin{proof}
From the coordinates \((b,h,v)\) form
\[
       t=v-\tau(b),\qquad g=\rho(-v)h,\qquad
       k=\rho(-\tau(b))h,\qquad w=\rho(-v)k.
\]
In particular \(g=\rho(-t)k\) and \(w=\rho(-\tau(b))g\).
Write \(Q_y\) for equality of the indicated coordinate or tuple. Define the following axes.
\begin{center}
\begin{tabular}{ccccc}
\toprule
Axis&Chart&Moving coordinate&First relation&Second relation\\
\midrule
\(B_0\)&\((b,h,v)\)&\(b\)&\(Q_{hv}\)&\(Q_b\)\\
\(D\)&\((b,h,v)\)&\(h\)&\(Q_{bv}\)&\(Q_h\)\\
\(A\)&\((b,g,v)\)&\(g\)&\(Q_{bv}\)&\(Q_g\)\\
\(E\)&\((b,h,t)\)&\(t\)&\(Q_{bh}\)&\(Q_t\)\\
\(C\)&\((b,k,t)\)&\(b\)&\(Q_{kt}\)&\(Q_b\)\\
\(F\)&\((b,k,v)\)&\(b\)&\(Q_{kv}\)&\(Q_b\)\\
\bottomrule
\end{tabular}
\end{center}
Each chart is bijective by reversing the shift in \(V\) and the permutation on \(H\). Changing the remaining coordinates by a joint bijection independent of the moving coordinate leaves an axis unchanged. The five orthogonalities and the appropriate charts are
\[
\begin{array}{c|ccccc}
 &A\perp B_0&D\perp B_0&A\perp C&D\perp E&C\perp E\\ \hline
 & (b,g,v)&(b,h,v)&(b,g,t)&(b,h,t)&(b,k,t).
\end{array}
\]
For \(A\perp C\) use \(Q_{bv}=Q_{bt}\) and \(Q_{kt}=Q_{gt}\), and for \(C\perp E\) use \(Q_{bh}=Q_{bk}\). The three sums are
\[
 A\oplus B_0=(Q_v,Q_{bg}),\quad
 D\oplus B_0=(Q_v,Q_{bh}),\quad
 C\oplus E=(Q_k,Q_{bt}).
\]
Each dominates \(F\). The first comparison follows in \((b,w,v)\) because \(Q_{bg}=Q_{bw}\), \(Q_{kv}=Q_{wv}\). The last two sums use \((b,k,v)\), since \(Q_{bh}=Q_{bk}\) and \(Q_{bt}=Q_{bv}\). These charts verify permutability as well as both inclusions.

For every weak morphism \(\phi:\Fact(X)\to L\) to an OML, Lemma~\ref{lem:forcing} now yields
\[
                         \phi(F)\le\phi(B_0).
\]
The permutation \(T(b,h,v)=(b,\rho(\tau(b))h,v)\) has finite order, say \(r\), and transports \(B_0\) to \(F\). Transporting relations along any permutation preserves all the defining operations of factor pairs. Apply the inequality to the composites of \(\phi\) with the actions of \(T^i\) for \(0\le i<r\). Chaining them around the orbit forces \(\phi(F)=\phi(B_0)\). The \(v\)-axis is fixed as an element of the source. The \(h\)-axis is the complement of the sum of the other axes, giving its assertion.
\end{proof}

If \(X=V^3\) for a vector space \(V\ne0\) over \(\mathbb F_2\), shears adding one coordinate to another preserve the equivalence classes of all three axes, by using the translation action in Lemma~\ref{lem:shear}. The subgroup of permutations preserving these three classes contains every coordinate swap, since a swap is the product of three such shears. Hence the three axes are equivalent. Their common image is orthogonal to itself, so it is zero, whereas their sum is the unit. This proves part (a), by taking \(V\) of dimension \(|X|\) for an infinite set and identifying \(X\) with \(V^3\) by cardinal arithmetic. It also proves the no-morphism conclusion for \(n=8\) and any nontrivial target.

\subsection{Prime axes}
For the remainder suppose \(n\) is finite with \(\Om(n)\ge3\), \(n\ne8\). Call an axis a \(p\)-axis if its moving coordinate has size \(p\). We use two elementary permutation facts. A subgroup containing all three-cycles on a finite set contains its alternating group, since a product of an even number of transpositions can be grouped into pairs and each pair is a product of three-cycles. A family of three-cycles whose supports cover a finite set and form a connected hypergraph generates its alternating group. To see this, start from one triple. If two vertices of a further triple are in a set on which all even permutations are already available, conjugation and inversion yield every three-cycle on the new point and two old ones. This uses transitivity on unordered pairs, also valid on three points. For a triple \((u,a,b)\) with just \(u\) old, conjugate to obtain \((v,a,b)\) with another old \(v\). Multiplying the first cycle by the inverse of the second gives a cycle on \(u,v,a\), so the preceding step adds \(a\), then \(b\). Iteration proves the assertion.

\begin{lemma}\label{lem:alt}
Suppose \(p\mid n\) is prime, \(m=n/p\), and the smallest prime divisor \(r\) of \(m\) satisfies \(r\le p\). For a \(p\)-axis \(P\), one has \(gP\sim P\) for every even permutation \(g\) of \(X\). If \(p\) is odd this holds for every permutation.
\end{lemma}
\begin{proof}
Write \(X=B\times Y\) with \(P\) moving \(B\), \(|B|=p,\ |Y|=m\). Since \(m\) is composite, write \(Y=H\times V\) with \(|H|=m/r\ge r,\ V=\mathbb Z/r\mathbb Z\). The set
\[
                  K=\{g\in\Sym(X):gP\sim P\}
\]
is a subgroup by permutation invariance, containing \(\Sym(B)\times\Sym(Y)\). Call the sets \(\{b\}\times Y\) rows.

Two families of elements of \(K\) will be used. First, within any one row we can apply a product of \(r\) disjoint \(r\)-cycles while fixing all other rows. In Lemma~\ref{lem:shear} take \(\rho(1)\) to cycle \(r\) points of \(H\) and take \(\tau\) equal to \(1\) at just the indicated row and zero elsewhere. By conjugation we have every relabeling of this action within that row. Second, we can apply any \(r\)-cycle of \(B\) simultaneously at any \(r\) selected points of \(Y\), fixing the rest. Exchange the roles of \(B,H\), take an \(r\)-cycle of \(B\) and a control supported on one point of \(H\), and use the conclusion of the shear lemma for the axis being changed. Conjugating by \(\Sym(Y)\) allows any such subset.

For \(m\ge5\), each row supports its full alternating group inside \(K\). Indeed let \(s\) be one of the first family and let \(t\) be a transposition of \(Y\), acting diagonally on all rows. The commutator \(sts^{-1}t^{-1}\) is supported in the indicated row. If \(r\ge3\), transpose two consecutive points of a cycle of \(s\). If \(r=2\), exactly four points in this row are moved, so transpose one of them with a fixed point there. In either case the commutator is a three-cycle since the two transpositions in the row have exactly one point in common. Relabeling gives all three-cycles of that row. The conjugates of these row groups by elements of the second family give alternating groups on sets meeting successive rows in \(m-r\) and \(r\) points. Any two rows can be made successive and \(0<r<m\). The connectedness argument therefore gives \(\Alt(X)\subseteq K\).

If \(m=4\), we have \(r=2,\ p\ge3\). The first family gives the three double transpositions within each row, hence a transitive group independently in each row. Use the second family on two pairs of rows meeting in one row, choosing their two-element subsets of \(Y\) to meet in one point. The two involutions have supports meeting in exactly one point. Their commutator is a three-cycle on three distinct rows, by cancellation of the disjoint transpositions. Relabel rows and use independent transitivity inside them. We obtain all three-cycles with entries from three distinct rows, a connected family. Finally, for odd \(p\), a transposition of \(Y\) acting diagonally in the rows is odd, giving \(K=\Sym(X)\) in both cases.
\end{proof}

\subsection{The parity convention and the proof}
Fix a labeling of \(X\) by \([n]=\{1,\ldots,n\}\). Suppose \(\nu_2=2\). For an axis \(P\) of moving size \(d\) with \(\nu_2(d)=1\), take its chart
\[
                    [n]\longrightarrow [d]\times[n/d].
\]
Regard the right side in lexicographic order. Let \(\epsilon(P)\) be the sign of this bijection. Both sizes are even, so changing the labeling within either factor repeats each transposition an even number of times. This proves independence of the chart. Reversing the initial labeling by an odd permutation just exchanges the names of the two signs.

Refine both factors of a chart to prime sizes. For \(\nu_2=2\) exactly two coordinates are binary. Permuting adjacent prime coordinates with at least one of the two binary coordinates untouched contributes even sign, since the same permutation is repeated over the untouched binary values. Interchanging the two adjacent binary coordinates contributes sign \((-1)^{n/4}=-1\), since exactly one transposition occurs for each fixed choice of the other coordinates. In particular the two binary axes have opposite signs. If a group of coordinates includes exactly one of them, the sign of the grouped axis is that of its binary member. Indeed, start with the group first and its complement second, and move the selected binary coordinate to the front without crossing the other binary coordinate. Internal relabelings do not affect the sign of either axis.

Define the subset \(\pi(P)\subseteq\mathcal T\) for an arbitrary moving size \(d\) by including every \(p\) with \(\nu_p=1\) and \(p\mid d\). When \(\nu_2=2\), include neither sign for odd \(d\), both signs for \(4\mid d\), and just \(\epsilon(P)\) in the remaining case. In any common chart refined to prime sizes the prime axes receive disjoint subsets partitioning \(\mathcal T\). The preceding parity argument shows that a sum of such axes receives the union of their subsets. Every orthogonal pair has such a refinement. This proves weak preservation, and grouping axes in one fixed prime chart realizes every subset, proving surjectivity.

Let \(\phi:\Fact(X)\to L\) now be any weak morphism. The set of all \(p\)-axes is a single orbit of the permutation group, by relabeling a product chart. We determine their images.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For odd \(p\) covered by Lemma~\ref{lem:alt} all images of \(p\)-axes coincide. If \(\nu_p\ge2\) this common image is zero by taking two such axes in one prime chart.
\item When \(\nu_2\ge3\), the swap of two binary coordinates in a prime chart is even, since \(n/4\) is even. By Lemma~\ref{lem:alt} the two orthogonal axes have equal images, hence zero. Any binary axis admits such a chart. For \(\nu_2=2\), two binary axes of the same sign are related by an even permutation, as seen by composing their charts. Lemma~\ref{lem:alt} therefore makes the image depend only on that sign.
\item The only possible prime outside Lemma~\ref{lem:alt} is the unique smallest prime of multiplicity one. If it occurs, take any such axis and refine its complement into prime axes. Their images are already determined and sum to the same element independently of the refinement, since they contribute the already fixed list of values, with both parity labels if applicable. Complementation now determines the image of the remaining axis.
\end{enumerate}
Thus the only potentially nonzero images are indexed by the labels in \(\mathcal T\). One prime chart gives these values as a mutually orthogonal family \((l_t)\) with sum \(1\), and any axis refines into prime axes. Consequently
\[
                         \phi(P)=\bigvee_{t\in\pi(P)} l_t .
\]
An orthogonal family of total sum \(1\) defines a bounded ortholattice homomorphism by taking subset sums. To see this directly, the sum over any complementary subset is the orthocomplement, and the two sums for arbitrary subsets join to the sum over the union. Meets follow by De Morgan's law. Uniqueness follows from surjectivity. For the excluded \(n=8\), \(\mathcal T\) is empty, and the earlier shear argument gives exactly this assertion. This completes the proof of Theorem~\ref{thm:all}.

\paragraph{Examples.}
For \(n=12\) the labels are \(3,+,-\), and for \(n=18\) only \(2\) remains. For \(n=36\) just the two signs survive. For \(n=72\) there are no labels and no nontrivial OML target admits a weak morphism. These examples concern maps preserving orthogonal sums. No condition is imposed on the images of joins of nonorthogonal pairs.

\begin{corollary}\label{th:factor-emb}
For \(X\ne\varnothing\), the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\Fact(X)\) has a weak embedding into an OML.
\item \(\Fact(X)\) is itself a lattice.
\item \(X\) is finite with \(\Om(|X|)\le2\).
\end{enumerate}
\end{corollary}
\begin{proof}
Only (i) implies (iii) needs an argument. The infinite case follows from Theorem~\ref{thm:all}(a), since the two bounds are distinct. Suppose \(\Om(n)\ge3\) and let \(p\) be the largest prime factor. Write \(X=B\times H\times V\) with \(|B|=p\), \(V=\mathbb Z/r\mathbb Z\) for the smallest prime \(r\) dividing \(n/p\), and \(|H|=n/(pr)\ge r\). Let \(1\in V\) act by an \(r\)-cycle on \(H\), and take \(\tau\) equal to \(1\) on exactly one row \(b\) and zero elsewhere. The shear changes the moving \(B\)-axis. Indeed, points in the chosen row and a different row with identical \(H,V\) entries cease to share these entries if the common \(H\) entry is moved. Lemma~\ref{lem:shear} gives equal images of the original and transported axes in every target. This contradicts injectivity, including when \(n=8\).
\end{proof}
More generally, in Theorem~\ref{thm:all}(b) the forced comparison \(P\preceq Q\) is exactly the inclusion \(\pi(P)\subseteq\pi(Q)\). This follows by applying the criterion first to \(\pi\) and then to all its factorizations.\par

\division{The two finite-input problems}{Finite inputs and undecidability}\label{part:decisions}
\section{Reduction from group words}\label{sec:reductions}
The criterion rejects a finite counterexample after finitely many stages. We now show that the required number of stages cannot be bounded computably in terms of input size. Throughout this part an input can be given by its finite order and complement tables, or by any effectively interconvertible encoding. In particular, the signed diagrams below specify the entire order. We distinguish
\[
\begin{aligned}
\eml &= \{P\text{ finite OMP}:P\text{ embeds weakly into an OML}\},\\
\emf &= \{P\text{ finite OMP}:P\text{ embeds weakly into a finite OML}\}.
\end{aligned}
\]
Height counts strict steps. The letter \(P\) in these sets is subject to the OMP axioms, decidable from a finite table. The reductions will always output valid tables.

Let \(R\) be a finite list of pairs of words over an alphabet of \(m\ge1\) letters with inverse letters. We require that for every letter \(a\) there is a letter \(b\) for which both \(ab=\epsilon\) and \(ba=\epsilon\) occur in \(R\), with \(\epsilon\) the empty word. The monoid quotient by the congruence generated by \(R\) is a group \(G_R\). This convention accommodates ordinary finite presentations by adding inverse letters and cancellations.

\begin{theorem}[Simultaneous reduction]\label{thm:red}
There is an effective construction of a finite OMP \(P(R,w)\) from \(R\) and a word \(w\), satisfying
\begin{align*}
 P(R,w)\in\eml&\quad\Longleftrightarrow\quad w\ne1\ \text{in }G_R,\\
 P(R,w)\in\emf&\quad\Longleftrightarrow\quad w\ne1\ \text{in some finite quotient of }G_R .
\end{align*}
Here \(\eml\) means weak embeddability into some OML, and \(\emf\) means the same with a finite target. Each source has height three, all its maximal Boolean blocks have three atoms, and it has two-valued states. For fixed \(R\) the number of triples in its diagram is linear in \(|w|+1\).
\end{theorem}

\begin{theorem}\label{thm:complex}
On finite OMPs, \(\eml\) is co-computably-enumerable complete and \(\emf\) is computably-enumerable complete, under computable many-one reductions. No total recursive classifier separates the disjoint classes of inputs outside \(\eml\) and inputs in \(\emf\). These conclusions hold within the source class in Theorem~\ref{thm:red}. Some finite sources in that class admit a weak embedding only with infinite target.
\end{theorem}

The two-action idea, the axis-and-square construction and the stack simulation used below originate in the earlier work on identities \cite{H}. We spell out the part of the graph needed here and supply a separate finite check. The general lattice word problem alone would give no reduction to this problem, since weak morphisms need not preserve joins of nonorthogonal elements. Sections~\ref{sec:bug} and \ref{sec:guard} address exactly this point and the separate requirement of injectivity. All graphs, sets and lattices are ordinary set-sized structures.

\paragraph{Structure of the reduction.}
A list of orthogonal partitions will enforce a group action. A nonzero proper test element supplies the distinguished starting point. The hard direction in constructing a model is to implement two commuting actions by lattice operations in a way that survives translation into partitions. We do this in three steps. First, a graph supplies an OML in which the required projections act on selected atoms. Second, additional vertices make each projection step expressible entirely by partitions of the unit. Third, a finite system of triples enforces properness while allowing independent copies of auxiliary labels to be separated. In the reverse direction any weak embedding recovers the partitions on an interval of the target. Finiteness survives both directions of the finite-quotient version.

Sun's results for finite inputs \cite[Definition~1.1, Theorem~1.3 and Section~11.5]{Sun} concern complex Hilbert lattices. In particular an input that is itself a finite OML already belongs to both classes above by the identity map. Hardness for such inputs with a Hilbert requirement does not supply the reduction here.

\section{Orthogonality graphs of height four}\label{sec:rect}
We use the graph criterion of \cite[Definition 6.1 and Lemma 6.2]{H}. For a simple undirected graph let \(N(a)\) denote the neighbors of \(a\), and \(E^*=\bigcap_{a\in E}N(a)\). A rectangle \((a,b;c,d)\) has \(a\ne b,\ c\ne d\), and all four edges across the two pairs. Assume the graph is nonempty and satisfies the following conditions.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item Every vertex has a neighbor. Each adjacent pair \(a,b\) occurs as the first pair of a rectangle.
\item In a rectangle all vertices of \(N(a)\cap N(b)\) are adjacent to all vertices of \(N(c)\cap N(d)\).
\item In a rectangle \(c\) has exactly one neighbor inside \(N(a)\cap N(b)\).
\end{enumerate}
The sets \(E=N(a)\cap N(b)\), \(a\ne b,\ |E|\ge2\), will be called lines. Their duals \(D=E^*\) are lines. Indeed for distinct \(c,d\in E\), (R2) gives \(N(c)\cap N(d)=D\), and \(D^*=E\). Thus a pair of distinct points on a line determines it. Inside a line the edges form a perfect matching by (R3). We call matched points mates.

\begin{lemma}\label{lem:rect}
The sets \(U=U^{**}\) form a complete atomistic OML of height four. Vertices are its singleton atoms, adjacency is orthogonality, and lines have height two. The two atoms of a matched pair generate their line by orthogonal sum.
\end{lemma}
\begin{proof}
Symmetry gives the double-polar closure and the resulting complete lattice, with intersection for meet, closure of union for join and \(*\) for complement. Irreflexivity gives \(U\cap U^*=\varnothing\). If \(N(a)\subseteq N(x)\), choose a neighbor \(b\) of \(a\) and a rectangle \((a,b;c,d)\). Both \(a,x\) are neighbors of \(b\) on the line \(N(c)\cap N(d)\), so \(x=a\). This proves that singletons are closed. Every closed set is the join of its points.

A closed set containing two points and with at least two points in its polar is a line, by (R2). A proper closed set with a singleton polar is a coatom. Lines strictly contain singletons and are strictly below coatoms, since the dual line has at least two elements. This gives height four. Two distinct points in a line generate it, by their common neighborhood formula.

For \(U\subsetneq V\) closed we show \(V\cap U^*\ne\varnothing\). The cases \(U=\varnothing,\ V\) the whole graph, and \(V\) a line follow from these descriptions and the matching. If \(V=N(c)\) and \(U\) a line, \(c\) lies on \(U^*\) and its mate suffices. If \(V=N(c)\) and \(U=\{a\}\), use (R1) on \(a,c\). This exhausts the cases. Set \(W=U\vee(V\cap U^*)\). Then \(W\subseteq V\) and \(V\cap W^*=\varnothing\), proving \(W=V\) by the strict-inclusion assertion.
\end{proof}

For an OML set
\[
          \Sas_a(x)= a'\wedge(a\vee x).
\]
If \(a\perp b\), then \(\Sas_a\Sas_b=\Sas_b\Sas_a\). Here is a short verification. Write \(P_p x=p\wedge(p'\vee x)\). Orthomodularity gives \(p'\vee P_p x=p'\vee x\) and \(P_p x=x\) for \(x\le p\). Hence \(P_rP_p=P_r\) whenever \(r\le p\), by joining with \(r'\). For \(p=a'\), \(q=b'\), one has \(P_p q=p\wedge q\), since \(a\le q\). Thus \(P_p P_q x\le p\wedge q\). Applying \(P_{p\wedge q}\) now shows \(P_pP_q=P_{p\wedge q}\), and the other order is identical. In a graph as above, if \(a,b\) are distinct points on a line, \(\Sas_a b\) is the mate of \(a\) on that line.

\section{Forcing a projection by orthogonal partitions}\label{sec:bug}
A partition clause is a finite list of symbols whose values are to be mutually orthogonal with sum \(1\). A proper realization in an OML takes every symbol to a value other than \(0,1\). Different symbols may have the same value. All fresh symbols below are local to the indicated construction.

For symbols \(p,q,c\) use seven four-element clauses, displayed as rows or parenthesized lists, with eleven further fresh symbols.
\begin{equation}\label{eq:bug}
\begin{gathered}
 (p,r_i,v_i,c),\quad (q,s_i,w_i,c),\quad
 (r_i,s_i,h_i,c)\qquad(i=1,2),\\
                  (h_1,h_2,f,c).
\end{gathered}
\end{equation}
This is the familiar two-path argument for the Specker bug, used here in an interval and with an element in place of a truth value. Any lower bound of \(p,q\) lies below \(c'\), is orthogonal to \(r_i,s_i\), and therefore lies below \(h_i\) for each \(i\). It is zero. Thus
\[
                             p\wedge q=0.
\]
The implication uses only the fact that the given clauses are partitions in an OML.

\begin{lemma}[Attaching the clauses]\label{lem:attach}
If \(p,q\) are distinct nonadjacent points on a line \(E\) in a graph of Section~\ref{sec:rect}, the graph extends to one satisfying the same conditions and realizing \eqref{eq:bug} with fresh \(c\). The construction adds \(c,d\) and those eleven symbols. Every previous four-clique remains a four-clique and every previous line retains its old members and their mates.
\end{lemma}
\begin{proof}
Use fresh \(c,d\). Add the edge \(cd\) and connect both \(c,d\) to all of \(E\). On \(E\) keep precisely its old matching. Join the vertices in each of the seven clauses as a clique. Make no further changes. On
\[
                 H= E\cup\{d\}\cup\{r_i,s_i,v_i,w_i,h_i:i=1,2\}\cup\{f\}
\]
the graph consists of the triangles on \(d\) and each matched pair of \(E\), and the seven triangles obtained from \eqref{eq:bug} by omitting \(c\). Vertex \(c\) is adjacent to all of \(H\) and to nothing else.

In the graph induced by \(H\), every vertex has a neighbor, adjacent pairs have a common neighbor and any distinct pair has at most one common neighbor. For detail, the first group of triangles is a family with only \(d\) shared. Among the seven further triangles, the triples through \(p\) meet at \(p\), the two through \(q\) meet at \(q\), and the two middle triangles connect the two paths to the last triangle through \(h_1,h_2\). The incidence graph on these seven triples after removing private points and suppressing points of degree two is a graph of three paths of lengths \(3,3,2\) between the two middle triples. There is no cycle of fewer than five triples. Any cycle using both groups must connect \(p\) and \(q\) in each group. This takes at least two triples in the first group since \(p,q\) are not mates, and at least three in the second. Distinct triples share at most one vertex. A four-cycle of vertices in the graph of the triangles would give a cycle of three or four triples, by combining consecutive edges in the same triangle. There is consequently no such four-cycle. This proves the common-neighbor assertions, and each neighborhood in \(H\) is a matching.

Here is a check of all rectangles in the enlarged graph. Write \(D=E^*\) in the original graph. In a graph satisfying (R2)--(R3) each common neighborhood of size at least two is a matched set whose any two points have the same common neighborhood, namely its dual matched set. It suffices to check this description after adjoining the new vertices.
\begin{itemize}
\item The two sets \(E\) and \(D\cup\{c,d\}\) are such a dual pair. Two old vertices in \(E\) gain exactly \(c,d\) as common neighbors. Any two vertices of the enlarged dual set have exactly \(E\) in common, since each of its old vertices is outside \(E\) and has no new neighbors, and \(c,d\) have common neighborhood \(E\).
\item All other pairs of old vertices have unchanged common neighborhood. An old line other than \(E,D\) has at most one point in either, since distinct lines share at most one point. Its dual data are thus unchanged. A pair consisting of an old vertex outside \(E\) and a new vertex can have common neighbors only in \(E\). It has at most one unless the old vertex belongs to \(D\) and the new one is \(c\) or \(d\), already treated.
\item The remaining pairs with a new vertex lie inside \(H\cup\{c\}\), with all their common neighbors there. Inside \(H\), a pair with a common neighbor \(z\) there has common neighborhood \(\{c,z\}\) in the cone. This set is matched and its dual is the neighborhood of \(z\) in \(H\), also matched. Conversely these are exactly the common neighborhoods for pairs \(c,z\) with \(z\in H\). If \(z\ne d\) this last neighborhood contains at most one old point, so all its pairs have the indicated common neighborhood also in the enlarged graph. For \(z=d\) the neighborhood is \(E\), treated in the first case.
\end{itemize}
Every new edge lies in a four-clique, by the triangles in \(H\) and the vertex \(c\). Thus (R1) holds as well. A four-clique is an orthogonal unit partition by Lemma~\ref{lem:rect}, or by height four. The check above proves the preservation assertions.
\end{proof}

For a step with input \(b\), axis \(a\), and output \(t\), use two four-element clauses
\begin{equation}\label{eq:step}
                 (a,t,c,d),\qquad (b,u,c,d)
\end{equation}
and \eqref{eq:bug} with endpoints \(t,u\) and the same \(c\). This uses fourteen fresh symbols beyond \(a,b,t\).
\begin{lemma}\label{lem:step}
Every realization of these nine clauses in any OML gives \(t=\Sas_a b\). Conversely, if \(a,b\) are nonadjacent distinct atoms on a line of a graph as in Section~\ref{sec:rect} and \(t\) is the mate of \(a\) there, one can extend the graph to realize all nine clauses by atoms.
\end{lemma}
\begin{proof}
The clauses give \(e=a\op t=b\op u=(c\op d)'\) and \(t\wedge u=0\). Thus
\[
          e\wedge(a\vee b)'=(e\wedge a')\wedge(e\wedge b')=t\wedge u=0.
\]
Since \(a\vee b\le e\), orthomodularity gives \(e=a\vee b\) and hence \(t=\Sas_a b\). In the graph take \(u\) the mate of \(b\). The two mates are distinct and nonadjacent, so apply Lemma~\ref{lem:attach} to them. Both four-cliques in \eqref{eq:step} occur as well.
\end{proof}

\section{A graph implementing two actions}\label{sec:action}
We need two families of projections on one OML. Every member of the first family must commute as a map with every member of the second, including on elements outside the specified orbit. We adapt the axis and square part of \cite[Appendix A.1]{H}, removing the terminal edges, diagonals and anchor. The finite verification uses six cycles of length seven in each direction. A local transfer proof allows any number of generators without an encoding by binary words.

\begin{lemma}\label{lem:action}
For a group \(G\) and a list \(g_a\in G\) indexed by \(1\le a\le m\), there is a graph as in Section~\ref{sec:rect}, finite if \(G\) is finite, with the following data.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each letter \(a\) there are lists of seven left axes and seven right axes. All axes are atoms, every left axis is orthogonal to every right axis, and each such pair belongs to a four-clique.
\item There are distinct atoms \(y_g\) for \(g\in G\), on a common line and pairwise nonadjacent.
\item Let \(L_a,R_a\) be the corresponding products of the maps \(\Sas\), written with the rightmost map acting first. Then
\[
               L_a y_g=y_{g_a g},\qquad R_a y_g=y_{g g_a}.
\]
At every elementary step the input and the axis are distinct nonadjacent points on a line, and the output is the mate of the axis on that line.
\end{enumerate}
\end{lemma}

\subsection{The construction}
Put \(M=\max(6,m)\) and pad the list of elements by identities. Take an index graph consisting of \(M\) directed seven-cycles with a single common root \(0\), otherwise disjoint. Write \(i_{a,0}=i_{a,7}=0\) and \(i_{a,1},\ldots,i_{a,6}\) for the positions on cycle \(a\). Use one copy of the index graph for each coordinate. Points are \(p=(i,j,\lambda)\), where \(i,j\) are horizontal and vertical indices and \(\lambda=(g,k)\in G\times\{1,\ldots,6\}\).

A horizontal move \(p\to_H q\) advances the first index on one directed edge. If it leaves the root on cycle \(a\), replace \(g\) by \(g_a^{-1}g\). Otherwise leave the label unchanged. A vertical move \(p\to_V t\) advances the second index and on leaving the root on cycle \(a\) replaces \(g\) by \(g g_a^{-1}\). All these moves leave \(k\) unchanged. A horizontal and a vertical move from one point complete a unique square since left and right translations commute.

Use four kinds of axis vertices \(A_i,\bar A_i,B_j,\bar B_j\), two vertices \(X_p,Y_p\) at each point, and one vertex \(U_{pq}\) or \(V_{pt}\) at each horizontal or vertical move respectively. An instruction \([L\mid R]\) on two lists of pairs inserts the edge in each listed pair and every edge between the two sides. Repetitions have no effect. Start with
\[
          [ (A_i,\bar A_i)_i\mid(B_j,\bar B_j)_j ] .
\]
For each \(p=(i,j,\lambda)\) insert
\begin{gather*}
 [ (A_i,X_p),(X_s,U_{sp})_{s\to_H p}\mid
             (B_j,Y_p),(Y_t,V_{pt})_{p\to_V t}],\\
 [ (B_j,X_p),(X_s,V_{sp})_{s\to_V p}\mid
             (A_i,Y_p),(Y_q,U_{pq})_{p\to_H q}].
\end{gather*}
For each horizontal and each vertical move from \(p\), respectively, insert
\[
        [ (X_p,Y_q)\mid(B_j,U_{pq})],\qquad
        [ (X_p,Y_t)\mid(A_i,V_{pt})].
\]
For each square \(p\to_H q\to_V s,\ p\to_V t\to_H s\) insert
\begin{gather*}
 [ (X_p,Y_s)\mid(U_{pq},V_{qs}),(V_{pt},U_{ts})],\\
 [ (X_p,V_{qs})\mid(U_{pq},Y_s)],\qquad
 [ (X_p,U_{ts})\mid(V_{pt},Y_s)] .
\end{gather*}
There are no other edges.

\subsection{The reference calculation}
In the flat reference graph use six cycles in each direction and exactly six labels, with identity transports. The following finite calculation is supplied in \texttt{verify\_flat\_graph.py}. Its arguments are \texttt{6 7 6}. All assertions must be enabled.
\begin{center}
\begin{tabular}{lr}
\toprule
Vertices & \(35\,224\)\\
Undirected edges & \(195\,300\)\\
Unordered distinct pairs with at least two common neighbors & \(560\,424\)\\
Distinct common neighborhoods of those pairs & \(139\,134\)\\
Elementary projection tests & \(18\,648\)\\
\bottomrule
\end{tabular}
\end{center}
For clarity, these are the full verification loops. Check symmetry, nonempty neighborhoods and absence of loops. For a set \(E\) of vertices let \(D_2(E)\) be the vertices adjacent to at least two members of \(E\). Compute it by scanning \(e\in E\), adding the intersection of \(N(e)\) with the union of previously scanned neighborhoods to an initially empty result, then extending the union by \(N(e)\). For each \(a\) check \(N(a)\subseteq D_2(N(a))\). For each earlier vertex \(b\in D_2(N(a))\), put \(E=N(a)\cap N(b)\), and for each distinct such \(E\) check
\[
             |N(c)\cap E|=1,\qquad D_2(E)\subseteq N(c)\qquad(c\in E).
\]
These tests are precisely (R1)--(R3). For every \(p\to_H q\) check \(A_i,Y_q\) distinct and nonadjacent, their common neighborhood of size at least two, \(Y_p\) adjacent to \(A_i\) and adjacent to every vertex in that common neighborhood. Check the vertical analog with \(B_j\). Thus \(\Sas_{A_i}Y_q=Y_p\) and \(\Sas_{B_j}Y_t=Y_p\) for the corresponding moves, by the line description. The program also checks that the \(Y\)'s at the root pair have both root axes as neighbors and are pairwise nonadjacent.

\subsection{Local transport}
We detail why this finite verification is enough for unbounded \(G,m\). The location of a moving vertex \(X_p,Y_p,U_{pq},V_{pt}\) is \(p\), using the source for a move. A type records all indices, including the destination of a move, but omits the label. Call the axes fixed vertices. The instructions have the following two elementary properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The graph on types, obtained by using one label, restricts to the corresponding type graph on any nonempty sublists of horizontal and vertical cycles. Here we keep types using only these cycles, with the root always available.
\item For two moving vertices of adjacent types, each coordinate of their locations agrees or differs by one index edge. Adjacency of the vertices is precisely agreement of their labels after transport between the locations, using inverse transports along reversed edges. For an incidence involving an axis only the types matter.
\end{enumerate}
For (i), the axis instruction is immediate. In either instruction at a point the paired source and move retain their move indices. A cross edge involving both an incoming and an outgoing neighbor recovers the intermediate point's indices from the two endpoints, one coordinate from each, since the moves are in distinct directions. A cross edge from an axis to a point vertex using the other direction is already supplied at that point. All other move indices needed in these instructions appear in the move vertex itself. In a single-move instruction the only pair not using the move vertex or both endpoint indices is again an existing axis incidence. In a square, every endpoint pair in the instructions either displays both index edges or uses only one of them and is already provided by a point or single-move instruction. For example \(X_p,U_{pq}\) and \(Y_s,V_{qs}\) already occur on their respective moves. This proves (i). For (ii), each edge inserted between moving points by an instruction uses vertices from one square, two incident moves in distinct directions, a single move, or one point. The two transports about any square agree, giving the necessity. Conversely the same instruction at the given indices can be lifted from either endpoint by bijectivity of the transports. When one endpoint is an axis its incidence imposes no label condition. This also explains the use of the source for a move even if the edge with that vertex was inserted at its destination.

Fix at most six vertices of the large graph. On each cycle in either coordinate remove one edge not joining two of their moving locations. Such an edge exists since the cycle has seven positions. If at most three vertices are specified, we may even remove an edge with neither end among these locations. Indeed three positions are incident to at most six edges. In each direction the remaining index graph is a tree.

Relabel each fiber by undoing transport along the tree paths from the root to its two indices. This is well defined by commutation of horizontal and vertical transports. In these coordinates a comparison of moving vertices is the flat one unless an edge between their locations was removed. Each vertex uses at most one cycle per direction and at most one independent source label. Relabeling the cycles and labels independently, the chosen vertices therefore have exactly the same adjacencies and equalities as vertices of the reference graph, by (i) and (ii). More precisely, choose injections of the six reference cycles in each direction and the six reference labels into their respective larger sets so that their images include the cycles and the relabeled labels used. Use these injections on types and the inverse change of labels at each location to map reference vertices into the large graph. This injection preserves and reflects adjacency between the specified vertices. With at most three specified vertices and neither end of each removed edge used, it also does so between any specified vertex and any further vertex in its image. This last assertion does not require adjacency preservation between two further vertices.

Failure of (R2) would be seen on at most six vertices, and failure of uniqueness in (R3) on at most five, by using the pair on one side, \(c\), and two alleged mates. These failures are excluded by the reference calculation. For (R1) use one old vertex to obtain a neighbor, or two to obtain two common neighbors. No incidence between the two new witnesses is required. For existence in (R3), use the first pair and \(c\). Their reference images admit a rectangle with \(c\) on its second side because the second vertex on that side could also be included. To justify this explicitly, when choosing the injections also include the cycles and the relabeled label of that fourth vertex. The edge removals still need avoid just the first three locations, and the fourth vertex need only see the first pair. Now a reference mate gives the required witness. The same three-specified-vertex argument transfers the elementary projection tests. The output point, input point and axis have the prescribed relative types and flat labels, since the two locations are consecutive and their connecting edge was retained. A hypothetical further common neighbor violating the inclusion could be included in the injections as above.

\begin{proof}[Completion of Lemma~\ref{lem:action}]
Use the axes \(A_{i_{a,0}},\ldots,A_{i_{a,6}}\) and the corresponding list of \(B\)'s, in that order. Set \(y_g=Y_{(0,0,(g,1))}\). The root line and nonadjacency assertions follow from the instructions. Reading the projections from right to left follows moves backwards around the cycle. Only the final move back to the root changes the label, by \(g\mapsto g_a g\) or \(g\mapsto g g_a\) respectively. The elementary tests give all assertions about the steps. The axis instruction gives a four-clique at each pair of axes of opposite kinds.
\end{proof}

\section{Encoding the group by a finite list of partitions}\label{sec:words}
We now build a system \(\mathcal D(R,w)\) of four-element clauses. Use just the \(m\) cycles named by the alphabet and write \(r=1+6m\) for the number of indices of each kind. Introduce left and right axis symbols \(A_i,B_j\). For every pair \(i,j\) impose one four-element clause on these two and two fresh symbols. This ensures \(A_i\perp B_j\), so that all left and right maps commute across families by Section~\ref{sec:rect}.

Use a symbol \(y\) and require, with the lists of Lemma~\ref{lem:action},
\begin{equation}\label{eq:word}
           L_a y=R_a y\quad(a\ \text{a letter}),\qquad
           L_u y=L_v y\quad((u,v)\in R).
\end{equation}
Here \(L_u\) denotes the product in word order, with \(L_\epsilon=\id\). These requirements are shorthand for partition clauses. Write one path for each evaluation, starting at \(y\), with seven elementary steps per letter, acting from the rightmost position first. Give each intermediate output a fresh symbol. Use the same terminal symbol for the two paths in each equality, using \(y\) if either path has length zero. At every step impose the nine clauses of Lemma~\ref{lem:step}. Use a final path for \(L_w y\) with terminal \(y_w\), again using \(y\) for the empty word. Add \eqref{eq:bug} with endpoints \(y,y_w\) and a new \(c\). Each individual clause has four distinct symbols, even when the endpoints of the last test coincide.

\begin{proposition}\label{prop:diagram}
A proper realization of \(\mathcal D(R,w)\) in some OML exists exactly when \(w\ne1\) in \(G_R\). A proper realization in a finite OML exists exactly when \(w\) survives in some finite quotient of \(G_R\).
\end{proposition}
\begin{proof}
For any proper realization all the equations in \eqref{eq:word} hold by Lemma~\ref{lem:step}. Every point \(L_s y\) is a product of right maps applied to \(y\). This follows by induction, moving a left map past an already obtained product of right maps and applying the generator equality at \(y\). Thus \(L_u,L_v\) agree on the full orbit \(\{L_s y\}\) for each relation, since both commute with all right maps. In particular the inverse-letter relations make the restrictions permutations, and these permutations give an action of \(G_R\). The last test gives \(y\wedge L_w y=0\). Properness gives \(y\ne0\), so \(w\) acts nontrivially. For a finite OML the permutation image is finite.

Conversely, take \(G=G_R\) or a specified finite quotient where \(w\) survives. In Lemma~\ref{lem:action} take \(g_a\) to be the images of the generators and take \(y=y_1\), where \(1\) in the subscript denotes the group identity. Both sides of every equation agree. Realize each path by the indicated points. Use Lemma~\ref{lem:step} repeatedly to add the required clauses. Old lines keep their points and mates, so every later application is still available. At the end \(y_1,y_{g_w}\) are distinct nonadjacent points on a line, permitting Lemma~\ref{lem:attach} once more. All values are atoms in the resulting graph lattice, so the realization is proper. There are only finitely many extensions and each adds finitely many vertices. The lattice is finite in the finite quotient case.
\end{proof}

To pass to clauses of size two and three, replace a four-element clause on \(a,b,c,d\) by
\[
                 (a,b,e),\quad (c,d,f),\quad (e,f)
\]
with fresh \(e,f\). Since \(e,f\) are complements, this preserves proper realizability in either target class. In the forward extension each of the two partial sums is nonzero and proper since all four original values are nonzero.

\section{Enforcing properness by an injective weak morphism}\label{sec:guard}
The next construction will not assume that different symbols of the partition system receive different values.

\subsection{Signed triples and forced order}
For a finite list of triples make a graph joining two letters when they occur together. Require every edge to be in a unique triangle, with precisely the listed triples as triangles. Form a bounded poset with an atom for each letter, its formal complement as a coatom, and \(i<j'\) exactly on the edges. This is an OMP. For adjacent atoms the unique third point \(k\) gives \(i\op j=k'\), and \(i'\wedge j'=k\) gives orthomodularity \(j'=i\op k\). All other orthogonal pairs involve zero or complementary elements. An assignment of unit partitions to the triples therefore extends to a weak morphism by complementation. When every letter is in a triple the poset has height three and all its maximal Boolean blocks have three atoms.

To enforce \(f\le b\) between nonadjacent letters, insert the following eight triples with all twelve other letters fresh.
\begin{equation}\label{eq:kite}
 abp,\quad acq,\quad bdr,\quad ces,\quad deh,\quad fpu,\quad frw,\quad fsx.
\end{equation}
The graph has the required triangle property, and the endpoints remain nonadjacent. This is the shortened kite of Section~\ref{sec:kite}, derived from \cite[Lemmas~7.5--7.6]{H96}. Indeed, in every OML assignment,
\[
 f\le(a\op b)\wedge(b\op d)=b\op(a\wedge d).
\]
The equality uses the interval isomorphism \(z\mapsto b\vee z\) between \([0,b']\) and \([b,1]\), with inverse \(v\mapsto b'\wedge v\). As \(a\wedge d\le(c\op e)'\) and \(f\le c\op e\), the same interval law gives \(f\le b\).

For later separation, enumerate all bit assignments selecting exactly one point per triple in \eqref{eq:kite}. There are \(8,3,2\) assignments with endpoint values \((f,b)=00,01,11\) respectively and none with values \(10\). The fourteen letters, their negations, and the two constants have thirty distinct signatures over this list. Within the eight \(00\) assignments every private letter takes both values. To verify these small counts loop over all \(2^{14}\) words in the alphabetically ordered letters and retain a word just when each of the eight indicated three-bit sums equals one. Counting columns and their complements gives the signatures.

\subsection{A guarded pair}
For a guard letter \(g\) and two new children \(a_0,a_1\), make a copy of the following diagram. All letters beyond the guard and children are private.
\begin{equation}\label{eq:split}
\begin{gathered}
       (t_0,t_1,t_*),\qquad (g,t_*,d),\\
       (a_i,v_i,q_i),\qquad (t_i,q_i,r_i),\qquad(g,v_i,s_i)
                              \qquad(i=0,1).
\end{gathered}
\end{equation}
Add four copies of \eqref{eq:kite}, enforcing \(a_i\le g\) and \(a_i\le t_i\). Then
\[
                  a_i\le t_i\le q_i'=a_i\op v_i,\qquad v_i\le g'.
\]
Thus \(t_i=a_i\op h_i\) with \(h_i\le g'\), by the interval law. Since \(t_*\le g'\), the three \(t\)'s partition \(1\) and their parts under \(g\) give \(a_0\op a_1=g\). For detail, \(t_0\op t_1\op t_*=(a_0\op a_1)\op(h_0\op h_1\op t_*)\), and the latter summand is below \(g'\). Taking complements gives \(g\le a_0\op a_1\).

\subsection{The full diagram}
Use one letter \(z\). For each symbol \(x\) of the given partition system use a guarded pair under \(z\) with children \(h_{x,0},h_{x,1}\). Under each \(h_{x,i}\) make another guarded pair with children \(u_{x,i},w_{x,i}\). These three diagrams for \(x\) are private except for \(z\).

For each original clause make a fresh triple of occurrence letters, one \(T\) per entry, and a dummy \(T_*\) if the clause has size two. In the latter case also use a new triple \((z,T_*,D)\). At each occurrence \(T\) of \(x\) insert two copies of \eqref{eq:kite} enforcing \(u_{x,i}\le T\), and two fresh triples
\begin{equation}\label{eq:occ}
                        (T,w_{x,i},D_i)\qquad(i=0,1).
\end{equation}
The \(D_i\) are private to that occurrence.

\begin{theorem}[Guarded partitions]\label{thm:compiler}
For a nonempty finite system of two- and three-element partition clauses, with distinct symbols within each clause and all symbols used, the full diagram defines a finite signed OMP. It weakly embeds into some OML exactly when the system has a proper realization in an OML. The equivalence also holds with both targets required finite. Independently of realizability, the OMP has a two-valued state.
\end{theorem}
\begin{proof}
\emph{Source.} The eight triples in \eqref{eq:split} have the triangle property by inspection and do not make the children adjacent to the guard or to each other. Separate guarded pairs are attached along individual letters. The occurrence triples are disjoint. Apart from private fillers the added edges join an occurrence to its two \(w\)'s or a dummy to \(z\). The two \(w\)'s for a symbol are nonadjacent. Two letters in the same occurrence triple cannot share an added neighbor, because the symbols there are distinct and only a dummy is linked to \(z\). Thus these operations introduce no unlisted triangles. The endpoints of every added kite are nonadjacent. Distinct copies have no adjacent private letters between them. A triangle using one private letter and two external letters would need an edge between the endpoints. Thus the triangle property and uniqueness are preserved.

\emph{Extraction.} In a weak embedding use the same names for the images. For each symbol put
\[
                  X_x=u_{x,0}\op u_{x,1},\qquad
                  Y_x=w_{x,0}\op w_{x,1}.
\]
The guarded pairs give \(X_x\op Y_x=z\). Both elements are nonzero by injectivity. At any occurrence \(T\) of \(x\),
\[
                         X_x\le T\le Y_x'=X_x\op z'.
\]
Hence \(T\) splits into \(X_x\) and a part below \(z'\), again by the interval law. A dummy is below \(z'\). Since each occurrence triple partitions the unit, the corresponding \(X_x\)'s partition \(z\). Thus the interval \([0,z]\), with relative orthocomplement \(X\mapsto X'\wedge z\), gives a proper realization. It is an OML and is finite when the host is finite.

\emph{Building the map.} Given a proper realization \(x\mapsto X_x\) in \(L\), we construct finitely many assignments to \(L\) and to the two-element Boolean algebra. We will take their product. Distinguish the following two kinds of coordinate.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In an \(L\)-coordinate put \(z=1\). Independently for each \(x\), choose a bit \(\sigma_x\). Give \(h_{x,\sigma_x}\) value \(1\), \(u_{x,\sigma_x},w_{x,\sigma_x}\) values \(X_x,X_x'\) respectively, and put the other three letters for \(x\) equal to zero. At the occurrence triples give \(T\) the value \(X_x\) and each dummy zero. Fill \eqref{eq:occ} and the dummy triples by the required complements of the indicated sums.
\item In a Boolean coordinate put \(z\) and all \(h,u,w\) equal to zero. At each occurrence triple independently select any one letter, allowing the dummy. Again the remaining fillers are determined by their triples.
\end{enumerate}
For a guarded pair with \(g=1\), use \(t_i=a_i,\ t_*=0,\ v_i=0\). If \(g=0\), then \(a_i=0\). Select any of \(t_0,t_1,t_*\) as true and independently choose each bit \(v_i\ge t_i\). Complete the other letters of \eqref{eq:split} by
\[
           q_i=(a_i\op v_i)',\quad r_i=(a_i\op v_i)\wedge t_i',
           \quad s_i=(g\op v_i)',\quad d=(g\op t_*)'.
\]
These formulas apply in either case. All prescribed inequalities now hold. Any kite with \(f\le b\) can be filled inside the Boolean algebra generated by its endpoints, using a legal bit assignment separately on each nonzero part among \(b', b\wedge f',f\). Allow all such choices independently. This gives the claimed assignments and, using just (ii), gives two-valued states even if the original system has no proper realization.

\emph{Injectivity.} Use all coordinates and choices above. It suffices to show the atom columns are nonconstant, pairwise different and never complementary. The letters \(z,h,u,w\) are zero on all Boolean coordinates. Each is nonzero somewhere in (i), and their columns are distinct by independent choices of \(\sigma_x\) and \(0<X_x<1\). In particular \(X_x\ne X_x'\).

Before the kites, all remaining letters vary on (ii), independently between different guarded pairs and different original clauses. Within one guarded pair their Boolean columns are
\[
              t_0,t_1,t_*,\ 1-t_*,\quad
              v_i,\ 1-v_i,\ v_i-t_i,\ 1-v_i\quad(i=0,1).
\]
Up to equality or negation, the only repetitions are those displayed by the same underlying variable. This follows by the eight choices obtained by selecting \(t_*\) and arbitrary \(v_0,v_1\), or selecting \(t_i\) and arbitrary \(v_{1-i}\). For the repeated columns, take a coordinate with \(g=1\). Then \(d=0\) while \(t_*'=1\). For each \(i\) the columns \(v_i',q_i,s_i\) there have values \(1,a_i',0\). They are pairwise distinguished over the coordinates with \(g=1\), since each child is sometimes nonzero and sometimes different from \(1\) there. For a bottom-level pair this uses properness in \(L\).

Within an original clause, the three one-hot columns are pairwise distinct even up to negation. For each occurrence the two fillers \(D_i\) have Boolean column \(1-T\), but in (i) one filler is zero and the other is \(X_x'\ne0\), with the roles interchangeable by the bit choice. This separates them from each other and \(T'\). The dummy filler equals zero in (i), whereas the dummy complement equals \(1\) there.

Finally in any kite all three endpoint patterns are available on nonzero parts of the product, since its external endpoints now satisfy \(0<f<b<1\). The local signature count gives separation within the kite, including signs and bounds. The pattern \(00\) occurs in an actual Boolean coordinate for each kite, by choosing \(T=0\) if necessary. Varying its private filling there distinguishes each signed private letter from any external letter. All assignments used range over finite sets of choices, even for infinite \(L\). Their finite product gives the desired weak embedding and preserves finiteness of the target when applicable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:red}]
Apply Proposition~\ref{prop:diagram}, the four-clause conversion and Theorem~\ref{thm:compiler}, in that order. No group word test occurs in the construction. The size computation below proves the linear bound.
\end{proof}

\begin{corollary}[One marked atom]\label{cor:single}
For the sources of Theorem~\ref{thm:red} mark the atom \(p=u_{y,0}\). The word is trivial in \(G_R\) precisely when every weak morphism into an OML sends \(p\) to zero. Likewise the word is trivial in every finite quotient precisely when every weak morphism into a finite OML sends \(p\) to zero. In all cases every two-valued state sends \(p\) to zero.
\end{corollary}
\begin{proof}
The extraction from the guarded construction works without injectivity, allowing values zero and one. If \(z=0\) all guarded children vanish. Otherwise, in the interval \([0,z]\) we have the original partitions, and the step equations and the action on the orbit of \(X_y\) still follow. The word acts trivially in the applicable case. The final clauses force \(X_y\wedge L_w X_y=0\), giving \(X_y=0\) and \(p=0\) in the image. The converse in each case uses the embedding of Theorem~\ref{thm:red}. For any Boolean target each elementary map \(\Sas_a\) is meeting with \(a'\), so the letter maps are idempotent. Since their restrictions to the orbit are permutations they fix it pointwise. Apply the same final clauses.
\end{proof}

In particular even a successful weak embedding of one of these sources need not be witnessed by any Boolean algebra. Every source also has some strict comparisons between distinct atom images in any embedding, through the kites. Thus the reduction pertains specifically to the weak notion.

\section{Size and a finite source requiring an infinite target}\label{sec:size}
Write \(r=1+6m\), let \(d\) be \(m\) plus the number of relations with at least one nonempty side, and put
\[
     s=7\left(2m+\sum_{(u,v)\in R}(|u|+|v|)+|w|\right).
\]
There are \(s\) elementary projection steps. The four-clause system has
\[
       B=r^2+9s+7\quad\text{clauses},\qquad
       N_4=2r+2r^2+13+15s-d\quad\text{symbols}.
\]
Indeed the axes and their cross completions account for \(2r+2r^2\) symbols. There is one initial \(y\), and the paths use \(s-d\) further outputs because each nonempty equation saves one terminal. The steps require \(14s\) fresh symbols and the last test a fresh guard and eleven others. After conversion there are \(N=N_4+2B\) symbols, \(2B\) ternary clauses and \(B\) binary clauses.

Each guarded pair adds fourteen letters counting its two children and excluding its guard, and eight structural triples, before its four kites. It therefore adds \(62\) letters and \(40\) triples. Each symbol needs three such pairs. A ternary clause adds \(81\) letters and \(55\) triples including its six kites. A binary clause adds \(56\) letters and \(38\) triples including four kites. Consequently the number of atoms and triples and the total carrier size are respectively
\begin{equation}\label{eq:counts}
       n=1+186N+218B,\qquad b=120N+148B,\qquad |P(R,w)|=2n+2 .
\end{equation}
These formulas refer to the direct construction without merging identical subexpressions. The additional cycles used in the existence proof are not source labels.

\begin{example}\label{ex:bs}
Use the four-letter input of \cite[Proposition 11.2]{H}, based on the Baumslag--Solitar group \cite{BS}. In addition to the four cancellations for \(a,A=a^{-1},b,B=b^{-1}\), take \(baa=aaab\). Use
\[
                       w=baBabABA=dad^{-1}a^{-1},\qquad d=bab^{-1}.
\]
In a finite quotient, equality of the orders of \(a^2,a^3\) forces the order \(k\) of \(a\) to be prime to both 2 and 3, since \(\gcd(k,2)=\gcd(k,3)\). Thus \(d\) is a power of \(d^2=a^3\), so \(w=1\). On \(\mathbb Z\times\mathbb N\), including zero in \(\mathbb N\), use the permutations
\[
 a(x,t)=(x+1,t),\qquad
 b(2q+r,t)=\big(3q+((2t+r)\bmod3),\lfloor(2t+r)/3\rfloor\big),\quad r=0,1.
\]
The second permutation is inverted by Euclidean division by three and then by two. It satisfies \(ba^2=a^3b\). But \(da(0,0)=(3,0)\), \(ad(0,0)=(2,0)\), so \(w\ne1\). The resulting OMP has \(s=217\), \(B=2585\) four-element clauses at the first stage, \(N=9729\) symbols after conversion, and finally
\[
            2\,373\,125\text{ atoms},\qquad
            1\,550\,060\text{ triples},\qquad
            4\,746\,252\text{ elements}.
\]
It belongs to \(\eml\setminus\emf\). The finite specification and the group proof establish this example without a search over targets.
\end{example}

\section{Effectivity and impossibility of a decision procedure}\label{sec:comput}
For finite inputs the complement of \(\eml\) is computably enumerable. For example, introduce constants for the old labels and require preservation of every specified operation and distinctness of the constants for unequal labels. These are finitely many first-order conditions together with the OML axioms. Enumerating proofs of inconsistency works by first-order completeness. This gives only a computability upper bound. Theorem~\ref{th:stream} gives the same upper bound directly by a search in the triple table. Membership in \(\emf\) is computably enumerable by listing finite tables and testing injections.

\subsection{An arbitrary target}
For clarity here is the familiar consequence of Higman's embedding theorem \cite{G} needed for hardness. Take a computably enumerable complete set \(K\) of positive integers and the recursively presented group
\[
       \langle a,t\mid [a,t^n a t^{-n}]=1\ (n\in K)\rangle .
\]
For \(n\notin K\) the indicated commutator is nontrivial. Indeed take generators \(a_j\) indexed by \(\mathbb Z\) with just the commutations \([a_i,a_j]=1\) for \(|i-j|\in K\). The shift \(a_j\mapsto a_{j+1}\) is an automorphism. In the semidirect product by this shift interpret \(a\) as \(a_0\) and \(t\) as the shift. In the base group on the indexed generators the map sending \(a_0,a_n\) to free generators and all other letters to \(1\) respects every commutation, so their commutator survives. Higman's theorem embeds the original two-generator group in a fixed finitely presented group. Fix words for the images of \(a,t\). Substitution therefore gives a many-one reduction from \(K\) to triviality in one finite presentation. The first part of Theorem~\ref{thm:red} gives the required co-computably-enumerable hardness.

\subsection{Finite targets and inseparability}
We use the following specific result of \cite[Sections 10.1--10.3, especially Lemma 10.2]{H}. A deterministic finite prefix program has several stacks of symbols, with a step replacing specified prefixes and retaining the remaining tails. Each step consumes at most one symbol per stack in net length and pushes one on a separate clock. Designate halting states \(a,b\). An effective finite group presentation and configuration words \(W(q,\mathbf u)\) have these properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Along each step the word stays equal as a group element. Reaching \(a\) gives the identity. Reaching \(b\) gives a word surviving in a finite quotient.
\item For each control state \(q\), start with a fixed group element \(a_q\). Reading the stacks in a fixed order, and each from top to bottom, applies one fixed map \(x\mapsto[x,g_j]\) per tagged symbol \(j\). The resulting element is \(W(q,\mathbf u)\). In particular in any finite image a string of copies of one symbol applies a power of a single self-map of a finite set.
\end{enumerate}
Only the specified command simulation is used. The extra step needed for a completeness result is to control infinite runs.

Use a deterministic program that simulates an arbitrary computation. On halting, enter \(b\). Otherwise, between successive simulated steps visit a comparison state with two additional unary stacks of equal lengths \(n,n\), apart from their fixed bottom symbols, with \(n\) increasing without bound along an infinite run. From this state compare the stacks, entering \(a\) on a discrepancy. When equal, restore them and increment both. This is implemented by popping them together onto a temporary stack until one reaches its bottom, checking the other bottom and, in the equal case, using the temporary stack to put both strings back. Head tests and bottom markers give deterministic prefix commands even on malformed stores. Keep the clock independent and push on every command. A fixed universal simulation suffices, since two stacks and finite control can store the two sides of a tape, with the head symbol in the control.

If the simulated run is infinite, fix any finite group image. The powers of the self-map for the unary symbol of the first extra stack are eventually periodic as functions on this finite image. At a sufficiently late comparison state, increasing just the first length by a positive period leaves the group image of its configuration word unchanged by (ii). The altered configuration reaches \(a\). Its word is therefore trivial by (i). It follows that the actual configuration and the initial one also have trivial image. This works separately for every finite image. If the simulated run halts, the word survives in a finite quotient by (i). We have reduced the halting problem to survival in a finite quotient of one fixed finitely presented group, hence to \(\emf\) by Theorem~\ref{thm:red}.

Finally take a program simulating the \(i\)-th partial computable function on \(i\), going to \(a\) on output zero and \(b\) on output one. A recursive separator of the two OMP classes would, by (i) and Theorem~\ref{thm:red}, separate the sets with these two outputs. This is impossible by taking an index for the total function returning one on the side designated for zero and zero otherwise, and evaluating it at itself. This proves inseparability. Together with Example~\ref{ex:bs} the preceding arguments complete Theorem~\ref{thm:complex}.

\paragraph{Consequence for structural tests.}
Any sound and complete effective family of finite obstruction patterns for \(\eml\) with decidable bounded stages must lack a computable bound on the required stage as a function of the size of a negative input. Otherwise checking through that bound would decide \(\eml\). The same argument rules out any computable size bound for finite OML witnesses of all inputs in \(\emf\). In particular the infinite nature of the incidence test in Theorem~\ref{th:stream} cannot in general be removed by a computable bound. These claims concern arbitrary abstract OMLs. There is no claim that the witnessing lattices are Hilbert projection lattices.

\division{Two-valued states of projections}{Projection systems}\label{part:physical}
\section{Three measurements and two different questions}\label{sec:phys}
Let \(A=(A_a), B=(B_b), C=(C_k)\) be finite projective measurements on a nonzero real or complex Hilbert space \(\HH\). Each measurement is a family of pairwise orthogonal projections with sum \(I\). Zero outcomes may be omitted. Write
\[
    \W=\W(A,B,C)
\]
for the smallest set of projections containing the outcomes and closed under \(E\mapsto I-E\) and \(E,F\mapsto E+F\) whenever \(EF=0\). These are the actual orthogonalities at each step. It contains differences \(F-E\) when \(E\le F\), since \(F-E=I-(E+I-F)\). It is an OMP under physical inclusion. Its inclusion in the lattice of all orthogonal projections already answers Problem~9 affirmatively for this source.

A \emph{state} in this part means a normalized two-valued state, a map \(s:\W\to\{0,1\}\) with \(s(I)=1\) and \(s(E+F)=s(E)+s(F)\) for every orthogonal pair. Such maps are monotone by the difference formula. We ask two further questions.
\begin{enumerate}
\item Do the states \emph{separate points}? For every \(E\ne F\), does some \(s\) satisfy \(s(E)\ne s(F)\)?
\item Do they \emph{determine order}? For every \(E\not\le F\), does some \(s\) have \(s(E)=1,\ s(F)=0\)?
\end{enumerate}
The first property is equivalent to weak embeddability in a Boolean algebra, by evaluation in a power of \(\bb\) in one direction and by separation by Boolean ultrafilters in the other. The second is the corresponding order-reflecting assertion. A positive answer to the second implies the first. In dimension three there is already a negative answer to the second for three ray bases.

A \emph{linear expression} is a formal finite real linear combination of events. We write \(Z\) for the corresponding operator and \(s(Z)\) for evaluation of the given expression. We will prove \emph{linear detection} in several cases,
\begin{equation}\label{eq:ld}
       \big(\forall s,\ s(Z)=0\big)\quad\Longrightarrow\quad Z=0 .
\end{equation}
This implies point separation by taking differences. The implication has a specified direction. Different expressions for the same operator can have different values at a state. A derivation by the weak operations, however, supplies a signed sum of the original labelled outcomes and the identity, with the same evaluations at every state.

\paragraph{Road map.}
Section~\ref{qsec} recalls the sharp dimension-three result of \cite[Theorem~16.1]{prev}. Sections~\ref{sec:bin} and~\ref{sec:cond} prove a conditional version of \eqref{eq:ld} for a binary third measurement. The condition concerns the states on which a specified event is true. Section~\ref{sec:dependent} treats a third measurement in the real span of the first two. Neither proof uses a dimension bound. In Sections~\ref{sec:six} and~\ref{sec:cut}, the third measurement has three outcomes and extra operator identities are hypotheses. Point separation for arbitrary ternary \(C\) remains open in this work.

\section{Three measurements in dimension three}\label{qsec}
A \emph{ray basis} means an unordered orthonormal basis of rays. Individual phases do not count. Write $\mathcal W$ for the concrete closure under orthocomplement and ambient orthogonal sums.
\begin{theorem}\label{threequtrit}
In $\mathbb F^3$, $\mathbb F=\mathbb R$ or $\mathbb C$, three finite projective measurements generate a $\mathcal W$ of at most $28$ events, separated by two-valued states. For three ray bases the states fail to determine order if and only if the unmarked incidence diagram is the classical Specker bug. The bound is sharp over both fields.
\end{theorem}
In particular an abstract OMP weakly generated by three finite partitions and weakly embedded in this specified target has a faithful Boolean representation, by pulling the states back. This does not give order reflection on the abstract source. The proof uses all ambient orthogonalities, including those arising between different contexts.

\subsection*{Repeated rays and the state test}
It suffices to complete each perpendicular ray pair to its unique orthogonal triad. The resulting rays, their complementary planes and the two bounds give $\mathcal W$ because other orthogonal sums cannot add events in dimension three. A two-valued state selects exactly one ray per triad. For order determination a distinct ray pair must allow $00,10,01$ and also $11$ exactly when not orthogonal. These patterns test all comparisons involving rays or their complements. A plane is never below a ray. For point separation one need only distinguish the ray signatures, their complements and the constants.

If two bases share $p$, the old rays are $p$ and at most two orthogonal pairs in $p^\perp$. Call this a star. Its states set $p=1$ alone, or $p=0$ and choose one member per pair independently. If the third basis contains $p$, add one plane pair. If it has a single ray $c$ in $p^\perp$ but does not contain $p$, first add $(c,c_*)$ to the star, $c_*$ its plane partner. The remaining two rays are oblique in $\langle p,c_*\rangle$, so the only additional triad is the basis attached at $c$. (Oblique means both components nonzero.) In both cases the old states extend and determine order. In fact, for a single attachment, choose an attached outcome exactly when $c=0$.

Otherwise write $z_i$ for unit representatives of the new basis. Their $p$-components all are nonzero. In $p^\perp$ let $h_i$ be the perpendicular to the plane component of $z_i$. These normals are distinct, since proportional plane components for $z_i,z_j$ would put $p$ in their span, and pairwise nonorthogonal, since overlaps of the plane components equal the negatives of products of nonzero axial components. At most two $h_i$ therefore belong to the star, in different plane pairs. The only bridges are those $h_i\perp z_i$. Their completing vectors $r_i=(I-P_{z_i})p$ have nonzero axial and plane parts, so the only perpendicular old plane ray is $h_i$. For $j\ne i$ the overlap of $r_i$ with $z_j$ equals that of $p$ with $z_j$. Also $\langle r_i,r_j\rangle=1-\|P_{z_i}p\|^2-\|P_{z_j}p\|^2>0$ (normalize $p$). The $r_i$ are distinct by their plane normals, are not basis rays, and cannot force further completions. There are at most $5+3+2=10$ rays. Choose an old state and a new outcome $j$, excluding only $h_j=1$ for an active $j$. Then $s(r_i)=1-s(h_i)-s(z_i)$. For a direct finite check of order, enumerate these choices with $k=1,2$ old plane pairs and $0\le l\le k$ bridges, one on the first member of each of the first $l$ pairs (independent relabeling). Each distinct ray pair realizes the patterns specified above. The script \texttt{check\_qutrit.py} checks these star tables and single attachments.

\subsection*{Classifying disjoint bases}
Between disjoint bases at most one cross orthogonality occurs. Two zeros in a row or column of their unitary transition matrix yield a common ray. With zeros at $(1,1),(2,2)$, column orthogonality forces a further zero in the third row, again giving a common ray. The graph on the three bases whose edges are cross perpendicularities is therefore empty, a single edge, a path, or a triangle.

With no edges the original triads are already closed. With one edge choose its endpoints as $p=e_1,b=e_2$, and write $h=e_3$. The remaining old rays are oblique in $\langle b,h\rangle$ or $\langle p,h\rangle$, hence $h$ has no other perpendicular there. If $h$ meets a ray $q$ of the third basis perpendicularly, it is the only one, since two would give $h$ in that basis and two further seed edges. Both $q$ and its partner $r$ in $\langle p,b\rangle$ are oblique. Each old satellite meets $r$ in just one nonzero coordinate. The other two third-basis rays are oblique in $\langle h,r\rangle$. This gives the first three rows of Table~\ref{qtab}.

\paragraph{Two seed edges at the same ray.}
Let $A$ be the basis with the repeated endpoint $p=e_3$. The endpoints $b,c$ of the other bases lie in $L=p^\perp$. Let $h,g$ be their in-plane partners. The other $A$ rays $a_1,a_2$ form a distinct plane pair. The $B$-satellites are oblique in $\langle h,p\rangle$, and the $C$-satellites in $\langle g,p\rangle$. Their only perpendicular directions in $L$ are respectively $b,c$. If $b\perp c$ then $h=c,g=b$, and only the triad $p,b,c$ is added. Otherwise both plane pairs are disjoint. With no satellite edge the two new rays $h,g$ suffice. If a satellite edge exists it must have ends $x,v$, neither of them $b,c$. Choose plane axes, phases and scales giving
\[
 b=e_1,\ h=e_2,\ c=(B,1,0),\ g=(1,-B,0),\qquad B\in\mathbb R\setminus\{0\}.
\]
Use the remaining $p$-phase so $x=h+\alpha p$, $\alpha$ real and nonzero. Then $v=g+\beta p$ and $x\perp v$ forces $\alpha\beta=B$, so $\beta$ is real. The other satellites are $y=-\alpha h+p$, $w=-\beta g+(1+B^2)p$. Put $M=(\beta(1+\alpha^2),\alpha,0)$. The partner $m=M-p$ of $x,v$ is perpendicular to none of $p,b,c,h,g$, since its overlaps with $b,c,h,g$ are $\beta(1+\alpha^2),\alpha[1+\beta^2(1+\alpha^2)],\alpha,\beta$. There is no second $B$--$C$ seed edge. Another satellite perpendicularity with $m$ would place $m$ at an old ray and give one. At most one of $a_1,a_2$ can be perpendicular to $m$. If so, it is the unique plane ray perpendicular to real $M$, itself real up to phase, and its partner with $m$ is $n=M+\|M\|^2p$. Its only perpendicular in $L$ is the same ray, and it is not perpendicular to $p$. Its overlaps with $x,v$ are $\alpha(1+\|M\|^2),\beta(1+\|M\|^2)$, with $y,w$ they are $\|M\|^2-\alpha^2>0,(1+B^2)\|M\|^2-\beta^2>0$. This terminates the branch. It also shows that a triangle with exactly two repeated-endpoint bases is impossible.

\paragraph{Distinct central endpoints.}
For a path choose its central basis. In the remaining triangle every basis has distinct endpoints. Put $A=(e_1,e_2,e_3)$, with $e_1\perp p$ in $B$ and $e_2\perp q$ in $C$. Rephasing $e_2,e_1$ independently relative to $e_3$ permits nonzero real scalars $B,C$ in the following coordinates
\[
 p=(0,B,1),\quad h=(0,1,-B),\qquad q=(C,0,1),\quad g=(1,0,-C).
\]
Here $h,g$ complete the two bridges. They are neither equal nor perpendicular. With arbitrary choices of satellites $x,v$ the complementary satellites $y,w$ have representatives
\[
\begin{array}{ll}
 x=(a,1,-B), & y=(-(1+B^2),\bar a,-B\bar a),\\
 v=(1,b,-C), & w=(-\bar b,1+C^2,C\bar b).
\end{array}
\]
All slopes $a,b$ are finite and nonzero, for otherwise that basis contains a coordinate ray. In the path, the only optional additional hits are $h$ with a $C$-satellite and $g$ with a $B$-satellite, at most one each. Relabel them to be $v,x$ when present. The first gives $b=-BC$ and new partner $r=(C(1+B^2),B,1)$. Its entries and its overlaps with $p,q,g$, respectively $1+B^2,1+C^2(1+B^2),CB^2$, are nonzero. Its only common nonzero coordinate with either $B$-satellite is along $e_1$ in the orthogonal frame $e_1,p,h$. Its overlap with $w$ is $B[1+C^2(1+B^2)]\ne0$. By symmetry the second hit gives $a=-BC$ and $s=(C,B(1+C^2),1)$. If both appear,
$\langle r,s\rangle=C^2(1+B^2)+B^2(1+C^2)+1>0$,
and $r\perp h$ but $s$ is not. Thus neither partner forces another ray.

In the triangle name the third edge $x\perp v$. This says $\bar a+b=-BC$. Its partner $m$ is the conjugate of $(Bb-C,aC-B,ab-1)$. The first two entries are nonzero, else $p\perp v$ or $q\perp x$ gives a second $B$--$C$ seed orthogonality. No further ray of either basis can be perpendicular to $m$, since that would identify it with a different seed in the same basis, again giving a second edge. Its overlaps with $h,g$ are nonzero because the corresponding algebraic products before conjugation are $a(C-Bb), b(B-Ca)$. Also $h^*v=b+BC=-\bar a$ and $g^*x=a+BC=-\bar b$. The only remaining hits are
\[
 h\perp w:\ \bar b BC=1+C^2;\quad
 g\perp y:\ \bar a BC=1+B^2;\quad
 m\perp e_3:\ ab=1.
\]
Each forces both $a,b$ real. For the last use $ab=-|a|^2-aBC$. At most one holds because the first two require $a,b$ both of sign $BC$, contrary to $a+b=-BC$. Either one requires opposite signs and excludes $ab=1$. By permuting the three bases any hit can be named $m\perp e_3$, as it connects the partner of an edge to the unused seed on the opposite basis. With $ab=1$, $m$ spans $(1,-a,0)$ and its last partner is $z=(a,1,0)$. Its overlaps with $e_1,e_2,p,q,x,y,v,w,h,g$ are, respectively,
\[
 a,\ 1,\ B,\ aC,\ 1+a^2,\ -aB^2,\ a+b,\ C^2,\ 1,\ a,
\]
all nonzero. This ends the geometric classification. The new partners above are genuinely new because equality to a ray in a seed basis would give the other two rays of that basis as perpendiculars. The listed tests exclude this. The completion $z$ is in $e_3^\perp$ but not on either coordinate axis. Distinct partners also have different displayed perpendiculars. Thus completing all perpendicular pairs cannot create an unlisted incidence.

\subsection*{The state certificate and sharpness}
\begin{table}[ht]\centering\small
\begin{tabular}{llrrr}
Seed graph and incidences & Additional triads & Rays&States&Signatures\\\hline
Empty & none &9&27&20\\
One edge & $039$ &10&24&22\\
\quad partner hit & $039,96a$ &11&20&24\\
Path, same & $039,06a$ &11&22&24\\
Path, distinct & $039,16a$ &11&21&24\\
\quad one hit & $039,16a,97b$ &12&17&26\\
\quad two hits & $039,16a,97b,a4c$ &13&14&28\\
Triangle, all same & $036$ &9&12&20\\
Triangle, one same & $039,06a,47b$ &12&19&26\\
\quad partner hit & $039,06a,47b,1bc$ &13&15&28\\
Triangle, all distinct & $039,16a,47b$ &12&18&26\\
\quad partner hit & $039,16a,47b,2bc$ &13&14&28
\end{tabular}
\caption{Ray-disjoint triples. The initial triads are $012,345,678$. $a,b,c$ as indices denote $10,11,12$. A signature is a column of state values. The last column includes planes and bounds.}\label{qtab}
\end{table}
For distinct central endpoints the initial rows are $e_1,e_2,e_3;\ p,x,y;\ q,v,w$. For coincident endpoints they are $p,a_1,a_2;\ b,x,y;\ c,v,w$. The twelve rows cover all inputs. Different marked cases may have isomorphic unmarked diagrams. To reproduce the table choose one outcome on each initial row (27 choices). For each listed extra triad $(i,j,k)$ in order, assign $s_k=1-s_i-s_j$. Reject if not a bit, or if an existing assignment disagrees. Compare all signatures $(s_i)_s$, their complements and the constants. This enumerates the states exhaustively, and the last column equals twice the ray count plus two in every case. The reproducibility archive includes an independent computation of these signatures. Testing all four allowable bit patterns as above, only $11$ is missing for $(4,7)$ in the two-hit path and for $(3,6)$ in the all-distinct triangle with a hit. The permutation from the former's ray indices to the latter's
\[
 (11,2,12,4,3,5,1,6,10,7,0,8,9)
\]
carries the seven triads exactly onto one another.

For sharpness take the real bases
\[
\begin{array}{lll}
e_1,&(0,1,1),&(0,1,-1),\\
e_2,&(2,0,1),&(1,0,-2),\\
(1,1,0),&(1,-1,1),&(1,-1,-2).
\end{array}
\]
The first partners are $e_3,(2,1,-1),(1,5,-2)$ and the last $(1,-1,0)$. Set $A=(0,1,1)$ and $B=(2,0,1)$ as terminal rays. If both had value one, $e_1,e_2,(1,-1,1),(1,-1,-2)$ would all be zero, forcing both $e_3$ and $(1,1,0)$ to one despite orthogonality. Yet $A$ and $B$ are not perpendicular. In the notation of \cite[Fig.~4(a), App.~D]{bug}, the six-cycle and chord use labels $(A,1,2,3,4,5,B,\allowbreak 6,7,8,9,10,11)$, which here are
\[
\begin{gathered}
 A,(0,1,-1),e_1,e_3,e_2,(1,0,-2),B,\\
 (1,5,-2),(1,-1,-2),(1,1,0),(1,-1,1),(2,1,-1),(1,-1,0).
\end{gathered}
\]
Thus the exceptional unmarked structure is exactly the familiar Specker bug. This says nothing about equality of projective angles. Svozil--Tkadlec already gave the nonfull example and six orthogenerators grouping into three orthogonal pairs \cite[Lemma~5.5 and Proposition~7.1]{st}. Their three-generator statement on a \emph{subortholattice} \cite[Corollary~7.5]{st} allows other joins. The classification in \cite[Theorem~16.1]{prev} concerns all triples of bases under the weak operations.

Finally, refine each arbitrary finite measurement separately to a ray basis in the ambient space. The original weak closure is a subclosure, so the cardinality bound and point separation restrict. This proves Theorem~\ref{threequtrit}. In the displayed example every state has \(s(A)\le s(I-B)\), whereas \(A\not\le I-B\), interpreting the rays as projections. Point separation still holds.

\section{A binary third measurement in any dimension}\label{sec:bin}
Fix \(A,B\), and write \(Q=\mathcal Q=\W(A,B)\) for the \emph{old} closure. Put \(\mathcal B(P)=\W(A,B,(P,I-P))\). A cell \((a,b)\) is \emph{active} if \(A_aB_b\ne0\). Call a projection \(P\) \emph{scalar-bit} if every block \(A_aPB_b\) equals zero or \(A_aB_b\). This forces vanishing also at all inactive cells. Theorem~\ref{thm:binary} extends the finite-dimensional orbit argument of \cite[Theorem~31.1]{prev}. We replace the trace steps by an integer moment estimate and a comparison of nested subspaces.

\subsection{An integer moment at a single contact}
A finite positive operator valued measure on the integers is a family \((L_d)\) of positive operators, zero except at finitely many indices, with sum \(I\).

\begin{lemma}\label{lem:moment}
Let \((L_d)\) and \((R_s)\) be two such measures, with means \(X=\sum dL_d\), \(Y=\sum sR_s\). If
\begin{equation}\label{eq:moment}
 \sum_d d(d-1)L_d+\sum_s s(s+1)R_s-XY-YX=0 ,
\end{equation}
then \(L_dR_s=0\) whenever \(d-s\notin\{0,1\}\).
\end{lemma}
\begin{proof}
For a unit vector \(v\) let \(p_d=\langle L_dv,v\rangle,\ q_s=\langle R_sv,v\rangle\) and let \(\lambda,\mu\) denote their means. Since \((d-s)(d-s-1)\) is nonnegative on integer pairs, \eqref{eq:moment} gives
\begin{align}
 0\le \Delta(v)&=\sum_{d,s}p_dq_s(d-s)(d-s-1)\nonumber\\
 &=2\operatorname{Re}\langle (X-\lambda I)v,(Y-\mu I)v\rangle .\label{eq:variance}
\end{align}
If \(Xv=mv\) for an integer \(m\), the two supports have every pair at difference zero or one. The support of \(p\) therefore lies in a pair of consecutive integers. Its integer mean forces it to be concentrated at \(m\). The support of \(q\) lies in \(\{m-1,m\}\). Positivity implies that the missing effects annihilate \(v\), and \(L_m v=v\).

Fix an integer \(m\), \(0<\eta<1/2\), and let \(v\) lie in a spectral interval of \(X\) of width \(\delta\) inside \([m+\eta,m+1-\eta]\). The probability vector \(p\) has at least \(c>0\) mass on each of \(d\le m\) and \(d\ge m+1\), where \(c\) depends only on \(\eta\) and the common bound of the finite supports and \(|m|\). Indeed a probability at distance at least \(\eta\) in mean from either endpoint requires mass at least \(\eta\) divided by the total available range on the corresponding side. For \(s\ge m+1\) the first group of \(d\)'s gives a defect at least two, and for \(s\le m-1\) the second group does. Thus
\[
      \Delta(v)\ge 2c(1-q_m),\qquad
      \|(Y-\mu I)v\|^2\le\sum_s(s-m)^2 q_s\le C(1-q_m).
\]
For the middle inequality, replacing the mean by \(m\) increases the squared norm. The isometry \(z\mapsto (R_s^{1/2}z)_s\) compresses the diagonal operator of entries \(s-m\) to \(Y-mI\), giving the bound. Also \(\|(X-\lambda I)v\|\le\delta\). Equation \eqref{eq:variance} now implies \(\Delta(v)\le C'\delta^2\), uniformly on all these intervals. Hence \(q_s=O(\delta^2)\) for \(s\ne m\). For small enough \(\delta\), \(q_m\ge1/2\), so also \(p_d=O(\delta^2)\) for \(d\notin\{m,m+1\}\).

Partition the fixed compact interval into \(N\) disjoint spectral pieces of width at most \(1/N\), using half-open endpoints as necessary. For any excluded effect \(G\) and vector \(w=\sum_j w_j\) in this interval the preceding estimates give
\[
 \|G^{1/2}w\|\le (C''/N)\sum_j\|w_j\|
                \le (C''/\sqrt N)\|w\|.
\]
Letting \(N\) tend to infinity shows exact annihilation. Exhausting \((m,m+1)\) proves the same assertions on the entire open spectral interval. On that subspace \(R_m\) acts as the identity.
Finally resolve \(I\) between \(L_d\) and \(R_s\) into the integer eigenspaces and open unit spectral intervals of \(X\). On each piece one of the two effects annihilates the piece whenever \(d-s\) is forbidden. Self-adjointness gives the desired product zero.
\end{proof}

\subsection{One-sided order on an overlap}
\begin{lemma}\label{lem:flag}
Suppose finite integer-indexed positive operator valued measures \(L_d,R_s\) have equal means and \(K\) is an injective bounded positive operator. If \(L_d K R_s=0\) for \(d<s\), then \(L_d K R_s=0\) for all \(d\ne s\).
\end{lemma}
\begin{proof}
Shift both finite lists into \(\{0,\ldots,N\}\) and define
\[
 A_i=\sum_{d\ge i}L_d,\quad B_i=\sum_{s\ge i}R_s,\quad
 V_i=\ker(I-A_i),\quad U_i=\overline{\operatorname{ran} B_i}\qquad (1\le i\le N).
\]
Write \(P_W\) for the projection onto a closed subspace \(W\). Since \((I-A_i)K B_i=0\), \(K U_i\subseteq V_i\). Both families of subspaces are nested decreasingly. By equality of means,
\[
 \sum_i P_{V_i}\ \le\ \sum_i A_i=\sum_i B_i\ \le\ \sum_i P_{U_i}.
\]
The kernel of the last sum is \(U_1^\perp\), so \(V_1\subseteq U_1\). Thus \(K\) preserves \(U_1\), and self-adjointness and injectivity give \(\overline{K U_1}=U_1\). Hence \(V_1=U_1\). Cancel this first projection and repeat to obtain \(V_i=U_i\) for all \(i\). The inequalities now force \(A_i=P_{V_i}=B_i\) termwise, by positivity of the individual differences. Their successive differences are common spectral projections reducing \(K\), as required.
\end{proof}

Write \(c=(a,b)\). For \(D=\sum d_a A_a\), \(Z=\sum z_b B_b\), the old combination \(J=D-Z\) has mixed table \(j(c)=d_a-z_b\), since
\(A_a J B_b=j(c) A_a B_b\). The active table determines \(J\), by summing its mixed blocks. Write \(\Lambda\) for the old integral span.

If \(q\in\Lambda\) is a projection, Lemma~\ref{lem:moment} applied to the two spectral measures of its diagonal parts gives a bit table. Conversely if an old integer table is binary, shift both lists by the same integer to be nonnegative and let \(R_l,S_l\) be their spectral projections for levels at least \(l\). The forbidden cells give
\[
                R_{l+1}\le S_l\le R_l .
\]
Thus the projection is the sum of the mutually orthogonal differences \(R_l-S_l\), which belong to the two-measurement weak closure \(Q\). These differences are products of a single row level and a single column level (\(d=l,z=l-1\)) because the two level projections commute by the displayed nesting, and their product is \(R_l-S_l\). In particular \(Q\) consists of exactly the projections in \(\Lambda\), each a sum of such rectangular pieces. For a nonnegative integral table only \(S_l\le R_l\) is needed, so its operator is positive. The same conclusion holds for real potentials by summing the corresponding differences at consecutive distinct levels with the positive level gaps as coefficients.

\begin{lemma}\label{lem:contact}
Let \(q,r\in Q\) and \(J=D-Z\in\Lambda\) with integral potentials.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(Pq=Jq\) for a projection \(P\), then \(j\) is a bit on every active cell where \(q\) is true.
\item If \(qJr=0\) and \(j\ge0\) on the active cells where \(q,r\) are both true, then \(j=0\) there.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a) take a rectangular piece \(P_0=RS=SR\) of \(q\), with \(R\) a row group and \(S\) a column group. The contact gives \(P_0(J^2-J)P_0=0\), by using \(J P_0=P P_0\) on both sides of the norm product. In the term \(P_0 D Z P_0\) one may insert \(P_0\) between \(D\) and \(Z\), because \(D P_0\) has range in \(R\), \(Z P_0\) has range in \(S\), and \(R,S\) commute. Hence the compressions of the spectral measures of \(D,Z\) to \(P_0\) satisfy \eqref{eq:moment}. If \(A_a\le R,\ B_b\le S\) and \(A_aB_b\ne0\), then \(A_aP_0 B_b=A_aB_b\ne0\). Consequently the compressed effects at \(d_a,z_b\) have nonorthogonal supports. Indeed their supports contain the closures of the ranges of \(P_0 A_a,P_0 B_b\), respectively. Lemma~\ref{lem:moment} proves (a).

For (b), take pieces \(P_0=RS\) of \(q\), \(P_1=TV\) of \(r\), with \(R,T\) row groups and \(S,V\) column groups, so \(RS=SR,\ TV=VT\). Put \(E=RT,\ F=SV\). Since \(P_0 J P_1=0\), we have
\[
 S E D V=R F Z T.
\]
Writing \(H=\HH\), on \(EH\) let \(A=ESE,\ B=EVE\), and set \(M=EF:FH\to EH\). Then
\[
 AB=E S R T V E=E S V E=MM^*=BA.
\]
Compress the first displayed identity on both sides by \(E\). With \(D_E,Z_F\) denoting the restrictions to \(EH,FH\), respectively, it gives
\[
                         A D_E B=M Z_F M^*.
\]
Write \(M=K W\), \(K=(MM^*)^{1/2}\), with \(W\) the partial isometry from the support of \(M^*M\) onto the support \(H_*\) of \(MM^*\). If that support is zero the two groups have no active cell in common.

Let \(P_n\) be the product of the two spectral cutoffs of \(A,B\) at \([1/n,1]\), and denote compression to \(P_nH\) by a subscript \(n\). These projections increase strongly to the projection \(P_*\) onto \(H_*\). Compress the equation for \(A D_E B\) and multiply on both sides by \(K_n^{-1}\). Since \(P_n\) commutes with \(A,B,K\), we obtain
\[
 H_n (D_E)_n H_n^{-1}=(W Z_F W^*)_n,\qquad
 H_n=A_n^{1/2}B_n^{-1/2}.
\]
The right side is self-adjoint. Hence \((D_E)_n\) commutes with \(H_n^2\) and therefore with its positive square root \(H_n\). The two compressions are equal without conjugation. Taking the strong limit gives
\[
              P_* D_E P_* = W Z_F W^* .
\]
Let \(E_d,F_s\) be the respective spectral projections of \(D_E,Z_F\), extended by zero. Define on \(H_*\) the measures \(L_d=P_* E_d P_*\), \(R_s=W F_s W^*\). They have equal means. The sign hypothesis says \(E_d F_s=0\) for \(d<s\), so \(L_d K R_s=P_* E_d F_s W^*=0\) for these pairs. Lemma~\ref{lem:flag} applies on \(H_*\) and in fact makes the effects common projections reducing \(K\). As the compression \(L_d\) is a projection, \(E_d\) preserves \(H_*\). Indeed \(\|E_d v\|^2=\langle L_d v,v\rangle=\|L_d v\|^2\) there. Likewise \(F_s\) preserves the initial space of \(W\). Thus \(E_d F_s=E_d M F_s=L_d K R_s W=0\) whenever \(d\ne s\). This proves (b) on every pair of pieces.
\end{proof}

We shall also need the converse vanishing assertion with a single old event. If an old real combination \(J=D-Z\) has table zero on the true cells of \(q\), then \(Jq=0\). On a piece \(P_0=RS\) as above, \(D R S=R S Z\) by the mixed blocks. Taking adjoints and compressing shows \(D P_0=P_0 D P_0=P_0 Z P_0=Z P_0\). Summing the pieces gives the assertion.

\subsection{The binary theorem}

\begin{theorem}\label{thm:binary}
Let \(W\) be the physical weak closure of two finite PVMs and an arbitrary binary PVM \(P,I-P\) on a nonzero real or complex Hilbert space. Every active pair of the first two measurements extends to a two-valued state on \(W\). The states separate events. More generally, a real linear combination of events whose values vanish in all the states is the zero operator.
\end{theorem}
\begin{proof}
First suppose \(A_a P B_b=p_{ab}A_a B_b\) with integral scalars on all pairs, including zero blocks on inactive pairs. Every \(E\in W\) likewise has such a table \(e\). From
\[
 0=A_a(E^2-E)A_a=\sum_b e_{ab}(e_{ab}-1)A_a B_b A_a
\]
the active entries are bits. In particular this case is precisely the scalar-bit case. Reading entries gives the required states and summing mixed blocks gives the linear assertion.

Otherwise let \(\mathcal O\) be the set reachable from \(P\) by adding any old \(q\in Q\) orthogonal to the current event or subtracting any old \(q\) below it. Write \(E=P+X_E\) with \(X_E\in\Lambda\) for orbit members. The active table of \(X_E\) is unique. Its entries are bounded because
\(
  |x_E(a,b)|\|A_a B_b\|\le\|E-P\|\le 2
\)
on the finite list of active pairs. Thus the orbit is finite. The set \(Q\) is also finite. List all nonzero-labelled moves by first taking a spanning tree rooted at \(P\), in parent-before-child order, and then all remaining moves. For each occurrence of an old label \(q\) at a source \(E\), with \(\beta=0\) for addition and \(1\) for subtraction, we obtain
\[
       Pq=Y_q q,\qquad Y_q=\beta I-X_E .
\]
The symbol \(Y_q\) depends on the occurrence. Its table \(y_q\) is binary on the true cells \(S_q\) of \(q\) by Lemma~\ref{lem:contact}(a).

These tables agree on every overlap. Induct on the length of a consistent initial list. For a new occurrence \(v\), inspect each previous occurrence \(u\) in order. We have \(u(Y_u-Y_v)v=0\). On cells of \(S_u\cap S_v\) seen in still earlier inspections, consistency and the inner induction give equality of the two tables. On the rest, the source offset of \(u\) vanishes, because it is a signed sum of earlier labels. There \(y_u\) is the constant bit \(\beta\), so \(y_u-y_v\) has one weak sign on the entire overlap. Lemma~\ref{lem:contact}(b), reversing sign if necessary, gives equality. This completes both inductions.

Denote the common table by \(b\) on \(\mathcal D=\bigcup_q S_q\). Each orbit offset vanishes outside \(\mathcal D\). Since \(E q=(Y_q+X_E)q\), part (a) also shows \(b+x_E\) is binary on \(\mathcal D\).

Suppose two orbit elements \(E,F\) are orthogonal. Then \(J=E-F\in\Lambda\) satisfies \(J^3=J\) and has entries in \(\{-1,0,1\}\). With the nonnegative shifted potentials for \(J=D-Z\), their thresholds satisfy \(R_{l+1}\le S_l\), \(S_{l+1}\le R_l\). For \(i<l\) both \(R_l,S_l\) lie under both \(R_i,S_i\), so the differences \(J_l=R_l-S_l\) mutually annihilate. Therefore \(J_l^3=J_l\) for each \(l\), by restricting to the closure of its range and then to its kernel. Expanding for projections \(R,S\), the identity \((R-S)^3=R-S\) gives \(RSR=SRS\). Compressing by \(R\) gives \(RSR=(RSR)^2\), hence \((I-R)SR=0\) and \(R,S\) commute. Thus all thresholds commute and so do \(D,Z\). It follows that \(E=(J^2+J)/2\) has mixed entries \(((d_a-z_b)^2+d_a-z_b)/2\) times \(A_aB_b\) on all pairs. Subtracting \(X_E\) contradicts the exclusion of an integral mixed table for \(P\). The same reasoning applies to two complements of orbit elements by reversing the difference and recovering \(P\) from the complement and the offset.

The three sets \(Q,\mathcal O,I-\mathcal O\) are disjoint. Indeed old membership would give \(P\in\Lambda\), and equality between opposite types would give an orthogonal pair in the orbit. They exhaust \(W\), since sums with old elements use the defining moves up to complement, sums of opposite types when orthogonal are projections in \(\Lambda\), and equal-sign pairs cannot be orthogonal.

For every active cell \(c\), give \(P\) the value \(b(c)\) on \(\mathcal D\), allowing either bit independently at a cell off \(\mathcal D\). Evaluate old elements by their tables, orbit members by \(s(P)+x_E(c)\), and complements by subtraction from one. These are bits. They give states by the preceding sum rules, including cancellation of \(P\) in sums of opposite types. Any real linear relation on these states has the form \(t+\lambda s(P)=0\), where \(t\) is the table of an old real combination \(T\). For \(\lambda=0\) this gives \(T=0\). For \(\lambda\ne0\) there can be no cell outside \(\mathcal D\), and \(L=-T/\lambda\) has table \(b\) everywhere. Thus \((L-Y_q)q=0\) by the single-event vanishing assertion, giving \(Lq=Pq\) for every contact. The contact ranges together span a dense subspace since \(\sum q\ge I\) by old table positivity. We get \(L=P\), proving the claimed operator relation, and in fact contradicting the exclusion of an integral mixed table. This completes the proof.
\end{proof}

\section{Detection conditional on a true event}\label{sec:cond}
In this section \(P\) is an arbitrary projection. Use the notation \(\mathcal B(P)\) of Section~\ref{sec:bin}.
\begin{theorem}\label{cond:main}
For every \(F\in\mathcal B(P)\) and every linear expression from \(\mathcal B(P)\),
\[
       \big(\forall s,\quad s(F)=1\ \Longrightarrow\ s(Z)=0\big)
                    \quad\Longrightarrow\quad ZF=0 .
\]
\end{theorem}

Taking \(F=I\) recovers linear detection. Taking \(Z=I-G\) for an event \(G\) proves order determination, since \(s(F)\le s(G)\) for all states then gives \((I-G)F=0\). More generally, if the columns \(E_\ell F\) are real linearly independent, so are their vectors of values on the states with \(s(F)=1\).

For use in the proof put
\[
       D=\sum_a d_a A_a,\quad M=\sum_b m_bB_b,\quad
       Y=D-M,\quad y_{ab}=d_a-m_b .
\]
Here the lists are real. By Theorem~\ref{thm:binary}, every active cell gives a state on the old events with an extension to \(\mathcal B(P)\). Conversely every state selects one active cell, since it selects exactly one label of each old measurement and cannot select an orthogonal pair.

\subsection{The common kernel of the contacts}
Assume first that \(P\) is not scalar-bit. Write \(\mathcal B=\mathcal B(P)\), \(U_{ij}=A_iB_j\). A \emph{contact} is a nonzero old step label of the orbit \(\mathcal O\) in the proof of Theorem~\ref{thm:binary}. This includes every old nonzero subevent of a contact, because the same move with the subevent is legal. A \emph{rectangular contact} is a contact with a representation \(q=U-V=U(I-V)\) where \(U\) is a row sum, \(V\) a column sum and \(V\le U\). Every contact is a sum of such pieces by the threshold decomposition.
Recall from the proof of Theorem~\ref{thm:binary} that the following holds. The disjoint families $\mathcal Q,\mathcal O,I-\mathcal O$ exhaust $\mathcal B$. At every active cell, old table evaluation extends to a state. The possible values $\epsilon$ at $P$ are both bits outside the contact true sets. On any contact true set there is a unique value $b$. For a contact $q$ at a source $E$ with $\beta=0$ for addition and $1$ for subtraction, put
\[
                   Y_q=\beta I-X_E.
\]
Then $Pq=Y_q q$, and the table of $Y_q$ on the true set of $q$ is $b$. The state evaluates the orbit event $F$ by $\epsilon+x_F$ with $x_F$ the active table of $X_F$.

Let $N$ be the orthogonal projection with range
\begin{equation}\label{kernel}
            \NN=\bigcap_{q\ \mathrm{contact}}\ker q
               =\bigcap_{E\in\mathcal O}\ker X_E .
\end{equation}
The second equality follows by summing steps and taking differences at their endpoints. This space reduces $P$ since $qP w=q Y_qw=0$ for $w\in\NN$ and all contacts. Define
\[
                 L=P(I-N),\qquad H=L+N .
\]
These are projections satisfying $L\le P\le H$.

\begin{theorem}\label{exact}
For every active cell with a forced bit $b$,
\[
                  A_i L B_j=A_i H B_j=b U_{ij}.
\]
In fact for every rectangular contact $q=U-V$ and either $K=L,H$ one has
\begin{equation}\label{blocks}
                 U(K-Y_q)(I-V)=0,\qquad (I-U) K V=0 .
\end{equation}
The full rectangles here include inactive pairs. In particular the original reverse corner satisfies
\[
                       (I-U) P V=(I-U) P N V .
\]
\end{theorem}

\begin{proof}
Fix such a contact and put $J=\ker q$. The set $\NN$ reduces $U,V$. To check this, note that $Uw=Vw$ on $\NN$. The common sign change $(2U-I)w=(2V-I)w$ preserves each old expectation by preserving the individual squared norms of all the row and column components. In particular all contact projections have expectation zero there, proving the claim.

Let $E_0$ be the endpoint of the given step which is orthogonal to $q$. Its partner is $E_0+q$. The orbit can be rooted at $E_0$ without changing the contacts. On $J$, the restrictions of $U,V$ agree and $E_0$ is a projection preserving $J$. We claim
\begin{equation}\label{comm}
              [E_0,V]=0\qquad\text{on }J\ominus\NN .
\end{equation}
To check the claim, proceed as follows. Let $J_*$ be the orthogonal complement in $J$ of the sum of the four common eigenspaces of $E_0|_J,V|_J$. This subspace reduces both, as well as $U$. Every old contact $r$ has compression to $J_*$ commuting with $V|_{J_*}$, since its row part commutes with $U$ and its column part with $V$. Inspect moves in parent-before-child order from $E_0$, then any remaining moves. If the earlier labels kill $J_*$, the next source agrees with $E_0$ there. Thus $r E_0 w=\gamma r w$ for all $w\in J_*$, with $\gamma\in\{0,1\}$. The range of the compression of $r$ to $J_*$ is invariant under $V|_{J_*}$ by commutation and contained in the $\gamma$-eigenspace of $E_0|_{J_*}$ by adjunction. A nonzero range would yield a common eigenvector, by applying $V$ or $I-V$. Hence the compression vanishes, and positivity gives $rJ_*=0$. Induction shows $J_*\subseteq\NN$, as required in \eqref{comm}.

Now $(I-U) X_{E_0} V=0$. Indeed its row part commutes with $I-U$, its column part with $V$, and $(I-U)V=0$. The range of $V(I-N)$ lies in $J\ominus\NN$. Therefore
\[
  (I-U)L V=(I-U)P V(I-N)
     =(I-U)E_0 V(I-N)=0
\]
by \eqref{comm}. The same holds for $H$ since $N$ commutes with $V$. This proves the second identity of \eqref{blocks}.

For either choice of $K$, we still have $(K-Y_q)q=0$ as $Nq=0$. By self-adjointness and the decompositions $U=q+V$, $I-V=q+(I-U)$,
\[
          U(K-Y_q)(I-V)=V(K-Y_q)(I-U)=0 .
\]
The last equality uses the second identity and the vanishing old reverse corner. This proves \eqref{blocks}. Decompose a general contact into its rectangular subevents using the same source and $\beta$. Their active true sets cover its true set. Applying the mixed-block rule to $Y_q$ gives the exact bit assertions.
\end{proof}

\subsubsection{Signed profiles}
For \(R\) not scalar-bit, the old orbit starts at \(R\) and proceeds by additions of orthogonal old events and subtractions of contained old events. Apply Theorems~\ref{thm:binary} and~\ref{exact} with root \(R\). The closure \(\mathcal B(R)\) consists of the old events, this orbit, and complements of its members. These types are disjoint. Choose a finite walk from \(R\) covering all contacts, that is, all old step labels in this orbit. This is possible since walks are reversible and the orbit is finite. For instance each orbit displacement has an integral table bounded in modulus by one on every active cell by binary extension, and these tables determine the displacements. Split the steps into rectangular pieces \(q_l=U_l-V_l\), omitting zero pieces. Record \(\beta_l=0\) for addition and \(1\) for subtraction. The row profile \(\rho_a\) and column profile \(\sigma_b\) record membership in the \(U_l,V_l\) respectively. Activity implies \(\sigma_b\subseteq\rho_a\).

An active cell with equal profiles allows both bits at \(R\). For distinct profiles it forces \(\beta_l\) at \(R\) for the first difference \(l\). Let \(N\) project onto \(\bigcap_l\ker q_l\). It commutes with \(R\) and
\[
                 L=R(I-N),\qquad H=L+N
\]
are projections with \(L\le R\le H\). For \(K=L,H\) on all distinct profiles the mixed block \(A_a K B_b\) is zero on inactive cells and the forced bit times \(A_a B_b\) on active ones. Indeed a different profile occurs in some rectangle of \eqref{blocks} or its reverse. In the forward rectangle at the first difference the previous offset table is zero. In the reverse rectangle the pair is inactive. Number the profiles in increasing lexicographic order of their words
\[
          \big((1-2\beta_l)\Id_{\{l\in\tau\}}\big)_l
\]
and write \(\lambda(\tau)\) for the resulting rank. In particular
\begin{equation}\label{cond:order}
 A_a K B_b\ne0\quad\Longrightarrow\quad
                    \lambda(\rho_a)\le\lambda(\sigma_b) .
\end{equation}
An active cell forcing zero has \(\lambda(\sigma_b)<\lambda(\rho_a)\). For a scalar-bit \(R\) use \(L=H=R\), without profiles. Every active cell then gives a state by its mixed bits, by the first case of Theorem~\ref{thm:binary}.

\subsection{An old expression at a binary root}

We use the elementary observation that if a bounded operator \(T\) is nilpotent and \(\operatorname{Re}T=(T+T^*)/2\ge0\), then \(T=0\). In fact for \(t\ge0\), \(\|\exp(-tT)v\|^2\) is nonincreasing by differentiation. The vector polynomial \(\exp(-tT)v\) is therefore bounded on this half-line, hence constant. Its linear coefficient gives \(Tv=0\).

\begin{theorem}\label{cond:old}
Let \(R\) be any projection and suppose \(y_{ab}=0\) on every active cell admitting a state of \(\mathcal B(R)\) true on \(R\). For each of the two extremal projections \(K=L,H\) one has
\begin{equation}\label{cond:inter}
             DK=MK=KD=KM .
\end{equation}
In particular \(YR=0\). No assumption on the support of \(Y\) is required.
\end{theorem}

\begin{proof}
First suppose \(R\) is not scalar-bit. Use the ordered product
\[
                 W=D^2+M^2-2MD,\qquad
 B_b W A_a=y_{ab}^2 B_b A_a,\qquad \operatorname{Re}W=Y^2 .
\]
Whenever \(B_b W A_a\ne0\), the cell is active and must force zero. Hence \(\lambda(\sigma_b)<\lambda(\rho_a)\). Every term in the expansion of \((KWK)^r\) has successive factors
\[
      (B_{b_j} W A_{a_j})\,K\,(B_{b_{j+1}} W A_{a_{j+1}}) .
\]
If it is nonzero, the strict inequalities across \(W\) alternate with weak increases across \(K\) by \eqref{cond:order}. The profile set is finite. This gives nilpotence of \(KWK\), whose real part is \(KY^2 K\ge0\). Thus \(KWK=0\) and \(YK=0\).

Now \(Z_K=DK-KM=DK-KD\) is skew-adjoint. Its mixed blocks are \(y_{ab}A_a K B_b\). A nonzero block must be at an inactive pair of equal profile, by the hypothesis and the exact distinct-profile formula. Hence for every index \(l\) one has \(U_l Z_K= Z_K V_l\). Taking adjoints gives \(Z_K U_l= V_l Z_K\). Thus \(q_l Z_K=-Z_K q_l\), forcing both products to vanish since \(q_l\) is an orthogonal projection. Consequently \(Z_K=N Z_K N\). But \(K\) is zero or identity on \(\ran N\), so \(N(DK-KD)N=0\). This proves \eqref{cond:inter} for both projections, and \(R\le H\) gives \(YR=0\).

For a scalar-bit \(R\) the mixed blocks give \(DR=RM\) directly. This gives \(DR=RDR\), hence \(DR=RD\) by adjunction. It also gives \(RM=RMR=MR\). This proves the same conclusions.
\end{proof}

\begin{corollary}\label{cond:support}
If all active cells with \(y_{ab}\ne0\) force \(R\) true in \(\mathcal B(R)\), then \(Y=LYL\), and \(D,M\) reduce \(L\) and agree on its orthogonal complement.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{cond:old} at \(I-R\). Its upper projection is \(I-L\), since the walks are complemented with the same contacts.
\end{proof}

\subsection{Conditioning on an old event}

\begin{lemma}\label{cond:oldF}
Theorem~\ref{cond:main} holds for every old \(F\).
\end{lemma}
\begin{proof}
Choose a weak derivation for each event in the expression and rewrite by linearity as \(Z=D-M+cP\), with real lists and \(c\in\RR\). These substitutions preserve evaluations. Resolve \(F\) into rectangular pieces \(q=U(I-V)\) as above. If \(s(q)=1\) then \(s(F)=1\). Fix one such piece. All active cells of the rectangle \(U,I-V\) are true on \(q\).

If \(c=0\), \(y\) vanishes on the active cells of this rectangle by binary extension. Consequently \(U(D^2+M^2-2DM)(I-V)=0\). Compressing by \(q\) and taking real parts gives \(q Y^2 q=0\), hence \(Zq=0\).

Suppose \(c\ne0\). For any of the two extremal projections \(K=L,H\) at \(P\) form
\begin{align*}
 W_K &= D^2+M^2-2DM+2c(DK-KM)+c^2 K,\\
 \operatorname{Re} W_K&=(D-M+cK)^2,\\
 A_a W_K B_b&=y_{ab}^2 A_a B_b+(2c y_{ab}+c^2)A_a K B_b .
\end{align*}
For scalar-bit \(P\), the last line vanishes throughout the rectangle. Indeed at an active cell with bit \(p\) it is \((y_{ab}+cp)^2 A_a B_b\). The hypothesis gives \(y_{ab}+cp=0\). Inactive blocks are zero. Therefore \(q W_K q=0\).

For \(P\) not scalar-bit, no active cell of the rectangle has equal profiles, since both possible bits would give zero for the same \(y_{ab}+cp\) with \(c\ne0\). On distinct profiles the exact block formula gives vanishing as before. Hence
\[
 UW_K(I-V)=\sum_{\tau} R_\tau W_K S_\tau,\qquad
       R_\tau=U A[\tau],\qquad S_\tau=(I-V)B[\tau],
\]
where \(A[\tau],B[\tau]\) sum the labels of profile \(\tau\). Here \(S_\tau R_\sigma\ne0\) requires \(\tau\subsetneq\sigma\) by profile inclusion and absence of active cells of equal profile in the whole rectangle. Consequently \(U W_K(I-V)\) is nilpotent. For \(r\ge1\),
\[
          q\big(UW_K(I-V)\big)^r q=(q W_K q)^r ,
\]
because \((I-V)U=q\). As \(q W_K q\) has positive real part, it is zero.

In all cases \((Y+cK)q=0\) by taking real parts of the compression. Applying this to both \(L,H\) gives \((H-L)q=0\), so \(Lq=Pq=Hq\) and \(Zq=0\). Summing over pieces finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cond:main}]
By Lemma~\ref{cond:oldF}, assume \(F\) is not old. Choose a legal expression \(F=X+nP\) with \(X\) old integral. Necessarily \(n\ne0\), since every old integral projection is old. Thus \(Z\) can be rewritten as an old real expression plus a multiple of \(F\), both at the operator and at every state.

If \(P\) is not scalar-bit, \(F\) or its complement belongs to the orbit of \(P\). Reversing the walk gives \(\mathcal B(F)=\mathcal B(P)\). With \(Z=Y+cF\), apply Theorem~\ref{cond:old} at \(R=F\) to \(Y+cI\) to obtain \(ZF=0\).
If \(P\) is scalar-bit then so is \(F\). Write \(Z=Y+cF\) by the substitution. All active cell evaluations at which the mixed bit of \(F\) is one are among the states covered by the hypothesis. Hence
\[
                   (D+cI)F=FM
\]
by mixed blocks, with zero blocks at inactive cells. As in the scalar part of Theorem~\ref{cond:old}, this gives \((Y+cI)F=0\) and therefore \(ZF=0\).
\end{proof}

\section{A third measurement in the real span}\label{sec:dependent}
Let $A=(A_a)_a$ and $B=(B_b)_b$ be finite projective measurements on a nonzero real or complex Hilbert space $\cH$. Each measurement is a finite family of pairwise orthogonal self-adjoint projections summing to $I$. Zero outcomes and repeated labels across measurements are allowed. Write $\mathcal A,\mathcal B$ for the real linear spans of $A,B$, respectively, and $\cV=\mathcal A+\mathcal B$. Suppose $C=(C_1,\ldots,C_r)$ is a third finite projective measurement with every $C_k\in\cV$. Choose decompositions
\[
 C_k=D_k+Z_k,\qquad D_k=\sum_a d^k_a A_a,\qquad Z_k=\sum_b z^k_b B_b .
\]
For $c=(a,b)$ put $x_k(c)=d^k_a+z^k_b$ and call $c$ active if $A_aB_b\ne0$. For active $c$ the $x_k(c)$ are intrinsic since
\[
 A_a C_k B_b=x_k(c) A_a B_b,\qquad \sumk x_k(c)=1.
\]
No positivity of $x_k$ is assumed. Let $W$ be the smallest projection set containing all outcomes and closed under orthocomplementation and sums of physically orthogonal pairs. A state here is a normalized $\{0,1\}$-valued function on $W$ additive on these sums.

\begin{theorem}\label{dep:thm:main}
For every active cell $c=(a,b)$ and every $k$ with $x_k(c)\ne0$, selecting the three labels $a,b,k$ defines a state $\se_{c,k}$ of $W$. These states determine physical order. They also detect all real linear combinations of the labelled seeds, in the sense that vanishing of a formal combination at all these states implies vanishing of the corresponding operator.
\end{theorem}
The last statement has only the indicated direction. An arbitrary linear dependence of the actual seed operators need not hold for evaluations on the formal seed labels.

\subsection{A simultaneous deformation}
For a projection $E\in\cV$ fix any decomposition $E=D+Z$ with $D\in\mathcal A$ and $Z\in\mathcal B$. For sufficiently small real $s$ let
\[
 P_E(s)={\bf1}_{(1/2,\infty)}(E+sD).
\]
The expression is used as a germ at zero. In particular each finite list of identities can be applied on a sufficiently small common interval. The spectral theorem and the bound $\|sD\|<1/8$ place the spectrum within $1/8$ of $\{0,1\}$. These spectral projectors are norm-continuous near zero, for example by using a fixed continuous function on the two disjoint spectral neighborhoods and uniform polynomial approximation. The spectral theorem on real Hilbert space, or complexification followed by restriction, gives the same construction over the real field.

\begin{lemma}\label{dep:lem:deform}
The germ $P_E$ is independent of the chosen decomposition. It fixes each $A_a,B_b$ and the bounds. For $E,F\in\cV$ orthogonal projections one has
\[
 P_E(s)P_F(s)=0,\qquad P_{E+F}(s)=P_E(s)+P_F(s).
\]
It also preserves complements.
\end{lemma}
\begin{proof}
Two choices of $D$ differ by an element of $\mathcal A\cap\mathcal B$, commuting with all of $\cV$. The two pencils therefore commute, and the norm of their difference tends to zero. For small $s$ the difference has norm less than $1/4$. If their high spectral projectors differed, the commuting projectors would have a nonzero high-low or low-high joint subspace. On a unit vector there the two expectations would differ by at least $3/4$. This proves independence. The choices $D=A_a$ or $D=0$ for $B_b$ fix the old outcomes, and the bounds are fixed by taking $D=0$.

For orthogonal $E=D+Z$ and $F=D'+Z'$, the commutator of $(1+s)D+Z$ and $(1+s)D'+Z'$ is $(1+s)[E,F]=0$ by the two separate commutativities. Use their sum as the pencil of $E+F$. Require all three spectra to be in the indicated neighborhoods. On a common high-high subspace the sum would be at least $7/4$, which is impossible. On a low-low subspace the sum is at most $1/4$, and on either mixed subspace it is at least $3/4$. Joint spectral calculus proves both assertions. Applying them to $F=I-E$ gives complement preservation.
\end{proof}

Use $C_k(s)=P_{C_k}(s)$ with the displayed $D_k$. By Lemma~\ref{dep:lem:deform}, these form a projective measurement for small $s$. Every weak expression for $E$ has the form
\begin{equation}\label{dep:eq:expression}
 E=J+\sumk h_k C_k,\qquad J=D_J+Z_J=\sum_a u_a A_a+\sum_b v_b B_b,
 \qquad u_a,v_b,h_k\in\mathbb Z .
\end{equation}
Indeed finite expressions in the allowed operations form a closed family containing the seeds, and all such expressions yield integer coefficients. A weak expression requires every indicated orthogonality to hold. Write $j(c)=u_a+v_b$ and $e(c)=j(c)+\sum_k h_k x_k(c)$. The latter gives the actual mixed scalar $A_aEB_b=e(c)A_aB_b$. The lemma gives
\begin{equation}\label{dep:eq:moving}
 P_E(s)=J+\sumk h_k C_k(s).
\end{equation}
In particular two legal expressions for the same projection give the same germ. This fact is stronger than a formal coefficient identity and is used in the construction of states.

\subsection{Reducing subspaces of the control pencils}
For each $i$ let
\[
 K_i=\bigoplus_{d\in\sigma(D_i)}\big(\ker C_i\cap\ker(D_i-dI)\big).
\]
The sums are finite. The summand at $d$ consists of the common vectors on which $D_i=d$ and $Z_i=-d$.

\begin{lemma}\label{dep:lem:sectors}
Every $K_i$ reduces all $D_j,Z_j$. The projections onto the $K_i$ commute with one another. Their joint decomposition gives an orthogonal sum of nonzero sectors
\[
 \cH=\bigoplus_{T\in\cT}\cH_T,\qquad
 \cH_T=\bigcap_{i\in T}K_i^\perp\ \cap\ \bigcap_{i\notin T}K_i.
\]
Here $\cT$ consists of the sets $T\subseteq\{1,\ldots,r\}$ for which the indicated space is nonzero. Each $T$ is nonempty. Write $\Pi_T$ for its projection. On $\cH_T$ the $C_i(s)$ with $i\notin T$ vanish for small $s$. For every $i\in T$ and every sufficiently small interval $(-\delta,\delta)$,
\begin{equation}\label{dep:eq:span}
 \overline{\operatorname{span}}\{\ran(C_i(s)|_{\cH_T}): |s|<\delta\}=\cH_T .
\end{equation}
\end{lemma}
\begin{proof}
Fix $v$ in the summand of $K_i$ at $d$ and put $u=D_jv$, $w=Z_jv$. Separate commutativity gives $D_i u=d u$ and $Z_i w=-d w$. Since $C_iC_jv=0$ also when $i=j$, one has $C_i u+C_i w=0$. The two summands are orthogonal, since
\[
 \langle C_i u,C_i w\rangle=\langle u,(D_i+Z_i)w\rangle
 =d\langle u,w\rangle-d\langle u,w\rangle=0 .
\]
Both vanish. Thus $D_i w=d w$ as well, and $u,w$ are in the original summand. Self-adjointness proves reduction. Each projection onto $K_i$ commutes with the defining operators of $K_j$, hence preserves $K_j$ and commutes with its projection. This gives the displayed sectors, reducing all $D_j,Z_j$. The empty active set would make every $C_i$ zero on that sector, contrary to their sum being $I$. On $\cH_T$ for $i\notin T$ the pencil has form $sD_i$, so its high projection vanishes.

For $i\in T$, put $L$ equal to the left side of \eqref{dep:eq:span}. It contains $\ran(C_i|_{\cH_T})$ at $s=0$. For nonzero $s$ the range of $C_i(s)$ in this sector is invariant under $C_i+sD_i$. Subtract the $C_i$ term to obtain that $D_i$ carries this range into $L$. Norm continuity at zero and boundedness of $D_i$ give $D_iL\subseteq L$. If the orthogonal complement of $L$ within $\cH_T$ were nonzero, it would reduce $D_i$ and be contained in $\ker C_i$. Since $D_i$ has finite spectrum, this complement would contain a nonzero eigenvector of $D_i$. Such a vector belongs to $K_i$ and to $K_i^\perp$, a contradiction.
\end{proof}

\subsection{The coefficient restriction on each sector}
Given \eqref{dep:eq:expression}, call a sector $T$ constant for the expression when $h$ is constant on $T$, and varying otherwise. On a constant sector with value $b_T$, formula \eqref{dep:eq:moving} gives
\[
 P_E(s)\Pi_T=(J+b_TI)\Pi_T .
\]
The range need not be in $\cH_T$.

\begin{lemma}\label{dep:lem:restriction}
On a varying sector, if $m_T=\min_{i\in T}h_i$, then
\begin{equation}\label{dep:eq:invariant}
 h_i\in\{m_T,m_T+1\}\ (i\in T),\qquad J\Pi_T=-m_T\Pi_T .
\end{equation}
Consequently this sector reduces $P_E(s)$, whose restriction there is the sum of the $C_i(s)$ with $i\in T$ and $h_i=m_T+1$. It also reduces both $D_J$ and $Z_J$.
\end{lemma}
\begin{proof}
We first prove \eqref{dep:eq:invariant} by induction on the weak expression, with $T$ fixed. For the old seeds and bounds the coefficient vector is constant. For a $C_i$ the claim follows from its indicator coefficients and zero offset. Complementation negates the vector and replaces $J$ by $I-J$, preserving the assertion. Suppose two expressions for orthogonal events are to be summed. Their deformations are orthogonal by Lemma~\ref{dep:lem:deform}.

If both vectors are constant the sum is constant. If both vary, their restrictions to $\cH_T$ have the indicated sums of control projections by induction. Their two sets of upper labels must be disjoint. Indeed, for any common label $i$ the range of $C_i(s)$ in this sector would be zero for all sufficiently small $s$, contrary to \eqref{dep:eq:span}. Thus the sum of the two coefficient vectors is the sum of the two minima plus the indicator of the union of upper-label sets. If it varies, its minimum is the sum of the minima, and its offset satisfies \eqref{dep:eq:invariant}.

If just one vector varies, write $F$ for the event with constant vector of value $b_T$ and offset $J_F$. Choose an upper label $i$ of the varying vector. By orthogonality the fixed operator $(J_F+b_TI)\Pi_T=P_F(s)\Pi_T$ annihilates the range of $C_i(s)$ in $\cH_T$ for all sufficiently small $s$. By \eqref{dep:eq:span} it vanishes on $\cH_T$. Thus $J_F\Pi_T=-b_T\Pi_T$, exactly the shift required by \eqref{dep:eq:invariant} for the sum. This concludes the induction.

For reduction by the two old diagonal parts individually, put
\[
 L=(D_J+m_TI)\Pi_T=-Z_J\Pi_T .
\]
The first representation commutes with all $D_i$ and the second with all $Z_i$. Hence $L$ and $L^*$ preserve every $K_i$ by the defining kernels, so $L$ commutes with $\Pi_T$. Each of $D_J,Z_J$ therefore takes $\cH_T$ into itself. Self-adjointness gives reduction.
\end{proof}

For a cell $c=(a,b)$ and a sector $T$ such that $A_a\Pi_T B_b\ne0$, one has
\begin{equation}\label{dep:eq:support}
 x_i(c)=0\quad (i\notin T), \qquad \sumk x_k(c)=1.
\end{equation}
Indeed $A_a C_i\Pi_T B_b=x_i(c)A_a\Pi_T B_b$ by reduction of $\Pi_T$ for $Z_i$. Apply the vanishing of absent labels and sum over all labels. For a varying sector the same calculation with $D_J,Z_J$ gives
\begin{equation}\label{dep:eq:j}
 j(c)=-m_T\qquad\text{if } A_a\Pi_T B_b\ne0 .
\end{equation}
For an active cell, at least one such sector exists since the $\Pi_T$ sum to $I$.

\subsection{The constant sectors and integer spectra}
We use the following elementary spectral observation, including when the Hilbert space is infinite-dimensional.
\begin{lemma}\label{dep:lem:integers}
Let $D,Z$ be bounded self-adjoint operators of finite spectra and suppose $D+Z$ is a projection. Write $U_d,V_z$ for their spectral projections. If $d+z$ is an integer whenever $U_dV_z\ne0$, then $D$ and $Z$ commute and every such sum belongs to $\{0,1\}$.
\end{lemma}
\begin{proof}
The spectral projections for $D$ and $-Z$ grouped by residue modulo $\mathbb Z$ coincide. In fact a group from one operator is orthogonal to every differently labelled group from the other, so containment holds in both directions. On each common group subtract the same residue from $D$ and $-Z$ to obtain operators $X,Y$ of integer spectra with
\[
 X-I\le Y\le X .
\]
On a nonzero group put $M=\max\sigma(X)$. The largest eigenvalue of $Y$ is either $M$ or $M-1$ by the two inequalities and integrality. If it is $M$, each $Y$-eigenvector of eigenvalue $M$ is an $X$-eigenvector of the same eigenvalue, by positivity of $MI-X$ and the upper bound on $Y$. Remove that entire common subspace. If the largest eigenvalue of $Y$ is $M-1$, every vector in the top eigenspace of $X$ is a $Y$-eigenvector with eigenvalue $M-1$ by the lower bound on $Y$ and its maximum. Remove this common subspace. In either case the orthogonal complement reduces both operators and at least one distinct spectral value disappears from one of the two lists. Finite induction gives commutation. The projection identity for $D+Z$ then forces the asserted sums on all nonzero joint eigenspaces.
\end{proof}

\begin{lemma}\label{dep:lem:bits}
For any weak expression \eqref{dep:eq:expression}, active cell $c$ and label $k$ with $x_k(c)\ne0$, the number $j(c)+h_k$ is a bit.
\end{lemma}
\begin{proof}
Let $U$ be the sum of the projections $\Pi_T$ over the sectors constant for this expression. By Lemma~\ref{dep:lem:restriction} its complement reduces $D_J,Z_J$ as well as all the $D_i,Z_i$. Thus $U$ reduces
\[
 D_E=D_J+\sumk h_kD_k,\qquad Z_E=Z_J+\sumk h_k Z_k .
\]
On $\ran U$ these two operators have finite spectra and sum to a projection. Every nonzero product of spectral projections of their restrictions, at $d,z$ respectively, is of the form $R_d U S_z$ with $R_d,S_z$ their full spectral projections. Expanding $R_d$ and $S_z$ in the old measurements gives an $a,b$ with $A_a U B_b\ne0$ at these levels. Some constant sector $T$ has $A_a\Pi_T B_b\ne0$. By \eqref{dep:eq:support},
\[
 d+z=e(c)=j(c)+b_T\in\mathbb Z,\qquad c=(a,b).
\]
Lemma~\ref{dep:lem:integers} now proves that all such spectral sums are bits. If $U=0$ no assertion about a restriction is needed.

Fix the active $c$ of the lemma. If any varying sector has $A_a\Pi_T B_b\ne0$, then $k\in T$ by \eqref{dep:eq:support} and \eqref{dep:eq:j} gives the result by \eqref{dep:eq:invariant}. Otherwise $A_a U B_b=A_a B_b\ne0$, so the old levels $d,z$ of $D_E,Z_E$ at $a,b$ satisfy $R_d U S_z\ne0$. A contributing constant sector has $k\in T$ and $j(c)+h_k=e(c)=d+z$, a bit as just proved.
\end{proof}

\subsection{States and linear detection}
For two expressions of one event, subtract \eqref{dep:eq:moving} to obtain $J+\sum_i h_i C_i(s)=0$ for their difference. Fix $T$ and $i\in T$. The fixed operator $J+h_iI$ kills the range of $C_i(s)$ in $\cH_T$ for all sufficiently small $s$, so \eqref{dep:eq:span} gives $J\Pi_T=-h_i\Pi_T$. As $\cH_T$ is nonzero, all $h_i$ coincide on $T$. Therefore at any active $c$ and any $k$ with $x_k(c)\ne0$, the difference of evaluations is
\[
 j(c)+h_k=j(c)+\sum_i h_i x_i(c)=0.
\]
The first equality uses \eqref{dep:eq:support} with any contributing sector and the second uses the zero operator at $s=0$. Thus
\[
 \se_{c,k}(E)=j(c)+h_k
\]
is well-defined on the physical event. It is a bit by Lemma~\ref{dep:lem:bits}. Evaluating the legal expression for a sum or a complement gives additivity and complement preservation. The values at the bounds are $0,1$, so these are states.

For an arbitrary real combination of formal labelled seeds, use the same notation $J,h$ with real coefficients. If every displayed evaluation vanishes, then for every active cell,
\[
 j(c)+\sum_i h_i x_i(c)=\sum_i x_i(c)(j(c)+h_i)=0.
\]
The mixed blocks of the actual combination therefore vanish at all active cells. They vanish at inactive cells since the combination belongs to $\cV$. Summing all blocks gives the zero operator. This proves linear detection and in particular point separation.

\subsection{Determination of order}
Let $E,F$ have selected weak expressions with coefficient vectors $h,g$ and offsets $J,L$, respectively. Write $f$ for the mixed table of $F$. Suppose
\begin{equation}\label{dep:eq:order}
 \se_{c,k}(E)\le\se_{c,k}(F)
 \quad\text{for all active $c$ and all $k$ with $x_k(c)\ne0$.}
\end{equation}
Form the finite joint spectral partitions $(R_\alpha)$ of
\[
 D_1,\ldots,D_r,D_J,D_L
\]
and $(S_\beta)$ of $Z_1,\ldots,Z_r,Z_J,Z_L$. Each is a coarsening of the respective old partition. The tables $x_i,j,\ell,e,f$ are constant on each such pair of coarse levels, where $\ell$ is the table of $L$. Every coarse product $R_\alpha S_\beta\ne0$ contains at least one original active cell, by expansion in the finer projections. Hence \eqref{dep:eq:order} and the bit assertion hold for these tables at each active coarse pair. If $R_\alpha\Pi_T S_\beta\ne0$, expansion also yields a fine cell with $A_a\Pi_T B_b\ne0$, so \eqref{dep:eq:support} holds at the coarse levels. This latter expansion does not require that the specific fine cell be active.

First consider each $T$ varying for both expressions. It reduces every operator defining the two coarse partitions by Lemma~\ref{dep:lem:restriction}. For every $i\in T$, the restriction of $C_i$ to $\cH_T$ is nonzero. Otherwise $D_i$ on this nonzero reducing subspace would have an eigenvector in $\ker C_i$, contradicting $\cH_T\subseteq K_i^\perp$. Expand $C_i\Pi_T$ across the coarse partitions to find a pair with
\[
 0\ne R_\alpha C_i\Pi_T S_\beta
   =x_i(\alpha,\beta)R_\alpha\Pi_T S_\beta .
\]
Since $\Pi_T$ commutes with these coarse projections, $R_\alpha S_\beta\ne0$. Both offsets have the values given in \eqref{dep:eq:j} there. The inequality \eqref{dep:eq:order} for $k=i$ thus says that if $i$ is an upper label of $E$ on $T$, it is an upper label of $F$ there. This proves $E|_{\cH_T}\le F|_{\cH_T}$ by the description of restrictions in Lemma~\ref{dep:lem:restriction}.

Let $V$ be the projection onto the orthogonal complement of all these doubly varying sectors. It commutes with the coarse partitions and reduces $E,F$. If $R_\alpha V S_\beta\ne0$, then $R_\alpha S_\beta\ne0$ and some $T$ constant for at least one expression has $R_\alpha\Pi_T S_\beta\ne0$. When $h$ is constant on $T$, the bit $j+h_i$ is independent of $i$ over the nonzero $x_i$ at this pair by \eqref{dep:eq:support}. This bit equals $e$. If it is one, \eqref{dep:eq:order} forces all corresponding $F$ bits to be one and hence $f=1$. If $g$ is constant on $T$, the $F$ bits equal $f$, and when $f=0$ the same inequality forces $e=0$. In all cases
\[
 e(\alpha,\beta)\big(1-f(\alpha,\beta)\big)=0 .
\]

For completeness, for two sums of row and column diagonal operators $X,Y$ relative to the coarse partitions on $\ran V$, with additive tables $x,y$, one has
\[
 \tfrac12(XY+YX)=
 \tfrac12\sum_{\alpha,\beta} x(\alpha,\beta)y(\alpha,\beta)
 (R_\alpha V S_\beta+S_\beta V R_\alpha)\big|_{\ran V}.
\]
For two row operators the formula follows by summing over columns, and two column operators are handled by summing over rows. For one row and one column operator it is the definition of the symmetrized product. Bilinearity gives the assertion. Taking $X=E|_{\ran V}$ and $Y=(I-F)|_{\ran V}$ gives zero. Multiplying on each side by $X$ yields $XYX=0$, so $YX=0$ because $Y$ is a projection. This proves the order on $\ran V$, completing $E\le F$.

Conversely, physical inclusion gives $F=E+(F-E)$ with $F-E=I-(E+(I-F))\in W$, so every state has the corresponding inequality. This completes the proof of Theorem~\ref{dep:thm:main}.

\paragraph{Scope.}
No finite generation bound, tracial state, rank hypothesis, or restriction on the zero pattern of $A_aB_b$ was used. The proof requires decompositions $C_i=D_i+Z_i$ in the actual real linear span. Deforming three independent diagonal families by three scalar factors need not preserve commuting pairs. The argument gives no such extension.

\section{A ternary measurement and six operator products}\label{sec:six}
Let \(A=(A_a)\) and \(B=(B_b)\) be two finite projective measurements and \(C=(C_1,C_2,C_3)\) a third, on a nonzero real or complex Hilbert space \(\HH\). Let \(\W\) be the physical closure under complements and orthogonal sums of projections. A state takes values in \(\{0,1\}\), takes \(I\) to one and is additive on every orthogonal sum. A real linear expression in events is \emph{invisible} if it vanishes in every state. By a weak derivation we mean an expression built from seeds, bounds, complementation and sums of physically orthogonal terms. We use any such derivations to rewrite the linear expression as an old real combination \(Y\) plus \(\sum_i h_i C_i\). Invisibility is unaffected.

For \(D_i\ge0,\ \sum_iD_i=I\), let \(Jv=(D_i^{1/2}v)_i\), \(T_i=\pi_i J\), using coordinate projections on \(\HH^3\). Use the columns \(JY+\sum_i h_i T_i\). Let \(\mathcal D\) be the set of triples of positive operators with sum \(I\) for which columns of events respect all original names, linear identities of the weak operations, and \(T_E^*T_F=0\) for every required pair \(EF=0\). Equivalently, fix a derivation for each event, require agreement at the seeds, bounds, complements and sums, and impose \(T_E^*T_F=0\) for every orthogonal pair. These are affine conditions by taking squared norms of the linear differences, using \(T_i^*T_j=\delta_{ij}D_i,\ J^*T_i=D_i\). Thus \(\mathcal D\) is convex and contains \(C\). Our main hypothesis is
\begin{equation}\label{sol:six}
 \text{for each permutation }(i,k,j)\text{ of }(1,2,3)
     \text{ there exists }D\in\mathcal D\text{ with }D_iD_kD_j\ne0.
\end{equation}

For the old combination \(Y=D_A-M_B\), \(D_A=\sum_a d_a A_a\), \(M_B=\sum_b m_b B_b\), use the table \(y(ab)=d_a-m_b\) on the \emph{active} cells \(A_a B_b\ne0\). Indeed \(A_a Y B_b=y(ab)A_aB_b\) on all pairs, and the table determines \(Y\). The old projections given by integral combinations are precisely the old events and have bit tables by Section~\ref{sec:bin}. We drop zero labels of the first two measurements for the graph below.

\begin{theorem}\label{sol:main}
Assume \eqref{sol:six}. Every invisible expression \(Y+\sum_i h_i C_i\) has \(h_1=h_2=h_3\). Make the bipartite graph on the old labels with the active cells as edges. Retain an edge if some state of \(\W\) selects both endpoints, keeping all vertices. The following are equivalent.
\begin{enumerate}
\item Every invisible real expression is zero as an operator.
\item States separate any two distinct events of \(\W\).
\item States distinguish any two unequal projections \(A[U]=\sum_{a\in U} A_a\) and \(B[V]=\sum_{b\in V}B_b\).
\item The retained graph has the same connected components as the original graph.
\end{enumerate}
The dimension of the space of operators represented by invisible expressions equals the increase in the number of components.
\end{theorem}

The first two requirements on columns have a direct meaning. Give an old event \(E\) the column \(JE\), give \(C_i\) the column \(T_i\), and give \(I\) the column \(J\). During a derivation subtract from \(J\) at complements and add at sums. If several derivations produce the same event, all must give the same column. In addition we impose the orthogonality condition for every pair of orthogonal events. For the solution \(D=C\), \(T_i=JC_i\), so all these statements hold by applying the isometry \(J\) to actual projections. The positive solutions serve only as auxiliary operators.

Theorem~\ref{sol:supports} describes these solutions using the offsets of the actual events. The proof of Theorem~\ref{sol:main} will match groups of old labels to find pairs of states. We do not know that the two graphs in that theorem always have the same components.

\subsection{Connectivity of the support intersections}

\begin{lemma}\label{sol:conn}
On a nonzero Hilbert space let \(D_1,D_2,D_3\) be nonzero positive operators with sum \(I\), none having eigenvalue one. Let \(P_i=\supp D_i\). If a projective measurement \(C_i\le P_i\) exists, the graph with vertices \(1,2,3\) and edges
\[
                   i\sim j\quad\Longleftrightarrow\quad
                   \ran P_i\cap\ran P_j\ne\{0\}\qquad(i\ne j)
\]
is connected.
\end{lemma}
\begin{proof}
If a vertex \(i\) is isolated, for \(j,k\) the other two indices we have
\[
 (I-P_j)(D_i-C_i)(I-P_k)=0
\]
by subtracting the two sums, since the other two differences are supported on the respective projections. The image of \(\ker P_j\) under \(P_i\) is dense in \(\ran P_i\), as its orthogonal complement there is the intersection for \(i,j\). The same holds for \(k\), so \(D_i=C_i\). This would give \(D_i=C_i=0\). This contradicts the hypothesis.
\end{proof}

\subsection{The forms of all expressions}\label{sol:forms}

We may choose \(D\) as a finite convex combination with a strictly positive weight on \(C\) and with all six products nonzero. Indeed take a scalar matrix coefficient nonzero at each of the six witnesses, taking a real or imaginary part if needed. The product of the corresponding polynomials on the simplex of weights is nonzero as a polynomial, so it is nonzero somewhere in the interior. We can include any additional specified solution with positive weight as well.

Write \(G_i\) for the projection onto \(\ker(I-D_i)\), \(G=\sum G_i\), \(P=I-G\), and let
\[
              D_i^0=D_i-G_i,\quad P_i=\supp D_i^0,\quad
                     T_i^0=T_i-JG_i.
\]
Here support means the projection onto the closed range span. The \(G_i\) are orthogonal. All solutions used in this average agree on each \(G_i\), and \(G_i\le C_i\le G_i+P_i\). On \(P\HH\), \(D_i^0\) have no eigenvalue one and sum to \(P\). Their six products are unchanged. The intersection graph on \(1,2,3\) with edges when \(\ran P_i\cap\ran P_j\ne0\) is connected by Lemma~\ref{sol:conn}, applied to the subordinate sharp tuple \(C_i-G_i\).

\begin{lemma}\label{sol:three}
Each derivation after absorbing common constants has one of three forms
\[
          \text{old event},\qquad C_i+X,\qquad I-C_i-X ,
\]
where \(X\) is an old integral combination. In the last two forms \(L=G_i+X\) is a projection killing \(P_i\). The positive forms \(C_i+X\) can be built from the \(C_i\) using just two steps.
\begin{enumerate}
\item adding an orthogonal old event or subtracting a contained old event at the same label,
\item completing a frame of three positive forms of distinct labels summing to \(I\), given two of them.
\end{enumerate}
In a frame all three \(L\)'s are under \(G\) and the three offsets sum to zero. The normalized coefficient type is the same for all derivations of a given event.
\end{lemma}

\begin{proof}
We first compute all pairs of columns with zero inner product, where the inner product of two columns \(U,V\) means \(U^*V\). For projections \(L,F\), write \(O(L)=JL,\ X_i(L)=T_i^0+JL,\ Y_i(L)=J-X_i(L)\). In \(X_i,Y_i\) require \(L P_i=0\). Up to order, the allowed pairs and sums are
\[
\begin{array}{lll}
 O(L),O(F)& LF=0 & O(L+F)\\
 O(L),X_i(F)& LF=LP_i=0 &X_i(L+F)\\
 O(L),Y_i(F)& L\le F &Y_i(F-L)\\
 X_i(L),X_j(F)&i\ne j,\ LF=0,\ L,F\le G&Y_k(G-L-F)\\
 X_i(L),Y_j(F)&i=j,\ L\le F&O(I-F+L).
\end{array}
\]
Indeed \(X_i(L)\) compresses to \(L+D_i^0\) with eigenspace at one exactly \(\ran L\). For distinct labels, an orthogonal pair of two positive forms forces both projections to kill both effects, since compressing \(L D_j^0+D_i^0F+LF=0\) by \(L\) first gives \(L D_j^0=LF=0\), leaving \(D_i^0F=0\). The joint kernel is \(\ran G\), since on \(P\HH\) such a vector would be fixed by the remaining effect. A positive and negative form of distinct labels would force \(D_i^0D_j^0=0\) on multiplying by the two effects on the outside. Indeed \((D_i^0)^2D_j^0=0\) implies \(D_i^0D_j^0=0\) by equality of the two kernels. Two negative forms of distinct labels would force \(D_i^0 D_k^0 D_j^0=0\) the same way. For equal labels two positive forms are excluded by \(D_i^0\ne0\), and two negative ones by \((D_i^0)^2(I-D_i^0)\ne0\). The other rows follow directly by multiplication.

Start the induction at \(X_i(G_i)\). The rows of the table preserve the indicated integral expressions. In the fourth row the new offset is the negative sum of the two prior ones. In the last row the opposite coefficients cancel, leaving an old integral projection, hence an old event. This also proves the generation assertion, with complements used to orient the last two forms positively.

For uniqueness, if the difference of two expressions has zero column, write \(\sum h_iT_i=JZ\) with \(Z\) self-adjoint. Then \(D_i^{1/2}Z=h_i D_i^{1/2}\), so the ranges of \(D_i^{1/2}\) lie in the respective eigenspaces of \(Z\) by adjunction. All two-effect products are nonzero, thus all \(h_i\) coincide. The possible normalized types are distinct modulo constants. The remaining old part is unique as an operator and on the active table.
\end{proof}

\subsection{All positive solutions}\label{sol:system}

Let \(\mathcal X_i\) consist of every offset \(X\) of a positive form of label \(i\), including zero. Define
\[
        N_i=\text{projection onto }\bigcap_{X\in\mathcal X_i}\ker X,\qquad
        L_i=C_i(I-N_i),\qquad P_0=I-\sum_i L_i .
\]
Each \(N_i\) reduces \(C_i\), since the kernel of a difference of projections reduces both. Thus \(L_i\le C_i\) are orthogonal projections and \(P_0\) is a projection. These definitions are independent of the choice of the average.

\begin{theorem}\label{sol:supports}
Under \eqref{sol:six} one has
\[
 \mathcal D=\left\{(L_i+M_i)_{i=1}^3:
             M_i\ge0,\ \supp M_i\le N_i,\ \sum_i M_i=P_0\right\}.
\]
\end{theorem}
\begin{proof}
Given \(D'\in\mathcal D\), include it in the average of Subsection~\ref{sol:forms}. Then \(D'_i-C_i\) is supported on \(P_i\), and \(P_i\le N_i\) by Lemma~\ref{sol:three}. This proves necessity.

Conversely take \(D'_i=L_i+M_i\) from the right side, and put \(M_i^{\rm old}=C_i-L_i\). The difference \(Z_i=D'_i-C_i\) is supported on \(N_i\). For every positive form \(C_i+X\), the projection \(Q_i=L_i+X\) is obtained by removing \(M_i^{\rm old}\) from that form, since \(X N_i=0\). Its new compression \(Q_i+M_i\) is positive. For the new column, the identity \(T_E^*T_E=J^*T_E\) follows by expansion since \(Z_i X=X Z_i=0\), and it passes to the complement.

All required linear identities persist by the normalized types in Lemma~\ref{sol:three}. For an old step with label \(q\) at \(i\), the two offsets differ by \(q\) up to sign, so \(Z_iq=qZ_i=0\), preserving the prescribed column orthogonality with the appropriate old term. For a frame the three projections \(Q_i\) and the three positive operators \(M_i\) sum to \(I\). Thus \(Q_i M_j=0\) for every \(i,j\), and the same holds with \(M_j^{\rm old}\). In particular \(X_i Z_j=0\) for the frame offsets since \(L_i Z_j=0\).
 The product of the two new columns at distinct labels differs from the original by \(X_i Z_j+Z_i X_j=0\), proving the frame condition. Every other orthogonal pair is old or belongs to a triple obtained from one of these steps by taking the complement of the sum. Column orthogonality passes to all pairs in that triple by the self-product identities. This proves sufficiency.
\end{proof}

\subsection{Matching the offsets of two labels}\label{sol:matches}

Fix distinct \(i,j,k\) and let \(K_{ij}=\ran N_i\cap\ran N_j\). We give the full calculation for the present setting. In particular, all frames here have positive orientation by Lemma~\ref{sol:three}.

\begin{lemma}\label{sol:agree}
There are finite partitions of the rows and columns, with common group names \(e\) and possibly empty parts, such that
\[
                         A[e]v=B[e]v\qquad(v\in K_{ij}).
\]
On every matched active cell, meaning one with the same group name on both sides, every offset at \(i,j\) and every frame offset at \(k\) has table zero. Each matched active cell is retained in the state graph of Theorem~\ref{sol:main}.
\end{lemma}

\begin{proof}
Call an old step at a label a contact. List its old projection \(q\) as a comparison if its label is \(i\) or \(j\). At label \(k\) group positive forms into orbits connected by old steps. Each orbit has a first frame member, since a new orbit can enter only through a frame, including the seed frame.

For every subsequent frame occurrence in a \(k\)-orbit use as comparison the difference between its offset and the first frame offset of that orbit. This difference has table bounded in modulus by one. Indeed one may root a binary closure at the first frame member. Along old steps Theorem~\ref{thm:binary} evaluates both endpoints as bits at each active cell. These comparisons and all contacts at \(i,j\) are old integral combinations killing \(K_{ij}\), the former by the zero sum of frame offsets.

Order the comparisons \(X_s=D_s-M_s\) by discovery so that each new \(i,j\) offset is a linear combination of those already listed. Use contacts as their endpoints are reached. When using a frame to obtain a new \(i,j\) offset, first compare the known \(k\) member with its orbit base. That base is already available, since its birth used two earlier \(i,j\) members, or the seed frame. Then the zero sum of offsets gives the new offset. If a frame introduces the first \(k\) member, its offset is already given by the other two. Additional frames and contacts can be inspected at the end. There are finitely many forms. Indeed pairwise distinct offsets have distinct integral tables with bounded entries, by \(\|X\|\le1\) and the finitely many nonzero \(\|A_aB_b\|\). Thus the joint kernel of the comparisons is exactly \(K_{ij}\).

For a \(k\) comparison \(X_s\) the two operators \(F_s=G_k+X_{\rm base}\) and \(F_s+X_s\) are projections by Lemma~\ref{sol:three}, and the base offset is a linear combination of earlier comparisons. Their agreement kernel \(\ker X_s\) reduces \(F_s\).

Each \(\ker X_s\) reduces \(D_s,M_s\). To see this, shift the integer lists together to be nonnegative and use upper levels \(U_l,V_l\) of \(D_s,M_s\). The unit bound gives \(U_{l+1}\le V_l,\ V_{l+1}\le U_l\), so the \(U_l-V_l\) annihilate one another for distinct levels. The kernel of their sum is the joint agreement space. It is invariant under each common level action because levels on each side are nested.

For \(v\in K_{ij}\) put \(z_s=D_s v=M_s v\), so \(X_s z_s=0\). Commuting within each old list gives
\begin{equation}\label{sol:exchange}
                            X_t z_s=X_s z_t .
\end{equation}
If \(X_s\) is a contact, \(\langle z_t,X_s z_t\rangle=0\) since \(X_t z_t=0\), and positivity gives \(X_s z_t=0\). If any interaction remains, choose the lexicographically first \(s<t\) with \(X_t z_s\ne0\). These are both \(k\) comparisons. Every earlier comparison than \(t\) kills \(z_s\) by the choice and \eqref{sol:exchange}, so \(F_t z_s=G_k z_s=F_s z_s\). Hence \(X_t z_s\) lies in the range of \(X_s\) and is orthogonal to both \(z_s\) and \(F_t z_s\). The projection identities for \(F_t\) and \(F_t+X_t\) yield \(\|X_t z_s\|^2=0\), a contradiction. Thus \(K_{ij}\) reduces all \(D_s,M_s\), which agree there. Take the simultaneous exact potential groups for these lists.

On a matched active cell all comparisons vanish as tables. Thus the offsets at \(i,j\) and all frame offsets at \(k\) vanish there too. If no \(k\) contact is true there, every other \(k\) offset vanishes by following a walk from its frame base. Otherwise take one true \(k\) contact \(q\) at source \(C_k+X\), with \((C_k+X)q=\beta q\). For every \(k\) offset \(X'\),
\[
                (C_k+X')q=(\beta I-X+X')q .
\]
By Lemma~\ref{lem:contact}(a), \(\beta-x+x'\) is a bit at this cell. Taking \(X'=0\) allows the bit \(\beta-x\) for \(k\), compatible with every offset there.

In either case choose a permissible bit at \(k\) and distribute the remaining unit among \(i,j\). All event expressions now evaluate to bits. The normalized types and the old tables are unambiguous by Lemma~\ref{sol:three}, proving that evaluation respects every operation. This is a state selecting the cell.
\end{proof}

\begin{lemma}\label{sol:choices}
If \(0\ne v\in K_{ij}\cap\ker G_k\), some matched active cell admits both choices \(i,j\) as the selected label of \(C\). Here \(G_k\) comes from the chosen average of Subsection~\ref{sol:forms}.
\end{lemma}
\begin{proof}
Inspect the \(k\) contacts in walks rooted at the first frame member of each orbit, always reaching a source before using it. Enlarge the matching by including all old contacts at \(k\) that kill \(v\). The group equalities on \(v\) persist. Indeed adding their old projections to the comparisons preserves the argument \eqref{sol:exchange} on the smaller joint kernel, since the new interactions all involve a positive projection and vanish immediately.

Every base projection \(G_k+X_{\rm base}\) kills \(v\). If no contact acts nontrivially on \(v\), all \(k\) offsets vanish on the refined matched cells. There is at least one such active cell since \(A[e]v=B[e]v\ne0\) for some \(e\). Otherwise take the first contact \(q\) with \(qv\ne0\). Its source \(G_k+X\) kills \(v\), so it must be an addition. Indeed the two projections in this walk with root \(G_k+X_{\rm base}\) differ by the same signed \(q\), which forces containment in the case of subtraction. Some refined matched active cell makes \(q\) true. If none did, \(A[e]q B[e]=0\) for every group would imply \(q A[e]v=0\) by positivity, contrary to \(qv\ne0\). Every earlier contact is false there, so the source has offset zero at this cell. The preceding proof applied to this contact with \(\beta=0\) allows the bit zero at \(k\). Both choices follow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sol:main}]
For any edge of the support intersection graph, choose \(0\ne v\in\ran P_i\cap\ran P_j\). It lies in \(K_{ij}\cap\ker G_k\). Subtract the values of the invisible expression in the two states of Lemma~\ref{sol:choices}. This gives \(h_i=h_j\), hence all coefficients agree by connectivity. Absorb the common coefficient into the old expression.

Now the table \(d_a-m_b\) of an old invisible expression vanishes exactly as required on every retained edge. This is equivalent to the potentials being constant on each component of the retained graph. Its operator vanishes precisely when they are constant on the original components. This proves the dimension assertion and (4) implies (1). The implications (1) to (2) to (3) are immediate.
 If a component splits, take as potentials the indicator of a new component touching an original edge going outside it. The resulting difference of two subset sums is invisible and nonzero by that mixed block. Thus (3) implies (4).
\end{proof}

\section{Distinguishing two subset sums on one outcome}\label{sec:cut}
Here \(J,K\) will denote two old projections. The isometry in Section~\ref{sec:six} will no longer be used.\par
\label{cut:form}

On a nonzero real or complex Hilbert space \(\HH\) consider two finite families of pairwise orthogonal projections \(A=(A_a)\) and \(B=(B_b)\), each summing to \(I\). Fix subset sums
\[
 J=\sum_a j_a A_a,\qquad K=\sum_b k_b B_b,\qquad j_a,k_b\in\{0,1\}.
\]
Set \(Y=J-K\), and let \(H\) project onto \(\ker Y\), \(R=I-H\). The common one and common zero spaces of \(J,K\) sum orthogonally to \(H\HH\), as is seen by writing \(h=Jh+(I-J)h\) for \(h\in\ker Y\). Write \(T=JH=KH\) for their common action. A mismatch is a cell with \(A_aYB_b\ne0\), or equivalently \(j_a\ne k_b\) and \(A_aB_b\ne0\).

An old integral expression \(X\) and its table have the form
\[
   X=D-M,\quad D=\sum_a d_a A_a,\quad M=\sum_b m_b B_b,\quad
   x_{ab}=d_a-m_b,\qquad d_a,m_b\in\mathbb Z.
\]
We have \(A_a X B_b=x_{ab}A_a B_b\). There is no restriction on table entries away from the mismatches unless specified. On a pair \((E,X)\) of a projection and an old integral expression we impose
\begin{equation}\label{cut:link}
                 (E-X)Y=0,\qquad
                 x_{ab}\in\{0,1\}\ \text{at every mismatch}.
\end{equation}
The operator equality is equivalent to \(ER=XR\) by density.

\begin{theorem}\label{cut:disjoint}
Suppose \((E,X)\) and \((F,Z)\) satisfy \eqref{cut:link}. If \(EF=0\) and \(X\le E\), then at every mismatch
\[
                            x_{ab}+z_{ab}\le1 .
\]
\end{theorem}

No comparison is required of \(Z\) with \(F\). The inequality \(X\le E\) means precisely that the correction \(E-X\) is positive. The weaker bound \(X\le I\) alone is insufficient. The theorem concerns two arbitrary projections and does not require that either be reached by adding or subtracting old events. Its application to states is in Subsection~\ref{cut:full}. The proof proceeds by localization, simultaneous resolution of two levels and a comparison on their common subspace.

\subsection{Disappearance of all other diagonals}\label{cut:diag}

For one pair \((E,X)\) satisfying \eqref{cut:link}, write
\[
 P_i=A[d_a=i],\quad Q_j=B[m_b=j],\qquad
 U_i=\sum_{k\ge i} P_k,\quad V_j=\sum_{k\ge j} Q_k .
\]
We sum projections in brackets over the indicated label set. Levels can be empty. All sums involving exact levels have finite support. By the bit condition,
\begin{equation}\label{cut:band}
                  P_i Y Q_j=0\quad(i-j\notin\{0,1\}) .
\end{equation}

\begin{lemma}\label{cut:tridiag}
One has
\[
\begin{array}{ll}
 \ran(Y U_i H)\subseteq Q_{i-1}\HH\cap R\HH,&
 \ran(Y V_i H)\subseteq P_i\HH\cap R\HH,\\
 P_k Y P_i=0\quad(|k-i|>1),&
 Q_k Y Q_i=0\quad(|k-i|>1).
\end{array}
\]
\end{lemma}
\begin{proof}
In \(Q_j Y U_i H\), \eqref{cut:band} gives zero for \(j<i-1\), and gives \(Q_j Y H=0\) for \(j\ge i\). This proves the first assertion. Likewise \(P_k Y V_i H\) vanishes for \(k<i\) or \(k>i\).

For \(w\in Q_j\HH\cap R\HH\) one has \(Ew=(D-jI)w\). Hence
\[
   0=\|Ew\|^2-\langle w,Ew\rangle
       =\sum_k(k-j)(k-j-1)\|P_k w\|^2.
\]
The coefficients are nonnegative integers. Only rows \(j,j+1\) can occur. Similarly \(w\in P_i\HH\cap R\HH\) has only columns \(i-1,i\).

Inside \(P_i\HH\) the orthogonal complement of \(P_i\HH\cap R\HH\) is \(\overline{\ran(P_i H)}\). On the intersection we have just proved that \(Yw\) has rows only in \(i-1,i,i+1\), using \eqref{cut:band}. On the other part use \(Y P_i H=Y(U_i-U_{i+1})H\) and the two localizations. This proves the first tridiagonal assertion. Using \(Q_i=V_i-V_{i+1}\) gives the second.
\end{proof}

\begin{lemma}\label{cut:skew}
\(R[D,M]R=0\), and hence
\begin{equation}\label{cut:square}
             \sum_{i,j}(i-j)(i-j-1)\,Y P_i Q_j Y=0 .
\end{equation}
\end{lemma}
\begin{proof}
Set \(\mathcal L=\bigoplus_i(P_i\HH\cap R\HH)\) and
\(\mathcal L'=\bigoplus_j(Q_j\HH\cap R\HH)\). Put
\[
 Z_0=R(D^2-2DM+M^2-X)R
     =\sum_{i,j}(i-j)(i-j-1)\,R P_i Q_j R.
\]
Since \(R(X^2-X)R=0\) by \(XR=ER\), \(Z_0=-R[D,M]R\) is skew-adjoint. In the sum only pairs outside the band occur, so \eqref{cut:band} gives \(J Z_0=Z_0 K\). Adjunction and skew-adjointness then give \(Y Z_0=-Z_0 Y\).

By the row and column localizations in Lemma~\ref{cut:tridiag}, \(Z_0\) kills \(\mathcal L'\) and has range in \(\mathcal L^\perp\). By skew-adjointness its range is also in \((\mathcal L')^\perp\). Now \(Y\mathcal L^\perp\subseteq\mathcal L'\), since this holds on the ranges of all \(P_i H\) by the first line of the lemma. Thus \(Y Z_0=-Z_0 Y\) has range in both \(\mathcal L'\) and its orthogonal complement. This gives \(Z_0=0\) since \(Y\) is injective on \(R\HH\). Multiply by \(Y\) on each side.
\end{proof}

\begin{theorem}\label{cut:compress}
For all \(i,j\) with \(i-j\notin\{0,1\}\),
\[
                              R P_i Q_j R=0 .
\]
\end{theorem}
\begin{proof}
Fix integers \(k,l\) and multiply \eqref{cut:square} on the left by \(Q_k\) and on the right by \(P_l\). By \eqref{cut:band} and its adjoint the only terms come from
\[
 C_{ab}=Q_k Y P_{k+a}Q_{l-b}Y P_l,\qquad
                          a,b\in\{0,1\}.
\]
Here \(a,b\) are local indices. Put \(s=k-l\) and \(f(t)=t(t-1)\). We have
\begin{align*}
    &\sum_{a,b} f(s+a+b)C_{ab}=0,\\
    &\sum_b C_{ab}=Q_k Y P_{k+a}Y P_l=0 \quad\text{if }|s+a|>1,\\
    &\sum_a C_{ab}=Q_k Y Q_{l-b}Y P_l=0 \quad\text{if }|s+b|>1 .
\end{align*}
The last two assertions use Lemma~\ref{cut:tridiag}.

If \(s\ge2\) or \(s\le-3\), all four marginal sums vanish, so the first equality reduces to
\((f(s)-2f(s+1)+f(s+2))C_{00}=2C_{00}=0\). All terms vanish. For \(s=1\), \(C_{10}=C_{01}=-C_{11}\), so the first equality gives \((6-2-2)C_{11}=0\). Only \(C_{00}\) may remain. For \(s=-2\), \(C_{10}=C_{01}=-C_{00}\) and only \(C_{11}\) may remain. For \(s=0,-1\) the first equality has a single nonzero coefficient at \(C_{11},C_{00}\), respectively. In every case each entry outside the two allowed diagonals vanishes separately. Summing the compressions over \(k,l\) gives \(Y P_i Q_j Y=0\) at each such pair. Density gives the conclusion.
\end{proof}

\subsection{A joint resolution on the range of the cut}\label{cut:path}

The permitted pairs form a path with edges \((i,i-1)\) and \((i,i)\) between row and column levels. Use the old expressions
\[
       L_{i,i-1}=U_i-V_i,\qquad L_{i,i}=V_i-U_{i+1}.
\]
Their tables on this path are the indicator functions of the indicated edges. They are zero operators outside a finite index range. Write \(E_e\) for projection onto \(\overline{\ran(L_e R)}\) and \(E^\circ\) for projection onto \(\overline{\ran(E R)}\). Thus \(E^\circ=E-(E\wedge H)\), since the orthogonal complement of \(\ran(ER)\) inside \(E\HH\) is \(E\HH\cap H\HH\).

\begin{lemma}\label{cut:joint}
For path edges \(e,f\),
\[
 R L_e L_f R=\delta_{ef}\,R L_e R.
\]
The \(E_e\) are mutually orthogonal and \(E_e R=L_e R\).
\end{lemma}
\begin{proof}
Write \(W_{ij}=R P_i Q_j R\). Off the path \(W_{ij}=0\) by Theorem~\ref{cut:compress}. Row and column sums are self-adjoint. In a finite part of a path the value on a terminal edge is a marginal sum. Removing this edge and updating the adjacent marginal proves by induction that every \(W_{ij}\) is self-adjoint. In particular \(R Q_j P_i R=W_{ij}\).

For any two real row-minus-column expressions \(Z,Z'\) on these levels, expansion of the four products now gives
\[
 R Z Z' R=\sum_{ij} z_{ij} z'_{ij} W_{ij},
 \qquad R Z R=\sum_{ij} z_{ij} W_{ij}.
\]
Using the edge indicators proves the first formula, and their columns \(L_e R\) have pairwise orthogonal ranges. Since \(\sum_e L_e=I\) by telescoping, \(E_e R=L_e R\).
\end{proof}

\begin{lemma}\label{cut:shape}
For an edge \(e=(i,i-1)\), write \(A_0=I-U_i,\ B_0=V_i\), so \(L_e=I-A_0-B_0\). Then \(A_0 Y B_0=0\) and \(R A_0 B_0 R=0\). Put
\[
  p=A_0\wedge H,\quad u=B_0\wedge H,\quad
  \alpha=A_0-p,\quad \beta=B_0-u,\qquad n=H\wedge(I-\alpha-\beta).
\]
Then \(\alpha\beta=0\) and
\[
                  E_e=I-\alpha-\beta-n .
\]
The projections \(p,u,n\) commute with \(T\), and \(H E_e H\) commutes with \(T\) as well. For the edges \((i,i)\) the same statement holds on exchanging the two sides and using \(A_0=I-V_i,\ B_0=U_{i+1}\).
\end{lemma}
\begin{proof}
Both vanishings follow from \eqref{cut:band} and Theorem~\ref{cut:compress} by summation. The projections \(\alpha,\beta\) project onto \(\overline{\ran(A_0 R)},\overline{\ran(B_0 R)}\), which are orthogonal by the second vanishing. The projection \(I-\alpha-\beta\) has column \(L_e R\), proving the formula for \(E_e\). Since \(A_0,H\) commute with \(J\), so do \(p,\alpha\). Likewise \(u,\beta\) commute with \(K\). Hence both compressions \(H\alpha H,H\beta H\) commute with \(T\), as do \(p,u\). The kernel of \(H(\alpha+\beta)H\) inside \(H\HH\) is \(n\HH\) by positivity, giving the rest. The exchanged argument uses \(K-J\) in place of \(Y\).
\end{proof}

\begin{theorem}\label{cut:nosurplus}
One has
\[
             \sum_i E_{i,i-1}=E^\circ,\qquad
             \sum_i E_{i,i}=(I-E)^\circ .
\]
\end{theorem}
\begin{proof}
Write \(P=\sum_i E_{i,i-1}\), \(Q=\sum_i E_{i,i}\). Thus \(PR=ER\) and \(QR=(I-E)R\) by summation and Lemma~\ref{cut:joint}. It is essential to rule out an extra summand of \(P\) supported on \(H\). By Lemma~\ref{cut:shape}, \(HPH\) commutes with \(T\), so the eigenspace at one within \(H\HH\), namely \(P\HH\cap H\HH\), reduces \(T\).

Take \(h\) in that intersection with \(Jh=Kh=\eta h\), \(\eta\in\{0,1\}\). Since \(h\) is perpendicular to every range of \((V_i-U_{i+1})R\), we have \(R(V_i-U_{i+1})h=0\). Consequently
\[
                  Y V_i h=Y U_{i+1}h .
\]
The left side is \((J-\eta I)V_i h\), of \(J\)-eigenvalue \(1-\eta\) when nonzero. The right side is \((\eta I-K)U_{i+1}h\), of the same \(K\)-eigenvalue. The common value lies in \(H\HH\) and in \(R\HH\), so must vanish. This holds for all \(i\), whence \(R U_i h=R V_i h=0\). Now \(h\) is perpendicular to \(P\HH\), so is zero. Both possible \(\eta\)'s having been considered, \(P\wedge H=0\), which proves the first equality. For \(Q\) use \(Y U_i h=Y V_i h\) from orthogonality to the other edges, with the same conclusion.
\end{proof}

\paragraph{The effect of a one-sided bound.}
Fix an edge \(e=(i,i-1)\) of table value one. In the notation of Lemma~\ref{cut:shape} define \(n_0=H\wedge(I-A_0)\wedge(I-B_0)\), a subprojection of \(n\) commuting with \(T\). Indeed on \(H\HH\) it is the kernel of the compression of \(A_0+B_0\). If \(X\le E\) and \(h\in n_0\HH\), then \(U_i h=h,\ V_i h=0\), so
\[
 \|h\|^2\ge\langle h,Xh\rangle
        \ge i\|h\|^2-(i-1)\|h\|^2=\|h\|^2.
\]
As \(X\le E\le I\), this proves \(Eh=h\). Hence
\begin{equation}\label{cut:extend}
  E_e+n_0=I-\alpha-\beta-(n-n_0)\le E ,
\end{equation}
where we have used Theorem~\ref{cut:nosurplus} and \(E_e\perp n\). This is the only use of the positive correction.

\subsection{Two simultaneous changes}\label{cut:both}

In this subsection only, use \(A,B,C,D\) for four subset sums, with \(A,C\) from the rows and \(B,D\) from the columns. Write \(\bar L=I-L\) for a projection. In particular \([A,C]=[B,D]=0\), \([J,A]=[J,C]=[K,B]=[K,D]=0\). Choose an edge \((i,i-1)\) of table value one for each of the two expressions in Theorem~\ref{cut:disjoint}. As in Lemma~\ref{cut:shape}, denote their differences by \(I-A-B,\ I-C-D\), respectively. We have
\begin{gather*}
  A Y B=C Y D=0,\quad A=p+\alpha,\quad B=u+\beta,\quad
  C=q+\gamma,\quad D=v+\delta,\quad\alpha\beta=\gamma\delta=0.
\end{gather*}
Each splitting is orthogonal. By \eqref{cut:extend}, Lemma~\ref{cut:shape} and Theorem~\ref{cut:nosurplus}, the projections
\[
        E'=I-\alpha-\beta-n,\qquad F'=I-\gamma-\delta-m
\]
satisfy \(E'\le E,\ F'\le F,\ E'F'=0\). Here \(n\) now denotes the \emph{reduced} remainder \(n-n_0\) of \eqref{cut:extend}, and \(m\) the unmodified remainder for the other edge. In particular
\begin{equation}\label{cut:nohidden}
        n\HH\cap\ker p\cap\ker u=0 .
\end{equation}
Indeed \(n\le H\), \(\alpha n=\beta n=0\), and any such vector would lie in the removed space. All \(p,u,q,v,n,m\) are under \(H\) and commute with \(T\). We have \(\gamma m=\delta m=0\).

\begin{lemma}\label{cut:compressed}
For \(U=\bar A\bar C,\ V=\bar B\bar D\) we have \(H U Y V H=0\).
\end{lemma}
\begin{proof}
For an operator \(S\) use
\[
              \partial(S)=[T,H S H]=H(JS-SK)H .
\]
All row and column sums separately have zero \(\partial\), as do operators supported in \(H\) commuting with \(T\). Inserting any such supported operator between two factors of zero \(\partial\) again gives zero \(\partial\), by inserting \(H\)'s on both sides of that operator. For a row expression \(L\) and a column expression \(M\), \(\partial(LM)=H L Y M H\).

Put \(Z=H A Y D H\). We have \(Z=H B Y C H\). In fact \(\partial(E'F')=0\), and writing each of \(E',F'\) as the pertinent old difference plus an operator supported in \(H\) commuting with \(T\), this reduces to \(\partial(AD+BC)=0\). Now
\[
             W=H U Y V H=Z+Z^*
\]
by expanding and using \(A Y B=C Y D=0\). For example \(AC Y B=C A Y B=0\), and \(A Y B D=0\) as well.

We calculate \(W\) a second way. Since \(\gamma\delta=0\),
\[
 \bar C\bar D=F'+m-q\bar D-\bar C v-qv .
\]
Multiplying on the left by \(\bar A\), on the right by \(\bar B\), and taking \(\partial\) leaves
\[
                         W=\partial(\bar A F'\bar B).
\]
Use \(F'=(\alpha+\beta+n)F'(\alpha+\beta+n)\). As \(\bar A\alpha=\beta\bar B=0\), we can expand the last expression with \(\beta+n\) to the left of \(F'\) and \(\alpha+n\) to its right. The term with \(n\) on both sides has zero \(\partial\). The term with \(\beta,\alpha\) has zero \(\partial\) too. To see this, note that
\[
    \bar A\beta=(I-p)\beta,\qquad
    \alpha\bar B=\alpha(I-u),\qquad
    K\beta F'\alpha=\beta F'\alpha J .
\]
For the last identity write \(F'=I-C-D+(q+v-m)\). Use
\(\beta C\alpha=\beta p C\alpha\) by \(AC=CA\), and
\(\beta D\alpha=\beta D u\alpha\) by \(BD=DB\).
Here \(\beta\) commutes with \(K\), \(\alpha\) with \(J\), and \(Kp=pJ,\ Ku=uJ\). These give the stated identity term by term. Since \(p,u\) commute with both cut projections, the two factors \(I-p,I-u\) preserve this reversed intertwining, which suffices after compression by \(H\).

In the remaining two terms we may replace \(\beta+n\) on the left or \(\alpha+n\) on the right by the identity next to \(F'\), since the term with two \(n\)'s contributes zero. Using \(\bar A n=(I-p)n,\ n\bar B=n(I-u)\), we obtain
\begin{align}
 W&=\partial(\bar A F')\,n(H-u)+(H-p)n\,\partial(F'\bar B)\notag\\
  &=Z n(H-u)+(H-p)n Z^*.\label{cut:twosides}
\end{align}
For the last step the only contributing products are \(AD,CB\), respectively.

Let \(S\) project onto \(H\HH\cap\ker(n+p+u)\). Then \(SZ=Z\), since the first expression for \(Z\) gives \(pZ=nZ=0\) and the second gives \(uZ=0\). Multiplying \(W=Z+Z^*\) and \eqref{cut:twosides} on the left by \(S\) and on the right by \(H-S\), then using the adjoint of \eqref{cut:twosides} in place of \eqref{cut:twosides}, gives
\[
            Z(H-S)=Z n(H-u)=Z n(H-p).
\]
For each \(w=(H-S)Z^*\xi\) this means
\(w=(H-u)n w=(H-p)n w\). Equality of norms through products of orthogonal projections forces \(nw=w\) and \(uw=pw=0\), so \(w=0\) by \eqref{cut:nohidden}. Thus \(Z(H-S)=0\). Equation~\eqref{cut:twosides} gives \(W=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cut:disjoint}]
With the notation in this section, \(U Y V=0\). Indeed let \(U_*,V_*\) project onto \(\overline{\ran(UH)},\overline{\ran(VH)}\), respectively. By Lemma~\ref{cut:compressed}, \(U_* Y V_*=0\). For \(r\in U\HH\cap R\HH\), the identities \(E'r=\bar B r,\ F'r=\bar D r\) follow from \(Ar=Cr=0\) and the support of the corrections. Hence
\[
                    \|Vr\|^2=\langle E'r,F'r\rangle=0 .
\]
Likewise \(Us=0\) for \(s\in V\HH\cap R\HH\). These spaces are the orthogonal complements of the two closed ranges inside \(U\HH,V\HH\). It follows that \(UV=U_*V_*\). As \(J\) commutes with \(U,U_*\) and \(K\) with \(V,V_*\), we get
\[
             U Y V=JUV-UVK=U_* Y V_*=0 .
\]
At a mismatch giving both tables the value one, each expression has a unique edge of type \((i,i-1)\) at that cell. Choose these edges. Its row projection is under \(U\) and its column projection under \(V\), a contradiction.
\end{proof}

\subsection{All changes of ternary frame under the six-product condition}\label{cut:full}

Return to the names \(A=(A_a),B=(B_b)\). Take a third measurement \(C=(C_1,C_2,C_3)\). Write \(\W\) for the closure of the three measurements and the bounds under complements and sums of orthogonal pairs of projections. A state is a normalized additive map into \(\{0,1\}\). A weak expression is a derivation by these operations. Expanding it gives an old integral expression plus \(\sum_i h_i C_i\), \(h_i\in\mathbb Z\). At a cell \(ab\) and a label \(t\), evaluate this by the old table plus \(h_t\). The substitutions at the three measurements select \(a,b,t\). The value can a priori depend on the derivation.

\begin{corollary}\label{cut:first}
Suppose \(Y C_t=Y\). Choose an expression of minimal size among those failing to evaluate to a bit at some mismatch for the prescribed \(t\), if such expressions exist. Its last step is a sum of two orthogonal events whose expressions both give one at that mismatch. In each summand there is some \(i\) with \(h_i<h_t\).
\end{corollary}
\begin{proof}
Minimality is over \emph{all} mismatches for this same \(t\). Complementation preserves bits. For each summand replace the third measurement by the prescribed label to obtain the old expression \(X\). Its event \(E\) satisfies \(E-X=\sum_i(h_i-h_t)C_i\), so \((E-X)Y=0\). Both summands satisfy \eqref{cut:link} by minimality. If in either summand \(h_t\) were a minimum, we would have \(X\le E\), contradicting Theorem~\ref{cut:disjoint}.
\end{proof}

We now impose the six-product condition \eqref{sol:six} on the positive solutions of Section~\ref{sec:six}.

\begin{theorem}\label{cut:survive}
Assume \eqref{sol:six} and \(Y C_t=Y\). At each mismatch \(ab\) there is a state of the entire closure \(\W\) selecting \(a,b,t\). In particular if \(J\ne K\) then \(J,K\) are distinguished by a state.
\end{theorem}
\begin{proof}
Under \eqref{sol:six}, Lemma~\ref{sol:three} and its proof give the following full list of unordered pairs that can be added, in terms of the coefficient vector modulo common constants. Use \(O\) for the zero class, \(X_i\) for the \(i\)-th unit vector and \(Y_i\) for its negative. Every derivation has one of these types. The pairs are
\[
     O,O\qquad O,X_i\qquad O,Y_i\qquad
          X_i,X_j\ (i\ne j)\qquad X_i,Y_i .
\]
For a pair containing \(O\), that summand has \(h_t\) minimal. Of two distinct positive types at least one has index other than \(t\) and hence \(h_t\) minimal. In the last pair take \(X_i\) if \(i\ne t\) and \(Y_i\) if \(i=t\). Corollary~\ref{cut:first} excludes all failures at once.

For any two derivations of the same event, adding the first to the complement of the second is legal in either order of the two derivations. The bit property implies their evaluations are equal. Thus the evaluation descends to events and defines the asserted state, since all operations are respected on expressions. Finally \(J\ne K\) implies a mismatch by \(Y=\sum_{ab} A_aY B_b\).
\end{proof}

In particular under \eqref{sol:six}, every nonzero invisible difference of two old subset sums must act on at least two distinct outcomes of the third measurement.

\subsection{A failure with two negative corrections}\label{cut:negative}

In real dimension four take an orthonormal basis \(a,x,b,y\). Put \(\lambda=3/5,\ \mu=4/5\) and
\[
 d=\lambda a+\mu x,\quad r=-\mu a+\lambda x,\qquad
 c=\lambda b+\mu y,\quad s=-\mu b+\lambda y.
\]
Write \([z]\) for a line projection. Use the vectors
\[
               h=x+y,\quad g=r-s,\quad e=x-y,\quad f=r+s .
\]
Let \(J,K\) project onto \(\spn(a,g)\) and \(\spn(b,g)\). Their common one space is \([g]\HH\), their common zero space is \([h]\HH\). Take the joint sign partitions of \(([a],[c],J)\) and \(([b],[d],K)\) as the old measurements. These are defined since \(Ja=a,\ Jc=0,\ Kb=b,\ Kd=0\). Set
\[
 C_1=[h],\quad C_2=[g],\quad C_3=I-C_1-C_2,\qquad Y=J-K=YC_3 .
\]
The old projections \(X=I-[a]-[b]\), \(Z=I-[c]-[d]\) have bit tables on active cells. The events
\[
           E=X-C_1=[e],\qquad F=Z-C_2=[f]
\]
are legal differences of contained projections and are orthogonal. Their corrections kill \(Y\) but are both negative. The joint sign cells in the order \(101,010,001,000\) on each side, omitting zero groups, have two mismatches with both old bits one. Namely the row and column signs are \(001,000\) or \(000,001\), and in each case the trace of the product of the two corresponding line projections is \(576/7225\), by substitution. Thus \(X\le I,\ Z\le I\) do not suffice in Theorem~\ref{cut:disjoint}.

At either cell, selection of \(C_3\) would give \(E,F\) both one. Thus Theorem~\ref{cut:survive} cannot be extended to every triple merely by imposing \(Y C_t=Y\). In fact \(C_1\le I-J,\ C_2\le J\) force \(J D_1=0,\ J D_2=D_2\) for all positive solutions, by the orthogonality of the corresponding columns. Consequently \(D_1 D_3 D_2=0\) for every solution since \(D_3=I-D_1-D_2\). The prescribed selection fails although the states separate points. Exact enumeration gives 74 events and 16 states with distinct event signatures. For the enumeration, start with the three sets of outcomes and the bounds. Repeatedly insert complements and sums of orthogonal pairs until no new matrix appears. For each choice of one outcome per measurement, propagate values through all operations and discard inconsistent choices. Every event has a derivation, so each surviving choice gives just one state.

\subsection{Scope of the selection argument}
Theorem~\ref{sol:main} reduces point separation under \eqref{sol:six} to distinction of unequal old subset sums. Theorem~\ref{cut:survive} supplies this distinction if \(Y=YC_t\) for one label. The first remaining case under \eqref{sol:six} has \(YC_i\ne0\) for at least two labels. In the absence of \eqref{sol:six} we have neither the general reduction nor the prescribed selection. The example in Subsection~\ref{cut:negative} shows why that particular selection cannot be required without further hypotheses. It leaves open whether some state distinguishes each unequal pair.

The exact checks on the example and on the identities of the proof are supplied as \texttt{check\_negative.py} and \texttt{check\_path.py}. In the latter check the two nested controls include an eleven-dimensional instance in which \(UV\ne0\) for one level pair while \(UYV=0\). The argument above is independent of these sample calculations.

\section{At most two nonscalar-bit outcomes in finite dimension}\label{v17-scalar-contact}

We return to finite-dimensional Hilbert spaces. The following result from \cite[Theorem~43.1]{prev} allows more outcomes than Theorem~\ref{thm:binary}, provided all but at most two are scalar-bit. This proof uses the trace. It requires neither membership of the scalar-bit outcomes in the old weak closure nor order reflection in the general case.

Fix a nonzero finite-dimensional real or complex Hilbert space, finite PVMs $(A_i)_i,(B_j)_j$, and a finite third PVM $(C_k)_k$. Write $U_{ij}=A_iB_j$ and let $\mathcal J=\{(i,j):U_{ij}\ne0\}$, with weights $w_{ij}=\tr(U_{ij}^*U_{ij})>0$. A projection $S$ is called \emph{scalar-bit} relative to $A,B$ if
\[
 A_iSB_j=b_S(i,j)U_{ij},\qquad b_S(i,j)\in\{0,1\}\quad((i,j)\in\mathcal J),
\]
and its mixed blocks at inactive cells are zero. The requirement concerns the actual mixed blocks. Extend the bit tables and weights by zero off $\mathcal J$.

\begin{theorem}[At most two exceptions]\label{v17-main}
If at most two outcomes of $C$ are not scalar-bit, the physical weak closure $W$ of $A,B,C$ admits an injective normalized weak morphism into a finite Boolean algebra. More strongly, if a real linear combination of the labelled seed projections has zero affine evaluation under every normalized two-valued state of $W$, then that combination is the zero operator. In particular, for a third ternary measurement, a single scalar-bit outcome suffices, regardless of its rank or membership in the old weak closure.
\end{theorem}

\subsection{The expanded old base}
Let $(S_a)_a$ be the scalar-bit outcomes of $C$, $R_0=\sum_a S_a$, with $R_0=0$ for an empty collection. Distinct $S_a,S_b$ have disjoint bit tables because
\[
 0=\tr(S_aS_b)=\sum_{c\in\mathcal J}w_c b_a(c)b_b(c).
\]
Thus $R_0$ and $I-R_0$ are scalar-bit projections. Set
\[
 \Lambda_* =\operatorname{span}_{\mathbb Z}\{A_i,B_j,S_a\},
 \qquad V_* =\operatorname{span}_{\mathbb R}\{A_i,B_j,S_a\}.
\]
Every $X\in V_*$ has a real scalar mixed-block table $x$, unique on active cells, and the map $X\mapsto x$ is injective by summing the mixed blocks. Members of $\Lambda_*$ have integral tables. For $X,Y,Z\in V_*$,
\begin{equation}\label{v17-moments}
 \operatorname{Re}\tr(XY)=\sum_c w_cxy,\qquad
 \operatorname{Re}\tr(XYZ)=\sum_c w_cxyz .
\end{equation}
The pair identity follows from Hilbert--Schmidt orthogonality of distinct mixed blocks. For the cubic identity, expand in the three generating families. A word with a repeated family can be cyclically rotated and reduced by its orthogonal idempotents. The same reduction holds on tables. In a word containing one member of every family, real trace is invariant under the six permutations by cyclicity and adjoint reversal, and $\tr(A_iS_aB_j)=b_a(i,j)\tr(A_iB_j)=w_{ij}b_a(i,j)$. This proves the identity, including inactive cells.

Let $\mathcal Q_*$ be the actual projections in $\Lambda_*$. This is weakly closed, contains all old seeds and the $S_a$, and every member has a bit table because $\tr(q^2-q)=\sum_cw_cq(c)(q(c)-1)=0$ is a sum of nonnegative summands for integral tables. Hence $\mathcal Q_*$ is finite and cell evaluations separate it. No converse from an arbitrary bit table to an actual projection is needed. If fewer than two nonscalar outcomes remain, the complement $I-R_0$ shows that every third outcome already belongs to $\mathcal Q_*$. In the other case select one nonscalar outcome $P$. The other is $I-R_0-P$. Write $W_*$ for the weak closure of $\mathcal Q_*$ and $P,I-P$. Then $W\subseteq W_*$, every event of $W_*$ is in $\Lambda_*+\mathbb ZP$, and $P\perp R_0$. If $P\in\Lambda_*$, cell states already suffice. Otherwise we prove the state assertion on $W_*$ and restrict its states to $W$.

\subsection{Old contact assignments}
\label{v17-contact-orbit}
For any projection $P$ (not necessarily orthogonal to $R_0$ in this subsection), let $\mathcal O$ be its orbit under reversible weak moves $E\mapsto E+q$ for $E\perp q$ and $E\mapsto E-q$ for $q\le E$, with $q\in\mathcal Q_*$. Every orbit member is $E=P+X_E$ for $X_E\in\Lambda_*$. The orbit is finite, since each $X_E$ is a difference of projections, so its norm is bounded. Since
$\lvert x_E(c)\rvert\,\lVert U_c\rVert=\lVert A_iX_EB_j\rVert\le\lVert X_E\rVert$,
its integral table has finitely many possibilities.

Order all contact occurrences by first listing the edges of a rooted spanning tree in parent-before-child order and then the remaining allowed directed contacts. Discard $q=0$. At an occurrence with source $E$, write $Eq=\beta q$ for $\beta\in\{0,1\}$ and $Y_q=\beta I-X_E$. The offset $X_E$ is a signed sum of older occurrence labels along the tree path, and
\[
 Pq=Y_qq,\qquad
 \tr(qY_q^2)=\lVert Y_qq\rVert_{\HS}^2
 =\lVert Pq\rVert_{\HS}^2=\tr(qP)=\tr(qY_q).
\]
By \eqref{v17-moments} and integrality, $y_q$ is a bit on the true support $D_q$ of $q$. For two occurrences labelled $q,r$, compute $\operatorname{Re}\tr(qPr)$ in two ways using $qP=qY_q$ and $Pr=Y_rr$. This gives
\[
 \sum_{D_q\cap D_r}w_c(y_q(c)-y_r(c))=0.
\]
Proceed by induction on the new occurrence $r$. Compare older occurrences $q$ in chronological order. On the overlap cells belonging to still older occurrence supports, equality is already known by the previous comparisons with $r$ and the induction hypothesis. On the remaining overlap cells the offset path of $q$ has zero table, so $y_q=\beta$ is a fixed bit. All remaining differences have one sign. Strict positivity of the weights forces equality cellwise. In this way all contact values agree on overlaps. Write $D=\bigcup_qD_q$ and let $b:D\to\{0,1\}$ be the common function. Every orbit offset is supported in $D$, and $b+x_E$ is a bit on $D$ for every $E\in\mathcal O$.

The contact computation applies to any actual projection $H=nP+R$ with $n\in\mathbb Z$ and $R\in\Lambda_*$, giving
$Hq=(nY_q+R)q$. Comparing $\tr(qH)$ with $\lVert Hq\rVert_{\HS}^2$ using \eqref{v17-moments} gives that $n b+r$ is a bit on $D$, where $r$ is the old table of $R$. This conclusion also holds for $R\in V_*$ with integral old table.

\subsection{High coefficients force scalarity}
\begin{lemma}[Cubic contact scalarization]\label{v17-high}
Suppose $H=nP+R$ is an actual projection, $n\in\mathbb Z\setminus\{0,1\}$, and $R$ is a real combination of the contact occurrence labels for $P$ with integral old table. Then $P$ itself is scalar-bit. Moreover the cell tables of all actual projections of $\Lambda_*+\mathbb ZP$ are bits and determine their order.
\end{lemma}
\begin{proof}
Extend $b$ by zero outside $D$. Since $r$ is supported in $D$, the preceding bit condition gives on all active cells
\begin{equation}\label{v17-poly}
 r(r-1)+2nbr+n(n-1)b=0.
\end{equation}
For a real table $f$ put $M(f)=\sum_cf(c)U_c$ and $J(f)=(M(f)+M(f)^*)/2$. Every $X\in V_*$ satisfies $X=J(x)$ by the mixed-block formula. The following operator identity is valid for $X,Y\in V_*$
\begin{equation}\label{v17-jordan}
 (XY+YX)/2=J(xy).
\end{equation}
Indeed expand bilinearly in the three generating families. Products within one family use the orthogonal idempotents and disjoint tables. For $A_i,B_j$ use the definition of $J$ on a single cell. For $A_i,S_a$, sum the mixed-block formula over $j$ to obtain $A_iS_a=\sum_j b_a(i,j)U_{ij}$, then symmetrize. For $B_j,S_a$ sum over $i$ and symmetrize $S_a B_j$. These exhaust the cases. No closure of $V_*$ under ordinary products is asserted.

From the contact action $Pq=Y_qq$ and \eqref{v17-jordan},
\[
 PR+RP=2J(br),\qquad R^2-R=J(r^2-r).
\]
Here the first identity follows by writing $R=\sum_a\alpha_aq_a$ and using $y_{q_a}=b$ on the support of $q_a$. Thus the projection identity $H^2-H=0$ gives
\[
 n(n-1)P=J(r-r^2-2nbr)=n(n-1)J(b),
\]
by \eqref{v17-poly}. In particular $P=J(b)$. Mixed-block orthogonality gives $\lVert M(b)\rVert_{\HS}^2=\sum_c w_cb(c)$. Also $\tr P=\tr J(b)=\sum_c w_cb(c)=\lVert P\rVert_{\HS}^2$. The Hermitian and skew-Hermitian parts of $M(b)$ are orthogonal for the real Hilbert--Schmidt inner product, so the skew-Hermitian part is zero. Hence $P=M(b)$, which is exactly the scalar-bit condition, including inactive blocks.

Consequently any $X+mP$ has mixed-block table $x+mb$ and its operator value is determined by that table. An actual projection with integral table has a bit table by the trace-of-idempotence argument above. For projections $E,F$ with bit tables $e,f$, $\tr(E(I-F))=\sum_cw_ce(c)(1-f(c))$. Its vanishing is equivalent to $(I-F)E=0$. Thus pointwise inclusion determines physical order.
\end{proof}

\begin{corollary}\label{v17-like-sign}
Two orthogonal members of $\mathcal O$, or two orthogonal members of $I-\mathcal O$, force $P$ to be scalar-bit.
\end{corollary}
\begin{proof}
For members $P+X_E$ and $P+X_F$, their orthogonal sum has the form $2P+X_E+X_F$, where both offsets are contact combinations. Apply Lemma~\ref{v17-high}. For the complementary orbit apply that lemma with $I-P$ in place of $P$. Its old moves are precisely the complements of the original moves, in reverse signs. Scalarity of $I-P$ implies scalarity of $P$.
\end{proof}

\subsection{Low-coefficient closure and localization}
Assume $P\notin\Lambda_*$ and neither $\mathcal O$ nor $I-\mathcal O$ contains two orthogonal members. The three families $\mathcal Q_*,\mathcal O,I-\mathcal O$ are disjoint because an old member would give $P\in\Lambda_*$, and $E=I-F$ with $E,F\in\mathcal O$ would make them orthogonal. (A projection equal to its own complement is impossible on a nonzero Hilbert space.) Their union is exactly $W_*$ because old-old sums remain old, old-orbit sums are allowed moves, old-complement sums are complements of subtraction moves, opposite-sign orthogonal sums have zero $P$ coefficient and are old, and like-sign sums are absent. Complements preserve the families.

For each active cell $c$, choose $\varepsilon=b(c)$ if $c\in D$, or either of the two bits if $c\notin D$. Evaluate an old event by its table, evaluate $P+X_E$ by $\varepsilon+x_E(c)$, and its complement by one minus that value. The contact construction and the offset support property give bits. Additivity on the indicated four legal sum types follows from addition or subtraction of offsets and cancellation of the $P$ coefficient for opposite signs. These assignments are normalized two-valued states of $W_*$. Thus there is at least one state at every cell and two at every free cell.

Suppose a real seed combination $X+nP$, with $X\in V_*,n\in\mathbb R$, has zero evaluation at every constructed state. If there is a free cell, the two choices force $n=0$. Then cell evaluations give $x=0$ at all cells, so $X=0$. This also treats $n=0$ when $D=\mathcal J$. It remains to handle $D=\mathcal J$ and $n\ne0$. Put $Y=-X/n\in V_*$. Its table is $b$ at every active cell. For each contact $q$ we have
\[
 \lVert(P-Y)q\rVert_{\HS}^2=\lVert(Y_q-Y)q\rVert_{\HS}^2
 =\sum_c w_c q(c)(y_q(c)-b(c))^2=0.
\]
Thus $P-Y$ kills all contacts and has range in $\ker T$, where $T$ is the sum of a finite contact list covering $D$. This uses selfadjointness of $P-Y$.

We now use the special relation $P\perp R_0$. If $R_0\ne0$ it is an initial contact with value zero, hence $b$ vanishes on its support (the empty case is automatic). By \eqref{v17-moments},
\[
 \lVert YR_0\rVert_{\HS}^2=\tr(R_0Y^2)=\sum_c w_c b_{R_0}(c)b(c)^2=0.
\]
Since $PR_0=0$, the range of $P-Y$ lies in $\ker T\cap\operatorname{ran}(I-R_0)$.

For completeness, the following localized positivity applies to the original integral span of $A,B$. Let $M$ be any scalar-bit projection, $X_0=\sum_i d_iA_i+\sum_j z_jB_j$ with integer $d_i,z_j$, and assume $d_i+z_j\ge0$ on the true cells of $M$. By shifting the two coefficient lists oppositely, take all $d_i\ge0$. For positive integers $m$ put $L_m=\sum_{d_i\ge m}A_i$, $K_m=\sum_{-z_j\ge m}B_j$. Then
\[
 X_0=\sum_{m\ge1}(L_m-K_m)+\sum_{z_j>0}z_jB_j.
\]
All sums are finite. Each forbidden cell with $d_i<m$ and $-z_j\ge m$ has zero mixed block of $M$ by the nonnegative-table assumption, so $(I-L_m)MK_m=0$. Taking adjoints shows, for $v=Mv$, that $K_mv=K_mML_mv$. Hence $\lVert K_mv\rVert\le\lVert L_mv\rVert$ and
$\langle v,(L_m-K_m)v\rangle\ge0$. Summing yields $MX_0M\ge0$.

Apply this to $M=I-R_0$. Write $T-I=X_0+\sum_a n_aS_a$ with $X_0$ in the original integral span. Since the contact list covers every active cell, the table of $T$ is at least one there. On the true cells of $I-R_0$, all $b_{S_a}=0$, so the old table of $X_0$ is nonnegative. Localized positivity gives $(I-R_0)X_0(I-R_0)\ge0$. For $v\in\ker T\cap\operatorname{ran}(I-R_0)$ the scalar outcomes annihilate $v$, and
\[
 0\le\langle v,X_0v\rangle=\langle v,(T-I)v\rangle=-\lVert v\rVert^2.
\]
Thus $v=0$, so $P-Y=0$ and $X+nP=0$.

\paragraph{Completion of Theorem~\ref{v17-main}.}
When a like-sign pair exists, Corollary~\ref{v17-like-sign} and the concluding argument of Lemma~\ref{v17-high} give cell states and linear separation, with order determination. When there is no such pair, the low-coefficient construction provides linear separation for all real combinations of old seeds and $P$. Every other third outcome is either $S_a$ or $I-R_0-P$, and states respect this last relation by orthogonal additivity. Restrict the states of $W_*$ to $W$. If two events of $W$ agree on all its states, write their difference as a real seed combination (indeed an integral one). It vanishes physically by the established assertion. Taking the incidence sets of the finitely many constructed states gives the required weak Boolean injection. In the low-coefficient case no general order reflection is claimed.

\paragraph{Remaining ternary obstruction.}
For three nonscalar-bit outcomes $C_i$, the single-colour orbits of $C_i$ over the original old closure and their complementary orbits contain no like-sign orthogonal pair, by Corollary~\ref{v17-like-sign}. Otherwise one outcome is scalar-bit and Theorem~\ref{v17-main} applies. The one-colour calculation alone leaves mixed sums undecided. For instance a positive member $C_i+X$ and an opposite-colour complement $I-C_j-Y$ may be orthogonal. Their offsets use contacts of different colours, and the calculation of Lemma~\ref{v17-high} does not combine them. We record what can be achieved by changing the generating measurements.

\section{Changing a ternary frame in a two-dimensional quotient}\label{v17-rank2}
We recall the change of frame from \cite[Theorem~44.1]{prev}. Consider an arbitrary finite-dimensional real or complex model with old finite PVMs $A,B$ and a third ternary PVM $C=(C_1,C_2,C_3)$. Let $V_0=\operatorname{span}_{\mathbb R}\{A_i,B_j\}$. Assume the images $u_i$ of $C_i$ in the real seed span modulo $V_0$ span dimension two. Since $\sum_i u_i=0$, any two $u_i$ are independent and their integral span is a rank-two lattice $\Gamma$. Each weak event has a unique degree in this quotient lattice, by its genuine integral expression. Here the quotient is taken on actual operators.

A \emph{generating ternary frame} $D=(D_1,D_2,D_3)$ consists of three pairwise orthogonal projections in the weak closure $W$ whose sum is $I$ and which, together with $A,B$, generate $W$. Such frames exist, and their collection is finite by Corollary~\ref{ac-pvms}. Their images again generate $\Gamma$ integrally because each $D_j$ has an integral expression in the original seeds, while each $C_i$ has an integral expression in $A,B,D$. Thus any two degrees of any generating frame are a lattice basis, and all three are nonzero.

For each $D_i$ let $\mathcal O_i$ be its orbit under reversible additions of orthogonal old projections and subtractions of contained old projections, using the old two-measurement weak closure. This preserves its degree. If any outcome of any generating frame is scalar-bit, Theorem~\ref{v17-main} already gives point separation of $W$. The residual case has all outcomes of all generating frames nonscalar-bit.

\begin{theorem}[Reversible frame mutation and an isolated colour]\label{v17-isolated}
If $E\in\mathcal O_i$, $F\in\mathcal O_j$ with $i\ne j$ and $E\le F$, then
\[
 (E,F-E,I-F)
\]
is another generating ternary frame. If $a,b$ are the respective old frame degrees of $D_i,D_j$, the new degrees are $a,b-a,-b$, replacing $a,b,-a-b$ by a unimodular change. Fix any positive definite real inner product on the quotient plane. A generating frame maximizing the sum of squared degree norms exists. At such a frame all cross-colour inclusions between positive orbit members are confined to at most one unordered pair of colours. In particular one colour has no such inclusions in either direction with the other two.
\end{theorem}
\begin{proof}
Since $E\le F$, $F-E$ belongs to $W$ as the complement of $E+(I-F)$. The three displayed projections form an actual orthogonal partition. From them recover $F=E+(F-E)$. Reverse the old moves from $D_i$ to $E$ and from $D_j$ to $F$ to recover $D_i,D_j$. Recover $D_k$ as the complement of their orthogonal sum. Thus the new frame generates exactly $W$. Its degrees follow by addition, and replacement of $b$ by $b-a$ is unimodular. In fact the mutation can be reversed on generating frames, up to permutation because $D_i$ lies in the old orbit of $E$, and $I-D_j$ in the old orbit of $I-F$, with $D_i\le I-D_j$ by original orthogonality. Applying the same construction returns $(D_i,I-D_i-D_j,D_j)$.

For a generating frame of degrees $a,b,-a-b$, let $\Phi$ be the sum of their squared norms. It has a maximum because $W$ is finite. A cross-colour inclusion at a maximizing frame would produce a new frame whose change in $\Phi$ is
\[
 \lVert b-a\rVert^2-\lVert a+b\rVert^2=-4\langle a,b\rangle.
\]
Maximality therefore requires the respective dot product to be nonnegative. Write $v_i=\deg D_i$ at the maximizing frame. Of the three nonzero vectors $v_1,v_2,v_3$ summing to zero, at most one unordered pair can have nonnegative dot product. Indeed, if two such pairs share $v_i$, their dot products sum to $\langle v_i,v_j+v_k\rangle=-\lVert v_i\rVert^2<0$. Thus all cross-colour inclusions between positive orbit members are confined to a single unordered pair, or none occur. This proves the assertion.
\end{proof}

The conclusion controls inclusions between members of these orbits. In the residual nonscalar case the single-colour prohibitions of Corollary~\ref{v17-like-sign} persist at the new frame. It remains to control mixed-colour events not covered by the positive orbits, and to glue compatible state evaluations across changes of frame. The rank-one and rank-zero quotient cases are not covered by Theorem~\ref{v17-isolated}. Theorem~\ref{dep:thm:main} already treats quotient dimension zero. The general ternary point-separation question remains open here.

\section{The limits of nonnegative Gram conditions}\label{v17-acute}
The physical character of the hypotheses matters. An acute vector model can satisfy the weak sum rules and have no two-valued states. We reproduce the example of \cite[Theorem~45.1]{prev} with its incidence structure identified.

The 27 points and 45 lines below form the classical generalized quadrangle \(\mathrm{GQ}(2,4)\). In the description of \cite[arXiv v2, Sec.~2.2, Fig.~1, p.~5, and Sec.~3.1, p.~7 after (21)]{LSVP}, the labels \(a_i,b_i,c_{ij}\) correspond to \(i,i',\{i,j\}\). A set meeting each line in exactly one point is an ovoid. The nonexistence of an ovoid here is known. The proof includes the elementary calculation for these labels, identifies three generating triples and rules out projection realizations in all dimensions.

\begin{theorem}[Acute vector obstruction]\label{v17-acute-main}
There is a finite real Euclidean vector family with distinguished order unit $u$, closed under $x\mapsto u-x$ and sums of orthogonal members, generated by three orthogonal triples summing to $u$. It has 56 events, satisfies $\langle x,x\rangle=\langle x,u\rangle$ and $\langle x,y\rangle\ge0$ for all events, and admits no normalized two-valued additive state. Its 45 orthogonal triples of nonzero minimal events admit no projection realization on a nonzero real or complex Hilbert space, even without injectivity.
\end{theorem}
\begin{proof}
In the coordinate-sum-zero hyperplane of $\mathbb R^8$ use the following coordinates. Write $e_0,e_1,f_1,\ldots,f_6$ for the ambient coordinate vectors and put
\[
 v=e_0+e_1-\tfrac14\mathbf 1,\qquad u=2v .
\]
Take all vectors $v\pm(e_i+e_j-\tfrac14\mathbf 1)$, where in this expression $i,j$ range over unordered pairs of distinct ambient coordinate labels (including the six $f$ labels). There are 56 distinct vectors, including $0,u$ and 27 vectors of squared norm two
\[
 a_i=e_1-f_i,\quad b_i=e_0-f_i,\quad
 c_{ij}=e_0+e_1+f_i+f_j-\tfrac12\mathbf1
 \quad(1\le i<j\le6).
\]
Here $a_i,b_i$ are indexed by $1\le i\le6$. The other 27 proper vectors, of squared norm four, are their complements. This follows by taking the dot product with $v$ of the signed pair vectors. Every event lies on the sphere centered at $v$ of radius $\lVert v\rVert$, giving $\langle x,x\rangle=\langle x,u\rangle$ and $\lVert u\rVert^2=6$.

Among distinct minimal events, products are zero or one. For example, $a_i\cdot a_j=b_i\cdot b_j=1$ for $i\ne j$, $a_i\cdot b_j=\delta_{ij}$, the product of $a_i$ or $b_i$ with $c_{st}$ is zero exactly if $i\in\{s,t\}$ and otherwise one, and $c_{ij}\cdot c_{st}=|\{i,j\}\cap\{s,t\}|$. On the diagonal the product is two. Products between minimal events and complements are two minus the corresponding minimal-event product. Between complements they are $6-2-2$ plus that product. All products are therefore nonnegative.

The 45 orthogonal triples of minimal events summing to $u$ are the 30 oriented triples $(a_i,b_j,c_{ij})$ for $i\ne j$ (using $c_{ji}=c_{ij}$), and the 15 triples $(c_{ij},c_{st},c_{pq})$ from partitions of the six indices into unordered pairs. The product table shows these exhaust all orthogonal pairs of distinct minimal events. A minimal event and a complement are orthogonal exactly when complementary. Two complements are never orthogonal. Hence all actual vector orthogonal sums are present.

Start with the three triples $(a_1,b_2,c_{12})$, $(a_2,b_3,c_{23})$, $(a_4,b_5,c_{45})$. The following two rounds, where an entry $z:(x,y)$ denotes $z=u-x-y$ for a known orthogonal pair, generate the remaining minimal events.
\[
\begin{array}{lll}
c_{13}:(a_1,b_3)&c_{15}:(a_1,b_5)&c_{25}:(a_2,b_5)\\
b_1:(a_2,c_{12})&c_{24}:(a_4,b_2)&c_{34}:(a_4,b_3)\\
a_3:(b_2,c_{23})&c_{36}:(c_{12},c_{45})&c_{16}:(c_{23},c_{45})\\[3pt]
b_6:(a_1,c_{16})&b_4:(a_2,c_{24})&c_{35}:(a_3,b_5)\\
c_{14}:(a_4,b_1)&a_5:(b_1,c_{15})&a_6:(b_1,c_{16})\\
c_{56}:(c_{12},c_{34})&c_{46}:(c_{13},c_{25})&c_{26}:(c_{13},c_{45})
\end{array}
\]
Each source belongs to the seeds or an earlier round, and the $9+9+9$ minimal events are distinct. Their complements and the bounds exhaust the family.

For a normalized two-valued state $s$, comparing the two orientations of each triple gives $s(a_i)-s(b_i)=\delta\in\{-1,0,1\}$, independently of $i$. If $\delta=1$ or $-1$, all $c_{ij}$ have value zero, contradicting a matching triple. Thus $s(a_i)=s(b_i)$ for each $i$. Orthogonality of $a_i,b_j$ for $i\ne j$ implies at most one $s(a_i)=1$. But summing the three oriented triple equations over a perfect matching and using its $c$-triple gives $\sum_i s(a_i)=2$. This is impossible.

Finally suppose actual projections $A_i,B_i,C_{ij}$ satisfy the 45 displayed triple sums to $I$. Comparing orientations gives a fixed selfadjoint $D=A_i-B_i$ independent of $i$. For $i\ne j$, $A_iB_j=B_iA_j=0$, so $A_iA_j=A_iD=DA_j$. Using a third distinct index shows all $A_iD$ and all $DA_i$ agree with a common operator. Hence $D$ commutes with every $A_i,B_i$. Since it is a difference of commuting projections its spectrum lies in $\{-1,0,1\}$. A matching yields
\[
 \sum_{i=1}^6 A_i-3D=2I.
\]
On the $D=1$ spectral sector all $A_i=I$ and $B_i=0$. On $D=-1$ all $A_i=0$. In either case the displayed equation would be $3I=2I$ on that sector, so both sectors are zero. Thus $D=0$ and $A_i=B_i$, and the $A_i$ are pairwise orthogonal, so their sum is a projection, contradicting $\sum_iA_i=2I$ unless $I=0$. The argument works in arbitrary Hilbert dimension and does not require faithfulness.
\end{proof}
There is also a prior route to the finite-dimensional projection obstruction. The collinearity graph has degree \(10\) and respectively \(1,5\) common neighbours for adjacent and nonadjacent vertices, by the displayed triples. Its adjacency matrix \(M\) satisfies \(M^2=5I-4M+5J\), with \(J\) the all-ones matrix. Its eigenvalues \(10,1,-5\) have multiplicities \(1,20,6\) by regularity and the trace. Corollary~3.5 of \cite{WEA} bounds the projective packing value by \(6\). A \(d\)-dimensional projection model would have value \(9\), since every point occurs on five lines and their equations give \(5\sum_v P_v=45I\). Real models may be complexified. The direct argument above also covers infinite dimension.

Thus the nonnegative Gram conditions alone allow an obstruction that cannot occur as this system of actual projections. The model leaves the general three-measurement point question open.

\section{What remains open for projections}\label{sec:scope}
For arbitrary finite \(A,B\) and ternary \(C\), point separation asks whether for every pair \(E\ne F\) in \(\W(A,B,C)\) there is a normalized two-valued state assigning different bits to them. If the Hilbert space is finite-dimensional, the first case outside Theorem~\ref{v17-main} has three nonscalar-bit outcomes. Even then one must also exclude the solved families, such as Theorem~\ref{dep:thm:main}. The conditional implication of Theorem~\ref{cut:survive} concerns a specified difference of subset sums. It does not remove either of its two hypotheses. The failure of order determination in Theorem~\ref{threequtrit} cannot be substituted for a failure of point separation.

Corollary~\ref{ac-pvms} ensures finiteness for the ternary profile in finite dimension. Theorem~\ref{v16-firstfailure-main} bounds a history witnessing failure even in infinite dimension. To deduce the full assertion from a positive finite-dimensional theorem by this route, one would also need to transfer such a history, with the relations used to exclude states and the distinction it witnesses, to finite dimension. This transfer is unproved. A Gram matrix satisfying necessary positivity conditions alone does not realize the required projections. These questions do not enter either direction of Theorem~\ref{th:main}.

\paragraph{Version and evidence.}
The earlier edition \cite{prev} appeared as version~0.17 in the series
\href{https://doi.org/10.5281/zenodo.25551684}{10.5281/zenodo.25551684}.
Its version DOI is
\href{https://doi.org/10.5281/zenodo.25586223}{10.5281/zenodo.25586223}.
The previous \href{https://joaquim-reizi.github.io/scholar-preprints-pilot/papers/zenodo-25551684/}{author's archive entry} and \href{https://hexagonmath.org/2612.06951v2}{Hexagon version 2} identify the same edition. Those identifiers describe the series or the previous deposit. The present revision uses the manuscript version number 1.0.

The source archive contains the English \LaTeX{} manuscript. The reproducibility archive contains the six Lean files described in Section~\ref{sec:formal}, finite calculations for the group reduction, examples with exact projection matrices and the enumeration programs for Part~\ref{part:greechie}. The executable verification of the reference graph in Part~\ref{part:decisions} is part of the computer-assisted proof. The projection examples check specific instances. The arguments for arbitrary Hilbert dimension are mathematical proofs.

\paragraph{Preparation and status.}
AI assistance was used in developing and checking arguments, writing and testing code, and preparing this revision. The comparison with earlier results identifies the use of those results throughout the text. Historical priority remains unconfirmed. Internal proof checks and the formal results stated in Section~\ref{sec:formal} do not establish external peer review.

\division{Finiteness and finite histories}{Finiteness and finite histories}\label{part:finite}
The next three sections reproduce the finite-dimensional finiteness proof and the two bounds of \cite[Sections~32--34]{prev}. The hypothesis of the transfer statement in Section~\ref{v16-uniform} is spelled out to include distinct initial values. The arithmetic proof, the uniform bound and the bound on histories answer different questions. None is a bound on the dimension needed to realize a prescribed history.

\section{Finiteness at additive corank at most two}\label{ac-section}

The controlling parameter is the difference between the rational and real dimensions of the span of the seeds together with the identity.

\begin{theorem}[Additive-corank finiteness]\label{ac-main}
Let $\mathcal T$ be a finite family of orthogonal projections on a
finite-dimensional real or complex Hilbert space.  Put
\[
 \Lambda=\operatorname{span}_{\mathbb Z}(\mathcal T\cup\{I\}),\qquad
 k=\dim_{\mathbb Q}\operatorname{span}_{\mathbb Q}\Lambda
       -\dim_{\mathbb R}\operatorname{span}_{\mathbb R}\Lambda.
\]
If $k\leq 2$, the physical weak closure of $\mathcal T$ under
orthocomplementation and sums of orthogonal projections is finite.
\end{theorem}

\begin{corollary}\label{ac-pvms}
Two arbitrary finite projective measurements and a third projective
measurement with at most three outcomes have finite physical weak
closure in every finite real or complex Hilbert dimension.
The same holds for two arbitrary finite projective measurements
followed by two binary ones.
\end{corollary}
\begin{proof}
For the first two measurements $(A_i)$ and $(B_j)$, kernel relations
\[
 \sum_i x_i A_i+\sum_j y_j B_j=0
\]
are exactly the rationally defined relations $x_i+y_j=0$ on the
occupied cells $A_iB_j\ne0$, by multiplication on the left and right
and summation of the resulting blocks.  Thus the old additive
corank is zero, even when there are zero cells or repeated outcomes.
Adjoining a three-outcome partition of $I$ adds at most two to the
rational dimension, and cannot reduce the real dimension.  Two
binary partitions likewise add at most two.  Apply
Theorem~\ref{ac-main}.
\end{proof}

\paragraph{Relation to earlier finiteness questions.}
Smith~\cite[Theorem~2.1]{ac-smith} proves finiteness in dimension
three for algebraic partial Boolean algebras generated by finitely
many algebraic subspaces, using lattice operations on compatible
pairs.  He also discusses infinite examples in higher dimensions
and the question of nonalgebraic input in dimension three.
Theorem~\ref{ac-main} permits nonalgebraic input in every finite
dimension under a different, additive-rank hypothesis and with
the physical partial operations used in the present paper.  It does
not establish finiteness under all joins of compatible pairs in
higher dimensions, or the unrestricted three-dimensional
conjecture considered there.  The proof uses the classical Subspace Theorem of Schmidt~\cite{ac-schmidt}, in the form of \cite[Sec.~2, p.~4, Eq.~(2.1) and the following paragraph]{Evertse}.

\subsection{Formal coordinates and finite anchors}\label{ac-coordinates}

We may regard real matrices as complex matrices. The operations and
equality of the original projections are unchanged.  The
zero-dimensional case is trivial.  Put $n=\dim_{\mathbb Q}
\operatorname{span}_{\mathbb Q}\Lambda$.  Choose a real-linearly
independent basis $(O_j)_{j=1}^r$ of the real span of $\Lambda$ from its
rational span, beginning with $I$.  Extend it to a rational basis
\[
 (B_1,\ldots,B_n)=(O_1,\ldots,O_r,C_1,\ldots,C_k)
\]
of the rational span.  Its members are Hermitian, though they need
not be projection seeds.  Define
\[
 f(x)=\sum_i x_i B_i,\qquad K=\ker_{\mathbb R}f,\qquad
 e\in\mathbb Q^n,\qquad f(e)=I .
\]
Here $e$ denotes the unique rational coordinate vector of $I$.
The complex-linear extension $f_{\mathbb C}$ has kernel $K_{\mathbb
 C}$ because the real vector space of Hermitian matrices has zero intersection with its
multiple by $i$.  In particular $K_{\mathbb C}$ contains no
nonzero rational vector.  All generated events have coordinates in
a common lattice $D^{-1}\mathbb Z^n$ for some positive integer $D$,
because their operations are addition and $m\mapsto e-m$.  Coordinates
in this rational lattice are unique.  Physical projection matrices
are bounded, so all such $m$ have bounded distance from $K$.
When $k=2$ write
\begin{equation}\label{ac-graph}
 C_a=\sum_j\lambda_{ja}O_j,\qquad
 v_a=(-\lambda_{1a},\ldots,-\lambda_{ra};e_a),\quad a=1,2 ,
\end{equation}
where $e_a$ is a coordinate vector in the last two positions.
The last two coordinates $h=(h_1,h_2)$ of $m$ are its \emph{heights}.
Thus $K=\operatorname{span}_{\mathbb R}(v_1,v_2)$,
$m=\sum_a h_av_a+O(1)$, and the heights of the members of a partition
of $I$ sum to zero.

For an automorphism $\sigma$ of $\mathbb C$ fixing $\mathbb Q$ put
\[
 g_\sigma(x)=\sum_i x_i\,\sigma(B_i).
\]
Coefficients of $x$ are held fixed in this linear map.  On rational
coordinates it is entrywise application of $\sigma$ to $f(x)$.
It preserves idempotence and both zero products of orthogonal
pairs of represented projections.  We never assume positivity or
continuity after applying $\sigma$.

We will use two elementary facts about these coordinates.  A
complex subspace invariant under every automorphism of $\mathbb C$
over $\mathbb Q$ is defined over $\mathbb Q$, since its unique
reduced-row-echelon basis is invariant, and the fixed field of
these automorphisms is $\mathbb Q$.  The fixed-field assertion
follows by moving an algebraic nonrational element to a different
conjugate or moving a transcendental element in a transcendence
basis, and extending the resulting field isomorphism.  It follows
that, for every nonzero $v\in K$, some $g_\sigma(v)$ is nonzero.
Otherwise the span of all conjugates of $v$ would be a nonzero
rational subspace of $K_{\mathbb C}$.  Also, if
$\gamma_1,\ldots,\gamma_b$ are finitely many rationally independent
complex numbers, the arrays $(\sigma(\gamma_l))_{l=1}^b$ span
$\mathbb C^b$.  Otherwise their invariant span would have a
nonzero rational annihilator.

\begin{lemma}[Finite anchors]\label{ac-anchors}
Suppose there is a finite set $S$ of projection events such that
each generated partition of $I$ into three orthogonal events has
a member in $S$.  Then the weak closure is finite.
\end{lemma}
\begin{proof}
Use the real Hilbert--Schmidt inner product of physical Hermitian
matrices.  First, for a fixed finite set of anchors, consider walks
of legal signed additions of those anchors (a subtraction is the
reverse of an addition).  The formal coordinate displacement of
every such walk is bounded independently of its starting event
and number of steps.  Prove this by induction on the number of
anchors.  A walk omitting an anchor is covered by induction.
Otherwise, for each nonzero anchor $a$ compare the positions just
before its first and last uses.  The physical inner product with
$a$ at those positions is either zero, before an addition, or
$\|f(a)\|_{\HS}^2$, before a subtraction.  Thus their coordinate
difference, less one of $0,a,-a$, belongs to the real span $L_a$
of all rational coordinate displacements in the rational span of
the anchors whose physical inner product with $f(a)$ is zero.
By induction the prefix before the first use and suffix after the
last use, which omit $a$, have bounded displacements.  The omitted
last step and the correction by $0,a,-a$ are also bounded.  Hence
the total displacement is within bounded distance of $L_a$ for
each $a$.

The intersection of the $L_a$ is rational.  Its physical image is
in the real span of the anchors and perpendicular to every anchor.
It is therefore zero.  Rational injectivity makes the intersection
zero.  On their finite-dimensional ambient span the maximum
distance to the $L_a$ is consequently bounded below by a positive
multiple of the norm.  This proves the claimed displacement bound.
Zero anchors may be dropped.  Boundedness and the fixed rational
grid give only finitely many possible displacements.

Now take the finite walk seed list consisting of the original
generators, $S$, and their complements.  Complement of a legal
signed walk is again a legal signed walk.  If $z=x+y$ is an
orthogonal sum, the partition $x,y,I-z$ has an anchor.  If it is
$I-z$, then $z$ is a seed.  Otherwise $z$ is one legal step from
the other operand.  Induction on finite expressions puts every
generated event within the finite walk-displacement list of the
finite seed list.
\end{proof}

In particular, if $k=2$ and the closure is infinite, there is a
sequence of generated partitions $P_1+P_2+P_3=I$ in which all
three height norms tend to infinity.  Otherwise one fixed bound
on heights gives a finite anchor set, because physical coordinates
transverse to $K$ are bounded.  We refer to these as partitions
\emph{with all heights unbounded}.

\begin{lemma}[One escaping line]\label{ac-line}
There cannot be a sequence of generated partitions $m_1+m_2+m_3=e$
with $m_i=t_i v+u_i$ for one fixed nonzero $v\in K$, bounded $u_i$,
and all $|t_i|\to\infty$.
\end{lemma}
\begin{proof}
Choose $\sigma$ with $S=g_\sigma(v)\ne0$.  Put
$U_i=g_\sigma(u_i)$.  Idempotence of $t_iS+U_i$, first divided by
$t_i^2$, gives $S^2=0$.  Dividing the remaining equation by $t_i$
gives $SU_i+U_iS=S+O(1/|t_i|)$.  As $\sum_i g_\sigma(m_i)=I$,
the left sides sum to $2S$, while the right sides tend to $3S$.
\end{proof}

For $k=0$ finiteness follows immediately from the bounded formal
coordinates.  For $k=1$ an infinite closure would give partitions
escaping at all three members of the single kernel line, by
Lemma~\ref{ac-anchors}, and Lemma~\ref{ac-line} excludes them.
It remains to exclude infinitude for $k=2$.

\subsection{The two residual quadratic alternatives}\label{ac-residual}

Expand the scalar entries of $f_{\mathbb C}(x)^2-f_{\mathbb C}(x)$
in a rational basis of their finitely many numerical coefficients.
This gives rational forms $Q_l$ homogeneous quadratic and $L_l$
linear such that all rational projection events satisfy
$Q_l(m)-L_l(m)=0$.  In particular if $m=k_0+u$ with $k_0\in K$
and $u$ bounded, then
\begin{equation}\label{ac-tube}
 Q_l(k_0)=O(1+\|k_0\|).
\end{equation}
Denote the binary quadratic forms $Q_l|_K$ by $q_l$.

\begin{lemma}\label{ac-quadrics}
If the closure is infinite, either all $q_l$ vanish identically
or their span is generated by a single nonzero square of a real
linear form.
\end{lemma}
\begin{proof}
Otherwise some $q_l$ is nonzero, their common real projective
zero set has at most two points, and at every common zero some
$q_l$ has a simple projective zero (if all vanish to order two
there, they are multiples of the same square).  Estimate
\eqref{ac-tube} on the unit circle in $K$.  Away from its finitely
many common zero directions there is a uniform positive lower
bound on $\max_l|q_l|$.  Near each simple common zero one of the
$q_l$ bounds angular distance below by a positive constant
multiple.  Consequently all events have uniformly bounded
distance from one of at most two fixed real lines in $K$, or
belong to a bounded set if there is no common zero.

In an orthogonal triple with all heights unbounded, pass to a
subsequence fixing the directions of the lines.  If two
different lines occur, exactly one member lies near one of them
and the other two near the second.  The partition sum, projected
modulo the second line, contradicts the unbounded first member.
All three must therefore lie near the same line, contrary to
Lemma~\ref{ac-line}.
\end{proof}

The equations defining the $Q_l,L_l$ have the following
automorphism interpretation.  If an expression in the $Q_l,L_l$
vanishes, its entrywise reconstruction using the numerical
coefficients transformed by $\sigma$ also vanishes.  In the
converse direction an identity valid for every $\sigma$ implies
the corresponding rational component equations by the full span
of the arrays of conjugated independent coefficient values
established above.

\begin{lemma}[Residual gate]\label{ac-gate}
Under infinitude in corank two, one of the following holds.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item (Flat case) For every $\sigma$ and $v,w\in K$,
$g_\sigma(v)g_\sigma(w)=0$.
\item (Parabolic case) There is a real basis $v,w$ of $K$ with
$v$ spanning the common radical of the restricted quadrics,
and a single real $\lambda\ne0$ independent of $\sigma$, such that
\[
 g_\sigma(v)=\lambda g_\sigma(w)^2,\qquad
 g_\sigma(w)^3=0
\]
for every $\sigma$.  Some $g_\sigma(w)^2$ is nonzero.
\end{enumerate}
\end{lemma}
\begin{proof}
In the zero-quadrics case, for any $v,w\in K$, put
$S=g_\sigma(v),T=g_\sigma(w)$.  The quadratic component equations
give $S^2=T^2=0$ and $ST+TS=0$.  Suppose some $ST\ne0$, using
$v,w$ as a real basis of $K$.  In this basis the ordinary product
of two kernel evaluations is the determinant of their two
coordinate columns times $ST$.  For an orthogonal partition
$m_i=k_i+u_i$ with all $\|k_i\|$ divergent and bounded $u_i$,
the zero products consequently give
\[
 |\det(k_i,k_j)|\,\|ST\|
      =O(1+\|k_i\|+\|k_j\|).
\]
Choose a largest kernel vector on each partition and normalize
it to a unit direction $\ell$.  The other two kernel vectors
are at uniformly bounded distance from its line.  The directions
may vary, but $g_\sigma(\ell)$ is uniformly bounded away from
zero on the unit circle because $ST\ne0$ implies complex independence
of $S,T$.  The same divided idempotence and summation as in
Lemma~\ref{ac-line}, now with varying $\ell$ and uniformly bounded
remainders, gives $2g_\sigma(\ell)=3g_\sigma(\ell)+o(1)$, an
impossibility.  Thus all ordinary products in (i) vanish.

In the rank-one quadratic case choose $v$ in the radical and
$w$ transverse.  Writing $m=h v+t w+u$, with bounded $u$,
\eqref{ac-tube} gives $t^2=O(1+|h|+|t|)$ and hence
$t^2=O(1+|h|)$.  Let $S=g_\sigma(v),T=g_\sigma(w)$.  The
quadratic components give $S^2=ST+TS=0$.  Choose a sequence of
partitions with all heights unbounded.  All three $|h_i|$ tend
to infinity and all $t_i^2/h_i$ are bounded.  On a common
subsequence set $\lambda=\lim\sum_i t_i^2/h_i$.  Dividing the
idempotence equations for $h_iS+t_iT+U_i$ by $h_i$ gives
\[
 SU_i+U_iS=S-(t_i^2/h_i)T^2+o(1).
\]
Their sum gives $S=\lambda T^2$, using $S^2=ST+TS=0$.
The subsequence was chosen without $\sigma$.  Some
$g_\sigma(v)$ is nonzero, so $\lambda\ne0$ and some $T^2\ne0$.
Finally $ST+TS=0$ gives $T^3=0$.
\end{proof}

\subsection{The relation field and a rank-two conjugate}\label{ac-field}

\begin{lemma}[One real place]\label{ac-fieldlem}
In the infinite case, the graph coefficient field
$F=\mathbb Q((\lambda_{ja})_{j,a})$ from \eqref{ac-graph} is a
nontrivial finite extension of $\mathbb Q$ with exactly one real
embedding.  In particular its degree is odd.
\end{lemma}
\begin{proof}
In either residual case the evaluation $g_\sigma(k)$ is
nilpotent for every $k\in K$ and every $\sigma$.
We first prove that $K$ has a real algebraic basis.  In the
flat case the real common zero locus of the $Q_l$ equals $K$ because
every such solution has $f(x)^2=0$, which implies $f(x)=0$
for a real linear combination of Hermitian matrices, and all
$Q_l$ vanish on $K$.  Two independent solutions exist, with a
specified nonzero coordinate minor. Transfer for real closed
fields~\cite{ac-marker} yields two real algebraic ones.

In the parabolic case the common real zero locus of the $Q_l$
is precisely the radical line.  Normalizing a nonzero coordinate
to one gives a unique real vector $v$ on that line, which is
therefore real algebraic by the same transfer.  Rescale a
transverse vector $w$ in Lemma~\ref{ac-gate} so that
$g_\sigma(w)^2=\pm g_\sigma(v)$ with one fixed sign, for all
$\sigma$.  The rational component equations
$Q_l(w)=\pm L_l(v)$ follow from the preceding full-span property.
They, together with a nonzero independence minor, have a real
solution.  Transfer over the real algebraic numbers gives an
algebraic solution $w_0$.  At the physical evaluation
$f(w_0)^2=\pm f(v)=0$, hence $w_0\in K$.

Normalization to the graph in \eqref{ac-graph} is rational
linear algebra with these algebraic vectors.  Thus all the
$\lambda_{ja}$ are algebraic.  If they were rational the
graph would have a nonzero rational vector.  For any real
embedding $\tau:F\to\mathbb R$, extend it to an automorphism
of $\mathbb C$.  The prior nilpotence for its inverse gives
$f_{\mathbb C}(\tau(v_a))$ nilpotent. This is now a Hermitian
matrix since its coefficients are real.  It is zero.  Uniqueness
of the normalized graph coefficients forces $\tau(v_a)=v_a$.
Hence the given real embedding is the only one.
\end{proof}

Every subfield of $F$ also has just one real embedding, since the
extension from the subfield to $F$ has odd degree, so for any
real embedding of the subfield its primitive element polynomial
for this extension has a real root.  Thus the subfield embedding
extends to some real embedding of $F$ and must be the given one.

\begin{lemma}[Rank-two conjugate]\label{ac-rank2}
In the infinite case some $\tau$ makes
\[
 f_{\mathbb C}(\tau(v_1)),\qquad f_{\mathbb C}(\tau(v_2))
\]
complex-linearly independent.
\end{lemma}
\begin{proof}
Suppose all conjugate defect dimensions are at most one.  From
the graph expression,
\[
 g_\sigma(v_a)
   =\sum_j(\sigma(\lambda_{ja})-\lambda_{ja})\sigma(O_j).
\]
The $\sigma(O_j)$ are complex independent.  For each nonidentity
embedding of $F$ the pair is not both zero, and its one-dimensional
span is square-zero by Lemma~\ref{ac-gate} (in the parabolic
case a nonzero square already supplies two independent
matrices).  Accordingly write the evaluation at height $h$ as
$\phi_\sigma(h)S$ for a nonzero square-zero $S$ and a nonzero
complex linear form $\phi_\sigma$.  Every orthogonal triple has
some $|\phi_\sigma(h_i)|$ bounded by a common bound for that
fixed $\sigma$ because three divergent values would give $2S=3S$
by divided idempotence, exactly as in Lemma~\ref{ac-line}.

Take partitions with all heights unbounded and pass to common
limits of their three real unit height directions.  Every
$\phi_\sigma$ vanishes on one of those directions, so it is
proportional to a real form with one of at most three real
projective coefficient directions.  Independence of the old
basis now implies that, for a fixed embedding, ALL displacement
pairs $(\sigma(\lambda_{j1})-\lambda_{j1},
\sigma(\lambda_{j2})-\lambda_{j2})$ lie on the corresponding
one complex line having a real direction.

Choose a generic rational linear combination $z$ of the points
$(\lambda_{j1},\lambda_{j2})$.  Its embeddings give distinct
ordered pairs, since any collision would be a proper rational
linear constraint on the combination coefficients. There are
only finitely many pairs of embeddings.  Thus its coordinates
generate $F$.  Every nonphysical conjugate point is nonreal by
Lemma~\ref{ac-fieldlem}.  It lies on one of at most three real
direction lines through $z$, and its complex conjugate is a
distinct third point on that line.  Galois transitivity now
shows that each orbit point has at most three secants and every
secant has at least three orbit points.

If the orbit is noncollinear, every secant has at most three
points (join its points to a point off that secant).  Thus all
secants have exactly three points, and for an orbit of size
$n_0$ we have $n_0-1=2r_0$ with $r_0\le3$.  The noncollinear
possibilities are $5,7$. Five is excluded by the nonintegral
secant count $5\cdot4/6$.  Seven is the Fano incidence
configuration, impossible in characteristic zero. To see why, choose
noncollinear coordinate points $A,B,C$, and after diagonal
rescaling use their third pair-line points
$D=(1,1,0), E=(1,0,1),F_0=(0,1,t)$.  The seventh point on
$AF_0,BE,CD$ forces $t=1$, whereas the remaining line through
$D,E,F_0$ forces $t=-1$.

Therefore the entire conjugate orbit is collinear.  Its line
is defined over $\mathbb Q$ because it is Galois-invariant and
determined by two distinct orbit points.  Genericity ensures
each nonidentity embedding has a nonzero displacement of $z$,
so all individual coefficient-pair displacements at that embedding
have this same rational line direction.  A nonzero rational
form annihilating that direction takes rational values on
every original coefficient pair (fixed by all embeddings).
This gives a nonzero rational relation on the formal graph
basis, a contradiction.
\end{proof}

\subsection{Rational Gram matrices and the small-form ranks}\label{ac-gram}

We now turn to the physical Hilbert--Schmidt Gram matrix of the
formal basis. Positivity is used only in this physical inner product.  Set
\[
 G_{ij}=\tr(B_iB_j),\qquad G=\sum_l\beta_l G_l ,
\]
where the $\beta_l$ form a rational basis of the real numerical
coefficient span of the entries of $G$ and each $G_l$ is a rational
symmetric matrix.  The physical $G$ is real positive semidefinite
with kernel exactly $K$.  Entries of the basis matrices and of
$G$ need not be algebraic.  The full-span property of
$(\sigma(\beta_l))_l$ implies that for a fixed $v\in K$,
bounds $v^TG^\sigma m=O(\delta)$ at every fixed $\sigma$ imply
$v^T G_l m=O(\delta)$ for every $l$, by selecting a finite
invertible array of coefficients.  No uniform estimates over
the automorphism group are necessary.  In particular when
$v$ has entries in $F$ these small forms have real algebraic
coefficients.

\begin{lemma}[First Gram rank]\label{ac-rank1gram}
Let $U$ be any rational subspace of the formal coordinate space,
and let $0\ne v\in K\cap U_{\mathbb R}$ have entries in $F$.
The restrictions of the forms $v^T G_l$ to $U$ span a real
space of dimension at least two.
\end{lemma}
\begin{proof}
Use a rational basis of $U$ and restrict all symmetric forms
to it.  In this proof the same letters denote the restrictions.
The kernel $K_U$ of the complexified physical $G$ has dimension
at most two and no nonzero rational vector.  For rank zero,
all $G_lv=0$ would imply $G_l\tau(v)=0$ by rationality for
every $\tau$.  The nonzero rational orbit span would lie in
$K_U$, impossible.

Suppose rank one.  Choose $G_0$ among the $G_l$ with
$G_0v\ne0$, and write $G_lv=c_lG_0v$ with $c_l\in F$.
One $c_l=1$.  Since $Gv=0$ and the $\beta_l$ are
rationally independent, the $c_l$ cannot all be rational.
Let $E=\mathbb Q((c_l)_l)$.  This nontrivial subfield of $F$
has one real embedding and odd degree at least three.

For any $\tau$ whose restriction to $E$ is nonidentity some
$\tau(c_l)$ is nonreal.  The transformed relations and rational
symmetry give
\[
 \overline{\tau(v)}^{\,T}G_l\tau(v)
  =\tau(c_l)\overline{\tau(v)}^{\,T}G_0\tau(v)
  =\overline{\tau(c_l)}\,
       \overline{\tau(v)}^{\,T}G_0\tau(v).
\]
The physical Gram pairing with $G_0$ must vanish.  Summing
with the physical coefficients $\beta_l$ gives
$\tau(v)^*G\tau(v)=0$, so $\tau(v)\in K_U$.

Partition the projective conjugate orbit of $v$ into fibers
indexed by embeddings of $E$.  This is well defined because
each $c_l$ is a rational function of the projective coordinate
vector, obtained by dividing one nonzero component of $G_0v$.
All fibers occur and Galois acts transitively on them.  The
physical subspace $K_U$ contains the base line $[v]$ and
all lines in all fibers other than the physical fiber.
Choose $g$ sending that fiber elsewhere.  The intersection
$K_U\cap gK_U$ contains $[v]$ and a line in a third fiber,
two distinct projective lines.  Since both subspaces have
dimension at most two, they are equal.  Their union contains
every fiber, so the nonzero rational orbit span again lies in
$K_U$, a contradiction.
\end{proof}

\begin{lemma}[Second Gram rank]\label{ac-rank2gram}
If $U$ is rational and contains $K$ in its real span, the
restrictions of all forms $v_a^T G_l$ to $U$ have rank at
least three.
\end{lemma}
\begin{proof}
As before use rational coordinates on $U$.  Put $V=(v_1,v_2)$.
Suppose the span $W$ of the columns of $G_lV$ has dimension
at most two.  The first Gram-rank lemma implies it has
dimension exactly two and for each nonzero $F$-vector in $K$
its images under the $G_l$ span all of $W$.  In particular
the $2$ by $2$ maps $K_F\to W_F$ given by the $G_l$ have
joint image all of $W_F$ and common kernel zero.  Some linear
combination is an isomorphism. Indeed, if an entire space of
$2$ by $2$ matrices is singular, each rank-one member must
share either the image or the kernel of a fixed rank-one
member (otherwise a linear combination is invertible).
Members sharing only the image and only the kernel cannot
coexist either, since their sum is invertible.  Thus such a
space has common image line or common kernel line.  This
also shows a rational combination of our $G_l$ is invertible
as a map $K\to W$, since the determinant polynomial does
not vanish identically on rational coefficients.

Choose $\tau$ as in Lemma~\ref{ac-rank2}, so that
$(V^\tau)^*G V^\tau$ is strictly positive definite at the
physical metric.  Choose the rational combination $G_0$ of
the $G_l$ to be sufficiently close to $G$ to ensure
\[
 H_\tau=(V^\tau)^*G_0 V^\tau>0
\]
as well as invertibility of $G_0:K\to W$.  These conditions
are compatible because positivity is open and the determinant
nonvanishing condition is dense.  There are unique matrices
$D_l\in M_2(F)$ with $G_lV=G_0V D_l$.  Since $GV=0$,
\begin{equation}\label{ac-beta}
 \sum_l\beta_l D_l=0.
\end{equation}
After applying $\tau$ to the rational matrix identities, the
physical Hermitian matrix $(V^\tau)^*G_lV^\tau$ equals
$H_\tau D_l^\tau$.  Thus the tuple $D_l^\tau$ is simultaneously
similar to Hermitian matrices $E_l$ using $H_\tau^{1/2}$.

Every word trace of this Hermitian $2$ by $2$ tuple is REAL.
Indeed $\tr(E_i[E_j,E_k])$ is purely imaginary and is
$\tau(\tr(D_i[D_j,D_k]))\in\tau(F)$, a field of odd degree.
A nonzero purely imaginary algebraic number has even degree because
its negative is a conjugate, so its irreducible polynomial
has even or odd parity. In odd degree this would force a
zero root and hence the number zero.  All these triple traces
therefore vanish.  Decompose the Hermitian matrices into their
scalar parts and real Pauli vectors.  The triple commutator
trace is $4i$ times the determinant of the corresponding
three real vectors, so the vectors span a plane of dimension
at most two.  Such a tuple can be made simultaneously real
symmetric by a unitary. To do this, diagonalize one nonzero traceless
member and make the off-diagonal entry of a second independent
traceless member real by a diagonal phase change.  The other
members are real linear combinations of these and the identity.
The cases of smaller traceless span are immediate.

For every ordinary word $w$, the trace $\tr(w(D_l))$ is
an element of $F$ whose $\tau$-image is real.  Its generated
subfield has only one real embedding, so $\tau$ fixes that
trace.  Thus the two tuples have identical word trace
characters.  They are simultaneously similar because the unital
algebra of the Hermitian tuple is a semisimple matrix
$*$-algebra with nondegenerate trace pairing, and these
properties also hold for the conjugate tuple and its
semilinear inverse.  Equality of all word traces then
makes the assignment $w(D_l)\mapsto w(D_l^\tau)$ a
well-defined complex-linear algebra isomorphism (pair a
relation with every word and use nondegeneracy).  It
preserves the trace of each minimal idempotent in every
simple matrix block, hence the multiplicity of the defining
module on that block.  The two concrete representations
are therefore equivalent by an invertible similarity.

Applying this similarity to \eqref{ac-beta}, with the SAME
physical coefficients $\beta_l$, gives
$\sum_l\beta_l D_l^\tau=0$.  Hence
\[
 GV^\tau=G_0V^\tau\sum_l\beta_l D_l^\tau=0,
\]
contrary to strict positive definiteness of $(V^\tau)^*GV^\tau$.
The claimed rank follows.
\end{proof}

\subsection{Small forms in the flat case}\label{ac-flat}

Assume for contradiction that the closure is infinite in the
flat case.  For partitions with all heights unbounded, pass
to limits of the three unit height directions.  They cannot
all lie on the same projective line.  Indeed writing
$h_i=t_i a+o(|t_i|)$ along that line, use
$N_\sigma(h)=\sum_a h_a g_\sigma(v_a)$ at a rank-two conjugate
of Lemma~\ref{ac-rank2}.  Flatness makes all products of
$N_\sigma$ vanish.  The divided idempotence equations of
the three $N_\sigma(h_i)+U_i$ then give
$2N_\sigma(a)=3N_\sigma(a)$ in the limit, impossible by rank
two.  This argument only uses bounded $U_i$ and $\sum U_i=I$,
and does not require comparable height magnitudes.

Choose two members $p,q$ with independent limiting directions.
Let $H=\min(\|h_p\|,\|h_q\|)\to\infty$ and take their smaller
member $j$ as target, fixing its choice on a subsequence.
The formal norm of that member is comparable to $H$.

For each fixed $\sigma$, all generated conjugated projections
are $N_\sigma(h_i)+U_i$, with ordinary product of any two
$N_\sigma$ zero.  Let $R$ be the span of their two generator
images, contained in their common kernel.  Choose a complement
$D$ to that kernel and a complement to $R$ in the kernel.
In this decomposition each $N_\sigma(h)$ has only its
rectangular $R$-from-$D$ block $T_\sigma(h)$ nonzero.
Write $Z_j$ for the $D$-from-$R$ block of $U_j$.  In the
$R,R$ block of each exact equation
\[
 g_\sigma(m_i)g_\sigma(m_j)
     =\delta_{ij}g_\sigma(m_j)
\]
all terms except $T_\sigma(h_i) Z_j$ are bounded, since the
$N_\sigma$ products vanish and the $R,R$ block of
$U_iN_\sigma(h_j)$ is zero.  Thus for $i=p,q$,
\[
 T_\sigma(h_i) Z_j=O(1).
\]
Dividing by the respective height norms, the two coefficient
rows converge to independent directions and are uniformly
invertible.  Hence both $T_\sigma(e_a)Z_j=O(1/H)$.
Taking the trace with the full $g_\sigma(v_a)$ proves
\[
  v_a^TG^\sigma m_j
    =\tr\bigl(g_\sigma(v_a)g_\sigma(m_j)\bigr)
    =\tr(T_\sigma(e_a)Z_j)=O(1/H).
\]
This argument is valid at every fixed embedding, with
embedding-dependent constants, even if some of those
embeddings have zero or one-dimensional defect.  Extraction
of the rational Gram component matrices consequently gives
ALL the real algebraic small forms
\begin{equation}\label{ac-small-flat}
 v_a^TG_lm_j=O(1/H)\qquad(a=1,2;\text{ all }l).
\end{equation}

We use Schmidt's ordinary Subspace Theorem~\cite{ac-schmidt}.
Let $d\ge 2$. For $d$ independent homogeneous linear forms in $d$ variables with real
algebraic coefficients, the nonzero integer vectors on which the
absolute product of forms is less than $\|x\|_\infty^{-\epsilon}$
belong to a finite union of proper rational subspaces, for
each $\epsilon>0$.  A zero of any selected form likewise
lies in a proper rational subspace.  Fixed denominators and
fixed rational coordinate changes only modify constant bounds.

Here is the descent in the flat case.  Suppose an unbounded
target subsequence belongs to a rational subspace $U$.
The physical evaluations are bounded and its formal norms
comparable to $H$, so $k_U=\dim(K\cap U_{\mathbb R})$ satisfies
$1\le k_U\le2$.  The intersection has an $F$-basis, since the
graph equations have $F$ coefficients and $U$ is rational.
If $k_U=1$, Lemma~\ref{ac-rank1gram} gives two independent
small forms from \eqref{ac-small-flat}. If $k_U=2$,
Lemma~\ref{ac-rank2gram} gives three.  Thus $k_U+1$ independent
small real algebraic forms exist on $U$.  Complementary
forms annihilating $K\cap U_{\mathbb R}$ can be taken
algebraic and are bounded on the sequence, by bounded physical
evaluation on $U$.  Complete them by $k_U$ algebraic forms
of size $O(H)$. These lists span the dual.  Selecting an
independent basis extending the $k_U+1$ small forms gives a
product bounded by
\[
  O(H^{-(k_U+1)}H^{k_U})=O(H^{-1}).
\]
Clear a fixed denominator and use an integral basis of the
rational subspace's integer lattice, with height comparable
to $H$.  Schmidt's theorem with $\epsilon=1/2$ gives a proper
rational subspace containing an unbounded subsequence.  At
each new subspace the physical evaluation is still bounded
and the same small forms still apply. The kernel intersection
again has an $F$-basis and the indicated rank lemma.  Finite
strict dimension descent is impossible.  This excludes
the entire flat case.

\subsection{Small forms in the parabolic case}\label{ac-parabolic}

In the parabolic case choose the radical basis vector $v$
and a transverse $w$ with coordinates in $F$.  This is
possible because the restricted rational quadrics on the
graph \eqref{ac-graph} have $F$ coefficients and their
common radical is the kernel of a nonzero symmetric
rank-one matrix over $F$.  A change of adapted real basis
preserves the relation of Lemma~\ref{ac-gate}, changing its
one scalar $\lambda\ne0$.

For an unbounded sequence of generated coordinates write
$m=h v+t w+u$ with a fixed algebraic-coordinate complement,
so $u$ is bounded.  At every fixed $\sigma$,
\[
 g_\sigma(m)=p\,T^2+tT+U,\qquad
    p=\lambda h,\quad T=g_\sigma(w),\quad U=g_\sigma(u).
\]
Here $T^3=0$.  Some $\sigma$ has $T^2\ne0$.  Norms in its
idempotence equation give $t^2=O(1+|h|+|t|)=O(1+|h|)$.
Thus along the escaping sequence $H=|h|\to\infty$ and
$t=O(H^{1/2})$.

For any fixed $\sigma$ with $T^2\ne0$, put $T$ into its full
Jordan form $J$, so that the conjugated projection in these
coordinates is $pJ^2+tJ+A$ with $A$ uniformly bounded.
Its idempotence equation is
\[
 t^2J^2+t(JA+AJ)+p(J^2A+AJ^2)+A^2
       =tJ+pJ^2+A.
\]
On each diagonal length-three Jordan chain the $(2,3)$ entry
gives
\[
 t(A_{33}+A_{22})+p A_{21}=t+O(1),
\]
so $A_{21}=O((1+|t|)/H)$.  The $(1,1)$ entry gives
$t A_{21}+p A_{31}=O(1)$, hence $A_{31}=O(1/H)$.
Here terms of $A^2$ involving other blocks remain bounded.
No block invariance of $A$ is assumed.  Shorter chains give
no contribution of $J^2$.  Therefore
$\tr(J^2 A)=O(1/H)$, and the trace of $J^2$ times
$pJ^2+tJ$ is zero.  Translating back proves
\[
 v^T G^\sigma m=\lambda\tr(T^2g_\sigma(m))=O(1/H).
\]
At embeddings with zero square the form is zero identically.
Extracting the rational Gram components as before gives the
fixed real algebraic small forms
\[
   v^T G_lm=O(1/H)\qquad \text{all }l.
\]

On any rational subspace $U$ with an unbounded subsequence,
the normalized formal limiting direction lies along $v$,
because $t/H\to0$ and $u$ is bounded.  Thus $v\in U_{\mathbb R}$.
Lemma~\ref{ac-rank1gram} provides two independent small forms.
Complete them using the restricted algebraic coordinate forms
$h,t$ and the bounded complementary coordinates.  At most
one completed form costs $O(H)$ and one $O(H^{1/2})$.
The product is consequently $O(H^{-1/2})$.  Schmidt's theorem
with $\epsilon=1/4$, applied to the fixed-denominator
integer coordinates on $U$, forces a proper rational subspace
with an unbounded subsequence.  At every step the limiting
direction is still along the same $v$, so the two independent
small forms are again available.  Dimension descent is once
more impossible.  This excludes the entire parabolic case,
and completes Theorem~\ref{ac-main}.

\paragraph{Scope and consequences.}
The argument applies to arbitrary finite-dimensional physical
projection families satisfying the additive bound. Neither
finite-dimensional algebraicity of the original matrices nor a
full overlap pattern is required.  It is the rational component
Gram matrices and algebraic graph directions of a hypothetical
infinite family that furnish the algebraic forms for the
Subspace Theorem.  In particular the weak-generation procedure
must terminate on the configurations in Corollary~\ref{ac-pvms}.
For exactly specified algebraic projections the finite table can
be computed by repeated legal sums and complements.  Finiteness
does not imply that the resulting poset is a lattice or that
there are enough two-valued states.
\section{Uniform finite generation for fixed outcome profiles}\label{v16-uniform}

\subsection{General uniformity principle}\label{v16-uniform-general-uniformity-principle}

\begin{theorem}\label{v16-uniform-main}
Fix a finite ordered seed list (including the identity) of length \(r\). Let \(\mathcal C\) be a class of assignments of that list to self-adjoint projections on finite-dimensional real or complex Hilbert spaces over one fixed field. Assume that the class is closed under finite nonempty componentwise orthogonal direct sums of assignments. Suppose that the physical weak closure of each assignment in \(\mathcal C\) under \(P\mapsto I-P\) and \(P,Q\mapsto P+Q\) when \(PQ=0\) is finite. Then there exists a number \(B(\mathcal C,r)<\infty\) bounding the cardinality of every such closure. The same conclusion holds for the union of a real class and a complex class satisfying the hypotheses separately.

The class need not be algebraic, elementary, parametrized by a fixed dimension, or effectively enumerable.
\end{theorem}

\begin{proof} If \(\mathcal C\) is empty the conclusion is trivial. Otherwise suppose the finite cardinalities are unbounded. Include the zero projection among the available starting expressions, as the zero linear combination. Keep all \(r\) seed labels even if some happen to coincide in a particular assignment. A finite \emph{history} is a list of newly constructed expressions, each of which is either the complement of a previously available expression or the sum of two previously available expressions. Call a history realizable if some assignment in \(\mathcal C\) makes all its sums physically orthogonal and makes each newly constructed expression distinct from all preceding expressions and initial seed values. Initial seed labels themselves need not be pairwise distinct.

The realizable histories form a rooted, prefix-closed, finitely branching tree because at any finite stage there are finitely many available expressions and hence finitely many next choices. An unexhausted closure allows a new history step whenever the current values fail to exhaust it. Indeed, if no complement or orthogonal sum of the current values is new, they already form a weakly closed set containing the seeds. Consequently unbounded cardinalities give histories of arbitrary length. By K\"onig's infinity lemma choose an infinite branch \[
 a_1,a_2,a_3,\dots.
\] Each branch expression is represented by an integer coefficient vector in \(\mathbb Z^r\), where the initial seeds are the coordinate unit vectors, zero is the zero vector, complement sends \(u\) to \(e-u\), where \(e\) is the coordinate vector of the identity, and sum sends \((u,v)\) to \(u+v\).

For an assignment \(M=(P_1,\dots,P_r)\), write \[
 f_M(x)=\sum_{i=1}^r x_iP_i,\qquad
 L_M(T)=\sum_{i,j=1}^r T_{ij}P_iP_j
 \quad (x\in\mathbb Q^r,\ T\in\mathbb Q^{r\times r}).
\] For each sum on the branch with operand coefficient vectors \(u,v\), collect the tensor \(u\otimes v=(u_iv_j)_{ij}\). Their rational span is a subspace of \(\mathbb Q^{r\times r}\), so it has a finite basis consisting of actual collected tensors. (If there are none, take the empty basis.) All these basis tensors appear in some finite initial history of length \(N_0\). Every assignment realizing a prefix of length at least \(N_0\) annihilates these basis tensors under \(L_M\), and therefore annihilates \emph{every} collected tensor. In particular, all the branch sums are legal on every such assignment. Indeed, proceeding inductively, operands are self-adjoint projections, and \(f_M(u)f_M(v)=L_M(u\otimes v)=0\) implies their reverse product also vanishes and their sum is an orthogonal projection. Complement is always legal.

Let \(\mathcal M\subseteq\mathcal C\) consist of the assignments realizing some branch prefix of length at least \(N_0\). It is nonempty and contains realizers of arbitrarily long prefixes. Set \[
 K=\bigcap_{M\in\mathcal M}\ker(f_M:\mathbb Q^r\to\operatorname{End}(H_M)).
\] This intersection is already the intersection of the kernels of finitely many members \(M_1,\dots,M_s\) of \(\mathcal M\). To see this, starting with \(\mathbb Q^r\), if the current finite intersection properly contains \(K\), choose a vector outside \(K\) and a member whose kernel omits it. Each step strictly decreases the rational dimension. At most \(r\) such choices suffice. If no choice is needed use any one member, since then its kernel is \(\mathbb Q^r\).

Form the componentwise finite orthogonal direct sum \(M_*=\bigoplus_{\nu=1}^s M_\nu\), in the prescribed class. Every branch expression is physically legal on \(M_*\) by the preceding argument on each summand. Further, whenever \(a_j\) is a new branch expression and \(b\) is an initial expression or an earlier \(a_i\), choose a realizer in \(\mathcal M\) of a prefix including both and their stipulated distinction. If \(u_j,u_b\) are their coefficient vectors, then \(u_j-u_b\notin K\). Since the kernel of the direct-sum coefficient map is exactly \(K\), \(f_{M_*}(u_j)\ne f_{M_*}(u_b)\). Thus the branch gives infinitely many distinct generated projections in a finite-dimensional assignment \(M_*\in\mathcal C\), contrary to hypothesis. This proves the uniformity assertion. \end{proof}

\subsection{Application to the ternary closure theorem}\label{v16-uniform-application-to-the-ternary-closure-theorem}

Fix integers \(m,n\ge1\). Take the class of all finite-dimensional models of two PVMs with \(m,n\) outcomes and a third PVM with three outcomes. The bounds, outcome labels, zeros/repeated labels permitted across measurements, and each of the three identities giving the sum of a PVM's outcomes are preserved by a componentwise orthogonal direct sum. If the convention excludes zero outcomes, that convention is also preserved. Sector dimensions and ranks may vary freely among summands. Thus the class satisfies the direct-sum hypothesis.

By Corollary~\ref{ac-pvms} every model in this class has finite weak closure. The uniformity principle therefore gives a finite bound \(B_{m,n,3}\) depending only on the numbers of seed outcomes (and one may take the maximum for real and complex fields), independent of the Hilbert dimension, ranks, operator coefficients and angles. The same argument gives a bound for two PVMs with \(m,n\) outcomes followed by two binary PVMs. No claim is made that an arbitrary corank-at-most-two class of seed lists is closed under taking direct sums. These applications preserve the PVM profile, which independently ensures the required finite-closure hypothesis for the sum.

\subsection{Consequences and precise limitations}\label{v16-uniform-consequences-and-precise-limitations}

For each fixed profile \((m,n,3)\), there are only finitely many isomorphism types of physically weak-closed partial-operation tables with the generating outcomes labeled. This follows simply because the number of elements is uniformly bounded and the language has finitely many labels, one unary operation and one partial binary operation (and constants). Among those types actually realizable in finite real/complex dimensions each has a finite realizing dimension by its definition. Hence a maximal minimal realizing dimension exists, again uniformly at fixed profile. No effective numerical bound on that dimension or on \(B_{m,n,3}\) is obtained here, and no unrestricted realizability or decision algorithm is implied. In particular, the conclusion does not reduce arbitrary outcome counts to one finite test.

Suppose a physical weak closure with the stated profile in an infinite-dimensional Hilbert space has the following extra property. Every finite legal history has a realization of that profile in finite dimension preserving all distinctions among the available projections, including all distinct initial values. Then its closure also has size at most \(B_{m,n,3}\), since a larger finite history would violate the bound. The finite realization premise is not proved and is essential to this conditional implication. This section does not infer an unconditional infinite-dimensional finiteness theorem.

State existence and point separation for every ternary closure remain separate open obligations in the present work. The bound shows that for fixed \(m,n\) their finite-dimensional truth is determined by finitely many possible marked weak tables, but does not show that those tables admit separating two-valued states.

\section{An explicit finite first-failure bound for point separation}\label{v16-firstfailure}

\subsection{Hypotheses and conclusion}\label{v16-firstfailure-hypotheses-and-conclusion}

\begin{theorem}\label{v16-firstfailure-main}
Let three labeled finite PVMs \(A=(A_i)_{i=1}^m\), \(B=(B_j)_{j=1}^n\), \(C=(C_k)_{k=1}^h\) act on a nonzero real or complex Hilbert space of arbitrary dimension. Let \(W\) be the physical weak closure of their outcomes under bounds, orthocomplementation and sums of physically orthogonal projections. Occurrences of the same projection in different PVMs, and zero outcomes, are allowed. Two-valued states are normalized functions \(W\to\{0,1\}\) additive on every physically orthogonal pair.

Set \[
                 d=1+(m-1)+(n-1)+(h-1)=m+n+h-2.
\] The following bounds hold.

\begin{itemize}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item
  If two-valued states separate the distinct elements of \(W\), we have \(|W|\le 2^d\), even if no finiteness theorem for \(W\) is assumed.
\item
  If point separation fails, there is a finite physically realized weak-generation history whose collection of distinct available projections contains no more than \[
              \max\{m+n+h+2,\ 2^d+1\}
  \] elements, and whose current state constraints already make two distinct available projections indistinguishable. In particular, for \(h=3\) (and arbitrary \(m,n\ge1\)), the bound is \(2^{m+n+1}+1\). The latter also covers the case \(m,n\ge2\) often used to exclude trivial measurements.
\item
  Conversely such a realized indistinguishability certificate implies failure of point separation in the whole physical weak closure.
\end{itemize}
\end{theorem}

The finite bound is for the number of distinct elements and corresponding finite partial-operation data. It is not an asserted bound on the realizing Hilbert dimension. For a fixed profile there are finitely many combinatorial history/relation patterns to check under this bound. Whether any specified pattern has a faithful Hilbert realization, and whether such realizability admits an effective decision procedure, are separate questions.

\subsection{State assignments to finite histories}\label{v16-firstfailure-state-assignments-to-finite-histories}

Let \[
           T=\{1,\ldots,m\}\times\{1,\ldots,n\}\times\{1,\ldots,h\}.
\] Every two-valued state on \(W\) selects exactly one labeled outcome from each PVM, since each finite orthogonal partition of the unit sums to one. This determines a tuple \(t\in T\). If two outcome labels have the same physical value, their assigned bits must agree. A zero outcome has bit zero. Thus not every tuple is necessarily possible.

For a finite prefix we use a precise \textbf{partial valuation}, as follows. Initially keep the set of distinct physical projections among all seed outcomes and the two bounds. Keep the original outcome labels, including equal labels, attached to these values. Then adjoin new distinct projection values one at a time. Every new value must be the complement of an available value or the physical orthogonal sum of two available values. Record one such derivation for each new value. A finite prefix \(F\) is the set of available values together with these histories and the three labeled seed partitions.

Its partial valuations are the assignments of bits to the distinct values in \(F\) satisfying all of the following.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item
  the values of \(0,I\) are zero and one, and exactly one outcome label in each seed partition is selected (equal labels must have equal values).
\item
  if available values are physical complements, their bits add to one.
\item
  if two available values are physically orthogonal, their bits cannot both be one, even if their sum is not yet available.
\item
  if the physical orthogonal sum of two available values is also an available value, its bit is the sum of their bits.
\end{enumerate}

These are \emph{all} the stated constraints among the current values. The seed partition conditions are explicitly retained even if some partial sum of a seed partition has not yet been constructed. Every valuation of the whole \(W\) restricts to a partial valuation in this sense.

Every tuple \(t\in T\) gives a prescribed bit for each seed label. By induction on the recorded legal derivations, the bits of all later available values, if consistent, are uniquely prescribed. Indeed complement subtracts a bit from one, and an orthogonal sum adds the operand bits. Checking all four types of constraints above (including comparison of all equal initial labels) decides whether the resulting prescribed bits are a partial valuation. In particular, an orthogonal sum of available operands whose value is already available imposes its equality of prescribed bits, whether or not that equality was the chosen derivation. Let \(S_F\subseteq T\) be the surviving tuples. There is at most one partial valuation per tuple, and every member of \(S_F\) defines exactly one.

Every recorded projection value has an affine additive coefficient function on \emph{all} of \(T\), using the chosen history. In particular, initially the coordinate outcome indicators and constants, and under the two operations reflection about the unit and addition. The functions may take nonbinary integer values at nonsurviving tuples, but on \(S_F\) the function of a value gives exactly its bit. All these functions belong to \[
 \mathcal V=\{\,x(i,j,k)=\alpha_i+\beta_j+\gamma_k:
                          \alpha,\beta,\gamma\ \text{real lists}\,\}.
\] The dimension is \(d=m+n+h-2\), since the indicated parameterization has a kernel consisting of constant lists \(\alpha,\beta,\gamma\) whose three constants sum to zero. To see that these are all the kernel relations, vary one coordinate at a time while keeping the other two fixed. This argument concerns the functions on the \emph{full labeled grid}, regardless of physical label collisions. Restriction to \(S_F\) can only decrease dimension.

\subsection{Explicit cardinality bound inside separating prefixes}\label{v16-firstfailure-explicit-cardinality-bound-inside-separating-prefixes}

For any real linear subspace \(V\subseteq \mathbb R^S\) of dimension \(r\le d\) with \(S\) finite, evaluation at some \(r\) coordinates is injective on \(V\). Indeed the coordinate functionals span \(V^*\) (they separate all nonzero vectors), so choose a basis from among them. Hence the number of binary vectors in \(V\) is at most \(2^r\le2^d\) because their restrictions to these coordinates completely determine them.

Apply this to the image of \(\mathcal V\) under restriction to \(S_F\). If different physical values in \(F\) are distinguished by partial valuations, their prescribed binary functions on \(S_F\) are distinct, so \(|F|\le 2^d\). If there are no partial valuations, the two physically distinct bounds already fail separation, since the Hilbert space is nonzero.

The same argument for full states, all of which are determined by their tuple, bounds \(|W|\) by \(2^d\) if they separate \(W\). This does not require any finite-dimensionality, finiteness or discreteness theorem for projections.

\subsection{A first failure is attained after at most one further new value}\label{v16-firstfailure-a-first-failure-is-attained-after-at-most-one-further-new-value}

The legal weak expressions in the finitely many seeds can be enumerated in nondecreasing syntactic size, breaking ties by a fixed finite-alphabet lexicographic order. Bounds and seeds are available initially. Ignore expressions whose physical operations are undefined, and expressions whose values have already appeared. Each expression retained after the initial set has a new distinct value, and all its subexpression values are already available because their syntactic size is smaller. Thus the retained sequence is an enumeration of all distinct elements of \(W\), adjoining precisely one new physical value by a legal operation at each step. If there are finitely many, stop adjoining values after the last distinct value. Any finite collection of elements of \(W\) appears in a finite prefix.

Let \(F_0\subset F_1\subset\cdots\) be these initial sets, including every current physical relation in their partial valuation test, as in Subsection~\ref{v16-firstfailure-state-assignments-to-finite-histories}. The sets \(S_{F_j}\) decrease with \(j\). A tuple's assigned value on any already constructed element cannot change at later stages, because the earlier recorded derivation and its seed values are unchanged. The intersection of the surviving sets is exactly the set of tuples of genuine states on \(W\). For the nontrivial direction, a tuple surviving every prefix supplies a consistent assignment on their union. Every required physical complement, orthogonality, and orthogonal-sum equation among elements of \(W\) involves at most three finite terms, whose values all appear by some finite stage. The assignment satisfies that equation by the definition of partial valuation at that stage.

Suppose distinct \(E,F\in W\) are not separated by genuine states. Choose a prefix containing them. Every one of its surviving tuples whose prescribed bits on \(E,F\) differ disappears at some later finite stage, since otherwise it would produce a genuine distinguishing state. There are only \(|T|=mnh\) tuples altogether. Taking the maximum of these finitely many stages gives a finite prefix which already has indistinguishable distinct physical values. This includes the case with no full states.

Take the earliest index at which a prefix fails to separate its available physical elements. If it is the initial prefix, that prefix contains at most \(m+n+h+2\) distinct values, including the bounds. Otherwise the preceding prefix separates and has at most \(2^d\) distinct values by Subsection~\ref{v16-firstfailure-explicit-cardinality-bound-inside-separating-prefixes}. The failing step added exactly one new distinct physical value, so it contains at most \(2^d+1\). The use of all current physical relations here is essential because newly discovered relations among already available values need no extra stages, since those relations were included as soon as all their operands and, for sum equalities, result were available.

For \(h=3\), \(d=m+n+1\ge3\), so \(m+n+h+2=d+4\le2^d+1\). Similarly if every PVM has at least two outcomes. This gives the claimed simplified bound.

Conversely if actual distinct available projections in a finite legal history are indistinguishable by all its partial valuations, they cannot be separated by a full state, because restriction of a full state is necessarily a partial valuation of that history.

\subsection{Finite certificate patterns and scope}\label{v16-firstfailure-finite-certificate-patterns-and-scope}

For a fixed profile, record the outcome-label identifications, the finite list of new projection values and the chosen complement/sum construction of each, and the full finite complement, orthogonality and orthogonal-sum relations among available values. There are finitely many such labeled combinatorial patterns at the stated explicit upper bound. Their affine integer coefficient expressions also admit an explicit bound, for example \(2^{L}\) in coefficient \(\ell^1\)-norm after \(L\) additions to the initial list of seed outcomes and unit because initial coefficients have norm at most one, complement sends \(x\) to the unit coefficient minus \(x\), and a sum adds two existing coefficient lists. Therefore the patterns have a finite effective \emph{combinatorial enumeration} if one does not assume actual realizability.

A proof of general point separation at a fixed profile can in principle eliminate every nonseparating first-failure pattern by proving that in every physically realizing representation the specified distinct elements must coincide, or some required physical relation/distinction is impossible. An actual counterexample requires a genuine projection realization of the recorded legal operations and constraints preserving the distinguished difference. Inventing an extra orthogonality constraint is not a physical certificate. In particular, exact ideal membership in the universal projection relations can eliminate a pattern. A failed membership test does not prove realizability. No method for deciding arbitrary-dimensional projection realizability is supplied by counting the patterns, and this theorem does not make such a claim. Varying the outcome numbers still gives an unbounded family of proof obligations.

For the general ternary question, the previously proved uniform finite-size theorem for fixed \(m,n,3\) is separate because it gives unconditional per-profile finiteness of the entire finite-dimensional physical weak closure. The present first-failure bound is explicit for counterexample histories, applies without a trace and even in infinite Hilbert dimension, and does not prove that counterexamples exist or do not exist.

\division{Three generating blocks in Greechie diagrams}{Three generating blocks}\label{part:greechie}
We record a finite source classification and its two operator tests from \cite[Sections~35--37]{prev}. Every source in the first classification is already a lattice. The target here consists of projections on a Hilbert space. The classification therefore concerns a different question from Theorem~\ref{th:main}.

A pure three-atom diagram has a family of unordered triples, called blocks, covering its atoms. A loop of order \(r\) uses \(r\) distinct cyclically ordered blocks, with a distinct shared atom at each successive intersection. The simple diagrams below are linear, meaning two blocks share at most one atom. We assume at least one block. For the associated height-three structure take distinct atoms, their formal complements and both bounds. Distinct atoms are orthogonal exactly when they lie on a block, and their sum is the complement of the third atom. This is the signed construction of Section~\ref{sec:signed-diagram}. For the general diagram criterion see \cite[Theorem~2.5, p.~5382]{st}. The absence of three-loops ensures the orthogonal joins. With four-loops excluded as well, two distinct atoms have at most one common neighbour. Their join is the coatom of that neighbour if it exists, and one otherwise. This also gives all meets by duality.

\section{A finite classification for the lattice case}\label{v16-greechie-three}

\begin{theorem}\label{v16-greechie-main}
Let \(G\) be a (possibly initially infinite) Greechie diagram in which every block consists of three atoms, two different blocks share at most one atom, and there are no Greechie loops of order three or four. We use the associated pure height-three orthomodular lattice, with horizontal sums for disconnected diagrams. Suppose that this lattice is weakly generated by at most three of its complete blocks, using bounds, orthocomplementation and sums of orthogonal elements.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item
  There are at most \textbf{19 atoms}. Up to diagram isomorphism there are exactly \textbf{29} possibilities in this source class (connected and disconnected, one through three generating blocks). The bound 19 is attained by two abstract diagrams.
\item
  A diagram in this class admits a faithful weak embedding into the projection lattice of a nonzero finite-dimensional real or complex Hilbert space if and only if its two-valued states separate its distinct elements. Exactly \textbf{23} of the 29 diagrams pass this criterion. In particular an embeddable source has at most \textbf{15 atoms}, attained by the two 15-atom diagrams as a bound on the size of the source.
\item
  In fact, for each of the six nonseparating diagrams every pair of its elements identified by all two-valued states is identified by every weak morphism into a finite-dimensional real/complex projection lattice. In the state-free case no unital morphism into a nonzero finite-dimensional projection lattice exists. The necessity proof works as well in any target projection algebra equipped with a faithful finite positive tracial state.
\end{enumerate}
\end{theorem}

The classification and atom-introduction bound are computed by the accompanying two independent exact implementations. They use no completeness assumption about an external catalogue.

The classical 28-element diagram of Svozil--Tkadlec~\cite[Fig.~2.2, Fig.~4.2, Prop.~7.1]{st} occurs as positive type $13{:}2$ in the enumeration. For clarity, with atom labels $0,\ldots,12$, its seven blocks can be written as
\[
\{0,1,2\},\{0,3,5\},\{1,6,11\},\{2,4,7\},\{5,8,10\},\{7,9,12\},\{10,11,12\}.
\]
The three blocks $\{0,1,2\},\{5,8,10\},\{7,9,12\}$ generate all atoms. In fact, first $3,4,11$ and then $6$ are added. Two seed blocks cannot generate thirteen atoms from these seven blocks (at most six initial atoms and at most five new atoms). There are fourteen two-valued states and twenty-eight distinct event signatures. However no state makes atoms $5,7$ both true, though these rays are not orthogonal in the classical real representation, since in the cited coordinates they are $(\sqrt 2,-1,0)$ and $(\sqrt 2,1,0)$. The example therefore already distinguishes point separation from order determination. It gives an independent check on the three-block classification.

\subsection{Reduction to a finite atom-introduction frontier}\label{v16-greechie-three-reduction-to-a-finite-atom-introduction-frontier}

A Greechie loop of order \(k\) uses \(k\) distinct blocks and \(k\) distinct successive intersection atoms, in cyclic order. Use the \textbf{atom graph} in which the three vertices of each block form a triangle. Every graph triangle is a block, for otherwise its three edges belong to distinct blocks (if two belonged to one three-atom block, all three would), making a forbidden order-three loop. Thus these graphs determine the diagrams, and ordinary graph isomorphism determines diagram isomorphism.

Mark an atom and its coatom together. The only nontrivial weak operation that can add an unmarked atom or coatom is the sum of two known distinct atoms in one block, followed by complement, which yields the third atom of that block. Indeed two atoms are orthogonal precisely when they belong to a common block. An atom \(a\) is perpendicular to a coatom \(b'\) precisely when \(a\le b\), hence when \(a=b\). Two distinct nonzero coatoms are never orthogonal in a pure height-three lattice. Bounds and complements introduce no additional atoms beyond this rule. Hence atom generation from complete blocks is exactly the successive completion rule. Specifically, whenever two atoms of a block are marked, mark its third. This holds for infinite diagrams as well, since each term is finite.

There are seven unmarked initial diagrams for at most three distinct chosen blocks. The possibilities are one block, two disjoint blocks, two sharing one atom, three disjoint blocks, three with just one intersecting pair, three in a path with two distinct intersection atoms, and three sharing the same atom. Three pairwise intersecting blocks with three different intersection atoms form a forbidden order-three loop. If two of the pairwise intersections were equal, then that atom belongs to all three blocks, and pairwise linearity forces the third intersection to be the same atom. Repeated chosen blocks add nothing to the initial diagram.

Suppose a block introduces a new atom \(w\) from two existing atoms \(u,v\). In the atom graph before insertion, the distance of \(u,v\) must be at least four, or infinite if they lie in different components. Conversely this condition suffices to preserve the Greechie requirements when this one block is added.

\begin{itemize}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item
  Distance one means the pair already belongs to a block, so adding another violates linearity.
\item
  Distance two or three gives a shortest simple path. Successive edges cannot be in the same block because a block is a triangle, which would shorten that path. A length-three shortest path uses four distinct vertices, so its nonconsecutive edges cannot belong to the same three-atom block either. The path and the new block therefore make a forbidden order-three or order-four loop.
\item
  Conversely every newly created forbidden loop would contain the new block. Its other blocks give an old atom-graph path of length at most three between two old atoms of the new block. The new atom \(w\) belongs to no other block in the current prefix. This is excluded by the distance condition. The linearity condition was also excluded by distance at least four.
\end{itemize}

The same test, now imposed on all three pairs of endpoints, is necessary and sufficient when adding a block whose three atoms are already known. The test uses only the current graph.

Every weak-generation history can be reordered into two stages. Keep the chosen seed blocks, then keep the successive blocks that introduce one previously unmarked atom from two known atoms. Blocks having three already known atoms do not contribute to the generation history and may be omitted until all atoms have been introduced. Removing blocks never creates a short loop or a repeated pair. Thus each atom-introduction step is legal in the thinned diagram. Finally reinsert the omitted all-known blocks, in any order. The intermediate diagrams are subdiagrams of the target and still satisfy the Greechie requirements. Consequently it suffices first to enumerate atom-introduction prefixes, and then to enumerate all permitted extra blocks on their fixed atom sets. If an infinite diagram were generated, its finite term histories would contain arbitrarily many successive atom introductions, since the union of the finitely iterated marking steps from the initial blocks is the generated atom set, and new atoms can then be listed in order of first introduction. Thus termination of the atom-introduction frontier also rules out infinite members of the source class.

The exact frontier counts (up to ordinary graph isomorphism) are shown below.

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Atoms
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Atom-introduction types
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Completed types allowing all-known new blocks
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3 & 1 & 1 \\
5 & 1 & 1 \\
6 & 1 & 1 \\
7 & 2 & 2 \\
8 & 1 & 1 \\
9 & 3 & 4 \\
10 & 2 & 2 \\
11 & 3 & 3 \\
12 & 3 & 3 \\
13 & 2 & 2 \\
14 & 1 & 1 \\
15 & 1 & 2 \\
16 & 1 & 1 \\
17 & 2 & 2 \\
18 & 1 & 1 \\
19 & 2 & 2 \\
20 & \textbf{0} & \textbf{0} \\
\end{longtable}

At size 19 both atom-introduction types have zero legal extensions. No branch can therefore reach 20. The completed column totals 29. All outputs are reachable from the starts by legal transitions. No spurious ungenerated diagram has been added.

\subsubsection{Reproduction and completeness of isomorphism handling}\label{v16-greechie-three-reproduction-and-completeness-of-isomorphism-handling}

The C++ program `greechie-three-complete.cpp' constructs precisely the frontier above. The algorithm marks all seven starts and at each size tries every unordered pair at distance at least four and adds the corresponding triangle. For the fixed-size completion it tries every triple all of whose pairwise distances are at least four, until there is no new isomorphism type. Retaining only one graph per isomorphism type preserves every possible future transition because distances and adjacency are isomorphism invariant.

Its canonical labeling starts with degree classes ordered by degree, repeatedly refines every color class by its ordered vector of neighbor counts in all classes, and orders the resulting classes lexicographically by these count vectors. Each such step is invariant under graph isomorphism. When a nontrivial color class remains, choose one deterministically (smallest cardinality and first in the class order on ties), individualize each vertex of that class in turn, and recursively refine. At a discrete coloring encode the graph adjacency in the resulting order. Take the lexicographic minimum over all branches. Isomorphisms permute the individualization choices and preserve refinement, hence give the same set of leaf codes and the same minimum. Conversely equal leaf codes explicitly identify the adjacency graphs. No unproved symmetry heuristic or branch pruning is used.

The independent Python program `greechie-three-independent.py' instead performs exhaustive graph-isomorphism backtracking, only using degree, neighbor-degree and distance-ball-size signatures as \emph{necessary} filters. It recursively tries every eligible unmapped target vertex whose adjacency and nonadjacency to each previously mapped vertex agree. A full bijection is precisely an isomorphism. If none succeeds the graphs are not isomorphic. This program independently constructs the full frontier and fixed-size completion, and then checks a bijective isomorphism crosswalk with the C++ outputs. Both give the counts above, and the crosswalk passes.

\subsection{Exact state calculation}\label{v16-greechie-three-exact-state-calculation}

For each of the 29 diagrams the Python program finds a generating set of at most three blocks by the direct completion rule. Pad a list of one or two chosen blocks by repetition to obtain exactly three labeled PVMs. Repeated blocks do not change their weak closure or their possible states. Each two-valued state is uniquely determined by the selected atom in each of these three seed blocks. There are at most 27 such triples. When a chosen atom appears in more than one seed, its values in those seeds must agree. Completing a block with known atoms \(a,b\) forces the new atom to have value \(1-s(a)-s(b)\). Retain a candidate triple if every propagated value is 0 or 1, all repeated labels agree, and every block has exactly one true atom. Conversely these conditions are exactly the normalized additive two-valued-state conditions, since all nontrivial orthogonal sums in this source are block sums or their constituent pair sums, atom/complement sums, and trivial bound sums.

For every table, compare the complete signatures of all atoms, their coatoms (bits complemented), and the bounds (constant bits). The exact enumeration finds 23 separating tables. There are six exceptions listed below.

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Atoms
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Blocks
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Number of states
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Unordered indistinguishable pairs of elements
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Cubic-constraint rank
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
16 & 10 & 6 & 2 & 21 \\
17 & 11 & 6 & 4 & 21 \\
17 & 11 & 4 & 26 & 23 \\
18 & 12 & 2 & 166 & 25 \\
19 & 13 & 0 & 780 & 27 \\
19 & 13 & 2 & 188 & 25 \\
\end{longtable}

In particular both 15-atom types separate. The exact labeled lists, generating blocks, completion steps, and all indistinguishable pairs are recorded in `greechie-three-independent-results.json'.

For a separating table, evaluation on its states is an injective weak morphism into the Boolean algebra of subsets of its finite state set. Realize this Boolean algebra as the coordinate projection algebra of a finite real or complex Hilbert space. This proves sufficiency, with no order-reflection requirement.

\subsection{The finite tracial obstruction for every exceptional table}\label{v16-greechie-three-the-finite-tracial-obstruction-for-every-exceptional-table}

Suppose there is a unital weak morphism from one of these diagrams into projections, with a faithful finite positive trace, in particular a nonzero finite-dimensional Hilbert target with the ordinary trace. Let the images of the three chosen seed blocks be PVMs \(A=(A_i)_{i=0}^2,\ B=(B_j)_{j=0}^2,\ C=(C_k)_{k=0}^2\). They need not be distinct PVMs and some outcomes may coincide across different PVMs or be zero. Let \[
 T=\{0,1,2\}^3,\qquad
 \mu_{ijk}=\operatorname{Re}\operatorname{tr}(A_i B_j C_k).
\] The array may contain negative entries. For a real linear combination \(X\) of the seed projections and identity, write \(x(i,j,k)\) for its corresponding affine coefficient function on \(T\). For any three such marked expressions \(X,Y,Z\), \[
 \operatorname{Re}\operatorname{tr}(XYZ)
       =\sum_{(i,j,k)\in T}\mu_{ijk}x(i,j,k)y(i,j,k)z(i,j,k).       \tag{T1}\label{eq:T1}
\] Indeed expand the three factors. If all three terms have different seed types, the six orders are cyclic permutations of either \(A_iB_jC_k\) or its adjoint and hence give the same real trace. If a type repeats, cyclic rotation places its two commuting factors next to one another. Orthogonality in that PVM collapses their product to the corresponding common outcome or zero. The remaining type can be completed by summing the absent PVM, giving the indicated marginal. All factors from a single PVM and factors involving the identity are treated in the same way. This proves \eqref{eq:T1} over either field and includes the degree-two and degree-one trace statements by taking some factors equal to the identity.

Use the seven spanning functions \(1\) and the six indicators of the first two outcomes of each of the three labeled seeds. The third indicator in each PVM is one minus the first two. By formal block completion every atom \(a\) has a function \(f_a\) in this space and actual image \(F_a\), obtained by the same linear expression. If a new atom is introduced from \(u,v\), the expression is \(f_a=1-f_u-f_v\). When a seed label occurs more than once, record the affine equality between its expressions. The block equations \(\sum_{a\in b}f_a=1\) also record affine equalities. Every recorded equality difference \(r\) represents the zero operator. Let \(H\subseteq\mathbb Q^T\) be the rational linear span of \[
\begin{gathered}
 f_a f_b s \quad\text{for distinct atoms }a,b\text{ in one block and a basis function }s,\\
 r s t \quad\text{for any recorded equality difference }r
           \text{ and basis functions }s,t.
 \end{gathered}
\] All products here are pointwise scalar functions on the 27-element grid. In the actual weak model \(F_a F_b=0\) for a common-block distinct pair, and the operator for any equality difference \(r\) is zero. Equation \eqref{eq:T1} therefore shows that pairing any function in \(H\) against \(\mu\) gives zero.

Write \(f_p=0,1,f_a,1-f_a\) for the appropriate bound, atom or coatom \(p\). For each of the six exceptional finite diagrams, exact rational row reduction in the 27-dimensional function space verifies \[
              (f_p-f_q)^2\in H
       \quad\text{for every distinct pair identified by all two-valued states}.
                                                               \tag{T2}\label{eq:T2}
\] The program constructs the rows defining \(H\) from the labeled blocks and their generating steps, computes an exact reduced row echelon basis, and reduces each square to zero. It neither uses rounded matrices nor decides membership by a floating tolerance. In the state-free 19-atom case the space has rank 27, so \eqref{eq:T2} holds in particular for the pair 0 and 1. The individual records in the JSON and the independent replay make \eqref{eq:T2} a finite linear algebra certificate for every exceptional diagram.

For any pair in \eqref{eq:T2}, \eqref{eq:T1} and the annihilation of \(H\) now give the actual equality \[
   0=\sum_{T}\mu (f_p-f_q)^2
      =\operatorname{tr}\big((F_p-F_q)^2\big).
\] The difference of self-adjoint projections is self-adjoint, so the square is a positive operator. Faithfulness of the trace implies \(F_p=F_q\). For a nonseparating source at least one such pair is distinct, contradicting injectivity. In the state-free case this says that the identity of a supposed nonzero target equals zero. This proves necessity, and also proves the claimed universal identifications.

\subsection{Scope, exact sources and limitations}\label{v16-greechie-three-scope-exact-sources-and-limitations}

Svozil and Tkadlec~\cite{st} study state spaces and orthogeneration. The theorem here assumes generation by three complete blocks or fewer. The next section removes the trace hypothesis from the operator obstruction.

\section{Trace-free operator certificates for the 29 types}\label{v16-greechie-operator}

\begin{theorem}\label{v16-operator-main}
For the source class of the preceding section (all Greechie blocks of size three, linear block intersections, no loops of order three or four, weak generation by at most three complete blocks), every pair of source elements with identical signatures on all two-valued states has identical images under every unital weak representation by projections in a real or complex Hilbert space, \textbf{of any dimension}. In particular, a faithful weak embedding in some Hilbert projection lattice exists if and only if the source has separating two-valued states. Exactly 23 of the 29 diagrams admit it. A faithfully weakly representable source still has at most 15 atoms, and this bound is sharp as a \emph{source weak-embedding} bound by Boolean representations of the 15-atom types.

More generally the equality assertion is algebraic. In detail, let \(R\) be a unital associative \(\mathbb Q\)-algebra, and let the source labels be assigned idempotents in \(R\), with zero/unit assigned to \(0_R,1_R\), complement assigned to \(1_R-P\), and any orthogonal source pair assigned \textbf{two-sided} product-zero idempotents \(P,Q\) whose source orthogonal-sum label is assigned \(P+Q\). Then identical state signatures imply identical assigned idempotents. The hypotheses are purely algebraic. We do not call arbitrary non-self-adjoint idempotents Hilbert projections, and we make no assertion in positive characteristic. Self-adjoint orthogonal projections on arbitrary real/complex Hilbert spaces satisfy all the hypotheses in their unital bounded-operator \(\mathbb Q\)-algebras. No trace, positivity, finite dimension, closure topology or Hilbert lattice-order reflection is used in this strengthening.
\end{theorem}

In the source diagram without any two-valued states, the identity and zero labels are among the equal-signature pairs. Accordingly every such unital algebraic representation has \(1_R=0_R\), and no representation into a nonzero algebra of this type exists.

\subsection{Reduced noncommutative words and relations}\label{v16-greechie-operator-reduced-noncommutative-words-and-relations}

Let the three chosen seed blocks of a table be indexed by \(g=0,1,2\), padding by repetition as in the preceding section if fewer blocks are needed. Introduce six formal noncommuting projection symbols \(p_{g,0},p_{g,1}\), and use \[
 p_{g,2}=1-p_{g,0}-p_{g,1}.
\] The standard seed relations are \(p_{g,i}^2=p_{g,i}\) and \(p_{g,0}p_{g,1}=p_{g,1}p_{g,0}=0\). These hold in any representation in the theorem. In particular they imply the third outcomes are the complementary idempotents completing the three-way partition, with the indicated two-sided product-zero relations.

A reduced word is the empty word \(1\) or a word in the six symbols with successive symbols belonging to different seed blocks. Any product of the symbols may be reduced using only the just stated seed relations. In particular, adjacent occurrences from the same block give zero when different, and collapse to a single symbol when equal. To multiply two already reduced words, only their boundary can require such a reduction. The free-product normal form is standard. In fact only the fact that each reduction preserves evaluation in every target is needed below. We do not need a converse about identities of these words in any target.

For the integer coefficient expression of each source atom in the 29-type certificate, interpret the same linear expression as a noncommutative polynomial of degree at most one. Repeated seed labels have their distinct seed expressions equated. For a generated atom obtained from a known pair \(u,v\), its expression is \(1-f_u-f_v\), valid under every weak representation. The source block equations and product-zero conditions give the following additional zero polynomials \(r\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item
  differences of the recorded expressions for repeated seed labels,
\item
  \(f_a+f_b+f_c-1\) for every source block, and
\item
  both products \(f_a f_b\) and \(f_b f_a\) for each pair of distinct atoms in the same block.
\end{enumerate}

All have degree at most two in the six symbols and evaluate to zero in every representation satisfying the hypotheses.

Let \(\mathcal W_4\) be the list of reduced words of length at most four, viewed as formal coordinate labels. Its cardinal is \(1+6+24+96+384=511\). Form a rational linear row space \(J_4\subseteq\mathbb Q^{\mathcal W_4}\) from the following products. For each additional nonzero relation polynomial \(r\), of (reduced) degree \(d\), take all \[
                        u r v
            \quad \text{with reduced words }u,v,\quad |u|+|v|\le4-d,
\] expand linearly, and apply only the seed-word reductions. The resulting vector is a row of \(J_4\). Every row evaluates to zero in any target, by associativity, the two-sided multiplication of a zero relation, and rational linearity. Therefore any polynomial in \(J_4\) evaluates to zero in any target. In particular the argument does not require a trace and does not interchange noncommuting factors.

\subsection{Exact rational certificate for all six tables}\label{v16-greechie-operator-exact-rational-certificate-for-all-six-tables}

For a bound, atom or coatom \(a\), use its expression \(f_a=0,1,f_i,1-f_i\), respectively. The supplementary script greechie-three-operator-ideal.py reads the original complete exact state-signature classification, obtains each of the six exceptional tables, and constructs these zero polynomials from the seed list, orthogeneration steps and all source blocks. Its word coordinates use generators numbered \(2g,2g+1\). The function wordmul implements exactly the boundary reduction above. It enumerates all bounded-degree left and right reduced words, inserts the resulting relation vectors into a sparse echelon basis, and tests the \textbf{linear difference itself} \[
                         f_a-f_b \in J_4                           \tag{T3}\label{eq:T3}
\] for every distinct pair \(a,b\) with the same two-valued-state signature. All elimination uses the exact rational type \texttt{fractions.Fraction} in Python. The script has an optional finite-field exploratory mode, which is deliberately \emph{not} used for this certificate.

Run the following command in the directory of the diagram checks.

\begin{verbatim}
python3 greechie-three-operator-ideal.py 4
\end{verbatim}

Expected exact output is displayed below.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Atoms/type
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Number of tested indistinguishable pairs
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Rank of \(J_4\) in 511 coordinates
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Linear differences in \(J_4\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
16:1 & 2 & 501 & 2 \\
17:1 & 4 & 505 & 4 \\
17:2 & 26 & 507 & 26 \\
18:1 & 166 & 509 & 166 \\
19:1 & 780 & 511 & 780 \\
19:2 & 188 & 509 & 188 \\
\end{longtable}

The type indices here are those of the supplementary independent JSON classification (not McKay catalogue line numbers). The file greechie-three-operator-ideal-exact.log records this run. The script also checks the squares as an optional redundant diagnostic, and they all pass. Crucially, the \textbf{linear differences} are already certified, so neither positivity of the square nor faithfulness of a trace is needed.

For a weak representation, each row of \(J_4\) evaluates to zero by Subsection~\ref{v16-greechie-operator-reduced-noncommutative-words-and-relations}. Membership \eqref{eq:T3} gives \(F_a-F_b=0\) in the target algebra for all indistinguishable pairs. This proves the theorem. For the 23 separating sources, evaluation on the finite set of two-valued states still supplies the faithful Boolean weak embedding, which in particular has a finite-dimensional real or complex Hilbert realization. This also proves that 15 is the sharp bound on atom count among faithfully weakly representable sources of this class.

\subsection{Deliberate scope restrictions}\label{v16-greechie-operator-deliberate-scope-restrictions}

The source condition is exactly the preceding pure three-atomic-block Greechie orthomodular \textbf{lattice} class, with no three- or four-loops, generated by at most three complete blocks. It is not a classification for a general nonlattice OMP permitted to have four-loops. The atom-introduction distance bound there is different. Arbitrary two finite PVMs plus a third ternary PVM can have larger blocks, mixed-height weak closures, or non-Greechie structure and are not covered.  We require only weak morphisms. The bound of 15 atoms applies to the source. The image may generate additional physical events. No positive-characteristic extension or historical firstness is asserted.

\section{Four-loop sources through sixteen atoms}\label{v16-greechie-fourloop}

\subsection{The exact statement}\label{v16-greechie-fourloop-the-exact-statement}

Let \(P\) be a finite Greechie orthomodular poset of the following pure type. All blocks have exactly three atoms, different blocks intersect in at most one atom, and the incidence hypergraph has no three-loop (four-loops are allowed). Its elements are \(0,1\), the atoms and their distinct orthocomplements, and it is orthogenerated by the atoms in at most three complete blocks. Assume at most sixteen atoms.

\begin{theorem}\label{v16-fourloop-main}
If \(P\) has a faithful (injective) weak representation by real or complex Hilbert-space orthogonal projections, preserving \(0,1\), complement and orthogonal sums, then the two-valued states of \(P\) separate its distinct elements. The result holds for Hilbert spaces of arbitrary dimension. Conversely any separating family of two-valued states yields a faithful weak Boolean event representation, hence a finite-dimensional Hilbert weak representation.
\end{theorem}

The converse is the usual evaluation into the power set of the states, realized by diagonal projections. No reflection of physical order or of extra orthogonality is asserted. For the forward implication, the finite proof below excludes every generating first-failure source by identities valid in every Hilbert representation. It uses neither a finite-trace hypothesis nor a rank bound.

\subsection{Why the first-failure enumeration is sufficient}\label{v16-greechie-fourloop-why-the-first-failure-enumeration-is-sufficient}

Three seed blocks can be chosen with one of only seven overlap patterns, up to permuting blocks and atoms. The possibilities are one block, two disjoint or intersecting blocks, three disjoint, one overlap and one isolated block, a path of two overlaps at distinct atoms, or three blocks through one common atom. The no-three-loop and linear-intersection assumptions exclude all other patterns. A presentation with fewer than three blocks is padded by repeats for state propagation only.

In the stated pure structure, a nontrivial new atom can be obtained by completing a block with two already known atoms, namely \(c=(a+b)'\) when \(a\perp b\). Other allowed orthogonal sums of known atoms and coatoms either duplicate such completions or give an already determined element or the unit. Thus any orthogeneration gives an introduction sequence of blocks with one new atom each. Other blocks have all three atoms already known when introduced.

For a prefix abstract diagram, the choices of a single atom in each of its three seed blocks yield at most 27 candidate two-valued states. A repeated seed label must have the same bit at each occurrence. When completing a new atom from two known atoms, discard choices making those two atoms both true and assign the new bit as one minus their sum. For an additional block all of whose atoms are known, retain choices making exactly one of its three atoms true. The resulting choices are exactly the states of this prefix since the provenance determines every bit, and satisfying the listed partition relations suffices.

We compare all event signatures on these choices, including \(0,1\), each atom and its complement. Once a pair of different event labels has identical signatures, it stays indistinguishable on further state restrictions. A nonseparating source therefore has a first failure. We can enumerate these first-failure prefixes and stop extending them.

For completeness one may delay every all-known completion until after all introductions. Deleting such relations does not obstruct the introduction sequence and only enlarges the possible state set. Each source introduction remains valid because deleting blocks cannot create a forbidden loop. After the last introduction, insert the deferred all-known blocks in any order, stopping upon failure. If a failure already occurs during introductions it is recorded then. Thus no first failure needed for an excluded source is lost through this ordering.

The incidence graph on atoms has edges for co-members of a block. A new block with a new atom incident to old atoms \(a,b\) is admissible iff their distance before insertion exceeds two (including infinite distance), for otherwise it repeats a pair or creates a three-loop, and conversely any newly created such violation gives a previous path of length at most two. An all-known block is admissible iff all three old pairs satisfy the same test. The absence of three-loops implies that every graph triangle is a block, so this incidence graph also recovers the block hypergraph.

The accompanying exact enumerator uses these tests, the seven initial patterns, and canonical graph keys obtained by exhaustive individualization with refinement. Only point-separating prefixes are extended, with isomorphic prefixes identified. This is sound because the full state set of a generated prefix is the state set given by its blocks and hence is independent of the choice of generating history. Every stored representative itself carries a valid seed-and-completion history. Isomorphism preserves the graph-distance extension tests and point separation.

The bounded enumeration through sixteen atoms produces the following numbers of nonisomorphic first-failure prefixes. \[
\begin{array}{c|rrrrrrr}
 \text{atoms}&10&11&12&13&14&15&16\\ \hline
 \text{first failures}&1&2&6&30&133&796&5294
\end{array}
\] Total 6262. These include the failures during introduction and during all-known completion. They are not counts of all possible full OMPs or of all marked histories.

\subsection{Exact universal positivity certificates}\label{v16-greechie-fourloop-exact-universal-positivity-certificates}

For each recorded prefix introduce the original three seed partitions as noncommutative projection variables. In partition \(g\), two symbols \(p_{g0},p_{g1}\) suffice. The third is \(1-p_{g0}-p_{g1}\). Same-partition symbols are orthogonal idempotents. Use the reduced free product word basis consisting of the empty word and alternating-family words in these six symbols. A product with adjacent symbols from the same family reduces to zero if they differ and to one occurrence if they agree.

For each introduced atom express its projection as \(1-U-V\) using its recorded parents. Every atom is consequently an explicitly known self-adjoint affine polynomial in seed symbols. Complements are \(1-U\). The input relations are seed repeated-label equalities, all block sums minus one, both ordered products of each orthogonal pair in a listed block, and \(U^2-U\) for each atom expression. They vanish under every weak Hilbert interpretation because all atom images are orthogonal projections and every listed block is a partition of the identity.

For degree limit \(D\) build the rational row span of the polynomials \(u r v\), where \(r\) is a current relation and \(u,v\) are reduced words satisfying \(|u|+\deg r+|v|\le D\). Apply only the valid adjacent-family reductions above. Every row evaluates to zero under every weak Hilbert interpretation. Exact rational row reduction therefore proves any polynomial belonging to its span vanishes universally, without a trace or finite-dimensional restriction.

There are two additional universally sound positivity inferences. If a self-adjoint difference \(L=U-V\) of event projections has \(L^2\) in the zero row span, then \(L=0\), because \(\|Lh\|^2=\langle h,L^2h\rangle=0\) on all Hilbert vectors \(h\). Add \(L\) as a new relation. If two event projections satisfy \(FEF=0\) or \(EFE=0\) by row membership, then \(EF=FE=0\), since in the first case \((EF)^*(EF)=FEF=0\), and in the second interchange \(E,F\). Add both ordered quadratic products. Event projections used for these tests include all atoms and their complements. These are identities of operators.

For \(D=2,3,4\) successively, the attached verifier builds this row space, checks the difference of each still indistinguishable pair, applies the available positivity rules until no further relations are obtained at that degree or all indistinguishable pairs have been proved identical, and then proceeds to the next degree if necessary. The square test starts at \(D=2\) and the sandwich test at \(D=3\). Each state-collision pair is taken from the exact seed-bit table recorded above (including zero, unit, atoms and complements). Its two event labels are distinct in the source. The degrees bound only these specific certificates.

All computations use Python Fraction arithmetic. There is no modular inference in the final certificates. The exact run reports the following counts. \[
\begin{array}{c|rrrr}
 \text{first sufficient degree after positivity closure}&2&3&4&\text{uncertified}\\\hline
 \text{prefix count}&5732&526&4&0
\end{array}
\] In 972 prefixes at least one new relation was added by a positivity inference in the verifier (the count records use of this rule and makes no assertion of necessity). In total all 6262 prefixes have all their recorded indistinguishable event pairs forced equal. Thus no nonseparating source of the theorem can have a faithful weak Hilbert representation. This completes the forward implication.

\subsection{Reproduction and scope}\label{v16-greechie-fourloop-reproduction-and-scope}

The archive includes the C++ enumerator, the rational verifier, the input file and the output log. Consult the accompanying manifest for file hashes.

Compile with GNU g++ and libstdc++ in C++17 mode. Run the enumerator with argument 16 and keep stdout records whose first field is at most 16 (the introducer also inspects a next frontier, and these larger records are deliberately excluded). Run the rational verifier with argument 16 in the directory with the frozen input and compare its stdout to the frozen exact log. It writes any surviving record (none) to a separate JSONL file. The bounded input file is the filtered part of the original full run through its later size cap. Filtering never excludes a prefix of the theorem's size. No claim is made about larger prefixes.

This extends the previously verified pure three-atomic three-block classification from no-four-loop sources to the bounded four-loop-allowing source class, using a stronger positivity rule. It does not establish any fixed upper bound for all four-loop-allowing sources, any classification of all sixteen-atom diagrams, or separation of arbitrary physical closures of two arbitrary finite PVMs and one ternary PVM. The latter remains open.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\renewcommand{\runningtitle}{References}

\clearpage
\renewcommand{\Q}{\mathbb Q}
\counterwithout{equation}{section}
\renewcommand{\addtocontents}[2]{}
\renewcommand{\runningtitle}{Weak embeddings and complete targets}
\fancyhead[R]{\small\sffamily\color{quiet}Supplement\enspace C2.0}
\setcounter{page}{1}
\renewcommand{\thepage}{A\arabic{page}}
\setcounter{section}{0}
\setcounter{equation}{0}
\setcounter{footnote}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{sup2.\arabic{section}}
\renewcommand{\theHequation}{sup2.\arabic{equation}}
\renewcommand{\theHtable}{sup2.\arabic{table}}
\renewcommand{\theHfigure}{sup2.\arabic{figure}}
\pdfbookmark[0]{C2 - Finite obstruction and upper bounds}{supplement2}

\thispagestyle{empty}
\noindent\textcolor{teal}{\sffamily\bfseries SUPPLEMENT C2}
\hfill{\sffamily 27 December 2026\quad C2.0}\par
\noindent\textcolor{teal}{\rule{\linewidth}{.7pt}}
\vspace{6pt}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{21}{25}\selectfont
A finite orthomodular poset separating\\
abstract and countably complete targets\par}
\vspace{7pt}
\noindent{\sffamily\large\color{teal}Weak embeddings after Harding--Wang Problem 9\par}
\vspace{13pt}
\noindent{\sffamily\bfseries Joaquim Reizi Higuchi}\par
\noindent{\small\sffamily The Open University of Japan\ \(\cdot\)\ ORCID 0009-0006-1392-3770}\par
\vspace{12pt}
\noindent\textbf{Abstract}\par
\noindent
We construct a finite orthomodular poset with an order-reflecting weak
embedding in a modular ortholattice. Every weak morphism from it to a
countably complete orthomodular lattice identifies a fixed pair of
distinct elements. Weak morphisms preserve orthocomplement and
finite orthogonal joins. The obstruction uses a single countable
orbit join. A rational model modulo uniformly bounded rank gives
the finite source. We also give a signed example with \(106455\)
atoms and a computable infinite example with local Euclidean models.
An infinitary incidence criterion characterizes countably complete
targets. The same criterion works for each prescribed infinite
bound on join arity. A further width condition characterizes existence
of one complete host. We separate both questions from orthomodularity
of the full address completion. On finite inputs, weak embedding into
complete or countably complete targets is \(\Sigma^0_2\)-hard, even
with the promise of an abstract host. For Hilbert targets of unrestricted
dimension the bound is exact. These complexity statements hold with
or without order reflection.
\par\medskip
\noindent{\small\textbf{Keywords.} Orthomodular poset, orthomodular lattice,
weak embedding, completion, Sasaki projection, bounded rank, arithmetical hierarchy.}
\par\smallskip
\noindent{\small\textbf{2020 Mathematics Subject Classification.}
06C15, 03G12, 03C05, 03D35.}
\smallskip
\par\medskip\noindent\textbf{Guide.} Section 2 gives the finite obstruction. Section 4 supplies the cardinal and definability bounds used in C5. For the remaining constructions see the section bookmarks.
\clearpage
\section{The precise implication}\label{c2-sec:scope}
Harding and Wang ask in Problem~9 \cite[p.~13]{c2-HW},
\emph{When can an omp be embedded into an oml?}
The paragraph that follows specifies injectivity, orthocomplements and
finite orthogonal joins. We take these operations literally and change
only the target requirement. Problem~8 asks for the closed-subspace
lattice of some Hilbert space. Problem~1 and the OML branch of
Problem~2 concern embeddings preserving the lattice operations.
The OMP branch of Problem~2 uses the same weak maps as Problem~9
\cite[pp.~3, 13--14]{c2-HW}, with a \(\sigma\)-complete OMP as target.
Every finite OMP already qualifies as such a target, since every
orthogonal sequence in it has finite nonzero support. Here we require
an actual lattice, with no Hilbert representation assumption.

We work in classical ZFC and admit the singleton.
An orthomodular poset (OMP) \(P\) is a bounded poset with an
order-reversing involution \(x\mapsto x'\) satisfying \(x\vee x'=1\),
joins \(x\oplus y\) for \(x\le y'\),
and the law \(y=x\oplus(y\wedge x')\) for \(x\le y\).
An orthomodular lattice (OML) additionally has all binary meets and joins.
All structures have set-sized carriers. A weak morphism preserves
orthocomplement and finite orthogonal joins, including orthogonality
and the empty join. This implies monotonicity by the law just stated.
A weak embedding is an injective weak morphism. We say it reflects order
if \(m(x)\le m(y)\) implies \(x\le y\). No preservation of infinite
source joins is required.

For \(m=W,R\) write \(E_m^A(P),E_m^S(P),E_m^C(P)\) for existence of,
respectively, an abstract, a \(\sigma\)-complete or a complete OML target,
in mode \(m\) (weak or order-reflecting weak). Countable completeness
means existence of joins of all sequences. Requiring just countable
orthogonal sums gives the same class: replace a sequence by its partial
joins \(b_n\), then by \(b_0\) and \(b_{n+1}\wedge b_n'\).
Completeness means existence of all set-indexed joins.
The implications \(E_m^C\Rightarrow E_m^S\Rightarrow E_m^A\)
and \(E_R^j\Rightarrow E_W^j\) are immediate.

We prove, in particular,
\[
 \boxed{\ \exists P\ \text{finite OMP}\quad E_R^A(P)\ \land\
           \neg E_W^S(P).\ }
\]

\paragraph{Relation to the incidence criterion.}
Let \(p\preceq q\) mean that the four finite inference rules of
\cite[Sec.~1]{c2-P9} applied to the old orthogonal unit triples derive
the edge \(p\mathrel{\#}q'\). Set
\(K_P=\{(p,q):p\preceq q,\ q\preceq p\}\).
The criterion of the version 1.0 preprint gives
\[
 E_W^A(P)\ \Longleftrightarrow\ K_P=\Delta_P,\qquad
 E_R^A(P)\ \Longleftrightarrow\ {\preceq}={\le_P}.
\]
Here \(\Delta_P\) denotes equality. Thus even the exact recovered order is insufficient for either stronger
target. A finite OML would itself be a complete host, so the finite
source must lack some binary lattice operations.

\paragraph{Two distinct mechanisms.}
The orbit argument in \cite{c2-Orbit,c2-P1} uses infinitely many source
comparisons for finite words. Our finite diagram gives the requisite
bounds from two commuting families by a finite list of old partitions.
One can see why a cofinite reduced product alone would be ineffective.
A finite positive diagram in such a quotient holds on a common tail.
For each required inequality of distinctness, choose a coordinate on
that tail witnessing it. A finite product of the chosen complete factors
realizes the diagram and separates all marked pairs. The same reasoning
works for failed order comparisons. We use a different congruence that
discards bounded rank even at every coordinate.

The countable source of Section~\ref{c2-sec:counter} has the opposite local
behaviour. It realizes every finite fragment in a complete target.
The obstruction there uses the constant-coordinate theorem of
\cite{c2-Local,c2-P1}. Its extra steps address precisely the weak map signature.
Neither argument assumes the existence of atoms, traces or states
in the target.

\paragraph{Which result addresses which question?}
Theorems~\ref{c2-thm:finite} and \ref{c2-thm:obstruction} concern existence
of \emph{any} host with the required completeness. The first is a
finite source, with a separate explicit height-three variant in
Corollary~\ref{c2-cor:height-three}. The second is itself a countably
infinite modular ortholattice. In particular the proposed lifting
fails even if one can change the original embedding freely.
Section~\ref{c2-sec:arity} gives an exact test for countable completeness
and a strengthened test for full completeness.
Sections~\ref{c2-sec:all-addresses} and \ref{c2-sec:concrete-failure}
deal with a \emph{specified} completion. This completion may fail
orthomodularity even when a finite Boolean host is available.

Sections~\ref{c2-sec:order-reduction}--\ref{c2-sec:sharp} study computable
many-one reductions. We use \(E_m^F\) for a finite OML target,
\(E_m^H\) for a Hilbert projection lattice in unrestricted dimension.
The finite-input picture is as follows. The first two rows for
mode \(W\) are from \cite[Part~III]{c2-P9}. For the last row Sun
\cite[Theorem~1.3]{c2-Sun} proves \(\Pi^0_1\)-hardness and a
\(\Sigma^0_2\) upper bound in mode \(W\), as well as sharper statements
on special classes and for finite-dimensional targets.
We use a conjugation orbit indexed by all integers to obtain
the second-level lower bound.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Target & Finite input, either mode & Reference here\\
\midrule
Arbitrary OML & \(\Pi^0_1\)-complete & Theorem~\ref{c2-thm:order-red}, \cite{c2-P9}\\
Finite OML & \(\Sigma^0_1\)-complete & Theorem~\ref{c2-thm:order-red}, \cite{c2-P9}\\
Countably complete OML & \(\Sigma^0_2\)-hard, in \(\Pi^1_2\) & Prop.~\ref{c2-prop:upper}, Thm.~\ref{c2-thm:sharp}\\
Complete OML & \(\Sigma^0_2\)-hard & Theorem~\ref{c2-thm:sharp}\\
Hilbert lattice & \(\Sigma^0_2\)-complete & Theorem~\ref{c2-thm:hilbert}\\
\bottomrule
\end{tabular}
\end{center}
The complete-host upper bound in Proposition~\ref{c2-prop:upper}
is set-theoretic. The two middle completeness requirements remain
distinct in the analysis.

\section{A finite source inside a quotient of modular ortholattices}
\label{c2-sec:finite}
\begin{theorem}\label{c2-thm:finite}
There exists a \emph{finite} orthomodular poset \(P_*\) and distinct
\(t,d\in P_*\) such that
\begin{enumerate}
\item \(P_*\) embeds order-reflectingly, preserving orthocomplement
and every finite orthogonal join, into a modular ortholattice.
\item Every weak morphism \(P_*\to C\) to every \(\sigma\)-complete
orthomodular lattice identifies \(t,d\).
\end{enumerate}
\end{theorem}
The first claim uses a finite subposet closed under the indicated
partial operations. Extracting finite pieces of a presentation with
unrestricted binary joins would not justify this claim.

\subsection{A finite closure lemma}
For each \(N\ge 2\) let \(H_N\) be a finite-dimensional real inner product
space with a specified basis having rational Gram matrix.
Put \(L_N=\mathcal L(H_N)\), the lattice of all subspaces. For subspace
sequences write \(A\simeq B\) when
\[
 \sup_N \operatorname{dist}(A_N,B_N)<\infty,\qquad
 \operatorname{dist}(U,W)=\dim(U+W)-\dim(U\cap W).
\]
Here \(\operatorname{dist}\) is the sum of the two codimensions over
\(U\cap W\). It satisfies the triangle inequality: for the directed
codimension \(\delta(U,W)=\dim U-\dim(U\cap W)\), first intersect \(U\)
with an intermediate subspace \(D\) and then with \(W\). The losses are at
most \(\delta(U,D)\) and \(\delta(D,W)\). Adding or intersecting both
arguments with a fixed subspace cannot increase either distance, by
passage to the quotient or restriction to a subspace. Orthogonal
complements interchange the two directed losses. Consequently
\[
                   M=\left(\prod_N L_N\right)/{\simeq}
\]
is a bounded ortholattice and is modular, since these laws are equational.
It is thus an OML, without any assumption about infinite joins.

For each subspace \(U\) let \(p_U\) denote its orthogonal projector.
The kernel of \(p_U-p_W\) is
\((U\cap W)\oplus(U^\perp\cap W^\perp)\): a common projected value lies
in both spaces, and subtracting it leaves a vector in both kernels.
Thus \(\operatorname{rank}(p_U-p_W)=\operatorname{dist}(U,W)\).
In the real associative algebra
\[
 \mathcal A=\left(\prod_N\operatorname{End}_{\mathbb R}(H_N)\right)
       \Big/\{(B_N):\sup_N\operatorname{rank}B_N<\infty\}
\]
the denominator is a two-sided ideal stable under adjoints.
Sending a class to its projector class gives an injective assignment
\(A\mapsto p_A\) on \(M\). Complements go to \(1-p_A\).
If \(A\perp B\) in \(M\), replace \(A_N\) by \(A_N\cap B_N^\perp\)
without changing its class. Hence \(p_{A\oplus B}=p_A+p_B\).

\begin{lemma}\label{c2-lem:finiteclosure}
For any finite list of elements of \(M\) represented by subspaces having
rational bases in each \(H_N\), the closure in \(M\) under orthocomplement
and finite orthogonal sums is finite. With inherited order it is an OMP
and its inclusion is an order-reflecting weak embedding.
\end{lemma}
\begin{proof}
The given projectors have rational matrices by the Gram formula. Include
the identity among them. Choose a maximal \(\mathbb Q\)-independent sublist
\(A_1,\ldots,A_k\) of their classes in \(\mathcal A\).
They are also \(\mathbb R\)-independent. Indeed if a nontrivial real
combination had uniformly bounded rank, say at most \(R\), write its
coefficients using a basis \(\beta_1,\dots,\beta_l\) for their rational
span. With rational combinations \(B_j\) of the chosen representatives
the matrix at each coordinate would be
\(\sum_{j=1}^l\beta_j B_{j,N}\) of rank at most \(R\).
Choose at most \(R\) of its columns spanning its real column space.
The corresponding columns of all the \(B_{j,N}\) together span a
rational subspace of dimension at most \(lR\). Every rational linear
functional vanishing on that subspace vanishes on every column of the
real combination. By rational independence of the \(\beta_j\) it
therefore vanishes on every column of every \(B_{j,N}\).
Hence all \(B_j\) have uniformly bounded rank, contradicting the choice
of the \(A_i\). This argument permits the selected columns to depend on \(N\).

All projector classes in the closure lie in the integer span of the
original list. In \(E=\operatorname{span}_{\mathbb R}\{A_1,\ldots,A_k\}\)
this span lies in a discrete grid, by clearing the finitely many
denominators of the rational coordinates. The idempotents in \(E\)
are bounded. To see this, fix any norm on the finite-dimensional space
\(E+E^2\), where \(E^2\) denotes the span of products. An unbounded
sequence of idempotents in \(E\), normalized and passed to a subsequence,
would converge to a unit vector \(x\in E\) with \(x^2=0\) by continuity
of multiplication on \(E\times E\). But \(x\) has self-adjoint
representatives \(x_N\), and
\(\operatorname{rank}(x_N^2)=\operatorname{rank}(x_N)\) at every
coordinate. Thus \(x=0\) in \(\mathcal A\), a contradiction.
The grid contains only finitely many such bounded elements.

Finally, with \(0,1\) included, the closure has all inherited orthogonal
joins. For \(a\le b\) it contains \((a\oplus b')'=b\wedge a'\), so the
orthomodular law holds in the induced order. Inclusion reflects order
and preserves the required operations.
\end{proof}
\subsection{A finite partition system with a forced collision}\label{c2-sec:fc}
All orthomodular lattices here are bounded. We use \(x\perp y\) for
\(x\leq y'\) and \(x\oplus y\) for the join of an orthogonal pair.
In a finite list of unit partitions, symbols need not denote nonzero
or distinct elements. We use the following expansions throughout.
Each required complement \(x'\) is a symbol constrained by a binary
unit partition with \(x\). The equation \(z=x\oplus y\) abbreviates
the partition \((x,y,z')\). For \(x\le y\) introduce a fresh \(u\)
with \(y=x\oplus u\), and express \(x\perp y\) by \(x\le y'\).
For \(x\mathrel{\mathrm C} y\) introduce a unit partition
\((v_{11},v_{10},v_{01},v_{00})\) and impose
\(x=v_{11}\oplus v_{10}\), \(y=v_{11}\oplus v_{01}\).
This is compatibility. These conventions allow repeated values
between different symbols and permit the bounds.

\begin{proposition}\label{c2-prop:fc-collision}
There is an explicitly specified finite list of unit partitions with
two symbols \(t,d\) such that
\begin{enumerate}
\item every realization in every \(\sigma\)-complete orthomodular
lattice satisfies \(t=d\),
\item there is a realization with \(t\ne d\) in a quotient of a product
of finite-dimensional real subspace lattices by uniformly bounded
dimension errors. Every symbol has representatives whose projection
matrices are rational in a fixed basis of each factor, with a positive
definite rational Gram matrix for that basis.
\end{enumerate}
\end{proposition}

\subsubsection{Forcing zero common lower bound}
We first specify a finite list denoted \(Z_k(P,Q)\), for an integer
\(k\geq 0\). One step introduces \(H_\eta,R_\eta,E_\eta\) for each
\(\eta\in\{+,-\}\) and imposes
\begin{equation}\label{c2-eq:fc-step}
 E_\eta=H_\eta\oplus R_\eta,\qquad P\le E_\eta,\qquad
 Q\perp R_\eta.
\end{equation}
For \(k=0\) append \(H_+\perp H_-\). For \(k>0\) append
\(Z_{k-1}(H_+,H_-)\), with fresh internal symbols.
In any OML every \(z\le P,Q\) lies below each
\(E_\eta\wedge R_\eta'=H_\eta\). Here and below we use the interval
law \((u\oplus v)\wedge v'=u\), the dual orthomodular law.
Induction proves that \(Z_k(P,Q)\) forces \(P\wedge Q=0\).

The angle bound in the terminal step is related to the two-plane
calculation of \cite[Sec.~4]{c2-Brunet}. Here the constructions apply
to subspaces of arbitrary finite dimension, with rational coordinates
for both the new Gram matrices and the labels.
\begin{lemma}\label{c2-lem:fc-gad}
Suppose \(P,Q\) are rational subspaces in a finite-dimensional real
inner product space given with a rational positive definite Gram
matrix. Write \(\Pi_Q\) for orthogonal projection onto \(Q\).
In a finite orthogonal extension with rational positive definite Gram
matrix there are rational realizations of
\begin{enumerate}
\item \(Z_0(P,Q)\) if \(\|\Pi_Q|_P\|<1/3\),
\item \(Z_6(P,Q)\) if \(\|\Pi_Q|_P\|\leq 1/\sqrt{2}\).
\end{enumerate}
All such extensions for finitely many pairs may be made together.
\end{lemma}
\begin{proof}
Rational means spanned by vectors with rational coordinates.
For a rational basis matrix \(B\) of a subspace and ambient Gram
matrix \(G\), its projection is \(B(B^\top GB)^{-1}B^\top G\).
The zero subspace has zero projection.
Thus sums, complements, intersections and orthogonal projections
use rational arithmetic.

Let \(J:P\longrightarrow H\) be the inclusion into the current
space \(H\), \(T=\Pi_QJ\), \(Y=J-T\), \(D=T^*T\). Then
\(Y^*Y=I-D\) and \(T^*Y=0\).
We construct maps \(Y_\eta\) into \(Q^\perp\) in an enlarged
space, with
\[
 Y_\eta^*(Y-Y_\eta)=0.
\]
Set \(H_\eta=\operatorname{ran}(T+Y_\eta)\),
\(R_\eta=\operatorname{ran}(Y-Y_\eta)\), and
\(E_\eta=H_\eta\oplus R_\eta\). Their defining ranges are orthogonal,
\(J=(T+Y_\eta)+(Y-Y_\eta)\), and \(R_\eta\perp Q\).
This realizes \eqref{c2-eq:fc-step}.

For the terminal step use two new, mutually orthogonal summands,
also orthogonal to \(H\), and maps \(U,V\) from \(P\) into them
with
\[
 U^*U=(I-9D)/16,\qquad V^*V=(I+3D)/8.
\]
These operators are positive definite since \(\|T\|<1/3\).
For either operator \(F\), take a copy of the coordinate space of
\(P\) with the form \((x,y)\mapsto\langle x,Fy\rangle_P\), and
use the identity in these coordinates. This gives the required
map with rational entries and rational Gram matrix.
Set \(Y_\pm=Y/4+U\pm V\). Direct expansion yields
\[
 Y_\pm^*Y_\pm=(I-D)/4=Y_\pm^*Y,\qquad
 (T+Y_+)^*(T+Y_-)=D+(I-D)/16+U^*U-V^*V=0 .
\]
This is the terminal orthogonality.

For a nonterminal step let \(W\) be a copy of \(Y\) in a new
orthogonal summand, with \(W^*W=I-D\), and put \(Y_\pm=(Y\pm W)/2\).
Then \(Y_\pm^*Y_\pm=Y_\pm^*Y=(I-D)/2\). With \(L_\pm=T+Y_\pm\),
\[
 L_\pm^*L_\pm=(I+D)/2,\qquad L_+^*L_-=D.
\]
Consequently the cosine bound \(s=\|T\|\) becomes at most
\(F(s)=2s^2/(1+s^2)\) for \(H_+,H_-\).
Indeed \(L_\pm((I+D)/2)^{-1/2}\) are isometries onto these spaces
and the cross product of their adjoints and maps is
\(2D(I+D)^{-1}\), of norm \(F(s)\) by diagonalization.
The square root is used only in the norm estimate.
The zero domain has zero images and obeys the same bound.
The function \(F\) increases on \([0,1]\). Starting with
\(1/\sqrt{2}\), the first three values are \(2/3,8/13,128/233\),
with \(128/233<11/20\). The next three are less than \(7/15,9/25,1/3\),
respectively, by substitution. The terminal step applies after these
six steps. All specified ranges and sums extend by zero in further
orthogonal summands. Complements and witnesses for the abbreviations
are taken in the final ambient space. This permits all the auxiliary
systems to coexist.
\end{proof}

\subsubsection{The list of relations}
For \(i=0,1\) use symbols \(r_i,g_i,T_i,M_i,A_i,B_i\), and use the
further symbols \(a,b,t,X,e,f,d\).
Impose exactly the following constraints with the expansions above.
\begin{equation}\label{c2-eq:fc-system}
\begin{aligned}
 &a\mathrel{\mathrm C}r_i,\qquad
 g_j\mathrel{\mathrm C}r_i\quad(i,j=0,1),\qquad
 g_i\mathrel{\mathrm C}T_i\quad(i=0,1),\\
 &T_i=t\oplus M_i=A_i\oplus B_i,\qquad
 A_i\le r_i,\qquad B_i\le r_i'\quad(i=0,1),\\
 &Z_6(A_i,M_i),\qquad Z_6(B_i,M_i)\quad(i=0,1),\\
 &t\perp a,\qquad g_1=a\oplus b,\qquad
 Z_0(g_0,b),\qquad X\le g_0,\quad X\le g_1,\\
 &e=t\oplus f=X\oplus d,\qquad Z_0(f,d).
\end{aligned}
\end{equation}
In the compatible pairs only the indicated two indices are used.
Every expansion is finite and independent of any dimension.

\subsubsection{The collision in every countably complete target}
We give the finite algebra used in the target argument.
For \(p\) in an OML put \(\pi_p(x)=p\wedge(p'\vee x)\).
Orthomodularity gives \(p'\vee\pi_p(x)=p'\vee x\), and the interval
law gives \(\pi_p(u)=u\) for \(u\le p\). Hence
\[
 \pi_p(x)\le y\quad\Longleftrightarrow\quad
 x\le p'\vee(p\wedge y).
\]
The forward implication follows by adjoining \(p'\), and the reverse
one by applying \(\pi_p\). This adjunction makes \(\pi_p\) preserve
every existing supremum. Indeed, an upper bound \(y\) of all
\(\pi_p(x)\) in a family is equivalent to \(p'\vee(p\wedge y)\)
bounding the family, hence its supremum when that exists.

The elements compatible with \(p\) are precisely \(u\oplus v\)
with \(u\le p,\ v\le p'\). Such a decomposition gives
\(\pi_p(u\oplus v)=u=p\wedge(u\oplus v)\). Conversely, if
\(\pi_p(x)\le x\), set \(u=\pi_p(x)\). Then
\(x=u\oplus(x\wedge u')\), and \(x\wedge u'\le p'\) because
\(x\le u\oplus p'\). These decompositions give the four parts in
a compatibility partition, using \(p\wedge u'\) and \(p'\wedge v'\)
as the other two parts. In particular compatibility is symmetric.
For fixed \(p\) such elements are closed under finite joins by
joining the parts under \(p\) and the parts under \(p'\)
separately. They are closed under complementation by the same
four-part partition, and hence under finite meets.
If \(p\mathrel{\mathrm C}q\), then
\(\pi_p\pi_q(x)\le\pi_p(q)=p\wedge q\).
For \(u\le p\) one has \(\pi_u\pi_p=\pi_u\), by adjoining \(u'\)
to \(p'\vee\pi_p(x)=p'\vee x\). Applying \(\pi_{p\wedge q}\)
to \(\pi_p\pi_q(x)\) now gives
\[
 \pi_p\pi_q=\pi_{p\wedge q}=\pi_q\pi_p.
\]
These arguments use only the OML axioms.

\begin{proof}[Proof of Proposition~\ref{c2-prop:fc-collision}, first assertion]
Take a realization of \eqref{c2-eq:fc-system} in a \(\sigma\)-complete
OML. For either \(i\), consider the two triples
\((p,U,V)=(r_i,A_i,B_i)\) and \((r_i',B_i,A_i)\).
Since \(T_i=U\oplus V\), \(U\le p\), \(V\le p'\), we have
\(q=\pi_p(t)\le\pi_p(T_i)=U\).
Then \(U\wedge q'\le p\wedge q'\le t'\), the last inequality
following from \(p'\vee q=p'\vee t\).
Thus \(U\wedge q'\le U\wedge(T_i\wedge t')=U\wedge M_i=0\).
Orthomodularity gives \(q=U\) in both cases.

Let \(\mathcal W\) be all finite words, including the empty word, in
the four maps \(\pi_{r_i},\pi_{r_i'}\) for \(i=0,1\). Form
\[
                       c=\bigvee_{w\in\mathcal W}w(t).
\]
This countable supremum is the only infinitary operation required.
Every letter sends \(c\) below \(c\) by preservation of this
supremum. All words do so by monotonicity.
Each letter preserves the bound \(a'\), since \(a\) is compatible
with both \(r_i\). As \(t\le a'\), we obtain \(c\le a'\).
The preceding two projection identities give \(T_i=A_i\oplus B_i
\le c\). Consequently
\(\pi_{g_i}(t)\le\pi_{g_i}(T_i)\le T_i\le c\).
Every \(\pi_{g_i}\) commutes with every letter, so
\[
 \pi_{g_i}(c)=\bigvee_{w\in\mathcal W}w(\pi_{g_i}(t))\le c.
\]
It follows that \(c\) is compatible with \(g_0,g_1\) and their
meet \(y\). Since \(g_1\wedge a'=b\),
\[
 y\wedge c\le g_0\wedge b=0.
\]
Compatibility yields \(X\le y\le c'\), so \(t\perp X\).
Finally \(t\vee X\le e\) and
\(e\wedge(t\vee X)'=(e\wedge t')\wedge(e\wedge X')=f\wedge d=0\).
Orthomodularity gives \(e=t\vee X\) and the interval law gives
\(d=e\wedge X'=t\).
\end{proof}

\subsubsection{A rational model sequence with bounded dimension errors}
\begin{proof}[Proof of Proposition~\ref{c2-prop:fc-collision}, second assertion]
For each integer \(N\ge2\) put \(m=2N\) and
\(K=\mathbb R^m\) with orthonormal basis \(e_0,\dots,e_{m-1}\).
Start in \(K\otimes K\) with its Euclidean tensor product.
Set \(\delta=1/10\) and, for \(i=0,1\), let
\[
 J_i=\{j:0\le j<m-1,\ j\equiv i\pmod 2\},
 \qquad U_j=\operatorname{span}\{e_j,e_{j+1}\}.
\]
For \(j\in J_0\cup J_1\) put
\(v_j=e_j+\delta e_{j+1}\), \(w_j=e_j+e_{j+1}\).
Use the subspaces
\begin{align*}
 a&=\mathbb R e_0\otimes K,\qquad
 g_0=\left(\bigoplus_{j\in J_0}\mathbb R v_j\right)\otimes K,\\
 b&=\left(\mathbb R e_{m-1}\oplus
       \bigoplus_{j\in J_1}\mathbb R v_j\right)\otimes K,
       \qquad g_1=a\oplus b,\\
 r_i&=K\otimes\left(\bigoplus_{j\in J_i}\mathbb R w_j\right),
 \qquad T_i=\bigoplus_{j\in J_i}(U_j\otimes U_j),\\
 t_i&=\operatorname{span}\{e_k\otimes e_k:
                      k\in\{j,j+1\},\ j\in J_i\},\\
 M_i&=T_i\cap t_i^\perp,\qquad
 A_i=T_i\cap r_i,\qquad B_i=T_i\cap r_i^\perp .
\end{align*}
Within these formulas each \(T_i\) is a sum of full two-by-two
blocks. Its summands are preserved by the projections onto \(g_i\)
and \(r_i\), so \(g_i\mathrel{\mathrm C}T_i\) and
\(T_i=t_i\oplus M_i=A_i\oplus B_i\).
Left and right projections act on different tensor coordinates,
giving all required compatibilities with \(r_i\).
On each of the two rows of a block, \(A_i,B_i\) use the right
directions \(e_j+e_{j+1},e_j-e_{j+1}\), respectively,
and \(M_i\) uses the off-diagonal coordinate. Thus
\[
 \|\Pi_{M_i}|_{A_i}\|=\|\Pi_{M_i}|_{B_i}\|=1/\sqrt{2}.
\]
The odd-row component of every unit vector of \(g_0\) has norm at
most \(\delta\). The even-row component of every unit vector of
\(b\) has norm at most \(\delta\), since the unpaired last row is
odd. Splitting an inner product into the even and odd rows gives
\(\|\Pi_b|_{g_0}\|\le2\delta<1/3\).

Use \(t=t_1\), and put
\[
 u=\sum_{j=0}^{m-1}\delta^j e_j,\qquad
 X=\mathbb R u\otimes K,\qquad
 e=t+X,\qquad f=e\cap t^\perp,\qquad d=e\cap X^\perp.
\]
Then \(t\perp a\). On each adjacent pair the coordinates of \(u\)
are in ratio \(1:\delta\), so \(X\le g_0,g_1\).
For a column \(1\le j\le m-2\) set
\(x_j=(u/\|u\|)\otimes e_j,\ z_j=e_j\otimes e_j\) and
\(\alpha_j=\langle x_j,z_j\rangle=\delta^j/\|u\|\).
The corresponding parts of \(f,d\) are the lines spanned by
\(x_j-\alpha_j z_j,\ z_j-\alpha_j x_j\). Both vectors have norm
\(\sqrt{1-\alpha_j^2}\), and their normalized inner product is
\(-\alpha_j\). On columns \(0,m-1\) the space \(d\) vanishes.
Thus \(\|\Pi_d|_f\|\le\delta<1/3\).
Moreover \(t\cap d=0\), since every \(\alpha_j>0\).
Both \(t\) and \(d\) have dimension \(m-2\).
All of the subspaces are rational, since only the angle calculation
used normalized vectors.

Apply Lemma~\ref{c2-lem:fc-gad} to the six pairs in
\eqref{c2-eq:fc-system}. Use the resulting finite ambient space
\(H_N\), with all original subspaces included in its first summand.
Compatibility persists on extension by zero. For the abbreviations
take the final complements, relative differences and the four
simultaneous subspaces for each compatible pair. All these witnesses
are rational. In each coordinate all the expanded clauses hold,
with \(t_i\) used in \(T_i=t_i\oplus M_i\) and \(t_1\) used for all
other occurrences of \(t\). The sole change needed to use a single
label \(t\) is harmless in the quotient because \(t_0\) and \(t_1\)
differ in just two diagonal lines.

Use the quotient \(M\) of Lemma~\ref{c2-lem:finiteclosure},
with coordinates \(N\ge2\). There \(t_0,t_1\) coincide, whereas
\(\operatorname{dist}(t,d)=2(m-2)\) is unbounded. This gives the
required realization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c2-thm:finite}]
Use the rational model above and let \(P_*\) be the closure of the values
of all symbols of the expanded list in \(M\) under orthocomplement
and finite orthogonal sums. Take its induced order.
Lemma~\ref{c2-lem:finiteclosure} applies to this finite list, including all
auxiliaries. In particular \(P_*\) is finite, contains distinct \(t,d\),
and the inclusion into \(M\) is an order-reflecting weak embedding.
Every unit partition of the list is an old orthogonal partition in
\(P_*\). After applying any weak morphism to a \(\sigma\)-complete OML
it is still a unit partition. The first assertion of
Proposition~\ref{c2-prop:fc-collision} then gives equality of the two images.
\end{proof}

\subsection{A proper realization of every symbol}\label{c2-sec:fc-proper}
The finite list of \eqref{c2-eq:fc-system} can be expanded so that every
symbol is proper in the rational quotient realization. Here proper
means distinct from both bounds. In this expansion reuse each
complementary name, simplify double complements, and express
\(x\perp y\) by \((x,u,y)\) with a fresh \(u\). In particular, for
\(B_i\le r_i'\) use \((B_i,u,r_i)\). Keep all other witnesses private
to the displayed constraints.

\begin{lemma}\label{c2-lem:fc-proper}
The resulting 432 symbols in 292 unit partitions have a simultaneous
proper realization in the quotient of
Proposition~\ref{c2-prop:fc-collision}. The marked values
\(t,d,t',d'\) are pairwise distinct. There are 68 binary, 216 ternary
and eight four-entry partitions. No row repeats a symbol.
\end{lemma}
\begin{proof}
Write \(n_i=N-i,\ \ell_i=N+i,\ m=2N\) and let
\(D=\dim H_N\) for the specified auxiliary construction, using
minimal copies of the domains for the new summands.
For a mark \(x\) let \(\rho_x\) denote the dimension of its chosen
representative. We show that both \(\rho_x\) and \(D-\rho_x\) are
unbounded as \(N\) grows. These are exactly the distances to the
bounds in each coordinate.

For the 19 original symbols the ranks follow from the block
decompositions and the line computations in the rational model.
\[
\begin{array}{c|cccccc}
x&a,X,f&b&t,d&e&g_i&r_i\\ \hline
\rho_x&m&mN&m-2&2m-2&m\ell_i&mn_i
\end{array}
\qquad
\begin{array}{c|cc}
x&T_i&M_i,A_i,B_i\\ \hline
\rho_x&4n_i&2n_i
\end{array}
\]
At a step of \(Z_k(P,Q)\), put \(p=\rho_P,\ q=\rho_Q\), and in the
notation of Lemma~\ref{c2-lem:fc-gad} write \(D_0=T^*T\).
At a nonterminal step the Gram operators of the maps defining
\(H_\eta,R_\eta\) are \((I+D_0)/2,(I-D_0)/2\), respectively.
At a terminal step they are \((I+3D_0)/4,3(I-D_0)/4\), respectively.
The angle bounds give \(\|D_0\|<1\), so these maps are injective.
The ranks of \(H_\eta,R_\eta,E_\eta\) are \(p,p,2p\).
In particular \(p\) is unchanged throughout the recursion.
Each \(Z_6\) uses \(6p+2p=8p\) new dimensions. The two such
systems for a given \(i\) each have \(p=2n_i\).
The two \(Z_0\) systems have \(p=mN,m\). Thus
\[
 D=m^2+32(n_0+n_1)+2mN+2m
   =2m^2+34m-32 .
\]
In particular \(D-m^2\) tends to infinity. All original symbols,
and the \(H_\eta,R_\eta,E_\eta\), have unbounded rank at most
\(m^2\). At every step \(m-2\le q\le p\le m^2/2\).
The witnesses for \(P\le E_\eta\), \(Q\perp R_\eta\), and terminal
\(H_+\perp H_-\) have ranks \(p,D-p-q,D-2p\), respectively.
All three ranks and their codimensions are unbounded.

For a compatibility partition of \(x,y\), the ranks in the order
\(11,10,01,00\) are
\[
  s,\quad \rho_x-s,\quad \rho_y-s,\quad
  D-\rho_x-\rho_y+s,\qquad
  s=\begin{cases}
       n_i & (x,y)=(a,r_i),\\
       \ell_j n_i & (x,y)=(g_j,r_i),\\
       2n_i & (x,y)=(g_i,T_i).
     \end{cases}
\]
The first two intersection dimensions use the two tensor factors.
For the last one each paired block contributes one left direction
and two right coordinates. The \(00\) corner contains all the new
summands. For \((a,r_i)\) the middle two ranks are \(m-n_i\) and
\((m-1)n_i\). For \((g_j,r_i)\) they are \(\ell_j(m-n_i)\) and
\((m-\ell_j)n_i\), with \(m-\ell_j\ge N-1\). For \((g_i,T_i)\)
they are \(m\ell_i-2n_i\) and \(2n_i\).
Every corner therefore has unbounded rank and codimension.

The remaining order and orthogonality witnesses have the ranks
\[
\begin{array}{c|c}
\text{constraint}&\text{rank of its witness}\\ \hline
 A_i\le r_i&(m-2)n_i\\
 B_i\le r_i'&D-(m+2)n_i\\
 X\le g_i&m(\ell_i-1)\\
 t\perp a&D-2m+2
\end{array}
\]
Both these ranks and their complements are unbounded, since
\(N-1\le n_i\le N\), \(N\le\ell_i\le N+1\) and \(m=2N\).
Complement names interchange rank and codimension.
The single use of \(t_0\) in place of the representative \(t=t_1\)
changes the rank by two. This leaves all quotient values unchanged.
The two marked elements differ by Proposition~\ref{c2-prop:fc-collision}.
Their distance from being complementary is unbounded already by
the dimension difference \(D-2(m-2)\) between \(t'\) and \(d\).
In a nontrivial ortholattice no element equals its own complement.
These observations give all the claimed distinctions.

There are eight compatibility partitions and \(4\cdot7+2=30\)
steps of the zero-meet systems. The 19 original labels, 32 corners,
and \(30\cdot6=180\) step labels are supplemented by
\(6+60=66\) relative differences and \(1+60+6=67\) orthogonal
remainders. The complement names are those of
\(a,r_0,r_1,g_0,g_1,T_0,T_1,e\) and the 60 step values \(E_\eta\).
This gives 432 symbols and 68 binary partitions.
The ternary partitions comprise 16 compatibility sums, seven
original sums, six original order constraints, \(t\perp a\),
\(30\cdot6\) step constraints and six terminal orthogonalities.
This gives 216 ternary partitions. Each new witness has its own
name, the original pairs have distinct labels, and the summands in
a step have separate names from the complementary value of their
sum. Thus no partition repeats a name.
\end{proof}

If only two or three entries per row are desired, replace each
four-entry partition \((x,y,z,w)\) by
\((x,y,u),(z,w,v),(u,v)\) with private symbols \(u,v\).
Given the old partition use \(u=z\oplus w,\ v=x\oplus y\).
Conversely the three rows force \(x\oplus y=v,\ z\oplus w=u\)
with \(u\perp v\), so they give the old unit partition.
Both new values are proper whenever the four old parts are proper.
This version has 448 symbols, 76 binary and 232 ternary partitions.

\subsection{An explicit signed example of height three}
The construction of Theorem~\ref{c2-thm:finite} has a stronger positive
property, order reflection. We give a separate example in which
every atom and every unordered unit triple of atoms is specified by a short
algorithm and a checked file. This example concerns weak embeddings
alone.

\begin{lemma}[Two designated values]\label{c2-lem:anchors}
Let \(\mathcal D\) be a finite system of binary and ternary unit
partitions, with distinct symbols per clause and all symbols used.
Mark two different symbols \(t,d\). There is a computable height-three
OMP \(Q(\mathcal D;t,d)\) such that
\begin{enumerate}
\item every weak embedding into an OML yields in an interval a proper
realization of \(\mathcal D\) with unequal marked values,
\item every proper realization with unequal marked values in an OML
gives a weak embedding into a finite product of copies of that OML and
two-element Boolean algebras.
\end{enumerate}
Thus the equivalence holds for arbitrary, finite, countably complete
and complete OMLs separately. The source has a two-valued state
independently of the realization.
\end{lemma}

\begin{proof}
Use the guarded partition construction of \cite[Sec.~17]{c2-P9}. We recall
the features needed to make the modification precise. A letter denotes
an atom. A listed triple is a partition of the unit. Distinct triples
share at most one letter and there are no other triangles in the
co-occurrence graph. The order consists of bounds, the atoms, and their
formal complements, with \(a<b'\) exactly on edges. The unique third
letter in the triangle at an edge gives the complement of the
orthogonal sum, so these data give an OMP. A kite on nonadjacent
endpoints \(p,q\) adds twelve fresh letters and eight triples enforcing
\(p\le q\) in every OML realization. The letter names of different
kites are disjoint apart from the indicated endpoints.

There is a common guard \(z\). For each symbol \(x\), the construction
uses two levels of guarded pairs. The first pair has children
\(h_{x,0},h_{x,1}\), each with children \(u_{x,i},w_{x,i}\).
The guarded-pair equations imply, in every OML realization,
\[
 h_{x,0}\oplus h_{x,1}=z,\qquad
 u_{x,i}\oplus w_{x,i}=h_{x,i}.
\]
The occurrence triples and kites ensure that
\(X_x=u_{x,0}\oplus u_{x,1}\) solves the partitions in \([0,z]\).
Its relative complement there is \(Y_x=w_{x,0}\oplus w_{x,1}\).
In an embedding these two elements are nonzero. No assumption
that \(X_t\ne X_d\) is included in this earlier construction.

For each \(x=t,d\) add a private letter \(U_x\), two triples with
fresh \(D_{x,i}\), and three kites specified by
\[
      (U_x,w_{x,i},D_{x,i})\quad(i=0,1),\qquad
      u_{x,i}\le U_x\quad(i=0,1),\qquad U_x\le z .
\]
The two \(w\)'s for \(x\) are nonadjacent. The new triples therefore
create precisely their own triangles, each new kite has nonadjacent
endpoints, and no private letters of different kites are adjacent.
The triangle condition persists. Now \(X_x\le U_x\le z\wedge Y_x'=X_x\).
Injectivity on the two new letters forces \(X_t\ne X_d\), as required.

Conversely, fix a proper realization \(X_x\) in \(L\) with
\(X_t\ne X_d\). Use the two families of coordinates from
\cite[Sec.~17]{c2-P9}. On \(L\)-coordinates put \(z=1\) and independently
choose a bit \(s_x\) for each symbol, assigning
\((h,u,w)=(1,X_x,X_x')\) at \(s_x\) and \((0,0,0)\) at the other bit.
On the auxiliary Boolean coordinates put \(z=h=u=w=0\).
The earlier construction uses all its independent local choices
and separates all old signed letters and bounds.
Extend it by \(U_x=X_x\) on the first family and \(U_x=0\) on the
second, determining each \(D_{x,i}\) by its triple.
On the Boolean coordinates all of
\[
                   U_x,\qquad D_{x,i}'=U_x\oplus w_{x,i}
\]
vanish. The only old signed columns vanishing throughout this family
are \(0,z,h,u,w\), by the column calculation in \cite[Sec.~17]{c2-P9}.
On the first family the displayed new columns are everywhere nonzero.
\(U_x\) is constant proper and \(D_{x,i}'\) is \(1\) for \(s_x=i\)
and \(X_x\) otherwise. These columns are pairwise distinct by independent
bit choices and \(X_t\ne X_d\). None is identically \(1\) there, while
every old \(h,u,w\) sometimes vanishes. This separates the new columns
from all old columns and their complements, and the common zero on the
second family rules out complement coincidences among the displayed
columns.

Each new kite has strict endpoints \(0<p<q<1\) in the product, since
the marked values are proper and the active bit varies. Its endpoints
are both zero in a Boolean coordinate. The three possible endpoint
patterns \(00,01,11\) therefore occur on nonzero Boolean parts, and the
same kite fillings as in \cite[Sec.~17]{c2-P9} separate all its private
letters, also from external signed letters. In particular the Boolean
family alone gives a two-valued state. This finishes the construction.
\end{proof}

\begin{corollary}\label{c2-cor:height-three}
A height-three OMP with \(106455\) atoms and \(69460\) unordered unit triples of atoms,
and hence \(212912\) elements, admits a two-valued state and a weak
embedding into an OML, yet has no weak embedding into a countably
complete OML.
\end{corollary}
\begin{proof}
Use Lemma~\ref{c2-lem:anchors} on the converted list of
Lemma~\ref{c2-lem:fc-proper}. Its proper rational model separates \(t,d\).
In a countably complete OML the interval under \(z\) is countably
complete, so Proposition~\ref{c2-prop:fc-collision} excludes separation.
Each designated value adds \(1+2+3\cdot12=39\) atoms and
\(2+3\cdot8=26\) triples to the counts of \cite[Sec.~18]{c2-P9}.
Thus the respective totals are
\[
\begin{split}
 1+186\cdot448+56\cdot76+81\cdot232+78&=106455,\\
 120\cdot448+38\cdot76+55\cdot232+52&=69460.
\end{split}
\]
Every atom occurs in a triple, and each maximal Boolean block has
three atoms. The construction does not claim size minimality. In fact
the kites also explain why this particular signed example does not
meet the order-reflecting positive conclusion of Theorem~\ref{c2-thm:finite}.
\end{proof}

\section{A computable modular source with no weak countably complete host}
\label{c2-sec:counter}
\begin{theorem}\label{c2-thm:obstruction}
There is a computably presented countably infinite modular ortholattice \(P\)
with the following properties.
\begin{enumerate}
\item Every finite subset lies in a sub-ortholattice that embeds, preserving
all finitary lattice operations and orthocomplement, into the subspace
lattice of a finite-dimensional real Euclidean space.
\item Two distinct elements of \(P\) have equal images under \emph{every}
map preserving orthocomplement and finite orthogonal joins from \(P\) into
any \(\sigma\)-complete orthomodular lattice.
\end{enumerate}
In particular, \(P\) itself is an order-reflecting abstract host, but no
weak embedding exists even into a \(\sigma\)-complete host.
\end{theorem}

The strong obstruction in Higuchi's treatment of the completion problems
\cite[Theorems~9.2 and~10.1]{c2-P1} uses preservation of joins between nonorthogonal subspaces.
We need two changes. We first recover those joins on a specified
Archimedean coordinate system. We then force a collision using \emph{two}
such coordinate systems, without applying the recovered join law to
the non-Archimedean vectors.

\subsection{The source and its finite pieces}
Let \(k\) be the ordered field of real algebraic numbers and \(K=k(r)\)
the rational function field ordered by eventual sign on approach to \(1\)
from the left. In particular \(0<r<1\) and \(\alpha=(1-r^2)^{-1}\)
exceeds every positive integer. Work over \(K\) on the algebraic space \(V\)
with basis \(v,u_0,u_1,\ldots\) and symmetric bilinear form
\[
 (u_i,u_j)=\delta_{ij},\qquad (v,u_i)=1,\qquad (v,v)=\alpha.
\]
The squared length of \(t v+\sum_{i\in I}x_i u_i\) for finite \(I\) is
\[
   \sum_{i\in I}(x_i+t)^2+(\alpha-|I|)t^2.
\]
It is strictly positive on nonzero vectors. Write \([x]=Kx\), including
\([0]=0\). Take
\[
 P=\{F,F^\perp:F\text{ a finite-dimensional subspace of }V\}.
\]
Orthogonal projection onto each finite-dimensional subspace exists by
inversion of its Gram matrix. In particular \(V=F\oplus F^\perp\).
For finitely many such \(F\) take a common finite-dimensional carrier
\(H\) containing them. In \(H\oplus H^\perp\) their two types are
\(F\oplus0\) and \(F^{\perp_H}\oplus H^\perp\). All subspaces
\(U\oplus B\), \(U\le H,\ B\in\{0,H^\perp\}\), form a sub-ortholattice
of \(P\), with joins and meets given by ordinary sums and intersections.
This proves closure, the orthocomplement laws and modularity on all
of \(P\). Modularity and complementation imply orthomodularity.

All field operations and comparisons are effective: for \(k\) use algebraic
numbers specified by minimal polynomials and real-root indices, and for
\(K\) use reduced fractions with monic denominator and the first nonzero
coefficient at \(r=1\) in powers of \(1-r\). A finite subspace has a unique
finite reduced row echelon description with zero rows and trailing zero
columns suppressed. A sign bit distinguishes it from its orthogonal
complement, since \(V\) has infinite dimension. The preceding product
calculation with a carrier spanned by the finite union of basis supports
decides order and computes operations. The resulting infinite decidable
set of codes admits a computable increasing enumeration.

For the first assertion of Theorem~\ref{c2-thm:obstruction} enlarge the
finite carrier to the span of \(v\) and \(n\) of the \(u_i\). Specialize
\(r\) to a real transcendental number \(a\in(0,1)\) with
\((1-a^2)^{-1}>n\). This is an injective \emph{field} map, not required
to preserve the order of \(K\). The specialized form on the carrier
is positive definite. Extension of scalars to the reals preserves
ranks, sums and solution spaces of homogeneous linear systems, hence
intersections and orthocomplements. Ranks also reflect inclusion.
One extra orthogonal real coordinate realizes the second factor
\(\{0,H^\perp\}\). This proves the local assertion.

\subsection{Which joins a weak map must preserve}
Let \(m:P\to C\) be a map as in the theorem. For \(a\le b\),
\(b=a\oplus(b\wedge a')\) proves monotonicity of \(m\).
It carries orthogonal pairs to orthogonal pairs. For the Sasaki projection
\(\pi_b(x)=b\wedge(b'\vee x)\), orthomodularity gives
\(x\le b'\oplus\pi_b(x)\). Therefore
\[
       \pi_{m(b)}(m(x))\le m(\pi_b(x)).
       \tag{S}\label{c2-eq:sasaki}
\]
Indeed, apply monotonicity to the orthogonal sum and use
\(d\wedge(d'\vee z)=z\) for \(z\le d\). On finite subspaces of \(V\)
this Sasaki projection is the image under the ordinary linear orthogonal
projection to \(b\).

Consider any orthonormal sequence in \(V\). Call the \(K\)-spans of finite
lists of finite \(k\)-linear combinations of that sequence \emph{coordinate
subspaces} for the sequence. All references to coordinates in the next
lemma are to this one sequence.
\begin{lemma}\label{c2-lem:coordinate}
The map \(m\) preserves finite joins of coordinate subspaces.
This conclusion does not require countable completeness of \(C\).
\end{lemma}
\begin{proof}
We give the projection argument in detail. It is related to the
geometric amplification of angles for Sasaki filters \cite{c2-Brunet}.
Suppose \(h\le m(p),m(q)\) for different coordinate lines \(p,q\).
Choose orthonormal coordinate vectors \(e_1,e_2,e_3\) with
\(q=[e_1]\), \(p=[ce_1+se_2]\), \(0\le c<1\), \(s=\sqrt{1-c^2}\).
Gram--Schmidt and the square roots here take place in \(k\).
For \(c=0\), orthogonality gives \(h=0\). Otherwise let
\(\lambda\in k\cap[0,1]\) and put
\[
 D_\pm=\operatorname{span}_K
 \{e_1,\sqrt\lambda\,e_2\pm\sqrt{1-\lambda}\,e_3\}.
\]
As \(h\le m(q)\le m(D_\pm)\), (S) and monotonicity of Sasaki projection
give \(h=\pi_{m(D_\pm)}h\le m(\pi_{D_\pm}p)\). These projected lines have
representatives
\[
     ce_1+s\lambda e_2\ \pm\ s\sqrt{\lambda(1-\lambda)}\,e_3.
\]
Their dot product is \(c^2+s^2\lambda(2\lambda-1)\), and their common
squared length is \(c^2+s^2\lambda\). For \(0<c\le1/3\), take
\(\lambda=(1+\sqrt{1-8c^2/s^2})/4\). The product vanishes, so \(h=0\).
For \(c>1/3\) use \(\lambda=1/2\). The new normalized inner product is
\(2c^2/(1+c^2)<c\). If this step never crossed \(1/3\), the decreasing
sequence in the \emph{real} interval \([1/3,c]\) would converge to a
fixed point there, whereas the only fixed points are \(0,1\).
Iterating with the same \(h\) thus proves \(m(p)\wedge m(q)=0\).
The Archimedean restriction in this argument is essential to this proof.

In the coordinate plane \(E=p+q\), let \(p^*,q^*\) denote its perpendicular
mates. These too are distinct coordinate lines. Since \(E=p\oplus p^*
=q\oplus q^*\), the relative complement of \(m(p)\vee m(q)\) in
\([0,m(E)]\) is \(m(p^*)\wedge m(q^*)=0\). Thus \(m(p)\vee m(q)=m(E)\).
To adjoin a coordinate line \([x]\) to a coordinate subspace \(F\),
write \(x=y+z\) with \(y\in F,\ z\in F^\perp\), using coordinate
representatives. If either component vanishes the claim follows at once.
Otherwise the line calculation for \([x],[y]\) puts \(m([z])\) below
\(m(F)\vee m([x])\). Now \(F+[x]=F\oplus[z]\). This proves the assertion
for adjoining one line and hence, by finite iteration, in general.
\end{proof}
\subsection{A countable join and a second coordinate system}
We include the argument for the constant-coordinate equality of
\cite[Appendix A]{c2-P1}, to make explicit the precise join law it uses.
All infinite joins below are countable.

\begin{lemma}[Constant-coordinate equality, after Higuchi]\label{c2-lem:constant}
For any orthonormal sequence \((u_i)\) in \(V\),
\[
       \bigvee_i m([u_i])=\bigvee_{i,j}m([u_i-u_j]).
\]
\end{lemma}
\begin{proof}
For an infinite set \(A\) of indices denote the two joins over \(A\)
by \(D_A,X_A\) respectively and put \(z_A=D_A\wedge X_A'\).
Here \(X_A\le D_A\) by Lemma~\ref{c2-lem:coordinate}. Use finitely many
pairwise disjoint infinite blocks \(A_1,\dots,A_s\) and enumerate the
axes in block \(j\) as \(u_{j,i}\). For \(x\in T=k^s\) write
\(x(i)=\sum_j x_j u_{j,i}\). For subspaces \(F\) of \(T\) put
\[
 B(F)=\bigvee_i m(\operatorname{span}_K\{x(i):x\in F\}),\qquad
 Y(F)=\bigvee_{i,l} m(\operatorname{span}_K\{x(i)-x(l):x\in F\}).
\]
Both maps preserve binary joins by Lemma~\ref{c2-lem:coordinate} and
the least upper bound property. Also \(Y(F)\le B(F)\) and
\(B(F)\perp B(F^\perp)\), since all cross terms are orthogonal.
Consequently \(B(T)=B(F)\oplus B(F^\perp)\) and
\(Y(T)=Y(F)\oplus Y(F^\perp)\), where corresponding summands are nested.
In particular \(B(F)\) commutes with \(Z=B(T)\wedge Y(T)'\).
By the orthomodular commutant law (or Foulis--Holland),
\[
 z_s(F)=B(F)\wedge Z=B(F)\wedge Y(F)'
\]
preserves binary joins and orthogonality. This is a finite distributive
calculation with a common commuting element. No infinite distributivity
is invoked. Write \(z_s(x)\) for \(z_s(kx)\).

For nonempty \(J\subseteq\{1,\ldots,s\}\) let \(T_J\) be its coordinate
space, \(d=\mathbf1_J\) its indicator and \(G=T_J\cap d^\perp\).
For \(A=\bigcup_{j\in J} A_j\) one has
\[
       D_A=B(T_J),\qquad X_A=Y(T_J)\vee B(G),\qquad z_A=z_s(d).
\]
Indeed each cross-block difference is the sum of a within-block
difference and a difference at the same index. The latter span the
copies of \(G\). Conversely the displayed generators are spanned by
differences. These are finite span identities, so the join assertions
follow by Lemma~\ref{c2-lem:coordinate}. Now
\(B(T_J)=B(kd)\oplus B(G)\) and \(Y(G)\le B(G)\), proving the last
identity by the relative complement law.

For \(A\) infinite with infinite complement \(L\), write
\(A=P_0\sqcup Q_1\sqcup Q_2\) with each part infinite, \(Q=Q_1\sqcup Q_2\).
Use coarse blocks \((P_0,Q,L)\) and fine blocks \((P_0,Q_1,Q_2,L)\).
The vector \((1,-1,-1,0)\) is both the difference of the indicators
of \(P_0,Q\) and the difference of those of \(P_0\cup L,Q\cup L\) in
fine coordinates. Thus \(b=z_4(1,-1,-1,0)\) lies below both
\(z_{P_0}\vee z_Q\) and \(z_{P_0\cup L}\vee z_{Q\cup L}\).
The first join is orthogonal to \(z_3(0,0,1)\), the second to
\(z_3(1,1,-1)\). Their two indicated perpendicular vectors sum to
\((1,1,0)\), so \(b\perp z_A\). Finally
\[
    (1,1,1,0)=-3(1,-1,-1,0)+2(2,-1,-1,0).
\]
The last vector \((2,-1,-1,0)\) is orthogonal to \((1,1,1,0)\).
It follows that \(z_A\le b\vee z_4(2,-1,-1,0)\le z_A'\), hence \(z_A=0\).
When \(A\) is cofinite split it into two infinite parts. Applying the
two-block indicator identity bounds \(z_A\) by the join of their zero
residuals. In particular \(z_{\mathbb N}=0\), which gives the assertion
by orthomodularity.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{c2-thm:obstruction}]
Set \(w=v-u_0\), \(D=Kv+Ku_0\).
As \(v\) is perpendicular to every \(u_i-u_j\),
Lemma~\ref{c2-lem:constant} gives \(m([v])\perp m([u_0])\).
The old orthogonal sum \(D=[w]\oplus[u_0]\) now yields
\[
        m([v])\le m(D)\wedge m([u_0])'=m([w]).
\]
This comparison holds for every such map \(m\). The weak signature does
not require preservation of the nonorthogonal join of \([v]\)
and \([w]\). For the reverse comparison use \((w,w)=\alpha-1=r^2\alpha\).
The vectors \(v,r^{-1}w\) have equal squared length and are distinct.
For \(d=v-r^{-1}w\) the reflection
\(Sx=x-2(d,x)d/(d,d)\) is an involutory isometry interchanging them.
Indeed \(2(d,v)=(d,d)\). Thus \(S\) acts on \(P\) as an ortholattice
automorphism interchanging \([v]\) and \([w]\). Applying the already
proved comparison to \(m\circ S\) gives \(m([w])\le m([v])\).
The two distinct lines have equal images, as claimed.
\end{proof}

\section{A criterion for every fixed infinite arity}\label{c2-sec:arity}
For an infinite cardinal \(\kappa\), a \(\kappa\)-join OML means an OML
having joins of all subsets of size at most \(\kappa\).
The convention is inclusive. In particular \(\aleph_0\) means
countably complete. Denote existence of a host of this kind in mode
\(m\in\{W,R\}\) by \(E_m^{[\kappa]}(P)\).
The target may depend on the cardinal.

\begin{theorem}\label{c2-thm:arity}
For every set-sized OMP \(P\), every infinite cardinal \(\kappa\) and
both modes \(m\),
\[
             E_m^S(P)\quad\Longleftrightarrow\quad E_m^{[\kappa]}(P).
\]
In the forward direction a host of cardinal at most
\(\max(2,|P|)^\kappa\) suffices. More precisely, fix any two finitary bounded ortholattice terms
\(s,t\) on the old labels. The comparison \(s(f)\le t(f)\)
holds for all weak morphisms \(f\) into all countably complete
OMLs if and only if it holds for all weak morphisms into all
\(\kappa\)-join OMLs. These morphisms need not be injective.
\end{theorem}

We prove the result by an infinitary incidence construction,
then prune a single derivation. Existence for each prescribed
\(\kappa\) leaves the quantifier order
\(\forall\kappa\,\exists L_\kappa\) unchanged. No uniform bound
on the size of these hosts is asserted.

\subsection{Well-founded addresses}
Use the finite addresses and rules of \cite[Sec.~1]{c2-P9}, allowing
also a second kind of node. For convenience we specify all the
conventions. A leaf is labelled by an element of \(P\). An internal
node carries a bit and either a finite tag with four ordered
children or an infinite tag with children indexed by \(\kappa\).
The trees are well founded, meaning there is no infinite descending
path. Denote their set by \(X_\kappa\). Given ordered pairs
\(B=(b_0,b_1),D=(d_0,d_1)\), write \(U(B,D)\) for the two finite-tag
addresses with those children, in order, one for each root bit.
Similarly \(U_\kappa(A)\) denotes the two infinite-tag addresses on
the list \(A=(a_i)_{i<\kappa}\). A relation to a list means its
conjunction at all entries, and a list in a conclusion means separate
conclusions for the indicated entries.

Take the least symmetric relation \(\#_\kappa\) on these addresses
satisfying the following rules. We omit the subscript within the rules.
\begin{itemize}
\item For each old orthogonal unit triple \((a,b,c)\), put \(a\# b\).
From \(x\# a,b\) and \(y\# c\) infer \(x\# y\). Triples can be
permuted and may have repeated entries.
\item From \(x\#x\) infer \(x\#y\) for arbitrary \(y\).
\item For the four-entry list \(A=(B,D)\) and \(U=U(B,D)\), or
the \(\kappa\)-entry list \(A\) and \(U=U_\kappa(A)\), put
\(U\# A,\ U_0\# U_1\). From \(x\# A,\ y\# U\) infer \(x\# y\).
\item For \(U=U(B,D)\) and \(V=U(B,U)\), from \(x\# B,V\)
infer \(x\# D\).
\end{itemize}
All parameters, including those in the finite rules, range over
the enlarged set of well-founded addresses. The least relation
is precisely derivability by well-founded proof trees: combine
proofs of the premises at a fresh root, and conversely use induction
over any proof. These are set-sized objects. Each address has at
most \(\kappa\) nodes, since nodes are specified by finite paths.
The same bound holds for proof nodes. In particular
\(|X_\kappa|\le\max(2,|P|)^\kappa\).

\subsection{The host and the comparisons}
For a map \(f:P\to L\) preserving the weak signature with \(L\)
a \(\kappa\)-join OML, evaluate addresses by well-founded recursion.
At each pair \(U\) assign any orthogonal splitting of
\(\bigwedge_{a\in A}\nu(a)'\), for instance that meet and zero.
The rule about \(U\) is sound by the defining meet property.
For the last rule put \(w_B=\nu(b_0)'\wedge\nu(b_1)'\) and
\(t=w_B\wedge w_D\). The sums of \(U,V\) are \(t\) and
\(w_B\wedge t'\). An element below \(w_B\) and perpendicular to
\(V\) is below \(w_B\wedge(w_B\wedge t')'=t\le w_D\).
The two earlier rules use unit sums and the impossibility of
nonzero self-orthogonality. Thus every derived edge holds in
every such evaluation.

Write \(\perp\) for polarity on \(X_\kappa\) from this relation.
As in the finitary construction take only the pair polars
\[
                       L_\kappa(P)=\{B^\perp:B\in X_\kappa^2\}.
\]
For either kind of node with children \(A\) the rules give
\[
                    A^\perp=U^{\perp\perp}.
\]
Indeed \(U\subseteq A^\perp\) and the rule with premises
\(x\# A,\ y\# U\) gives the other inclusion after double closure.
Duplicating a pair \(B\) shows \(B^{\perp\perp}=U(B,B)^\perp\).
Hence the family is closed under polarity, and \(U^{\perp\perp}\)
itself is a pair polar. Any nonempty intersection of at most
\(\kappa\) pair polars is the polar of a list of length \(\kappa\)
by repeating entries. The whole set is \((0,0)^\perp\).
The bottom consists precisely of the looped points and is
\(X_\kappa^\perp\). This proves the ortholattice laws and existence
of all required meets and joins.

For \(W=B^\perp,\ T=B^\perp\cap D^\perp\) the two pairs \(U,V\)
in the last rule generate \(T=U^{\perp\perp}\) and
\(W\cap T^\perp=V^{\perp\perp}\). An \(x\) in
\(W\cap(W\cap T^\perp)^\perp\) is adjacent to \(B,V\), hence to
\(D\), so belongs to \(T\). The reverse inclusion is immediate.
Taking \(D^\perp\subseteq B^\perp\) yields the dual orthomodular law.

The map \(j(x)=\{x\}^{\perp\perp}\) takes values in this lattice.
It satisfies \(j(x)\perp j(y)\) if and only if \(x\#_\kappa y\).
For an old triple \((a,b,c)\), its rule gives
\(\{a,b\}^\perp=j(c)\), since \(c\) belongs to the left side and
every member is perpendicular to every point of \(\{c\}^\perp\).
The zero leaf has a loop. Applying the triple identity to
\((a,0,a')\) yields complementation and then the general triple
gives \(j(a)\oplus j(b)=j(c)'\). Thus \(j|_P\) is weak.

In particular, with
\[
 p\preceq_\kappa q\ \Longleftrightarrow\ p\#_\kappa q',
 \qquad K_\kappa=\{(p,q):p\preceq_\kappa q,\ q\preceq_\kappa p\},
\]
the exact criteria for \(E_W^{[\kappa]}\) and \(E_R^{[\kappa]}\)
are respectively \(K_\kappa=\Delta_P\) and
\({\preceq_\kappa}={\le_P}\). Soundness proves necessity, and
the one map just constructed proves sufficiency.

For finite terms built from old labels, meet and complement,
associate a pair \(B\) whose polar is the term in this host.
Use \((a',a')\) for \(a\), replace \(B\) by \(U(B,B)\) for
complement, and replace \(B,D\) by \(U(U(B,D),U(B,D))\)
for meet. These pair codes use finite tags only. Their values
\(w_B\) under any evaluation are exactly the corresponding terms.
A comparison \(B^\perp\subseteq D^\perp\) holds precisely when
\(U(B,B)\#_\kappa D\). It follows that finite-term comparisons
valid under all weak maps are tested by the same incidence relation.

\subsection{Pruning one proof}
\begin{proof}[Proof of Theorem~\ref{c2-thm:arity}]
It suffices to prove that an edge between finite-tag addresses
derived at arity \(\kappa\) is already derivable at arity \(\aleph_0\).
Fix one well-founded derivation of the edge, keeping track of
rule instances, including the index chosen in an initial edge
\(U_\eta\# a_i\) of an infinite-tag node.
For any countably infinite \(I\subseteq\kappa\), retain the root,
all finitely many premises of each retained finitary inference,
and in the infinitary inference retain the two premises concerning
\(U\) and all premises \(x\# a_i\) for \(i\in I\).
There are only countably many retained nodes since paths are finite.

Start with any countably infinite \(I_0\).
At stage \(n+1\) adjoin to \(I_n\) every selected index in an initial
edge of an infinite-tag node retained using \(I_n\). Put
\(I=\bigcup_n I_n\). Every node retained using \(I\) was retained at
some finite stage, since its path used only finitely many indices.
Therefore every selected index in a retained initial edge lies in \(I\).

Fix a bijection \(\mathbb N\to I\). In every address of the retained
proof, at every infinite-tag node restrict to those children and
reindex by this same bijection. In the proof tree do the corresponding
reindexing of the infinitary premises. Well-foundedness is preserved
by restriction. Every rule is still an instance of the countable rule because
equality of parameters is preserved by the common substitution and
no rule requires distinctness. In particular the retained initial
edges are legal by construction of \(I\). The root edge is unchanged.
This proves the assertion for finite addresses, hence for the two
embedding tests and all finite-term comparisons by the preceding
subsection. The reverse implication is containment of target classes.
\end{proof}

\begin{corollary}\label{c2-cor:local}
For any infinite fixed \(\kappa\), an OMP admits an embedding in mode
\(m\) into a \(\kappa\)-join OML if and only if every at most countable
induced sub-OMP closed under orthocomplement and finite orthogonal
sums admits one into a countably complete OML.
\end{corollary}
\begin{proof}
The forward implication follows by restriction. For the converse a
failure has one or two countable proof trees, using only countably many
old labels, including all labels in their rule parameters. Close those
labels, with the bounds, under the operations specified. The closure
is at most countable by finitarity, and is an OMP by orthogonal
difference. The same proof trees work there. This contradicts the
hypothesis. Apply Theorem~\ref{c2-thm:arity}.
\end{proof}

\subsection{A width condition for a single complete host}
For an infinite \(\kappa\) and \(Z\subseteq X_\kappa\) put an initial
loop at each address of \(Z\). Use the same least relation as above,
now denoted \(\#_{\kappa,Z}\), with these additional premises.
Call a set of addresses live and pairwise adjacent if none has a
derived loop and all distinct pairs have a derived edge.
Let the old comparison test for \(m\) mean the diagonal-kernel or
exact-order test with \(\#_{\kappa,Z}\), as appropriate.
\begin{theorem}\label{c2-thm:width}
For any set-sized OMP \(P\) and either mode \(m\), \(E_m^C(P)\) holds
if and only if there are an infinite cardinal \(\kappa\) and a subset
\(Z\subseteq X_\kappa\) satisfying both
\begin{enumerate}
\item the old comparison test for \(m\),
\item every live pairwise adjacent set has cardinal at most \(\kappa\).
\end{enumerate}
\end{theorem}
\begin{proof}
Given an embedding into a complete \(L\), take infinite \(\kappa\ge |L|\)
and evaluate the addresses using a fixed splitting, for example meet and
zero. Take \(Z\) to consist of all addresses evaluated at zero.
Every derived edge is sound, including the added premises, so the
old test holds. In a live pairwise adjacent set, evaluations are nonzero
and mutually orthogonal, hence distinct. This gives the width bound.

Conversely build the pair-polar lattice from the enlarged relation.
The host proof uses closure under the rules and holds unchanged.
Every nonzero polar in it contains some nonlooped address, whose
nonzero singleton closure it therefore dominates. Consequently any
pairwise orthogonal family of nonzero host elements has size at most
\(\kappa\), by choosing one such address per member.
A \(\kappa\)-join OML with this bound is complete. Indeed, given a set
of elements, choose repeatedly a member not dominated by the join of
the previously chosen members, stopping when impossible. At every
ordinal below \(\kappa^+\) that join exists. At each successor step
the new join has nonzero orthogonal difference over the old join.
These differences are pairwise orthogonal, forcing the process to
stop before \(\kappa^+\). The stopping join is a least upper bound.
The old comparison test now gives the required embedding in this
single complete lattice.
\end{proof}

This test uses only additional zero declarations, rule closure and
a forbidden size for cliques. No values of meet or join in a proposed
target are among the input data. Its extra quantifiers are substantial.
Even if all the unaugmented tests succeed, the theorem does not
produce loop premises satisfying the width condition.

\subsection{Uniform bounds on definability}
\begin{proposition}\label{c2-prop:upper}
For finite input tables and each mode \(m\), the set defined by
\(E_m^S\) is lightface \(\Pi^1_2\). The same upper bound holds
on computably presented countable inputs. For \(E_m^C\) there is a
\(\Sigma_2\) definition in the L\'evy hierarchy of set theory.
\end{proposition}
\begin{proof}
Code countable addresses by labelled trees on \(\mathbb N^{<\omega}\).
A countably branching derivation together with all its address
parameters is coded by a single real, by pairing natural numbers.
The assertions of correct labelling, structural equality of parameter
trees, legal local inferences and the specified root are arithmetic.
For example, at an infinite-arity inference one checks one subtree
for each index and the two for the output pair. Well-foundedness of
the proof and of all parameter trees is a \(\Pi^1_1\) condition, by
excluding infinite branches in their tagged disjoint union.
Thus existence of a derivation is \(\Sigma^1_2\).
For either failure of the old test one can include the one or two
necessary derivations and old labels in this real. Negating gives
the assertion for the countable target requirement.
Validity of a promised computable presentation uses only arithmetic
conditions, including totality of the designated algorithms.

For the full target requirement, existentially code the carrier, its
finitary operations and order, and the map. All the finitary
verification uses bounded quantifiers. The remaining assertion
quantifies universally over sets \(U\), requiring that if \(U\) is
a subset of the carrier, some member of the carrier is a least upper
bound of \(U\), again by bounded quantification. This is a set-theoretic
upper bound. It does not place the problem in a specified level of the
lightface analytical hierarchy.
\end{proof}

\section{The completion by all address polars}
\label{c2-sec:all-addresses}

Fix any set-sized bounded OMP \(P\). Write \(X\), \(\#\), \(L_P\) and
\(j(x)=\{x\}^{\perp\perp}\) for the finite addresses, their derived
symmetric relation, the OML of pair polars, and the singleton closures
in \cite[Sections 1--2]{c2-P9}. We use (2.1) and Lemmas 2.2--2.4
there. Thus \(L_P=\{B^\perp:B\in X^2\}\), ordered by inclusion, has
polarity as complement and intersection as meet, and
\(j(x)\perp j(y)\) holds exactly for \(x\mathbin{\#}y\).
For \(B,D\in X^2\), the two points of \(U(B,D)\) have orthogonal
images whose join is \(B^\perp\cap D^\perp\).
Let
\[
       \widehat L_P=\{S^{\perp\perp}:S\subseteq X\}.
\]
The question in this section concerns this particular complete
ortholattice. In particular it makes sense regardless of whether the
old map \(j|_P\) is injective.

\subsection{Loops, repeated neighbourhoods and cuts}
Put \(Z=\{x:x\mathbin{\#}x\}\). Rule N and symmetry give
\(Z=X^\perp\). Every closed set contains \(Z\). Identify two points
when their neighbourhoods in \(X\) coincide. Symmetry makes this
an equivalence respecting \(\#\) in both arguments. All looped
points form one class and no other point lies in that class. On
the set \(V\) of the remaining classes the induced adjacency is
irreflexive. Each closed set is a union of classes. More precisely,
for \(S\subseteq X\) let \(\overline S\subseteq V\) be the image of
\(S\setminus Z\). Then \(\overline{S^\perp}=\overline S^{\perp_V}\),
since every point is adjacent to \(Z\). Taking the union of the
classes in a closed set of \(V\) and adjoining \(Z\) gives the inverse
map on closed sets. These maps identify both orders and polarities,
including the case \(V=\varnothing\). Intersections give arbitrary
meets, closure of a union gives the corresponding join, and
\(Y\cap Y^\perp=Z\) for each closed \(Y\). Hence \(\widehat L_P\)
is a complete ortholattice.

For a closed \(Y\) we have
\[
        Y=\bigvee_{x\in Y} j(x)
         =\bigcap_{x\in Y^\perp}\{x\}^\perp .
\]
The first equality uses \(x\in j(x)\subseteq Y\) for \(x\in Y\),
the second uses double closure. Both generating families lie in
\(L_P\). Its inclusion preserves the two binary operations and
complement. These two densities identify \(\widehat L_P\) with the
MacNeille completion of \(L_P\). Indeed \(Y\mapsto L_P\cap\downarrow Y\)
takes values in the lower cuts, since \(Y\) is the meet of all its
upper approximants. Conversely a lower cut \(I\) equals the lower
approximants of \(\bigvee I\), since its upper bounds in \(L_P\)
bound that join and \(I\) consists of their common lower bounds.
Join density makes these two maps inverse.

In this description the Dacey test says that every maximal
pairwise adjacent subset \(D\) of each closed \(Y\subseteq V\)
satisfies \(D^{\perp_V\perp_V}=Y\). This is the usual criterion
\cite[Lemma 2.15]{c2-DaceyPV}, with the common zero suppressed.
For completeness, in an OML a strict inclusion of closed sets
\(D^{\perp_V\perp_V}\subsetneq Y\) would leave a nonempty
\(Y\cap D^{\perp_V}\), contradicting maximality. Conversely, choose
a maximal adjacent set in \(A\) and extend it to one in \(B\), for
closed \(A\subseteq B\). Such sets exist by the union of chains
argument. The extra points belong to \(B\cap A^{\perp_V}\) by the
test in \(A\). The test in \(B\) gives
\(B=A\vee(B\cap A^{\perp_V})\).

\subsection{An obstruction inside the original lattice}
For any OML \(L\) denote its MacNeille completion with its extended
polarity by \(\widehat L\). Equivalently, take the closed sets of
\(L\) under \(x\perp y\) iff \(x\le y'\). The singleton closures
are \(\downarrow x\), and the preceding two density arguments
apply. We use the following obstruction solely in \(L\).

\begin{proposition}\label{c2-prop:polar-obstruction}
The ortholattice \(\widehat L\) fails orthomodularity if and only
if there exist \(p,q\in L\) and \(U,W\subseteq L\) such that
\begin{equation}\label{c2-eq:bipolar-obstruction}
 \begin{gathered}
 p\not\perp q,\qquad U\perp W,\qquad U\perp p,\qquad W\perp q,\\
 \forall t\in L\quad
      \bigl(t\perp U\ \text{and}\ t\perp W\bigr)
                  \ \Longrightarrow\ t=0.
 \end{gathered}
\end{equation}
Relations to sets mean all cross pairs. If \(L=L_P\), the witnesses
\(p,q\) and every member of the two sets can be taken to be
singleton closures of nonlooped addresses. Testing \(t\) of that
form suffices. In particular this test quantifies over the address
graph and its subsets alone.
\end{proposition}

\begin{proof}
Failure of orthomodularity gives \(A<B\) in \(\widehat L\)
with \(B\wedge A'=0\). In fact, given \(D\le B\) violating the
law, take \(A=D\vee(B\wedge D')\). Then \(B\wedge A'\) lies below
both \(B\wedge D'\) and its complement. By join density choose
\(p\in L\) below \(B\) but not below \(A\), followed by \(q\in L\)
below \(A'\) with \(q\not\perp p\). Take \(U\) and \(W\) to be
join-dense approximants from below to \(B'\) and \(A\), respectively.
Their common orthogonals in \(L\) lie below \(B\wedge A'\).
For \(L_P\) the same choices can use only singleton closures by the
first density formula, deleting zero.

Conversely, in an orthomodular \(\widehat L\) put
\(u=\bigvee U,\ w=\bigvee W\). Then \(u\perp w\) and
\((u\vee w)'=0\) by join density and the last clause of
\eqref{c2-eq:bipolar-obstruction}. The interval law gives
\(u'=w\) and \(w'=u\). Now \(p\le w\) and \(q\le u\), contrary
to \(p\not\perp q\). The same density argument allows the restricted
test for \(t\).
\end{proof}

If \(L\) is countable, one may further require \(U\cup W\) to be
pairwise orthogonal after deleting zero. For example, enumerate
\(U\) with repetitions or zero padding, let \(v_n\) be the join
of the first \(n\) entries starting at \(v_0=0\), and replace \(U\)
by the nonzero terms \(v_{n+1}\wedge v_n'\).
Finite orthomodularity recovers each \(v_n\) from the first \(n\)
differences. The common orthogonals are unchanged and the
cross relations are preserved. Do the same for \(W\).
For \(L_P\) each resulting positive pair polar \(B^\perp\)
can be replaced by the nonzero singleton closures of the two
points \(U(B,B)\), using the splitting identity above.
Thus for countable \(P\) the obstruction can use a single maximal
adjacent set in \(V\) covered by the neighbourhoods of two
nonadjacent points. The argument for arbitrary cardinality in
Proposition~\ref{c2-prop:polar-obstruction} uses only cross orthogonality.

\subsection{A tree using only finitary moves}
Write \(\pi_r(x)=r\wedge(r'\vee x)\). Orthomodularity gives
\(r'\vee\pi_r(x)=r'\vee x\), so \(\pi_u\pi_r=\pi_u\) for \(u\le r\).
In particular, for \(m\le r\),
\[
                m\perp x\quad\Longleftrightarrow\quad
                m\perp\pi_r(x).
\]
Indeed, \(m\le r\) gives \(r'\le m'\), so bounding either
\(x\) or \(\pi_r(x)\) by \(m'\) is equivalent to bounding
\(r'\vee x\) by \(m'\).

For countable \(L\), enumerate all its elements as \(t_n\)
with repetitions allowed. Fix \(p\not\perp q\) with \(p\wedge q=0\).
Start at \(r_0=1\). At stage \(n\) put \(r=r_n\) and take
\((a,b)\) to be either ordering of
\((\pi_r(p),\pi_r(q))\). Choose any \(s\in L\) below \(r\wedge a'\)
and form
\begin{equation}\label{c2-eq:corrected-step}
 z=a\wedge(b\vee s),\quad k=\pi_{b'}(z),\quad
 m=s\wedge k',\qquad r_{n+1}=r\wedge m'.
\end{equation}
Keep the step only if \(t_n=0\) or \(t_n\not\le r_{n+1}\).
Zero moves are allowed. Finite strings of retained choices,
including the chosen ordering at each step, form a tree.

\begin{theorem}\label{c2-thm:polar-tree}
For countable \(L\), its MacNeille completion is orthomodular
if and only if every such tree is well founded. For a computably
presented countable \(P\), these trees for \(L_P\) admit a uniform
presentation recursive in the halting set. Thus orthomodularity of
the full polar completion has a \(\Pi^1_1\) upper bound on these inputs.
\end{theorem}

\begin{proof}
We first show that \eqref{c2-eq:corrected-step} generates exactly the
orthogonal moves on the chosen side preserving zero intersection of
the two residual projections. Suppose \(a\wedge b=0\). Put
\(z_1=a\wedge(b\vee m)\le z\). Since \(b,m\le k'\),
\[
    \pi_{b'}(z_1)\le k,\qquad
    \pi_{b'}(z_1)=b'\wedge(b\vee z_1)\le k'.
\]
Thus \(z_1\le b\) by \(b\vee\pi_{b'}(z_1)=b\vee z_1\),
and \(z_1=0\). For \(v=r\wedge m'\) one has \(a\le v\) and
\[
      \pi_v(a)=a,\qquad
      \pi_v(b)=v\wedge(m\vee b).
\]
The latter follows from \(v'=r'\vee m\), \(m\vee b\le r\)
and \(r\wedge(r'\vee(m\vee b))=m\vee b\).
Consequently the two next projections have meet \(z_1=0\).
Conversely any \(m\le r\wedge a'\) leaving this meet zero satisfies
\(a\wedge(b\vee m)=0\), so choosing \(s=m\) returns \(m\).
This proves the assertion and the initial invariant follows from
\(p\wedge q=0\).

An infinite branch supplies pairwise orthogonal moves, each
orthogonal to the chosen \(p\) or \(q\). Every nonzero \(t_n\)
is excluded from their common orthogonal by stage \(n+1\).
Partition the moves according to their chosen sides to obtain
\eqref{c2-eq:bipolar-obstruction}.

In the other direction use a pairwise orthogonal family \(M=U\cup W\)
from the countable form of that obstruction. Any finite subfamily
has residual \(r\) equal to the complement of its join. Every unused
member \(m\) lies below \(r\) and is orthogonal to the corresponding
residual projection. A common lower bound of the two projections
is therefore orthogonal to every unused member and, being below \(r\),
also to all used members. It is zero. This includes the empty
subfamily, giving \(p\wedge q=0\). Whenever a nonzero \(t_n\)
still lies below \(r\), some unused member is not orthogonal to it.
Use that member as the next move. Otherwise use zero. The preceding
exactness of the move formula gives an infinite branch.

For effectivity use pair-polars as possibly repeated codes. The
four rules give a computable enumeration of the edge relation.
By the splitting identity, \(B^\perp\subseteq D^\perp\) exactly
when both entries of \(U(B,B)\) are adjacent to both entries of
\(D\). Hence the order is computably enumerable. Complement and
binary meet are given on codes by (2.1) of \cite{c2-P9}, using
complement twice as needed. The halting set therefore decides
the finite checks including their negations. A countable universal
quantifier over codes for \(p,q\) followed by well-foundedness of
these arithmetically presented trees gives the stated upper bound.
\end{proof}

\subsection{Removing the dependent split generators}

Suppose \(A\) is a bounded sub-OML of \(B\) and for each \(b>0\)
in \(B\) some bounded OML retraction \(h:B\longrightarrow A\)
satisfies \(h(b)>0\). Then failure of orthomodularity of
\(\widehat A\) implies failure for \(\widehat B\).
Indeed \eqref{c2-eq:bipolar-obstruction} persists under the inclusion.
Any new positive common orthogonal in \(B\) could be sent to a
positive common orthogonal in \(A\). This argument makes no
assumption about extending an arbitrary homomorphism to completions.

Let \(G_I(P)\) be the OML freely generated by the old weak diagram
of \(P\) and unrestricted symbols \((z_i)_{i\in I}\).
Its universal property assigns a bounded OML homomorphism to
each weak valuation of the old labels and arbitrary values of these
symbols. One construction takes finite terms modulo agreement under
all such assignments. Comparison by assignments is a set-sized
test if desired, by restricting each target to the subalgebra generated
by the assigned elements, of size at most
\(\max(|P|,|I|,\aleph_0)\), and relabelling its carrier.
The term quotient satisfies the OML identities, and evaluation
gives the stated universal property. Write
\(\kappa=\max(|P|,\aleph_0)\).

\begin{theorem}\label{c2-thm:polar-free}
For \(|I|=\kappa\) the following are equivalent.
\begin{enumerate}
\item The full address polar completion \(\widehat L_P\) is orthomodular.
\item The MacNeille completion of \(G_I(P)\) is orthomodular.
\end{enumerate}
This equivalence still holds for \(|I|\ge\kappa\).
\end{theorem}

\begin{proof}
A split index \(k\) is an ordered quadruple of children in \(X\).
Write \(A_k=j(u_0(k))\) and \(T_k=\bigwedge_{\ell<4}j(k_\ell)'\).
Then \(A_k\le T_k\) and \(j(u_1(k))=T_k\wedge A_k'\) by the
splitting identity and the interval law. By
\cite[Proposition 2.5]{c2-P9}, in any target we may specify
the old weak valuation and then recursively assign an arbitrary
first part below the prescribed \(T_k\) at each index. This gives
a homomorphism on \(L_P\) realizing those assignments.
Every element of \(L_P\) depends on only finitely many split indices,
since every pair polar is the meet of two complemented singleton
closures and all addresses are finite.

There are \(\kappa\) distinct indices for which \(T_k=1\) in
every such valuation. For each \(x\in X\) the address
\(v_x=u_0(1,x,0,0)\) is forced to zero by its child \(1\).
Thus \(k_x=(v_x,v_x,v_x,v_x)\) works. The indices are syntactically
distinct, and \(|X|=\kappa\) since the nonempty alphabet has
arbitrarily deep finite trees. These unrestricted first parts can
be assigned independently even if a child uses an earlier split.

First embed \(G_I(P)\) into \(L_P\) by sending the old labels to
their singleton closures and the \(\kappa\) symbols to these
unrestricted first parts. A left inverse exists by the recursive
assignment just described. To make a given positive \(b\in L_P\)
survive a retraction, list the finitely many split indices in a pair
code for \(b\), including all descendants. At each listed split
outside the chosen unrestricted family assign first part
\(T_k\wedge z_{i(k)}\) in the target \(G_I(P)\), using distinct
fresh symbols outside those used by the listed unrestricted splits.
Here \(T_k\) is evaluated on the already assigned children.
Use the prescribed symbol at every unrestricted index, the old
labels of \(G_I(P)\) on leaves, and first part \(T_k\) elsewhere.
This fixes the embedded copy. Evaluation back in \(L_P\) that sends
the fresh symbols to the original \(A_k\) and all other symbols
to their prescribed unrestricted first parts recovers \(b\), by
induction on the displayed addresses. The retraction therefore
has positive value on \(b\).

For the opposite embedding, now index the \(\kappa\) unrestricted
symbols of \(G_I(P)\) by \emph{all} split indices. Map \(L_P\) into
\(G_I(P)\) by old labels and first parts \(T_k\wedge z_k\),
recursively. Sending \(z_k\) back to \(A_k\) is a left inverse.
For arbitrary \(A\le T\) in an OML put
\[
       u=A\vee y,\qquad R(T,A,y)=u\wedge (T\wedge u\wedge A')'.
\]
Then \(T\wedge R(T,A,y)=A\), since \(T\wedge u\) is the orthogonal
sum of \(A\) and \(T\wedge u\wedge A'\).
Also \(R(T,A,y)=y\) whenever \(T\wedge y=A\).
Consequently \(z_k\mapsto R(T_k,A_k,y_k)\) with the old labels
fixed gives a retraction for arbitrary \(y_k\in L_P\).

Given a positive term value \(g\) in \(G_I(P)\), let \(F\) be
the finite set of indices of its symbols, and include all their
descendant indices in \(F^*\). For \(k\in F\) take \(y_k\)
to be distinct unrestricted first parts in \(L_P\) indexed
outside \(F^*\), and elsewhere take \(y_k=0\).
To see that the retraction does not kill \(g\), evaluate \(L_P\)
back in \(G_I(P)\) by the just-defined embedding on all splits of
\(F^*\), but at the fresh unrestricted indices assign \(y_k\)
the value \(z_k\). These prescriptions do not conflict. Use the
same old labels and take first part \(T_j\) at each unspecified
index \(j\). For each \(k\in F\), \(A_k\) now evaluates to
\(T_k\wedge z_k\), so the retracted symbol evaluates back to \(z_k\).
Thus the composition fixes \(g\). The two applications of the
retraction argument give the equivalence for \(|I|=\kappa\).

Finally suppose \(|I|\ge\kappa\), and choose a subset \(J\subseteq I\)
of size \(\kappa\). The inclusion of \(G_J(P)\) has retractions
detecting each positive element of \(G_I(P)\), since the finitely
many extra symbols in a term can be replaced by distinct unused
symbols of \(J\). The converse transfer of failure uses
\eqref{c2-eq:bipolar-obstruction}. Given witnesses in \(G_I(P)\),
start with a size-\(\kappa\) set of symbols supporting \(p,q\).
At each stage, for each positive element supported on the current
set and the old labels, choose a member of \(U\cup W\) not
orthogonal to it. Adjoin all symbols in these chosen terms.
There are at most \(\kappa\) terms at each stage. The union after
countably many stages still has size \(\kappa\), and every element
supported on it has finite support contained in some stage.
The chosen witnesses therefore give the same obstruction in that
subalgebra. Relabelling its symbols gives \(G_J(P)\).
\end{proof}

\begin{corollary}\label{c2-cor:boolean-free}
If \(P\) is a nontrivial Boolean algebra, or a horizontal sum of
nontrivial Boolean algebras, the full address completion is
orthomodular if and only if the MacNeille completion of the free OML
on countably many generators is orthomodular. This includes \(P=2\).
\end{corollary}
\begin{proof}
In \(G_I(P)\) with \(|I|=\kappa\), the symbols freely generate
a copy of the free OML \(F_I\), since the old labels admit a weak
valuation in \(2\) by choosing a Boolean ultrafilter in each
summand. A horizontal sum identifies the bounds and orders
elements from distinct summands only through the bounds, so these
choices agree wherever required.

For a positive term value \(g\) in \(G_I(P)\), take the finitely
many Boolean summands occurring in its old labels, and inside each
the finite Boolean subalgebra generated by those labels.
Each such subalgebra is a Boolean retract of its summand. Indeed
choose for each of its atoms an ultrafilter of the summand
containing it, and send each element to the join of the atoms
whose chosen ultrafilters contain that element. The ultrafilter
laws prove preservation of Boolean operations and the map fixes
the finite subalgebra.

In \(F_I\), realize the atoms of each finite subalgebra as an
orthogonal partition, using distinct fresh symbols outside the term
\(g\). Starting at \(r=1\), assign \(r\wedge z\) to the next atom
and replace \(r\) by \(r\wedge(r\wedge z)'\), assigning the final
remainder to the last atom. Orthomodularity gives an orthogonal
partition of one. Sending each element to the sum of its atoms
gives a weak valuation. Compose with the Boolean retractions and
use the initial ultrafilter valuations on all untouched summands.
Together with the identity on \(F_I\) this gives a retraction of
\(G_I(P)\) onto \(F_I\). Sending the fresh symbols back to the
corresponding old atom images and fixing the other symbols
recovers \(g\), since those images already partition one.
Thus these retractions detect each positive element, transferring
failure from \(F_I\) to \(G_I(P)\).

For the converse suppose first that \(P\) is countable.
In each Boolean summand enumerate the elements and build the
finite subalgebras generated by successive prefixes, starting with
the bounds. At each step an old atom may split into two nonzero
children. Use a distinct extra free symbol \(z_k\) per actual split
and embed by replacing a parent with image \(T\) by the orthogonal
parts \(T\wedge z_k\) and \(T\wedge(T\wedge z_k)'\).
This defines consistent weak valuations on all finite subalgebras
and hence a weak valuation on \(P\). Use these valuations and the
unchanged symbols of \(I\) to map \(G_I(P)\) into the free OML on
\(I\) and all extra symbols. Each old parent \(T_k\) and chosen
first child \(A_k\) in \(G_I(P)\) satisfy \(A_k\le T_k\).
The map fixing the symbols of \(I\) and sending \(z_k\) to
\(R(T_k,A_k,y_k)\) is therefore a left inverse for arbitrary
\(y_k\). For any given positive term in the larger free OML take
the relevant \(y_k\)'s to be distinct symbols of \(I\) absent from
the term. Under the embedding, followed by substitution of
\(z_k\) for those fresh symbols, the retracted term returns to its
initial value. The partition formulas use only extra symbols, so
this substitution does not affect their values. Hence failure
passes from \(G_I(P)\) to a free OML of the same infinite rank.

For arbitrary \(P\), restrict to horizontal sums of subalgebras
of selected summands and subsets of the independent symbols.
The induced maps on \(G\) are injective. For each individual term,
its finitely many old labels lie in finite Boolean subalgebras.
Any valuation of the smaller diagram extends on those finitely many
labels to a valuation of the larger diagram by the ultrafilter
retractions above. Extra independent symbols can be assigned zero.
This detects every nonzero term and every failed inequality.
Given \eqref{c2-eq:bipolar-obstruction} in \(G_I(P)\), start with
countably many independent symbols and the finite old support of
\(p,q\), closing the old support within each used summand under
Boolean operations. At each of countably many stages add the finite
supports of one witness from \(U\cup W\) for each current positive
term, and close the used old labels within their summands again.
The union gives a countable horizontal sum, allowing just \(2\)
if no genuine summand is used, and countably many symbols.
It inherits the obstruction by finite support. Apply the countable
case. Ranks of infinite free OMLs give the same answer by the last
part of Theorem~\ref{c2-thm:polar-free} with \(P=2\), since the weak
diagram of \(2\) adds only the bounds.
\end{proof}

In particular the choice of independent orthogonal parts in the
address construction leads to a specific free-lattice question even
when the old input has only two elements. The reductions above
give no verdict on orthomodularity of the MacNeille completion of
that free OML. Every horizontal sum in the corollary itself has
an order-reflecting weak embedding into a complete Boolean algebra
if it has only one summand, and into a complete OML in general.
Indeed embed each Boolean algebra into the powerset of its
ultrafilters and take the horizontal sum of those powersets.
An arbitrary join involving nonzero elements in distinct summands
is the top, and all other joins are computed in one summand.
This underscores the distinction between a particular completion
and existence of some complete target.

\section{A finite concrete source whose address completion fails}
\label{c2-sec:concrete-failure}

The distinction between failure of a particular MacNeille
completion and nonexistence of a complete host appears already in
\cite[Corollary~3.3 and Remark~3.4]{c2-HW}. Here it matters for the
address construction even when the input is represented by sets. This application uses the finite list of
partitions and its projection model from
Proposition~\ref{c2-prop:fc-collision}. It does not require a verdict
about a free OML with unrestricted generators.

\begin{theorem}\label{c2-thm:concrete-failure}
There is a finite OMP \(P\) with an order-reflecting weak embedding
into a finite Boolean algebra and with two bounded ortholattice
terms \(F,G\) on its old labels having the following properties.
\begin{enumerate}
\item Every weak morphism of \(P\) into any \(\sigma\)-complete
OML makes \(F=G\).
\item Some weak morphism of \(P\) into a modular ortholattice
makes \(F\ne G\).
\end{enumerate}
Consequently the sub-OML of \(L_P\) generated by the old labels,
and hence also \(L_P\), admit no injective bounded OML
homomorphism into any \(\sigma\)-complete OML.
In particular, the complete ortholattice of all address polars
is not orthomodular.
\end{theorem}

\begin{proof}
Let \(\mathcal D\) be the finite partition list in
Proposition~\ref{c2-prop:fc-collision}, with symbol set \(V\) and
distinguished symbols \(t,d\). Assume each clause has distinct
symbols. To arrange this if needed, replace occurrences by fresh
copies and require each copy and the original to be complementary
to the same new symbol, using binary partitions. This preserves
all realizations on the original symbols in both directions.

Let \(\mathcal I\) consist of the subsets \(J\subseteq V\) of size
at most two that meet each clause in at most one symbol. Define
\[
       \Omega=(\{0,1\}^3\setminus\{(1,1,1)\})\times\mathcal I .
\]
Write \(g_i\) for the event \(\epsilon_i=1\), \(i=1,2,3\), and
\(Y_x\) for the event \(x\in J\) at a point \((\epsilon,J)\).
Include each of these events and all four cells of each Boolean
table for \(g_i,Y_x\). For each clause \(C\) and each \(i\) include
also the event
\[
       R_{C,i}=\{(\epsilon,J): C\cap J=\varnothing,\
                    i=\min\{j:\epsilon_j=0\}\}.
\]
Let \(P\) be the closure of these finitely many sets and the bounds
under complementation and finite disjoint unions in \(2^\Omega\).
With inclusion as order this is an OMP. For \(A\subseteq B\)
in \(P\) the difference \(B\setminus A=(A\cup B')'\) lies in
\(P\), giving the orthomodular decomposition. Each disjoint
union is also a least upper bound in the ambient Boolean algebra.
Thus inclusion is an order-reflecting weak embedding. If
\(n=|V|\), one has \(|\Omega|\le 7(1+n+\binom n2)\).

Consider any weak morphism into a \(\sigma\)-complete OML, using
the event names also for their images. Set
\[
      c=g_1\wedge g_2\wedge g_3,\qquad
      F=c\wedge Y_t,\qquad G=c\wedge Y_d .
\]
Each \(Y_x\) commutes with each \(g_i\) by the four table cells.
The commutant of \(Y_x\) is a sub-OML, so \(Y_x\) commutes with \(c\).
Each \(R_{C,i}\le g_i'\le c'\), since weak morphisms are monotone.
For each clause \(C\), the \(Y_x\) with \(x\in C\), together with
the three \(R_{C,i}\), form a partition of one. On the commutant
of \(c\), taking meet with \(c\) is the first projection under
the product decomposition into intervals \([0,c]\) and
\([0,c']\). Indeed each commuting element is
\((x\wedge c)\oplus(x\wedge c')\), with joins computed by
joining the two parts separately. The indicated partitions
therefore give a realization \(x\mapsto c\wedge Y_x\)
of \(\mathcal D\) in \([0,c]\), with relative complement
\(v\mapsto c\wedge v'\). This interval inherits countable
joins. If \(c=0\) both terms vanish, and otherwise
Proposition~\ref{c2-prop:fc-collision} gives \(F=G\).

For a separating realization take the modular ortholattice
\(M\) of subspace sequences modulo uniformly bounded dimension
errors from Proposition~\ref{c2-prop:fc-collision}, and let
\(b_x\in M\) be its realization of \(\mathcal D\) with
\(b_t\ne b_d\). Use the map \(b\mapsto p_b\) into the real
algebra \(\mathcal A\) of matrix sequences modulo uniformly
bounded rank. This map is injective, takes values in idempotents,
preserves orthogonal sums and sends complements to \(1-p_b\).
We will also use the implication
\[
                (p_b+p_e)^2=p_b+p_e
                       \quad\Longrightarrow\quad b\perp e.
\]
In fact for \(U=p_b,V=p_e\), idempotence gives \(UV+VU=0\).
Multiplying on both sides by \(U\) gives \(2UVU=0\), and then
multiplying the original relation on the left by \(U\) gives
\(UV=0\). Thus the ranks of the projection products
\(\Pi_{b_N}\Pi_{e_N}\) are uniformly bounded. The kernel of
\(\Pi_{b_N}\) on \(e_N\) is \(e_N\cap b_N^\perp\).
Replacing \(e_N\) by this intersection preserves its class,
proving orthogonality.

We intend to send each \(g_i\) to one, \(Y_x\) to \(b_x\),
each table cell to its corresponding value and every \(R_{C,i}\)
to zero. Although the bit vector \(111\) was omitted, these
prescriptions respect every equality of indicators and every
disjoint union used in the closure. Here is the required
interpolation argument.

Use formal integer linear combinations \(f\) of the listed
generator indicators and the constant one. At a fixed allowed
bit vector \(\epsilon\) each such combination is an affine function
\[
          f_\epsilon(y)=\alpha_0+\sum_{x\in V}\alpha_x y_x
\]
of the membership bits \(y_x=1_{x\in J}\). A table cell is a
product of a fixed bit or its complement with \(y_x\) or \(1-y_x\).
The only potentially nonzero slack in clause \(C\) is
\(1-\sum_{x\in C}y_x\) at the first missing bit.
Evaluate this affine expression in \(\mathcal A\) at \(y_x=p_{b_x}\).
Every slack then vanishes because the \(b_x\) in a clause
partition one.

If \(f=0\) on \(\Omega\), the empty set and all singletons give
\(\alpha_0=\alpha_x=0\) for every fixed allowed \(\epsilon\).
If instead \(f\) is indicator-valued on \(\Omega\), then
\(f_\epsilon^2-f_\epsilon\) vanishes on \(\mathcal I\).
After using \(y_x^2=y_x\), the empty set and singletons force
its constant and linear coefficients to vanish. Each allowed
pair forces its quadratic coefficient \(2\alpha_x\alpha_y\)
to vanish. The noncommuting evaluation of a pair contributes
\[
       \alpha_x\alpha_y(p_{b_x}p_{b_y}+p_{b_y}p_{b_x}).
\]
This is zero for allowed pairs by the coefficient test and
for excluded pairs by orthogonality in a common clause.
Thus \(f_\epsilon(p_b)\) is idempotent.

After the slack terms have vanished,
\(f_\epsilon(p_b)\) is affine in the three bits, since each
table uses only one of them. Evaluate this formula also at \(111\).
Both a zero relation and the idempotence defect are polynomials
in the bits of degree at most two with coefficients in
\(\mathcal A\). Their alternating sum over the eight bit vectors
is zero, since every monomial omits at least one bit.
Vanishing at the seven allowed vectors therefore implies vanishing
at \(111\).

Every member of \(P\) has an indicator of the prescribed linear
form. The zero-relation argument makes its evaluation at \(111\)
independent of this expression. Induction over the closure shows it
lies in the image of \(M\). This is true for all generators and
is preserved by complementation. For two disjoint sets the sum
of their indicators is indicator-valued. Its evaluation is
idempotent, so the reflection property makes the two corresponding
elements of \(M\) orthogonal and their orthogonal sum has the
required evaluation. Injectivity of the projector assignment
now gives a well-defined weak morphism into \(M\).
Here \(c=1\) and \(F=b_t\ne b_d=G\).

Finally this morphism extends to an OML homomorphism on \(L_P\)
by \cite[Proposition 2.5]{c2-P9}. Thus the two terms are
already distinct in the sub-OML generated by the old images.
An injective OML homomorphism on that sub-OML into a
\(\sigma\)-complete OML would compose with the original weak map
to preserve the distinction, contradicting the first part.
The inclusion of the pair polars into the full polar completion
preserves all finitary lattice operations and complement, so
orthomodularity of that completion is impossible.
\end{proof}

\section{Computable reductions for order reflection}\label{c2-sec:order-reduction}
The weak reduction in \cite[Part III]{c2-P9} forces some strict comparisons
between atom images. Its signed source cannot itself be used for order
reflection. We give a separate reduction.

\begin{theorem}\label{c2-thm:order-red}
On finite input tables, order-reflecting weak embeddability into an
arbitrary OML is \(\Pi^0_1\)-complete and into a finite OML is
\(\Sigma^0_1\)-complete. The problems with a countably complete target
and with a complete target are both \(\Pi^0_1\)-hard. In fact one
computable transformation of a group presentation \(R\) and a word
\(w\) gives a finite OMP \(P(R,w)\) with two properties.
\begin{enumerate}
\item For each of the three classes of arbitrary, countably complete
and complete OMLs there is an order-reflecting weak embedding if and
only if \(w\ne 1\) in the presented group.
\item For finite OMLs there is such an embedding if and only if some
finite group quotient detects \(w\).
\end{enumerate}
\end{theorem}

\paragraph{Input from the group construction.}
We use the \emph{uncompiled} four-entry partition diagram
\(\mathcal D(R,w)\) of \cite[Lemmas 13.1, 14.2, 15.1 and proof of Proposition 16.1]{c2-P9}.
Its labels form a finite
set \(V\) of size \(n\) with a specified label \(y\). Each row consists
of four distinct labels required to be orthogonal with sum \(1\).
We use two precise features of that construction.
\begin{enumerate}
\item In \emph{any} realization with \(Y_y\ne0\), \(w\) acts nontrivially
on a group orbit. If the target is finite the action has finite image.
Indeed the partition steps give the two commuting families, the
relators act identically on the orbit, and the final test forces
\(Y_y\wedge L_wY_y=0\). The proof uses no other properness condition.
\item When \(w\ne1\) there is a realization by atoms in the complete
height-four graph OML of that construction, finite in the finite
quotient case. Every orthogonal family of \(l\le4\) of its atoms can
be extended to four orthogonal atoms with sum \(1\). A singleton has
a neighbour. A pair lies on a line paired with a dual line, and any
third point on the dual line has a mate there.
\end{enumerate}
In particular a sum of \(l\) such atoms is \(0\) exactly for \(l=0\)
and \(1\) exactly for \(l=4\).
These features are used for soundness and existence, respectively.

\subsection{A finite concrete diagram with switches}
Join two labels by an edge when they occur together in a row.
Let \(\mathcal I\) consist of the empty set, singletons and independent
pairs of this graph. Set \(k=3(n+1)+1\). Take the finite sample space
\[
  \Omega=\{(U,b,i): U\in\mathcal I,\ b\in\{0,1\}^k,\
                     1\le i\le k,\ b_i=0\}.
\]
Regard bits as characteristic functions of subsets. For a label \(x\),
an index \(j\) and a row \(D\), use the events
\[
 Y_x=[x\in U],\qquad g_j=b_j,\qquad g_jY_x,\qquad
 R_{Dj}=[i=j]\bigl(1-\sum_{x\in D}Y_x\bigr).
\]
Each row, with the \(k\) additional events \(R_{Dj}\), partitions
\(\Omega\), and \(R_{Dj}\subseteq g_j'\). Here prime means set complement.
Let \(S\) be the closure of these events and the bounds under complement
and disjoint union. This is a computable finite concrete OMP.
It contains both parts of \(Y_x\) cut by \(g_j\), since it contains
differences of nested events. For the moment suppose every clique in
the graph has size at most four. This can be tested and is necessary
for the positive atomic realization above.

\begin{lemma}\label{c2-lem:switches}
There is a finite test which either rejects the instance,
in which case no such atomic realization exists, or computes
for each \(E\in S\) a tag
\(\tau(E)\in\{0,*,1\}\). For every atomic realization \(x\mapsto Y_x^H\)
in a graph lattice \(H\) as above there exists a weak morphism
\(F:S\to H\) taking \(Y_x\) to \(Y_x^H\), every \(g_j\) to \(1\),
and all \(R_{Dj}\) to \(0\). For every \(E\), its tag indicates exactly
whether \(F(E)\) is zero, proper, or one, in that order.
\end{lemma}
\begin{proof}
First fix \(b,i\) with \(b_i=0\). Each event of \(S\) restricts to an
affine Boolean-valued function of \(([x\in U])_{x\in V}\) on
\(\mathcal I\). The generators have this property, complement subtracts
from one, and disjoint union adds the functions. Such a function is
a sum of the bits of a clique or the complement of such a sum.
Indeed, after complementing if necessary, take the value at the empty set
to be zero. Singletons determine all coefficients as zeros and ones.
Two coefficients equal to one cannot correspond to an independent pair.

Thus there is a map \(F_{b,i}:S\to H\) obtained by replacing a clique
sum by the orthogonal sum of the corresponding atoms, and interpreting
a complement by a complement. This map is a weak morphism. Two disjoint
clique sums use disjoint cliques whose union is a clique, by testing
singletons and independent pairs. A clique sum disjoint from the
complement of another must use a subset of the latter clique.
Their union is the complement of the difference of the cliques.
Two complements of clique sums are both true at the empty set.
The three cases verify all the required laws.
In particular \(R_{Dj}\) goes to \(0\) even when \(i=j\), by the
partition for \(D\). The images of all generators now depend only on
\(b\), hence \(F_{b,i}=F_{b,j}\) whenever \(b_i=b_j=0\).
The tag for this fixed evaluation can be computed without \(H\)
from the clique size and the complement bit.

For each \(E\in S\) choose a fixed integer linear expression for its
indicator in the generator indicators and the constant \(1\).
For fixed \(i,U\) this has the form
\[
                c_i(U)+\sum_{j=1}^k a_j(U)b_j .
\]
The coefficients \(a_j(U)\) are independent of \(i\), because only
\(R_{Dj}\) uses that index and it does not involve \(b\).
For fixed \(U\) at most one \(a_j(U)\) is nonzero. Otherwise choose
\(i\) outside two offending indices and vary those two bits. The resulting
four values cannot all lie in \(\{0,1\}\).
Let \(J_E\) be the union of the exceptional indices for the empty set
and all singletons. Then \(|J_E|\le n+1\).
Write \(b^i\) for the vector with only its \(i\)-th bit zero, and
\(b^{ij}\) for the vector with zeros at \(i,j\) only. For distinct
\(i,j\notin J_E\),
\[
 F_{b^i,i}(E)=F_{b^{ij},i}(E)=F_{b^{ij},j}(E)=F_{b^j,j}(E).
\]
The outer equalities use agreement at the empty set and all singletons
to identify the restricted affine functions. The middle one uses the
equality of the maps just proved.

Define \(F(E)\) to be the common value for \(i\notin J_E\).
It is the strict majority among the \(k\) evaluations \(F_{b^i,i}(E)\).
The same majority of the calculated tags defines \(\tau(E)\).
An instance lacking a strict majority is rejected since a positive
realization would have produced one. To check a disjoint sum
of two events, choose \(i\) outside the three exceptional sets for the
summands and result. Such an \(i\) exists by the choice of \(k\).
All three values are now obtained by one weak morphism, hence the sum is
preserved with orthogonality. The same argument works for complements.
The asserted values on generators follow immediately.
\end{proof}

\subsection{Adding an order test}
Consider the poset \(D_5=\{0,1,*,z,\bar z\}\) with three incomparable
middle elements. Interchange the bounds, interchange \(z,\bar z\),
and fix \(*\) under a formal involution. This is just a labelling
device. From \(S\) form the following induced subposet of \(S\times D_5\),
with the componentwise involution and these allowed entries.
\[
 \begin{array}{c|ccc}
       \tau(E)&0&*&1\\ \hline
       \text{second entries above }E&0,z&*&1,\bar z .
 \end{array}
\]
Let \(j(E)=(E,\tau(E))\), and put \(Z=(\varnothing,z)\).
Check on finite tables that the result is an OMP, that \(j\) is a weak
morphism and that
\[
                 Z\le j(g_i)\ \ (1\le i\le k),
                    \qquad Z\not\le j(Y_y)'.
\]
For any failed test here or previously, output a fixed finite negative
instance, for example the weak signed reduction of \cite[Part III]{c2-P9}
on a trivial word. All tests are effective.

\begin{proof}[Proof of Theorem~\ref{c2-thm:order-red}]
Suppose first that the atomic realization in \(H\) exists.
Enlarge \(H\) by horizontal sum with a four-element Boolean algebra
with new atoms \(z,\bar z\). Denote the result by \(H^+\), which remains
complete and is finite if \(H\) is finite.
Use the map into \(\mathcal P(\Omega)\times H^+\) given by
\[
      (E,\tau(E))\longmapsto (E,F(E)),\qquad
      (E,z)\longmapsto(E,z),\qquad (E,\bar z)\longmapsto(E,\bar z).
\]
It preserves and reflects the indicated order. For two entries tagged
\(*\) with \(E\subseteq F_0\) this uses monotonicity
\(F(E)\le F(F_0)\).
In all other cases the order is determined by the bounds and the
incomparability of either fresh atom with every proper element of \(H\).
The displayed family is closed under complement.
It is closed under orthogonal sums as well. Two ordinary entries
use the weak map \(F\). A fresh atom in the second coordinate is
orthogonal only to zero and its mate there. Adding an ordinary entry
of value zero keeps the same tag and the same fresh atom.
Adding the two fresh mates yields an ordinary entry of value one
because the underlying ordinary values were zero and one.
Thus the family is an induced sub-OMP, by the orthogonal difference
law. The inclusion of the ordinary entries is a weak morphism.
Since \(F(g_i)=1\) and \(F(Y_y)\) is a proper atom, both order tests
hold. The construction passes all tests and gives the required
order-reflecting embedding.

Conversely, suppose there is an order-reflecting weak embedding into
an OML \(L\) of the specified class. A fallback instance is impossible.
Suppress \(j\) and the embedding in notation. Put \(c=\bigwedge_i g_i\)
in \(L\). Each \(Y_x\) is compatible with each \(g_i\) by the old
two-part splitting in \(S\). The commutant is closed under finite
meets, so each \(Y_x\) is compatible with \(c\).
Every \(R_{Di}\le g_i'\le c'\). Compress the rows to \([0,c]\).
The compatible orthogonal sums split into their \(c\)- and
\(c'\)-parts, so the \(Y_x\wedge c\) in each row partition \(c\).
Moreover \(Z\le c\), and \(Z\not\le Y_y'\) by order reflection.
If \(Y_y\wedge c=0\), compatibility gives \(c\le Y_y'\), a
contradiction. This realizes the input diagram with a nonzero marked
element. Its action detects \(w\), in a finite quotient if \(L\) is
finite.

Finally, the group-word hardness results used in
\cite[Corollary~17.2 and Sec.~19]{c2-P9} give the claimed lower bounds.
The finite-quotient part uses the prefix-program construction
of \cite[Sec.~10]{c2-Word}, as detailed in \cite[Sec.~19.2]{c2-P9}.
For the abstract upper bound enumerate finite incidence derivations
of any comparison absent from the input order. For finite hosts
enumerate finite OML tables and all maps, including the finite test
for order reflection.
\end{proof}

\section{A second-level lower bound from conjugation}\label{c2-sec:sigma2}
We now distinguish the new decision problems from abstract-host
embeddability at the level of computable reductions.
Write \(\mathrm{TOT}=\{e:\forall n\in\mathbb N\ \varphi_e(n)
\text{ halts}\}\) for the usual \(\Pi^0_2\)-complete set.
Our inputs are finite tables even though the proof uses an
infinite group and an infinite-dimensional positive realization.

\begin{theorem}\label{c2-thm:sigma2-hard}
There is a computable sequence of height-three finite OMPs \(Q_e\)
with a two-valued state, with the following alternatives.
\begin{enumerate}
\item If \(e\in\mathrm{TOT}\), no weak embedding of \(Q_e\) into
a countably complete OML exists.
\item If \(e\notin\mathrm{TOT}\), \(Q_e\) has a weak embedding into the
projection lattice of a separable real Hilbert space, and also into
one over the complex numbers.
\end{enumerate}
Thus the two finite-input problems \(E_W^S,E_W^C\) are
\(\Sigma^0_2\)-hard. In particular neither is co-c.e.
\end{theorem}

\subsection{A fixed group}
There is a fixed finitely presented group \(G\) and words \(a,b,s,t\)
with the following properties. Put
\[
 a_e=s^e a s^{-e},\qquad b_n=t^n b t^{-n}\quad(n\in\mathbb Z).
\]
All \(b_n\) are distinct. For \(n\le0\) we have
\(a_e b_n a_e^{-1}=b_n\). For \(n>0\) this equality holds if and
only if \(\varphi_e(n-1)\) halts. When equality fails, the conjugate
is outside the whole set \(\{b_m:m\in\mathbb Z\}\).

To see this, take generators \(a_x,b_x\) for \(x\in\mathbb Z^2\)
and impose only the commutations \([a_x,b_y]=1\) for which
\(x-y=(e,-n)\), with \(e\ge0\) and either \(n\le0\) or \(n>0\)
and \(\varphi_e(n-1)\) halts. The simultaneous translations of the
two families act by automorphisms. Form the semidirect product with
\(\mathbb Z^2\), with \(s,t\) the positive unit translations in the
first and second coordinates. This group is generated by \(s,t\)
and \(a=a_{(0,0)},b=b_{(0,0)}\) and has a recursive presentation
obtained by including the commuting shifts and translating each listed commutation to
words on these four generators. The shift formulas recover the
semidirect product presentation. An omitted commutation in the base
really fails, by mapping just the two indicated generators to free
generators and all others to the identity. The free abelian image
of the base retaining all \(b\)-indices distinguishes \(b_n,b_m\)
for \(n\ne m\), also after any conjugation by a base element.
Higman's embedding theorem \cite{c2-Higman} embeds this one fixed
group in a finitely presented group \(G\). Fix the presentation
and words once and for all. This use of the theorem requires no
uniform method of finding a finite presentation for varying inputs.
Use an alphabet with inverse letters and both cancellation relations
as in \cite[Sec.~12]{c2-P9}.

\subsection{A finite way to specify a projection step}
All diagrams in this section use the unit-partition abbreviations
of Section~\ref{c2-sec:fc}. In particular compatibility is imposed
by a four-part partition. To require \(h=\pi_p x\), introduce
\(E,v,u\) with
\begin{equation}\label{c2-eq:proj-step}
 E=h\oplus v=x\oplus u,\qquad h\le p,\quad v\le p',\quad Z_6(h,u).
\end{equation}
This forces the desired equality. In fact \(q=\pi_p x\le\pi_p E=h\).
Then \(h\wedge q'\le p\wedge q'\le x'\), so
\(h\wedge q'\le h\wedge u=0\). Orthomodularity gives \(q=h\).

For the positive construction we use closed subspaces of a real
Hilbert space. Suppose the restriction of projection onto \(p\)
to a nonzero closed subspace \(x\) is \(c\) times an isometry,
where \(1/\sqrt2\le c<1\). Use the projected ranges on \(p,p'\)
for \(h,v\), set \(E=h\oplus v\) and \(u=E\ominus x\).
Indeed, if \(x\) is parametrized by
\(\zeta\mapsto(cU\zeta,\sqrt{1-c^2}V\zeta)\) with \(U,V\) isometries
onto \(h,v\), then \(u\) is parametrized by
\(\zeta\mapsto(\sqrt{1-c^2}U\zeta,-cV\zeta)\).
Thus \(\|\Pi_u|_h\|\le1/\sqrt2\). Here \(\Pi\) is the linear
orthogonal projection, and the OML operation \(\pi\) gives its
closed image on subspaces.

The Hilbert version of Lemma~\ref{c2-lem:fc-gad} holds in arbitrary
dimension. The same formulas work with new orthogonal copies of the
domain, using the positive square roots of the displayed Gram operators.
At all steps \(\|T\|<1\), with the strict \(1/3\) bound at the terminal
step. The operators \(I-D_0\) and \(I-9D_0\) when required are bounded
below by positive constants, where \(D_0=T^*T\). All defining maps
of \(H_\eta,R_\eta\) have bounded-below Gram operators, so their ranges
are closed. The norm estimate follows from the spectral theorem, or
the bound on the positive operator \(2D_0(I+D_0)^{-1}\).
Thus \eqref{c2-eq:proj-step} is realizable after adding orthogonal
summands. For nonzero inputs the introduced spaces \(H_\eta,R_\eta\)
are nonzero, and \(E_\eta\ominus P\) is nonzero: in the two ranges
parametrized by the same domain, the original \(P\) is the diagonal.
This applies also when dimensions are infinite.

\subsection{The finite diagram}
Use two families of axes, adapting the two commuting actions
of \cite{c2-Word,c2-P9} to a conjugation orbit. For \(i=L,R\) use \(p_i,q_i,d_i\) and a
symbol \(V_{i,j}\) for each letter \(j\) of the presentation.
For each letter define a map by a composition of four Sasaki projections,
acting from the right by the formulas
\[
 L_j=\pi_{p_L}\pi_{d_L}\pi_{q_L}\pi_{V_{L,j}},\qquad
 R_j=\pi_{p_R}\pi_{d_R}\pi_{q_R}\pi_{V_{R,j}}.
\]
For a word \(uv\) put \(L_{uv}=L_uL_v\) and \(R_{uv}=R_vR_u\).
The empty word gives the identity. Require every left axis to be
compatible with every right axis. This guarantees commutation of
the two families as maps on the entire target, by the projection
identities used in Proposition~\ref{c2-prop:fc-collision}.
In a finite diagram every prescribed evaluation of a word uses
\eqref{c2-eq:proj-step} successively, identifying a final output
with any prescribed terminal symbol. Choose nonempty representatives
of fixed words by padding with cancellations as necessary.

Use two starting symbols \(y_0,y_1\). For \(\epsilon=0,1\) impose
\[
  L_j y_\epsilon=R_j y_\epsilon\quad(j\text{ a letter}),\qquad
  L_u y_\epsilon=L_v y_\epsilon\quad(u=v\text{ a defining relation}).
\]
An equation with an empty side uses the start as terminal on that
side. Trivial empty equations may be omitted. For notation write
\(\ell_g^\epsilon=L_g y_\epsilon\).
These values are well defined on \(G\) in any realization.
Indeed every word on \(y_\epsilon\) also has the form \(R_g y_\epsilon\),
by the letter equalities and commutation. Thus each relator equality
propagates to the whole left orbit by commuting its maps past the
right maps. The cancellation relations give permutations, and
\[
 L_u\ell_g^\epsilon=\ell_{ug}^\epsilon,\qquad
 R_v\ell_g^\epsilon=\ell_{gv}^\epsilon.
\]
Only finitely many of these evaluations are part of the diagram.

Add three further axes \(P,G_L,G_R\). Require \(P\) compatible
with both families of letter axes, \(G_L\) compatible with the
right family and \(G_R\) with the left. Impose
\begin{equation}\label{c2-eq:edge-axes}
\begin{aligned}
 &y_0\le P,\qquad y_1\le P',\qquad Z_0(G_L,G_R),\\
 &E_L=y_0\oplus\ell_t^1,\quad G_L\mathrel{\mathrm C}E_L,\qquad
 E_R=y_1\oplus\ell_{t^{-1}}^0,\quad G_R\mathrel{\mathrm C}E_R .
\end{aligned}
\end{equation}

Use fixed words (and their formal inverses) for the following
operations on arbitrary arguments. Only on the two starting orbits
have we proved independence of the representing word.
Define the three word maps
\[
       U=L_t R_{t^{-1}},\qquad \widetilde U=L_{t^{-1}}R_t,\qquad
       A=L_{a_e} R_{a_e^{-1}}.
\]
Write \(S=\ell_b^0\). With fresh symbols \(D,B,h,k,X,x,Y,W,J,f,d\)
impose
\begin{equation}\label{c2-eq:orbit-conditions}
\begin{aligned}
 &S\le D,\qquad U(D)=D,\qquad \widetilde U(D)=D,\\
 &B=G_R\oplus h=S\oplus k,\qquad Z_0(h,k),\qquad
 X\le G_L,\quad X\le B,\\
 &x=\pi_P X,\qquad Y=A(x),\qquad W\perp D,\\
 &J=Y\oplus f=W\oplus d,\qquad Z_0(f,d).
\end{aligned}
\end{equation}
The two marked symbols are \(Y,d\). These constraints, expanded with
fresh private witnesses, are finite and effective from \(e\).
Use top-level names only where specified. No row requires a repeated
symbol, since each elementary path step uses its own intermediate
symbols and the input and output occur in separate sums.

\subsection{Totality forces equality in a countably complete target}
Suppose \(e\in\mathrm{TOT}\). In any countably complete target form
\[
       c=\bigvee_{n\in\mathbb Z}
              \bigl(\ell_{b_n}^0\vee\ell_{t b_n}^1\bigr).
\]
We first show \(c\) compatible with \(G_L,G_R\).
For \(G_L\) apply \(R_{b_n}\) to the inequality
\(\pi_{G_L}E_L\le E_L\).
By commutation and preservation of joins this gives stability under
\(\pi_{G_L}\) of \(\ell_{b_n}^0\vee\ell_{t b_n}^1\).
For \(G_R\) apply \(L_{t b_n}\) to \(\pi_{G_R} E_R\le E_R\).
This time the stable element is
\(\ell_{t b_n}^1\vee\ell_{t b_n t^{-1}}^0
=\ell_{t b_n}^1\vee\ell_{b_{n+1}}^0\).
Both families have the same join \(c\), since bilateral indexing
allows a shift. Sasaki projections preserve this join. Stability
is equivalent to compatibility in an OML.

The equality \(B=G_R\vee S\) follows because
\(B\wedge(G_R\vee S)'=h\wedge k=0\).
Since \(S\le c\), the element \(c\) commutes with \(B\).
The part of \(B\) under \(c'\) is \(G_R\wedge c'\).
Therefore \(G_L\wedge B\) commutes with \(c\) and its part under
\(c'\) is zero by \(Z_0(G_L,G_R)\). Thus
\(X\le G_L\wedge B\le c\).
This step needs no preservation of a nonorthogonal meet by a weak map.

Since \(\pi_P\) commutes with the letter maps, it fixes
\(\ell_{b_n}^0\) and kills \(\ell_{t b_n}^1\).
Consequently
\[
               x\le \pi_P c =\bigvee_{n\in\mathbb Z}\ell_{b_n}^0.
\]
All these terms lie below \(D\), by the two orbit conditions on \(D\),
monotonicity and \(S\le D\). Each term is fixed by \(A\), since
\(a_e\) commutes with every \(b_n\) in the total case.
Applying \(A\), which preserves the join, gives \(Y\le D\).
In particular \(Y\perp W\). As \(J=Y\vee W\) by \(Z_0(f,d)\), the
interval law gives \(Y=d\).

\subsection{A Hilbert realization when totality fails}
In this construction \([v]\) denotes the real line of a nonzero
vector \(v\). Use \(\ell^2(G;\mathbb R)\) with basis \((e_g)_{g\in G}\), and
unitaries \(\lambda_u e_g=e_{ug}\), \(\rho_v e_g=e_{gv}\).
The first and second collections commute across families.
Use three additional two-dimensional tensor factors with indices
\(L,R,F\). Call their two coordinate directions \(0,1\).
The base Hilbert space is
\[
       H_*=\ell^2(G;\mathbb R)\otimes\mathbb R^2_L
                    \otimes\mathbb R^2_R\otimes\mathbb R^2_F .
\]
Unspecified tensor factors carry identity operators.
On the left factor take the two port projections \(p_L,q_L\) onto
directions \(0,1\), \(d_L\) the projection onto the diagonal
\(\{(v,v)\}\), and \(V_{L,j}\) the projection onto
\(\{(v,\lambda_jv)\}\) in left port coordinates.
Use \(\rho_j\) instead for the right family. The projection onto
the graph of a unitary \(V\) has block matrix
\(\tfrac12\left(\begin{smallmatrix}I&V^*\\V&I\end{smallmatrix}\right)\).
This proves all cross compatibilities. Starting on the zero port,
the four successive projections give vectors
\[
 (v,0)\longmapsto (v,Vv)/2\longmapsto (0,Vv)/2
      \longmapsto(Vv,Vv)/4\longmapsto(Vv,0)/4 .
\]
At each step the relative norm is \(1/\sqrt2\).
Thus for any nonzero closed input in the zero port,
\eqref{c2-eq:proj-step} applies throughout and the subspace action is
the intended translation.

Write \(\mathbf e_g^\epsilon=e_g\otimes e_0^L\otimes e_0^R
\otimes e_\epsilon^F\), where the superscripts on the coordinate
vectors specify the factors. Take \(y_\epsilon=[\mathbf e_1^\epsilon]\)
with subscript \(1\) the group identity. The word calculation realizes
both orbits. Use \(P\) for port zero on factor \(F\).
With \(\delta=1/10\) use in the \(F\)-coordinates the subspaces
\[
       G_L=\{(v,\delta\lambda_t v)\},\qquad
       G_R=\{(\delta\rho_{t^{-1}}v,v)\}.
\]
Their projections commute with the required opposite axes by the same
block calculation. Each of the two planes \(E_L,E_R\) is a coordinate
pair for its respective graph, hence compatible with it.
The norm of the projection between the two graph spaces is at most
\(2\delta/(1+\delta^2)<1/3\) by Cauchy--Schwarz.
Put \(D=\overline{\operatorname{span}}\{\mathbf e_{b_n}^0:n\in\mathbb Z\}\).
The shift conditions on \(D\) are exact.

Set \(B=G_R+S\), with the indicated relative orthogonal differences
for \(h,k\). The angle cosine between the line \(S\) and \(G_R\)
is at most \(\delta\).
In general if a unit vector \(u\) spans a line outside a closed
subspace \(V\), the two relative complements of \(V,[u]\) inside
\(V+[u]\) have projection norm \(\|\Pi_V u\|\) between them.
Indeed the mate of \(V\) is the line of the normalized residual
\(u-\Pi_Vu\), whose inner product with \(u\) after normalization is
\(\sqrt{1-\|\Pi_Vu\|^2}\). This verifies the bound for \(Z_0(h,k)\).
For \(X\) use the line of the convergent vector
\[
       \zeta=\sum_{n\ge0}\delta^{2n}
              \bigl(\mathbf e_{b_n}^0+\delta\mathbf e_{t b_n}^1\bigr).
\]
It lies in \(G_L\). Removing \(\mathbf e_b^0\) leaves a vector in
\(G_R\), because the second component indexed by \(t b_n\) contributes
the first component at index \(t b_n t^{-1}=b_{n+1}\).
Thus \(X\le B\). Projection onto \(P\) has relative norm
\(1/\sqrt{1+\delta^2}\) on \(X\). The prescribed step gives
\(x=[\sum_{n\ge0}\delta^{2n}\mathbf e_{b_n}^0]\).

Finally \(Y=[\eta]\), where
\[
      \eta=\sum_{n\ge0}\delta^{2n}
                     \mathbf e_{a_e b_n a_e^{-1}}^0.
\]
Choose \(W=[(I-\Pi_D)\eta]\). This is nonzero since at least one
positive index witnesses nonhalting, its conjugate outside the bilateral
set, and conjugation preserves distinctness of indices.
Moreover \(n=0\) contributes to \(D\). Thus \(Y\) and \(W\) are
distinct and nonorthogonal, with
\[
 0<\|\Pi_W(\eta/\|\eta\|)\|\le
            \frac{\delta^2}{\sqrt{1-\delta^4}}<1/3.
\]
Take \(J=Y+W\), with the indicated relative mates \(f,d\).
Their angle cosine has the same bound, so \(Z_0(f,d)\) is realizable.
Here \(Y\ne d\).

We detail properness for the use of Lemma~\ref{c2-lem:anchors}.
Extend all original subspaces by zero on the additional summands of
the gadgets and reserve one more unused dimension.
Perform all complements, interval differences and compatibility
partitions in that final space.
For any required pair of axes on different ports, both subspaces
and both complements on the first port have nonzero intersections
with each of the two parts of the second. Indeed, on \(H_*\),
the isometries into the coordinate spaces, a normalized graph and
its mate intertwine the opposite projections with the projections
on the remaining factors. Those projections have both nonzero
range and kernel. This applies to \(G_L,G_R\) against the designated
opposite axes as well. Each compatible plane \(E_i\) splits into
two lines, with both sectors also present outside the plane.
At every letter step the nonzero ranges \(h,v\) lie properly in the
axis and its complement: the input has a single fixed flag, with the
opposite flag available. At the projection of \(X\) these ranges
are lines inside infinite-dimensional spaces.
The starts lie strictly inside their flag sectors.
The inclusions \(S<D\), \(X<G_L\) and \(X<B\) are strict by dimension.
The sums for \(B,J\) have nonzero parts by the angle bounds.
Every orthogonality imposed by a gadget, and \(W\perp D\), has a
nonzero remainder by the unused dimension. The other strictness in
the gadgets was checked after \eqref{c2-eq:proj-step}.
Thus the listed expansions and also the ordinary conversion of a
four-part partition to two triples with complementary last entries
have only proper symbols.

Apply Lemma~\ref{c2-lem:anchors} to this converted diagram with the
two marked values \(Y,d\). In the total case the extracted interval
would be countably complete, giving the contradiction established
above. In the other case the product of projection lattices in
the lemma embeds as block-diagonal projections on a separable real
Hilbert direct sum. Complexification gives the complex version.
This proves Theorem~\ref{c2-thm:sigma2-hard}.

\section{A uniform promise and order-reflecting hardness}\label{c2-sec:sharp}
The lower bound persists if every input is promised to embed into
an abstract OML in the indicated mode. For order reflection we can
even promise the existence of a weak embedding into a finite Boolean
algebra. The reduction will control the whole orthogonality relation,
including pairs outside the prescribed partitions.

\subsection{Two independent sectors}
Call the partition system of \eqref{c2-eq:fc-system} (with all abbreviations
expanded) \(\mathcal D_0\), and that of Section~\ref{c2-sec:sigma2}
\(\mathcal D_1(e)\). We first record that either has a proper Hilbert
realization if separation is not required.

For \(\mathcal D_1(e)\) use the group construction for every \(e\).
Take \(W\) to be a new line orthogonal to \(D,Y\), so \(d=Y,\ f=W\).
The strictness checks still apply. For \(\mathcal D_0\) use as first
summand \(\mathbb R^2\otimes\mathbb R^2\), with both \(T_i\) equal to
this summand, \(t\) the span of the two diagonal basis tensors,
and both \(M_i\) the off-diagonal span.
Let \(A_i,B_i\) be the full left factor tensored with the lines
\([(1,1)],[(1,-1)]\) on the right. On this summand \(r_i=A_i\).
Take \(g_0,g_1\) to be the two row spaces, and \(a=0,\ b=g_1\)
on it. The norms for \(Z_6\) are \(1/\sqrt2\) as before.

On a further finite orthogonal summand use diagonal projections with
every Boolean assignment to \(g_0,a,b,r_0,r_1\) satisfying
\(a\perp b,\ g_0\perp b\), and put \(g_1=a\oplus b\) there.
Choose a coordinate line \(X\le g_0,a\) there. Put \(f=X,\ d=t\)
and use \(e=t\oplus X\) in \eqref{c2-eq:fc-system}.
Every required row-space comparison is strict, all four parts of
the compatibility partitions for \(a,r_i\) and \(g_j,r_i\) occur
by the Boolean assignments, and both rows occur inside and outside
each \(T_i\). The two \(Z_0\) pairs are orthogonal. The finite
gadget construction with an unused extra dimension gives all proper
witnesses as in Section~\ref{c2-sec:sigma2}.

Use disjoint names, with two complementary sectors \(c_0,c_1\).
Append \(c_{1-i}\) to every partition from system \(i\). Thus all
its values lie in \([0,c_i]\) and partition \(c_i\) on each row.
Write \(d_0,d_1\) for the two old occurrences of \(d\).
Introduce three new labels (here \(U\) is fresh and distinct from
the earlier word map)
\[
         T=t\oplus Y,\qquad U=X_0\oplus W,\qquad V=d_0\oplus d_1
\]
where \(X_0\) is the \(X\) of system zero.
Use fresh names for global complements as needed. Denote the result
by \(\mathcal D(e)\). A row longer than three can be split by a
binary tree of partial sums, ending in a complementary pair.
This preserves both the unconstrained and the proper semantics.
Use the converted diagram throughout. No row contains \(T,U\) together.

The following are the three properties needed.
\begin{enumerate}
\item For \(e\in\mathrm{TOT}\), every realization in a countably
complete OML has \(T=V,\ T\perp U\). Indeed its two intervals are
countably complete, including a possible singleton. The two collision
proofs give \(t=d_0\perp X_0\) and \(Y=d_1\perp W\).
\item For every \(e\) there is a proper realization in the product
of the bounded-rank quotient \(M\) and a Hilbert lattice, with
\(T\ne V,\ T\not\perp U\). Use the proper separating model of Lemma~\ref{c2-lem:fc-proper} in
the first factor, with \(c_0=(1,0)\), and the unmarked Hilbert model
in the second, with \(c_1=(0,1)\). Here \(t\not\perp X_0\)
because orthogonality would give \(t=d_0\) by the interval law
and \(Z_0(f,d_0)\).
\item For \(e\notin\mathrm{TOT}\), a proper realization with
\(T\ne V,\ T\not\perp U\) exists in a separable real Hilbert lattice.
Use the unmarked model of system zero and the separating model of
system one on orthogonal summands.
\end{enumerate}
In the two positive constructions the padded rows, the sectors,
all three sums and their global complements have nonzero parts.
Lemma~\ref{c2-lem:anchors} applied to \(T,V\) now gives the promised
version of Theorem~\ref{c2-thm:sigma2-hard}: every input satisfies
\(E_W^A\).

\subsection{A finite table for a failed orthogonality}

\begin{lemma}\label{c2-lem:shadow}
For \(\mathcal D(e)\) one can compute a finite OMP \(P_e\) with
a weak embedding into a finite Boolean algebra, satisfying the following.
\begin{enumerate}
\item In every OML admitting an order-reflecting weak embedding of
\(P_e\), some interval realizes the diagram with \(T\not\perp U\).
\item Either positive model in the preceding subsection yields an
order-reflecting weak embedding of \(P_e\) into the product of that
model's host with a finite Boolean algebra.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the switches from Section~\ref{c2-sec:order-reduction} with the
following changes. Join co-row labels by edges and add the extra
edge \(TU\). Use this enlarged graph to form \(\mathcal I,\Omega\).
Let \(n\) count all labels and \(k=3(n+1)+1\).
As there, take the indicators
\[
       1,\quad Y_x,\quad g_j,\quad g_jY_x,\quad R_{Dj}
\]
for labels \(x\), rows \(D\), and switch indices \(j\).
Take \emph{all} Boolean-valued functions on \(\Omega\) in their
real linear span. This list is computable by rational linear algebra.
We give a further computable test for which functions to retain.

Given such a function \(E\), use a linear expression for it in
the displayed generators. At fixed \(i\) it has the form
\[
       c_i(U_*)+\sum_j a_j(U_*)b_j ,
\]
where \(U_*\in\mathcal I\) denotes the sampled independent set.
The \(a_j\) are independent of \(i\). As in Lemma~\ref{c2-lem:switches},
for each empty or singleton sample at most one of the corresponding
coefficients is nonzero.
Choose \(i\) avoiding these at most \(n+1\) exceptional indices.
By affine dependence on the membership bits of \(U_*\),
\(a_i\) is then identically zero. At \(b^i\) (only bit \(i\)
zero) the restriction is a clique sum or its complement by the
empty, singleton and independent-pair tests in that lemma.
Retain \(E\) precisely when this clique does not contain both
\(T,U\).

To prove the rule valid for either positive model, represent the
host elements by their projections in a unital real algebra.
For the product model use the direct product of \(\mathcal A\)
from the finite closure proof with the real algebra of bounded
operators on the Hilbert factor.
In both cases
\[
 p_xp_y=0\ \Longleftrightarrow\ x\perp y .
\]
For the quotient, the rank of \(\Pi_x\Pi_y\) in a coordinate is
the codimension of \(y\cap x^\perp\) in \(y\), which gives the claim.
The representation is faithful and preserves complement and
orthogonal sums. Evaluate the linear expressions by
\[
   1\mapsto I,\quad Y_x\mapsto p_x,\quad
      g_j\mapsto I,\quad g_jY_x\mapsto p_x,\quad R_{Dj}\mapsto0.
\]
Write \(\Phi(E)\) for the resulting algebra element.
This evaluation is well defined on the linear span. Indeed in a
zero expression all coefficients \(a_j\) vanish on the samples
by varying \(b_j\) with \(i\ne j\), and all \(c_i\) vanish.
For a fixed \(i\), extrapolate to all bits one and replace the
membership bits by the corresponding projections. The empty and
singleton samples identify the affine coefficients. All residual
row terms disappear by the partition equations. Thus the zero
expression evaluates to zero.

It follows for the chosen good \(i\) that \(\Phi(E)\) is the
corresponding clique sum of projections or its complement.
It is idempotent precisely when \(E\) passes the retention test.
In fact all pairs in the clique are orthogonal except possibly
\(T,U\). For idempotents \(P,Q\),
\[
 (P+Q)^2=P+Q\quad\Longrightarrow\quad PQ+QP=0
                     \quad\Longrightarrow\quad PQ=QP=0,
\]
by sandwiching with \(P\) and then multiplying on each side.
Complementation preserves idempotence. The exceptional pair has
nonzero product by hypothesis. This proves independence of choices,
and for retained \(E\) gives \(\Phi(E)=p_{F(E)}\) for an actual
host element \(F(E)\), since the clique is genuinely orthogonal.

Give the retained list the ordinary complement and put
\[
            E\le E_0\quad\text{if and only if}\quad
 E\subseteq E_0\ \text{ and }\ E_0-E
                         \text{ is retained}.
\]
Here the right hand difference is that of indicators.
This is the induced order under \(E\mapsto(E,F(E))\).
Indeed, when \(E\subseteq E_0\), idempotence of the
difference is equivalent to orthogonality of \(F(E)\) and
\(F(E_0)'\), by applying the same sum test to the
complement of the difference.
The displayed image contains both bounds, preserves complement,
and is closed under orthogonal sums, since the indicator sum in
that case evaluates to an idempotent and is retained.
It is therefore an induced sub-OMP. Projection to its first
coordinate gives the asserted injective Boolean weak map.

All the listed generators are retained by their evaluations.
Each \(Y_x\) splits along every \(g_j\), and each row with its
residuals partitions the unit, with \(R_{Dj}\le g_j'\).
These assertions hold in both coordinates of the positive model,
so they hold in \(P_e\).
Moreover \(Y_T\not\perp Y_U\) there, whereas
\[
                      Y_T-g_jY_T\ \perp\ Y_U\qquad(1\le j\le k).
\]
For the last assertion the first coordinates are disjoint by the
added edge and the difference on the left has second coordinate zero.
These facts about the computed table use only the positive model
available for \emph{every} \(e\).

In an order-reflecting weak embedding suppress the map in notation
and put \(c=\bigwedge_j g_j\).
The splittings imply that each \(Y_x\) commutes with \(c\).
As before, compression to \(c\) realizes the diagram.
Since \(Y_T\) commutes with every \(g_j\),
\[
    Y_T\wedge c'=\bigvee_j(Y_T\wedge g_j')
                 =\bigvee_j(Y_T-g_jY_T)\ \perp\ Y_U,
\]
where the differences denote the images of the split parts.
If the two compressed values were orthogonal, \(Y_T\wedge c\)
would also be orthogonal to \(Y_U\), which commutes with \(c\).
This would give \(Y_T\perp Y_U\), contrary to order reflection.
\end{proof}

\begin{theorem}\label{c2-thm:sharp}
For \(m=W,R\), finite-input \(E_m^S,E_m^C\) are \(\Sigma^0_2\)-hard
by computable many-one reductions even on \(E_m^A\) inputs.
In mode \(R\) all outputs also embed weakly in finite Boolean algebras.
In either mode the positive outputs admit the required embedding
in a separable Hilbert lattice over either field.
\end{theorem}
\begin{proof}
For \(W\) use the two-sector construction and the marked compiler.
For \(R\) use Lemma~\ref{c2-lem:shadow}. In both cases totality
precludes even a countably complete target. Nontotality supplies
a real Hilbert model, using block sums for products. Complexification
preserves and reflects inclusion of real subspaces. The abstract
promise holds by the quotient model.
\end{proof}

\subsection{An exact bound for the Hilbert special case}
Write \(E_m^H\) for the indicated embedding in the lattice of closed
subspaces of some Hilbert space of unrestricted dimension.
We allow the zero space in the singleton case. Realification and
complexification at the level of the representing projections give
the same existence question over either field.

\begin{theorem}\label{c2-thm:hilbert}
On finite tables \(E_m^H\) is \(\Sigma^0_2\)-complete for both modes.
On computable countably infinite OMPs \(E_m^H\) is \(\Pi^0_3\)-complete
and \(E_m^S,E_m^C\) are \(\Pi^0_3\)-hard.
For the latter statements the inputs are promised valid computable
presentations. All hardness statements hold under the abstract-host
promise of Theorem~\ref{c2-thm:sharp}. For countable inputs in mode
\(R\) the additional Boolean weak promise uses a possibly infinite
Boolean algebra.
\end{theorem}
\begin{proof}
For the upper bounds use real Hilbert spaces.
The positive-gap argument for finite weak inputs is due to the
earlier work discussed in \cite[Prop.~2.1(ii)]{c2-Sun}, where the
space and input are nontrivial. We give the details to include
order tests and countable inputs.
Use one self-adjoint projection \(P_a\) per old element, impose
the bounds and complement equations, and for each old orthogonal
pair impose
\[
              P_aP_b=0,\qquad P_{a\oplus b}=P_a+P_b.
\]
For a single test put \(B=P_a-P_b\) for \(a\ne b\) in mode \(W\),
and \(B=(I-P_b)P_a\) for \(a\not\le b\) in mode \(R\).
We require a representation of all equations with \(B\ne0\).
The separate tests suffice by taking one Hilbert direct sum over
the tests. They are necessary by the projection interpretation of
inclusion. If there are no tests the source is the singleton.

For each test the required condition is
\[
   \exists k\ge1\ \forall l\ge1\quad
       \text{the level \(l\) real Gram system with gap \(1/k\) is feasible}.
\]
Here is a precise construction. Use vectors \(\xi_w\) indexed by
all words on the old elements including the empty word. On the
level of all words require a positive semidefinite real Gram kernel,
unit norm for \(\xi_\varnothing\), all norms at most one,
\[
 \langle\xi_{aw},\xi_v\rangle=\langle\xi_w,\xi_{av}\rangle,
       \qquad \xi_{aaw}=\xi_{aw},
\]
all the displayed operator relations and bound and complement
relations applied to every \(\xi_w\) by prefixing, and
\(\|B\xi_\varnothing\|^2\ge1/k^2\).
Each vector equality means zero squared norm of the difference.
Enumerate all these scalar conditions, including every finite
principal positive semidefiniteness condition, all entry bounds
\([-1,1]\), and the fixed gap condition. At level \(l\) use the
first \(l\) conditions with entry bounds for every involved entry.
This is decidable by quantifier elimination for real closed fields.

A genuine representation with \(B\ne0\) supplies a unit vector
with such a gap for some \(k\). Conversely for this fixed \(k\)
the bounded Gram entries satisfy compactness in the product of
closed intervals. Feasibility at every level gives a kernel satisfying
all conditions. Quotient its formal span by the null space.
Prefixing preserves this space since the squared seminorm of
a prefixed linear combination \(av\) is \(\langle v,av\rangle\)
by symmetry and idempotence. The same identity gives contractivity.
On completion we get self-adjoint projections, with all equations
by density and the required nonzero test by the gap.
The finite conjunction over tests is \(\Sigma^0_2\), and the
computable universal family is \(\Pi^0_3\).
The latter bound uses totality of the supplied procedures on
valid inputs. Equivalently use stage-bounded enumeration of the
conditions and tests so the finite predicates are total on all codes.
The finite lower bound follows from Theorem~\ref{c2-thm:sharp}.

For the countable lower bound use the standard \(\Pi^0_3\)-complete
condition \(\forall n\ [e_n\notin\mathrm{TOT}]\) on a uniformly
generated sequence of indices. Take the horizontal sum of the
corresponding finite tables from Theorem~\ref{c2-thm:sharp}, identifying
only the bounds. This is a computable countably infinite OMP.
One total index rules out a countably complete target by restriction.
The horizontal sum of the abstract hosts gives the abstract promise.
For the additional Boolean weak promise in mode \(R\), realize
each finite Boolean algebra in a different coordinate on the product
of its finite atom spaces. Proper cylinder sets from different
coordinates are distinct, as needed.

If every index is nontotal, represent the summands on the same
separable infinite-dimensional real Hilbert space, amplifying by
countably many copies if necessary. At each new summand conjugate
all its projections by an orthogonal operator so no nontrivial old
and new subspaces are comparable. Indeed for nonzero proper closed
spaces \(A,B\), the operators \(U\) with \(UA\subseteq B\)
form a norm-closed nowhere dense set in the complete metric group
of orthogonal operators. At such a \(U\) rotate a unit vector of
\(UA\) slightly toward a unit vector of \(B^\perp\).
The reverse comparison follows by inversion. The Baire theorem
therefore permits each choice. Across summands no other sums
have to be preserved. This proves all three lower bounds.
\end{proof}

\subsection{Strengthening the promise to a modular target}
\begin{corollary}\label{c2-cor:modular-promise}
All lower bounds of Theorems~\ref{c2-thm:sharp} and \ref{c2-thm:hilbert}
hold with the additional promise of a weak embedding into a modular
ortholattice, reflecting order in mode \(R\).
\end{corollary}
\begin{proof}
In the two-sector construction the unmarked \(\mathcal D_1(e)\)
has a proper finite-dimensional model for every input.
Replace the group Hilbert space in Section~\ref{c2-sec:sigma2} by
\(\mathbb R^2\), with all group unitaries the identity. Denote by
\(v\) its first coordinate vector tensored with the zero ports
\(L,R\). In the \(F\)-coordinates use
\[
 y_0=S=[(v,0)],\quad y_1=[(0,v)],\quad
 G_L=\{(w,\delta w)\},\quad G_R=\{(\delta w,w)\},
 \qquad X=[(v,\delta v)].
\]
Take \(D\) to be both coordinate directions of the first copy
tensored with zero ports \(L,R,F\).
Use \(B=G_R+S\) as before. It contains \(X\) because
\((v,\delta v)=(1-\delta^2)(v,0)+(\delta^2v,\delta v)\).
All word maps now act identically on the starts and on \(D\).
We have \(x=Y=S\), and may take \(W\) a new line, \(f=W,\ d=Y\).

Both port sectors still occur in every required cross splitting.
The graphs have dimension eight, with both parts present off the
compatible two-plane. Each relative letter range has dimension at
most two and is nonzero, and both flag parts of \(X\) are lines.
Thus every indicated inclusion is strict. The same norm bounds,
finite gadgets and a spare dimension give proper auxiliary values.
The bounded-rank quotient, finite-dimensional subspace lattice
and Boolean factors are modular. Both compilers use only products
of these hosts in the positive direction, proving the finite promise.

For the computable horizontal sum take one modular factor per
finite component. In that coordinate use its own modular embedding
on the component, and a two-valued state taking values in the
bounds on each other component. Such states exist by the signed
compiler in mode \(W\) and the Boolean weak representation in
mode \(R\). This gives weak morphisms agreeing at the shared bounds.
The product separates different components because a proper value
in its own coordinate differs from either bound. In mode \(R\)
use also all choices of the outside states. For a proper element
in a different component one can choose a Boolean evaluation
sending it to zero. A proper element of the chosen component
then fails to lie below that value. This proves order reflection,
as within-component failures are already detected. The full product
remains a modular ortholattice.
\end{proof}

\section{Consequences and verification boundaries}
The finite partition implication \eqref{c2-eq:fc-system} implies \(t=d\)
in every countably complete OML. After expansion it is a finite
quasi-identity in the bounded ortholattice language: a unit partition
asserts pairwise orthogonality and a join equal to \(1\). It fails
in the modular ortholattice \(M\). In particular, even universal Horn
truth in countably complete OMLs differs from universal Horn truth
in arbitrary OMLs. This observation concerns quasi-identities, leaving
the comparison for identities without premises separate.

\paragraph{Polars.}
In the notation of \cite{c2-P9}, taking all double polars of the address
space always gives a complete ortholattice. It contains the pair-polars
with unchanged orthocomplement, binary intersections and hence binary
joins. If that larger structure were orthomodular for \(P_*\), composing
the pair-polar embedding with inclusion would contradict
Theorem~\ref{c2-thm:finite}. Thus this particular completion fails
orthomodularity for \(P_*\). For a general input failure of a
particular completion would not by itself rule out another target.

\paragraph{Comparison with the earlier reductions.}
The finite-input reductions in \cite[Part~III]{c2-P9} already imply
\(\Pi^0_1\)-hardness for \(E_W^S,E_W^C\).
Their positive group-word instances admit targets built from
finite products of complete height-four lattices and Boolean factors.
Indeed a bounded lattice of finite height is complete since among
the finite joins from a subset, including the empty join, a maximal
one exists and is an upper bound. Their negative instances have no
abstract target. Theorem~\ref{c2-thm:sharp} strengthens this lower
bound, including on inputs for which the abstract test always succeeds.
A two-valued state or a bounded moment test is not used to infer an
abstract embedding. The use of a Hilbert model in a positive direction
is justified because every Hilbert projection lattice is complete.

\paragraph{Scope of the machine checks.}
The supplement imports \texttt{Problem9.lean} from \cite{c2-P9}.
The file \texttt{Collision.lean} defines \texttt{Diagram} directly
from sums, comparisons and finite \(Z_k\) conditions.
Compatibility of a pair is represented by an orthogonal splitting
of the second entry under the first and its complement.
The four-part partitions in the construction supply these splittings.
The proof builds the least element above \(t\) compatible with
\(r_0,r_1\) as the supremum of the sequence
\[
 c_0=t,\qquad c_{n+1}=c_n\vee \pi_{r_0}(c_n)\vee\pi_{r_1}(c_n).
\]
For \(g=g_i\), the bound \(t\le g'\vee(g\wedge c)\) and compatibility
of this upper bound with \(r_0,r_1\) give \(c\le g'\vee(g\wedge c)\)
by minimality. This is the same stability conclusion as in the
word proof. The theorem \texttt{weakCollision} transports the entire
diagram through the original weak map structure.
Lean~4.19.0 reports no axioms for \texttt{makeLeast},
\texttt{collision}, \texttt{weakCollision} or \texttt{noInjective}.
The rational model sequence, finite closure lemma and countable source
are mathematical proofs outside this Lean file. The exact-arithmetic
Python supplement checks three sample sizes only.

The file \texttt{Dacey.lean} verifies the all-polar interval-law
equivalence and the local corrected moves of the obstruction tree
without axioms. The file \texttt{SigmaHost.lean} checks the countable
incidence criterion in both modes using countably many pairs of
children at an infinite node, with the usual Lean axioms of choice,
propositional extensionality and quotient soundness.
There is a bijection between this list of positions and
\(\mathbb N\). The cardinal pruning, width theorem and complexity
reductions are mathematical proofs outside these files.
The signed finite example is supplied as an explicit incidence file
with independent checks of its triangle and partition data.
The file \texttt{Orbit.lean} proves the one-step projection
lemma, the word adjunction and the target collision from two
transported families of stable pairs, flag conditions and the
fixing and bounding properties of the orbit. Its five reported
declarations use no axioms. The reduction to these hypotheses from
group words is on paper. The auxiliary Python checks use three
periods of finite permutation orbits and a two-label instance of
the retention rule. They serve as tests of the formulas.

\paragraph{Lifting questions.}
A lifting from an abstract host fails already on finite sources.
For a lifting from a countably complete host, the implication to test
for each mode is
\[
 \forall P\quad E_m^S(P)\ \Longrightarrow\
  \exists \kappa,Z\ \text{ satisfying both tests of
                            Theorem~\ref{c2-thm:width}}.
\]
One can ask this separately over finite, computable countable
and arbitrary set-sized sources.
C5 and C6 refute this implication on countable inputs. The finite case remains open.
No conclusion about the MacNeille completion of a free OML
follows from the finite concrete example. Our explicit example
has no size-minimality claim.

\paragraph{Status.}
AI assisted with the proofs and checks. No claim of priority or external peer review is made.

\clearpage
\renewcommand{\runningtitle}{Analytic hardness for complete targets}
\fancyhead[R]{\small\sffamily\color{quiet}Supplement\enspace C3.0}
\setcounter{page}{1}
\renewcommand{\thepage}{S\arabic{page}}
\setcounter{section}{0}
\setcounter{equation}{0}
\setcounter{footnote}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{sup3.\arabic{section}}
\renewcommand{\theHequation}{sup3.\arabic{equation}}
\renewcommand{\theHtable}{sup3.\arabic{table}}
\renewcommand{\theHfigure}{sup3.\arabic{figure}}
\pdfbookmark[0]{C3 - Analytic hardness}{supplement3}
\thispagestyle{empty}
\noindent\textcolor{teal}{\sffamily\bfseries SUPPLEMENT C3}
\hfill{\sffamily 27 December 2026\quad C3.0}\par
\noindent\textcolor{teal}{\rule{\linewidth}{.7pt}}
\vspace{6pt}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{21}{25}\selectfont
Analytic hardness of weak embeddings\\
in complete orthomodular lattices\par}
\vspace{7pt}
\noindent{\sffamily\large\color{teal}Weak embeddings after Harding--Wang Problem 9\par}
\vspace{13pt}
\noindent{\sffamily\bfseries Joaquim Reizi Higuchi}\par
\noindent{\small\sffamily The Open University of Japan\ \(\cdot\)\ ORCID 0009-0006-1392-3770}\par
\vspace{12pt}
\noindent\textbf{Abstract}\par
\noindent
For finite orthomodular posets, existence of a weak embedding in
a complete orthomodular lattice is lightface \(\Sigma^1_1\)-hard.
The same lower bound holds for countably complete targets,
with or without order reflection, even when a host with no
completeness requirement is guaranteed. The reduction assigns a
finitely presented group action to a recursive tree. A countable
join localizes a product of projections to possible children.
The reversed product then forces an infinite branch. A unitary
with nonvanishing coefficients realizes every branch at the
level of lattice terms. To pass from terms to weak data we force
a zero meet by a fixed finite partition system. Any correct zero
meet admits such witnesses in an extension preserving the old
lattice and its completeness. For computably presented countably
infinite inputs we give an independent reduction by pasting
complete lattices along a branch. These are hardness results.
For sharper countable-input results see C5 and C6.
\par\medskip
\noindent{\small\textbf{Keywords.} Orthomodular poset, weak embedding,
complete lattice, analytical hierarchy, Sasaki projection, pasting.}
\par\smallskip
\noindent{\small\textbf{2020 Mathematics Subject Classification.}
06C15, 03G12, 03D35, 03E15.}

\smallskip
\section{Targets and reductions}
Harding and Wang's Problem~9 \cite[Sec.~5, p.~13]{sup-HW}
asks for conditions for embedding an orthomodular poset (OMP)
in an orthomodular lattice (OML). The incidence criterion in
\cite[Theorem~1.1]{sup-P9} treats arbitrary abstract targets.
We change the target by requiring the existence of infinite joins.
This is distinct from asking whether one particular canonical
completion is orthomodular, and from requiring any infinite joins
to be preserved by the embedding.

All structures are set-sized in classical ZFC.
An OMP here is a bounded poset with orthocomplement \(x\mapsto x'\)
(an antitone involution with \(x\vee x'=1\)), with
\(x\oplus y=x\vee y\) whenever \(x\perp y\), meaning \(x\le y'\),
and with \(y=x\oplus (y\wedge x')\) whenever \(x\le y\).
An OML additionally has all binary lattice operations.
A weak morphism preserves orthocomplement, orthogonality
and all finite orthogonal joins, including the empty join.
It preserves order by orthogonal difference.
An induced sub-OMP inherits order, bounds, orthocomplement
and orthogonal sums. Relative systems may also use the
singleton interval \([0,0]\).
Mode \(W\) requires an injective weak morphism and mode \(R\)
additionally requires reflection of order.
Let \(E_m^X(P)\) denote existence of such an embedding of \(P\)
in some OML of class \(X\), where \(A\) allows every OML,
\(S\) requires every countable join and \(C\) every set-indexed join.
We use \(S\) and \(\sigma\)-complete interchangeably.
Completeness of a target always includes the binary lattice laws.

\paragraph{Coding.}
Finite inputs carry the full operation and order tables.
Computable infinite inputs have domain \(\mathbb N\) with
computable equality, order, involution, bounds and orthogonal
sum on its decidable domain. For a promise, every output of
the reduction satisfies the promise, on both yes and no instances.
Lightface \(\Sigma^1_1\) means existential quantification over a
function on the natural numbers followed by an arithmetic predicate.
A lower bound for arbitrary real-coded tables under Borel reductions
would be a different assertion.

\paragraph{Proof plan.}
A unit partition is a finite list of pairwise orthogonal entries
with join one. Realizations may identify labels and use either
bound until properness is explicitly required. Complement pairs
are binary rows. A fresh remainder gives orthogonality by a
triple, and \(a=b\oplus c\) is a triple with \(a'\) as last
entry. Use a private orthogonal difference for \(b\le a\).
Compatibility \(p\mathrel{\mathrm C}x\) means that \(x\)
splits as a sum of parts below \(p,p'\). Equivalently there
is a four-part partition refining both binary partitions.
Indeed split the two axes at their common part and take the
remaining complement. In an OML compatibility is symmetric and the
elements compatible with an axis are closed under complements,
joins and meets of finite families by computing in the two
parts.

Theorem~\ref{sup-thm:analytic} proves hardness with infinite
computable inputs. The zero-meet extension in
Theorem~\ref{sup-thm:no-angle} and the finite tree construction in
Theorem~\ref{sup-thm:finite-analytic} remove the infinite input.
These two reductions use different mechanisms. The direct
countable proof requires neither an embedding of groups nor
a choice of presentation constants.

\paragraph{Nearby problems.}
For finite inputs \cite[Theorem~12.2]{sup-P9} gives a \(\Pi^0_1\)-complete
abstract-target test in mode \(W\). The companion note \cite{sup-C2}
gives the corresponding bound for \(R\), separates \(A\) from
\(S,C\), and obtains a \(\Sigma^0_2\) lower bound for the latter
targets in both modes. At that lower bound
one can obtain Hilbert hosts on all positive outputs. In the
present finite reductions this is impossible \emph{in the required
mode}. Otherwise the branch predicate would be the computable
preimage of a \(\Sigma^0_2\) test, since every Hilbert lattice
is complete. For this finite Hilbert upper bound see
\cite[Theorem~1.3]{sup-Sun} in mode \(W\) over the complex field
and \cite[Theorem~9.3]{sup-C2} for both modes and fields.
A weak Boolean representation of an \(R\)-input need not reflect
the failed comparisons.
Sun's analytic completeness theorem \cite[Theorem~6.1]{sup-SunCount}
uses countable OML operation tables under Borel reductions,
with both bounds, orthocomplement and binary meets and joins
preserved in a Hilbert target.
Indeed a finite-height OML is itself complete, since a finite
join of maximal height among the finite partial joins of a
given family is its supremum. Thus the finite-height sources
of that theorem already solve the abstract complete-host
question positively. Our lower bound uses different sources
and requires a converse valid in every countably complete OML.
\section{A countable choice forced by a finite obstruction}
We first obtain a direct countable construction without any
group embedding theorem. To enforce a zero intersection we will
use a finite signed lattice, here with a pair of atomic interfaces.

\begin{lemma}\label{sup-lem:two-wings}
There is a finite height-three OML with atoms \(f,p\) satisfying
\[
   f\not\perp p,\qquad f'\wedge p'=0,
\]
whose atom triples force \(f=0\) in every OML realization where
\(f\perp p\). There is also a Boolean realization with \(f=p=0\).
\end{lemma}
\begin{proof}
Use the following triples of distinct labels. The first triple
is common. For \(i=1,2\) put
\((a_1,b_1)=(a,b)\), \((a_2,b_2)=(b,a)\).
All indexed letters other than \(a_i,b_i\) are fresh.
\[
\begin{array}{c}
 (a,b,p),\\[2pt]
 (a_i,c_i,q_i),\quad (b_i,d_i,r_i),\quad(c_i,e_i,s_i),
 \quad(d_i,e_i,h_i),\quad(f,r_i,w_i),\quad(f,s_i,x_i).
\end{array}
\]
There are 22 letters and 13 triples.
Join co-triple letters by edges. The following finite test is
included to make all incidences explicit. For each letter \(v\)
form \(N_v\) by adjoining the other two letters of every triple
through \(v\). For each pair of distinct letters \(v,z\) count
\(|N_v\cap N_z|\).
The counts for unordered pairs are \(104\) zeros, \(127\) ones
and none larger, with zero for \(f,p\). In particular every
edge has its unique listed triangle.

Use the signed lattice with these atoms and their complementary
coatoms, with \(v<z'\) just on edges.
Two distinct atoms have as join the coatom of their unique common
neighbour if it exists, and \(1\) otherwise. This and its dual
give the lattice laws. In a proper atom--coatom comparison the
third atom of the triangle is the orthogonal difference, giving
orthomodularity. Thus \(f,p\) have the stated position.
The Boolean assignment taking value one exactly on
\(\{b,q_1,s_1,h_1,w_1,r_2,s_2,h_2\}\) satisfies every triple.

Now impose \(f\perp p\) in a realization. Then
\[
 f\le(a_i\oplus b_i)\wedge(b_i\oplus d_i)
                  =b_i\oplus(a_i\wedge d_i).
\]
The equality uses the interval isomorphism from \([0,b_i']\)
to \([b_i,1]\) given by adjoining \(b_i\).
Also \(f\le c_i\oplus e_i\), which is orthogonal to
\(a_i\wedge d_i\). The interval law gives \(f\le b_i\).
Both orientations together give \(f\le a,b\) and hence \(f=0\).
This is the twofold use of the implication in
\cite[Eq.~(17.1)]{sup-P9}, deleting the \(fpu\) triple
in both orientations. The extra hypothesis \(f\perp p\) restores
its required comparison. The source of the shortened implication
is discussed in \cite[Secs.~4 and 17.1]{sup-P9}.
\end{proof}

\begin{lemma}\label{sup-lem:paste}
Identify two complete OMLs on their bounds and one atom and
its coatom, or on the bounds and two atoms and their two coatoms.
Require that the proper shared elements are distinct and pairwise
incomparable, and in the second case that the two atoms have join
\(1\) in both lattices. No specified atom is a coatom in either lattice. The union with no new comparisons is a complete OML.
Both inclusions preserve arbitrary joins and meets, atoms and coatoms.
\end{lemma}
\begin{proof}
The common set \(K\) is a subortholattice. All its distinct proper
elements have join one and meet zero by hypothesis, atomicity and
coatomicity. A transitivity check through a shared proper element
introduces no new comparison. If it is an atom the lower element
is zero or that atom. If a coatom the upper element is itself or
one. Thus we have a poset with an antitone involution.

An arbitrary join inside one summand remains a join in the union.
Indeed an external upper bound of such a family requires that
every member be shared. The shared sublattice is finite and its
joins are unchanged in both summands. A family meeting both
nonshared parts has only shared upper bounds. Its join is the
meet in \(K\) of those upper bounds since this meet is computed
in each summand. Orthocomplement gives the dual assertions.
Every comparable pair lies in a summand, proving orthomodularity.
A nonshared atom acquires no new element below it. The only
shared elements which are atoms in either copy are the specified
atoms, since their mates are not atoms on either side. Duality gives the coatom
claim.
\end{proof}

\begin{lemma}\label{sup-lem:one-node}
There is a computably specified system of finite unit partitions,
with a label \(Y\) and a list \(s_n\) for \(n\in\mathbb N\),
having the following properties.
\begin{enumerate}
\item In any countably complete OML, \(Y\ne0\) requires
\(s_n\ne0\) for at least one \(n\).
\item For every \(n\) there is a complete OML realization with
\(Y\) and \(s_n\) distinct atoms, neither a coatom, \(Y\not\perp s_n\),
\(Y\ne s_n'\), and \(s_j=0\) for \(j\ne n\).
\item There is a Boolean realization with \(Y=0\) and all \(s_j=0\).
\end{enumerate}
\end{lemma}
\begin{proof}
Use the partition abbreviations of \cite[Sec.~2.2]{sup-C2}.
In particular \(Z_0(P,Q)\) introduces an orthogonal pair \(h_+,h_-\)
and for each sign a decomposition
\(P\le h_\pm\oplus r_\pm\) with \(Q\perp r_\pm\).
It forces \(P\wedge Q=0\), since a common lower bound is below
both \(h_+,h_-\). In a Hilbert space it is realizable in an
orthogonal extension when the norm of projection from \(P\) to
\(Q\) is strictly less than \(1/3\), by the Gram construction
in \cite[Lemma~2.4 and Sec.~8.2]{sup-C2}. The strict bound gives closed
ranges also for Hilbert spaces of infinite dimension.
To recall the calculation, let \(J_0:P\hookrightarrow H\),
\(T=\Pi_Q J_0,\ D=T^*T,\ V=J_0-T\). In two new orthogonal
summands take maps \(U,A\) from \(P\) with
\[
     U^*U=(I-9D)/16,\qquad A^*A=(I+3D)/8
\]
using positive square roots. The maps
\(L_\pm=T+V/4+U\pm A\), \(M_\pm=J_0-L_\pm\) satisfy
\[
 L_\pm^*M_\pm=L_+^*L_-=0,\qquad
 L_\pm^*L_\pm=(I+3D)/4,\quad
 M_\pm^*M_\pm=3(I-D)/4.
\]
This follows from \(V^*V=I-D\), \(V^*T=0\) and orthogonality
of summands. The ranges of \(L_\pm,M_\pm\) supply
\(h_\pm,r_\pm\). In particular \(M_\pm\) take values in
\(Q^\perp\). Final complements are always taken after enlargement.

For \(k,n\ge0\), require the following relations, writing
\(\mathrel{\mathrm C}\) for compatibility.
\[
\begin{aligned}
 E_k&=a_k\oplus a_{k+1},&
 E_{2n}&\mathrel{\mathrm C} G,&
 E_{2n+1}&\mathrel{\mathrm C} R,\\
 B&=R\oplus a_0,& Z_0(G,R),\qquad
 Y&\le G,& Y&\le B,\\
 a_{n+1}&=s_n\oplus u_n,& u_n&\perp W,& a_0&\perp W,\\
 J&=Y\oplus l=W\oplus d,& Z_0(l,d),&& p&\perp d .
\end{aligned}
\]
Append the triples of Lemma~\ref{sup-lem:two-wings} with \(f=Y\)
and the indicated \(p\). In particular the wing letters called
\(s_i\) in that lemma are fresh, distinct from the outputs above.
All unspecified names are local and
all helper names in the expansions private.

Suppose all \(s_n=0\). In a countably complete target form
\(c=\bigvee_{k\ge0}a_k\). It commutes with \(G\) as the join of
the even-indexed pairs, and with \(R\) as the join of \(a_0\)
and the odd-indexed pairs. Indeed commuting with an axis is
equivalent to stability under its Sasaki projection, which
preserves every existing join by adjunction. Hence \(B\) also
commutes with \(c\), and \(B\wedge c'=R\wedge c'\).
The element \(G\wedge B\) commutes with \(c\) and has zero part
under \(c'\) by \(Z_0(G,R)\). Thus \(Y\le c\).
All \(a_k\) are orthogonal to \(W\), giving \(Y\perp W\).
Now \(J=Y\vee W\) since the relative remainder is
\(l\wedge d=0\). Consequently \(Y=d\) by the interval law.
Then \(Y\perp p\) forces \(Y=0\).

Fix the desired output \(n\). On a real Hilbert space with
orthonormal basis \(e_0,e_1,\ldots\) take \(\delta=1/10\),
let \(a_k=[e_k]\) denote the corresponding lines, and put
\[
\begin{aligned}
 G&=\overline{\operatorname{span}}\{e_{2j}+\delta e_{2j+1}:j\ge0\},\\
 R&=\overline{\operatorname{span}}\{e_{2j+1}+\delta e_{2j+2}:j\ge0\},\\
 Y&=\left[\sum_{k\ge0}\delta^k e_k\right],\qquad
 W=s_n=a_{n+1},\qquad s_j=0\quad(j\ne n).
\end{aligned}
\]
The pair planes give the required compatibilities.
The norm of projection between \(G\) and \(R\) is at most
\(2\delta\) by splitting an inner product by parity. The geometric
series belongs to \(G\) and to \(R\oplus a_0\).
Use \(J=Y+W\) and the indicated relative complements \(l,d\).
The angle cosine of the two original lines and of their two
mates in this plane is \(\delta^{n+1}\sqrt{1-\delta^2}<1/3\).
The two zero-meet gadgets can therefore be realized simultaneously
in a larger Hilbert space, where the old spaces are included by zero
extension. The lines \(d,Y\) are distinct and nonorthogonal.

All Hilbert lines used as atoms are strictly below larger proper
subspaces. Paste a Boolean algebra with three atoms \(d,p,z\) to the resulting
projection lattice at \(d,d'\), using Lemma~\ref{sup-lem:paste}.
The atoms \(Y,p\) in the pasted lattice have no mutual comparison
with each other or one another's complements. They have join one:
the only possible proper shared upper bound of \(p\) is \(d'\),
and \(Y\not\le d'\).
Paste the finite OML of Lemma~\ref{sup-lem:two-wings} at this pair
and their complements. This preserves all the earlier partitions
and supplies the remaining triples. In particular \(Y,s_n\) are
still distinct nonorthogonal atoms, neither a coatom, and are not
complementary.
For the inactive Boolean realization take all labels in the display
of requirements to be zero, with zero witnesses for \(Z_0\).
Use the Boolean assignment of Lemma~\ref{sup-lem:two-wings} and
expand complements and other remainders in the two-element lattice.
\end{proof}

\begin{proposition}\label{sup-prop:tree}
From a recursive tree \(T\subseteq\mathbb N^{<\mathbb N}\)
containing the empty sequence one obtains uniformly a countable
computable system of finite unit partitions with one marked label
\(y\) such that
\[
\begin{array}{c}
 T\text{ has an infinite branch}\\
 \Updownarrow\\
 \text{a realization with }y\ne0\text{ exists in a complete OML}\\
 \Updownarrow\\
 \text{a realization with }y\ne0\text{ exists in a countably complete OML}.
\end{array}
\]
\end{proposition}
\begin{proof}
Take one copy of the previous system for each finite sequence
\(\nu\), even outside \(T\). Identify its \(s_n\) with
\(Y_{\nu^\frown n}\). For \(\nu\notin T\) require \(Y_\nu=0\),
for example by introducing private \(a,b\) and using the two
unit partitions \((Y_\nu,a,b),(a,b)\). Mark \(y=Y_\varnothing\).
In a countably complete realization a nonzero marked value
gives an infinite branch by repeatedly taking the least child
with nonzero value.

Conversely fix a branch. At each of its nodes choose the complete
realization with exactly its desired child active. Along this chain
identify the chosen outgoing atom with the next initial atom,
identifying also their complements and the bounds. The two
interfaces of each internal copy have disjoint proper parts by
Lemma~\ref{sup-lem:one-node}. Repeated application of
Lemma~\ref{sup-lem:paste} shows each finite prefix is a complete OML
and the inclusions preserve all joins, atoms and coatoms.
The union is an OML by the finitary laws. It is complete.
In fact every proper element belongs to at most two consecutive
copies, and every comparison occurs inside a copy. A family with
a proper upper bound therefore lies in a finite prefix. Its join
there remains least in the union, since any competing upper bound
belongs to a longer finite prefix. A family with no proper upper
bound has join one (the all-zero and empty families have join zero).
Put the inactive Boolean realization at every other node, using
the common bounds of the union. All identifications agree and
the extra zero requirements hold. The branch is used only for
existence of this model. None of its bits is used to present the
input.
\end{proof}

\section{From one nonzero value to a computable input table}
We give a uniform construction for each of the two embedding modes.
No realization or branch is used in computing the source.
A computable diagram will mean a finite or countably infinite
computably listed alphabet with decidable equality and a computable
list of finite rows. Every label occurs, the entries in any one
row are distinct, and every row has at least two entries. Each row
requires an orthogonal partition of the unit. The alphabets and rows
of Proposition~\ref{sup-prop:tree} have these properties, using fresh names
for local auxiliaries. A finite list is supplied as such.
We use classes of OMLs containing the two-element algebra and closed under intervals, the products used
below and horizontal sum with a four-element Boolean algebra.
The classes of all, countably complete and complete OMLs satisfy
these requirements. With finite diagrams only, so does the class
of finite OMLs.

\subsection{Arranging proper values}
\begin{lemma}\label{sup-lem:proper}
For a diagram with a designated \(y\) one can compute a binary
and ternary diagram with a new marked \(h\) such that, within any
one of the specified classes,
\begin{enumerate}
\item a realization of the original with \(y\ne0\) gives a proper
realization of the new diagram, meaning every label is strictly
between the bounds,
\item any realization of the new diagram with \(h\ne0\) gives
a realization of the original in an interval with \(y\ne0\).
\end{enumerate}
Its co-row graph is computable, and every clique with at least
two vertices belongs to a single row.
\end{lemma}
\begin{proof}
Use a label \(X_x\) per old label \(x\) and two switches \(g_0,g_1\).
Require each \(X_x\) compatible with each switch by a four-part
partition as above. For each row \(D\) use the extended partition
\[
       ((X_x)_{x\in D}, r_{D0},r_{D1}),\qquad r_{Di}\perp g_i .
\]
Require \(h\le g_0,g_1,X_y\).
If \(h\ne0\), take \(c=g_0\wedge g_1\). All \(X_x\) commute
with \(c\) and the residual entries are below \(c'\).
Thus \(X_x\wedge c\) solves the old rows in \([0,c]\) and
\(X_y\wedge c\ge h\ne0\).

In the opposite direction use one coordinate of the product
with the given realization, both switches one, the residuals
zero and \(h=X_y\). Add Boolean coordinates on which at most
one \(X_x\) is one, at least one switch is zero and \(h=0\).
For each unfilled row assign its missing unit to a residual
at a zero switch, allowing either choice if both are zero.
Use all such assignments. One may also take just the assignments
choosing the same available zero switch for every unfilled row.
The latter already cover every required pattern and are countable.
Each \(X_x\) and switch separately takes both values, and all four
joint patterns of \(X_x,g_i\) occur. Each \(r_{Di}\) is one
somewhere and zero somewhere. The remainder for \(r_{Di}\perp g_i\)
is one at a filled row with \(g_i=0\), and zero when \(g_i=1\).
The witnesses of the three comparisons involving \(h\) are
nonzero on Boolean coordinates, and have nonzero complements
since \(h\) is nonzero in the original coordinate. The same is
true of every complement name and all four-part compatibility
witnesses by the indicated patterns. This proves properness.

Convert longer partitions to triples and binaries by a tree of
partial sums, using private complementary names. Every auxiliary
is a sum of a nonempty proper subset of a proper row or its
complement. Thus all remain proper, and the partition semantics
without properness are unchanged.

Finally replace each occurrence of each label \(v\) by a private
copy \(v_j\). Use a new complement \(\bar v\) with all binary
rows \((v,\bar v),(v_j,\bar v)\), retaining \(v\) as the reference
label. These rows force all copies to equal \(v\).
A vertex \(\bar v\) has pairwise nonadjacent neighbours, since
no row repeats \(v\). The remaining edges are disjoint row cliques.
Thus every clique of size at least two is in a single row.
Membership of an edge is decidable directly from occurrence names.
\end{proof}

\subsection{Ordinary weak embeddings}
\begin{proposition}\label{sup-prop:W}
There is a uniform procedure taking the marked input diagram
to an OMP \(P_W\) which embeds weakly in some OML of the specified
class exactly when the diagram has a realization there with \(y\ne0\).
On the systems of Proposition~\ref{sup-prop:tree} these are computable
countably infinite height-three OMPs admitting a two-valued state.
\end{proposition}
\begin{proof}
Apply the original proper-partition compiler of
\cite[Theorem~17.1]{sup-P9} to the output of Lemma~\ref{sup-lem:proper}.
This uses only the original guard, splits, kites and occurrence
rows. The marked-pair extension of \cite{sup-C2} is unnecessary.
We give the details of taking the countable limit.

There is one shared guard. Every symbol has its own finite set
of letters for two successive levels of splits, and every row
has its own finite set for its occurrence pattern. A kite has
its own twelve private letters. Use disjointly tagged identifiers
for these slots. Any possible triangle or multiply covered edge
lies in the construction on a finite collection of rows and
their labels, possibly after adding one occurrence of each
additional symbol involved. The finite proof excludes every
extra triangle and gives one triangle on each edge. Thus the
same signed construction gives an OMP of height three.

Incidence and the third vertex at an edge are computable.
An edge with a private kite letter is tested in that kite.
Outside the kites, split rows use only a symbol's own slots
and its indicated guard. An occurrence triple uses its row
identifier. A further edge for an occurrence uses that occurrence,
one of its two specified split letters and a fresh filler, or
the dummy and shared guard with a fresh filler. Every potential
edge can therefore be tested from its two names even for infinite
degrees. Enumerator indices for named letters and their complements
give a computable presentation with decidable order and computable
orthogonal joins.

Extraction of a proper realization in the guard interval is
pointwise on rows, using the same split children for all
occurrences of a label. In the other direction, separating
assignments of \cite[Theorem~17.1]{sup-P9} extend from finite
sets of rows with the given proper values. The live coordinates
use a bit per symbol and then the fixed realization on occurrences.
The Boolean idle coordinates allow independent split choices and
a one-hot choice for each occurrence triple. The kite fillings
follow the endpoints, using their Boolean parts. All choices for
new rows and labels can be supplied without changing old ones.
Thus for each pair of distinct signed letters or bounds take a
finite instance containing them, choose a separating coordinate
and extend. Their product gives a weak embedding. Countably many
coordinates suffice for the pairs, finitely many for a finite input.
An idle Boolean assignment gives a two-valued state without
assuming realizability.
\end{proof}

\subsection{Order reflection with finitely many switches}
\begin{proposition}\label{sup-prop:R}
Suppose the original diagram has a realization with \(y\ne0\)
in some abstract OML. There is a uniform procedure producing
an OMP \(P_R\) such that an order-reflecting weak embedding
into a target of the given class exists exactly when the original
diagram has a realization in that class with \(y\ne0\).
On the systems of Proposition~\ref{sup-prop:tree} this too produces
computable countably infinite OMPs.
\end{proposition}
\begin{proof}
Let \(\mathcal D\) be the transformed diagram of
Lemma~\ref{sup-lem:proper} with marked \(h\).
We adapt the construction of \cite[Sec.~7]{sup-C2}.
The essential change is a bound independent of the number of
labels.

Let \(\mathcal I\) consist of the empty set, singletons and
independent pairs in the co-row graph.
Take \(k=13\), and use the sample space of triples \((U,b,i)\)
with \(U\in\mathcal I,\ b\in\{0,1\}^k,\ b_i=0\).
Take the events
\[
   V_x=[x\in U],\quad t_j=b_j,\quad t_j V_x,\quad
   R_{Dj}=[i=j]\Bigl(1-\sum_{x\in D}V_x\Bigr)
\]
for labels \(x\) and rows \(D\) of \(\mathcal D\).
The resulting closure \(S_0\) under complements and finite
disjoint unions, including the bounds, is a computable concrete
OMP. In fact two finite expressions only use a finite set of
labels. Restricting \(U\) to those labels realizes all relevant
samples, since every such restricted independent set is also
an allowed global sample. Thus equality, inclusion and disjointness
are decidable, so enumerate legal expressions and discard duplicates.

Assume a proper realization in \(H\).
At fixed \(b,i\), every event of \(S_0\) is Boolean affine in
the membership bits of \(U\), by induction. Thus it is a sum of
the bits of a clique or the complement of such a sum. To see this
make the value at the empty set zero by complementing if needed.
Singletons determine the zero-one coefficients, and independent
pairs prohibit two ones outside a clique. Replacing the labels
of the clique by their given orthogonal values defines a weak
morphism \(F_{b,i}:S_0\to H\).
Indeed disjoint clique sums use disjoint cliques with clique union.
A clique sum disjoint from a complemented sum uses a subset of its
clique, giving the complement of the difference upon addition.
Two complemented sums overlap at the empty set.
All \(R_{Dj}\) map to zero by the partition equations, so the
maps at a fixed \(b\) do not depend on the zero position \(i\).
Each value can be tagged computationally as zero, proper or one,
without knowing \(H\). A singleton is proper, an empty sum zero,
and for a larger clique the sum is one exactly when it exhausts
its row, by the clique property and properness. A completed row
can be recognized from the occurrence data.

Write an indicator \(E\in S_0\) as an integral linear expression
in the generators and \(1\). For fixed \(i,U\) it has the form
\[
            c_i(U)+\sum_{j=1}^k a_j(U)b_j
\]
where every \(a_j\) is affine in membership and independent of
\(i\). For each \(U\) at most one \(a_j(U)\) is nonzero.
Otherwise choose \(i\) outside two offending positions and vary
those two bits. The four evaluations cannot all be zero or one.

Let \(J_E\) be the indices nonzero at the empty set or some
singleton. There are at most four. Besides the possible one at
the empty set choose a witnessing singleton for each other index.
These singletons constitute a clique. Otherwise on an independent
pair of them the two distinct corresponding coefficients would
both be nonzero by affineness and vanishing of both coefficients
at the empty set. Every clique has size at most three.
All indices are found by the finite support of the expression.

Let \(b^i\) have just bit \(i\) zero. For \(i,j\notin J_E\)
with \(i\ne j\), changing the other bit to zero in both evaluations
does not change either restricted affine function. At that common
bit string the two maps agree. Thus \(F_{b^i,i}(E)\) has one common
value for \(i\notin J_E\). This defines a map \(F\) which is weak:
for two summands and their sum choose an index outside all three
exceptional sets, using \(13>3\cdot4\). Complements use only two sets.
It takes \(V_x\) to its prescribed value, each \(t_j\) to one
and each \(R_{Dj}\) to zero.
Compute a tag \(\tau(E)\) by strict majority of the thirteen
computable tags, with an arbitrary fixed default on ties or failure
of a majority. For every proper realization the tag of \(F(E)\)
is obtained, since at least nine evaluations agree. In the
absence of such a realization the rule still halts.

Use the following induced order on pairs as in \cite[Sec.~7.2]{sup-C2}.
The second poset has bounds \(0,1\) and incomparable middle labels
\(*,z,\bar z\), with involution swapping bounds and \(z,\bar z\)
and fixing \(*\). The allowed second entries over each \(E\) are
\[
\begin{array}{c|ccc}
 \tau(E)&0&*&1\\ \hline
 \text{entries}&0,z&*&1,\bar z .
\end{array}
\]

Here we use the abstract-host hypothesis in the proposition.
There is at least one proper realization of \(\mathcal D\) by
Lemma~\ref{sup-lem:proper}. Therefore this table is always an OMP,
even when the original has no realization in the smaller target
class. Indeed, for any proper realization, adjoin a new complementary
pair \(z,\bar z\) by horizontal sum to its host \(H\).
Take the product with the powerset of the samples. Send an
ordinary entry \(j(E)=(E,\tau(E))\) to \((E,F(E))\) and leave
the entries tagged \(z,\bar z\) unchanged. This is an induced
sub-OMP. For ordinary entries the order follows from monotonicity
of \(F\), and comparisons with fresh entries use only the computed
bounds. Complements are preserved. Two orthogonal ordinary entries
use \(F\) for the sum. A fresh atom in the second coordinate is
orthogonal only to zero and its mate. Adding an ordinary zero there
keeps the fresh tag. Adding the two mates gives an ordinary entry
with value one, since the underlying ordinary values are zero and
one. This proves closure under all inherited orthogonal sums.
The induced order and componentwise involution are computable.
For orthogonal entries take the union of first coordinates and
the just-described entry type above that union. Thus the orthogonal
sum is computable as well. The infinitely many different \(V_x\)
ensure infinitude for the indicated systems.

We have a weak morphism \(j\) and, writing \(Z=(\varnothing,z)\),
\[
                Z\le j(t_i)\quad(1\le i\le13),\qquad
                Z\not\le j(V_h)' ,
\]
since \(F(V_h)\) is proper. These are facts of the source.
In any order-reflecting weak embedding put \(c=\bigwedge_i j(t_i)\),
suppressing the embedding. Each \(j(V_x)\) commutes with \(c\)
by the old splittings along every switch. Each residual \(j(R_{Di})\)
lies below \(c'\), so the \(j(V_x)\wedge c\) realize \(\mathcal D\)
in the interval. The value of \(h\) is nonzero there, since otherwise
\(c\le j(V_h)'\) would violate the reflected comparison.
Apply Lemma~\ref{sup-lem:proper} to recover the original diagram.
Conversely, for an original realization in the specified class with
\(y\ne0\) the product construction above stays in that class and
is an order-reflecting weak embedding.
\end{proof}

\begin{lemma}\label{sup-lem:compact}
The tree diagrams of Proposition~\ref{sup-prop:tree} all admit an
abstract OML realization with \(y\ne0\).
\end{lemma}
\begin{proof}
A finite part mentions only finitely many nonroot nodes and
output positions at the root. Choose a root output outside them,
also avoiding every first edge of a nonroot node mentioned.
Use the full active root construction with that output.
All other mentioned nodes can use the inactive Boolean assignment.
The chosen child is unconstrained in this finite part. All
equalities on mentioned labels therefore agree. Apply first-order
compactness to the OML axioms with one constant per label, the
partition equations and the sentence \(y\ne0\).
\end{proof}

\begin{theorem}\label{sup-thm:analytic}
For each \(m\in\{W,R\}\) and \(X\in\{S,C\}\), existence of an
\(m\)-embedding in an \(X\)-host on computable countably infinite
OMP presentations is lightface \(\Sigma^1_1\)-hard under computable
many-one reductions, even on the promise of an abstract
\(m\)-embedding. For \(W\) the sources may also be required to
have height three and a two-valued state.
\end{theorem}
\begin{proof}
We recall why the tree problem used here is hard. Write an
arbitrary lightface analytic predicate of \(e\) as
\(\exists f\ Q(e,f)\) with \(Q\) arithmetic. Put its number
quantifiers in prenex form. Skolem functions for the existential
number quantifiers take the earlier universal variables as inputs.
Such witnesses exist when the formula holds by taking the least
successful value at each existential stage on reachable histories.
Encode the functions together with \(f\) into one
\(g\in\mathbb N^\mathbb N\), encoding any set arguments by bits.
Code the universal tuples by \(n\). This yields
\[
                 \exists g\ \forall n\ B(e,g,n)
\]
for a total recursive oracle test \(B\).
Take the tree \(T_e\) of finite strings \(w\) for which no
calculation with \(n<|w|\) rejects within \(|w|\) steps while
querying only positions below \(|w|\) of \(w\).
Rejection persists under extension. The empty string is present,
and every actual rejection on an infinite oracle is seen on a
finite initial segment. Thus \(T_e\) is uniformly recursive and
has an infinite branch exactly in the positive case.

Apply Proposition~\ref{sup-prop:tree}, Lemma~\ref{sup-lem:compact}
and the appropriate one of Propositions~\ref{sup-prop:W}
and~\ref{sup-prop:R}. Both constructions produce indices in the
promised domain regardless of the truth of the input.
\end{proof}
In particular no lightface coanalytic predicate, hence no arithmetic
predicate, agrees on the promise. For the diagonal argument use
a universal analytic predicate \(U(i,e)\), for example the
bounded-rejection tree construction above with the test program
as index \(i\). Even a partial program always gives an analytic
tree ill-foundedness predicate under this convention. If
\(U(e,e)\) were coanalytic then \(\neg U(e,e)\) would be a section
of \(U\), contradicting the diagonal evaluation.
This direct argument supplies no analytic upper bound. The finite
lower bound needs a separate construction.

\section{Forcing the meet of arbitrary old elements}
The same finite pattern gives an extension theorem.
We work in any one of the classes of abstract, finite,
countably complete or complete OMLs. No modular or Hilbert
conclusion is asserted.

\begin{lemma}\label{sup-lem:one-paste}
Let \(A,B\) be OMLs with a common induced sub-OMP \(K\) which is
a subortholattice of \(B\). Suppose every element of \(K\) is of
at least one of the following two kinds:
\begin{enumerate}
\item its lower intervals in both \(A,B\) lie in \(K\),
\item its upper intervals in both \(A,B\) lie in \(K\).
\end{enumerate}
Assume each point of \(B\) has a least common upper approximation,
that is, a least element of \(K\) above it.
Assume the copies are disjoint off \(K\). Order the union by
adding no comparisons. It is an OML containing \(A\) as a
subortholattice and \(B\) as an induced sub-OMP. If both
summands are countably complete or both are complete, so is
the union. In each case joins of the corresponding arities
in \(A\) are preserved.
\end{lemma}
\begin{proof}
A chain through a common point cannot start and end in opposite
nonshared parts by the interval condition. This proves transitivity.
The order and involution restrict to the given ones.
Write \(b^+\) for the least element of \(K\) above \(b\in B\).
Such approximations imply closure under every existing meet of
elements of \(K\) in \(B\), by approximating that meet.
By complementation \(K\) is also closed under all existing
joins in \(B\).

Work with the arities in question, always including the finite ones.
For a family in \(A\), an upper bound exclusive to \(B\) is possible
only for a family in \(K\). Then its \(B\)-join lies in \(K\),
hence dominates its \(A\)-join. Thus every such \(A\)-join is
preserved. A family in \(B\) meeting \(B\setminus K\) has no upper
bound exclusive to \(A\), so its \(B\)-join is preserved.
For a finite orthogonal pair entirely in \(K\) the joins coincide
because \(K\) is a common sub-OMP.

For a family meeting both nonshared parts, all upper bounds belong
to \(K\). Replace every \(b\in B\setminus K\) in the family by
\(b^+\), preserving precisely those upper bounds. Every such
\(b^+\) is of the second kind, as \(b\) itself excludes the first.
Hence the \(A\)-join of this replaced family is common and solves
the original join problem. Duality supplies meets. All comparable
pairs belong to summands and the expression
\((t\oplus u')'\) for the difference of \(t\le u\)
uses only preserved operations. This proves orthomodularity.
\end{proof}

The familiar special case with a four-element Boolean factor \(M\)
is a section pasting as used in \cite[Lemma~27]{sup-HardingConcrete},
where it is attributed to Greechie. We make no novelty claim
for this operation. The asymmetric hypothesis on \(K\) in
Lemma~\ref{sup-lem:one-paste} will matter at the final attachment.

A useful instance is to enlarge an interval at \(d\) in a lattice
\(L\) by new alternatives. Put \(I=[0,d']\) and attach
\(I\times M\), for a nontrivial OML \(M\), along
\[
       [0,d']\ \cup\ [d,1]\ \simeq\ I\times\{0,1\},
\]
where \(x\) and \(x\oplus d\) correspond to the two layers.
Here \(0<d\), and we use relative complements in all intervals.
The layers are lower and upper closed respectively and form
a subortholattice, by the compatible decomposition along \(d\).
In the product, the least common upper approximation just rounds
any nonzero second coordinate up to one. Lemma~\ref{sup-lem:one-paste}
applies, taking \(A=L\), \(B=I\times M\). In fact both summands
are subortholattices, since joins of shared pairs agree.
The enlarged interval at \(d\) contains \(M\) as a horizontal
alternative to the original interval.

\begin{theorem}\label{sup-thm:no-angle}
There is a fixed finite system of unit partitions on parameters
\(F,Q\) and auxiliary labels with these properties.
\begin{enumerate}
\item Every realization in an OML forces \(F\wedge Q=0\).
\item Given any \(F,Q\) in an OML \(L\) with \(F\wedge Q=0\),
there is an extension of \(L\) as a subortholattice realizing
the system on those parameters. The extension preserves
finiteness, countable completeness or completeness when present.
In the last two cases the inclusion preserves the corresponding
joins.
\end{enumerate}
\end{theorem}
\begin{proof}
Use the two wings of Lemma~\ref{sup-lem:two-wings} with
\(f=F\), and require \(p\perp Q\).
For every \(u\le F,Q\) one has \(u\perp p\) and
\(u\perp r_i,s_i\). The two inequalities of the proof there
apply to \(u\) in place of \(f\), so \(u=0\).

First suppose \(F\le Q'\). Use \(p=F\), and paste the indicated
Boolean assignment with \(f=p=0\) on \(F'\) and one with
\(f=p=1\) on \(F\). For the latter take exactly \(f,p,c_i,d_i\)
to be one for both indices. Thus the wing triples use
only \(0,1,F,F'\). The row for \(p\perp Q\) uses the additional
remainder \((F\vee Q)'\). This covers all degenerate cases.
In the remaining case \(F,Q\) are proper, and \(Q'\not\le F\).
Indeed \(Q'\le F\) implies \(F=Q'\) by orthomodularity and
\(F\wedge Q=0\).

Apply the preceding interval construction to \(L\) at \(Q'\)
with a four-element Boolean algebra. Let \(A\) be the result,
and \(p\) a new atom under \(Q'\). For each \(x\in L\),
\(p\le x\) holds precisely when \(Q'\le x\).
In particular neither \(p\le F\) nor \(p\le F'\) holds,
the latter since \(F\not\le Q\). All points below \(F\)
are old: a new point below it would have a common upper
approximation below \(F\) containing \(Q'\).
Also \(F\wedge p'=0\), since an old \(x\le p'\) must lie
below \(Q\).

Consider the induced set in \(A\)
\[
              K=[0,F]\ \cup\ [F',1]\ \cup\ \{p,p'\}.
\]
Its order is that of the horizontal sum of \([0,F]\times 2\)
and a four-element Boolean algebra. To see this, a nonzero
\(t\le F\) cannot lie below \(p'\) by the zero meet or below
\(p\) by atomicity and \(p\not\le F\).
Conversely \(p,p'\) cannot lie below \(t\), since \(p\not\le F\)
and \(p'\le F\) would give \(0<F'\le p\), impossible by
atomicity and \(p\not\le F'\). Use duality on the other layer.
Thus \(K\) is an induced sub-OMP in \(A\), since orthogonal
pairs with two nontrivial entries are internal to one summand.

Build \(B\) from the finite signed OML \(G\) of
Lemma~\ref{sup-lem:two-wings} by the interval construction at its
atom \(f\), with \(M=[0,F]\). Now the interval below \(f\)
is exactly \(M\), and its complementary layer is exactly
\([f',1]\). Identify these with the two layers of \(K\) in
the given way, and identify \(p,p'\) from \(G\) with their
namesakes. These two points lie off the product in \(B\), so
have no comparison with the new nonshared points of the product.
The identified copy of \(K\) has the same induced order and
complement. It has a least common upper approximation for
every point of \(B\). For a point \((v,t)\) of the
product, \(v\in[0,f']\), identify \(K\)'s two layers there
with \(\{0,f'\}\times M\). Round \(v\ne0\) up to \(f'\).
Indeed no nonzero product point lies below \(p,p'\).
Only a point shared with \(G\) could do so, and such a point
is below \(f'\) or above \(f\), both excluded on nonzero
points by the position of \(f,p\) in \(G\).
For a point exclusive to \(G\) the only candidates above it lie among
\(0,1,f,f',p,p'\), since the extra parts of \(K\) are
exclusive to the product and no exclusive points are comparable
across the paste. These six points form a subortholattice of
\(G\), yielding a least candidate.
By the approximation argument and duality \(K\) is therefore a
subortholattice of \(B\).

The lower layer and \(p\) have all their lower intervals in
\(K\) on both sides. The upper layer and \(p'\) satisfy
the dual condition. Apply Lemma~\ref{sup-lem:one-paste}.
The inclusion of \(A\) preserves the required joins, while
the inclusion of \(B\) preserves the wing triples.
This gives the asserted extension. The use of a sub-OMP on
the \(A\)-side is significant: an old join of a proper fragment
of \(F\) with \(p\) need not be one.
\end{proof}

\begin{corollary}\label{sup-cor:terms}
For each of the four indicated classes, finite diagrams of
ordinary OML term equalities with a designated nonzero term
can be converted effectively to finite unit partitions with one
marked nonzero label, preserving existence of realizations.
\end{corollary}
\begin{proof}
Name subterms, using complementary pairs and equality via
a common complement. A unit is imposed by requiring the sum
of a private binary row to lie below it. Use De Morgan duality
for joins. To impose \(z=x\wedge y\), require \(z\le x,y\),
write \(x=z\oplus u\), and impose the system of
Theorem~\ref{sup-thm:no-angle} on \(u,y\). Indeed \(x\wedge y\)
contains \(z\) and its relative remainder over \(z\) is
\(u\wedge y=0\). Conversely if the meet is correct the
required zero meet holds. Iterate the extension finitely many
times, preserving earlier equalities. Use private occurrences
equated by binary rows to avoid syntactic repetitions. Attach
a complementary pair even to an otherwise isolated mark.
\end{proof}

\section{Coding infinitely many choices in a finite diagram}
\label{sup-sec:analytic-finite}
We now prove the corresponding lower bound for finite inputs.
The intermediate finite diagram uses arbitrary OML terms.
The zero-meet construction of Theorem~\ref{sup-thm:no-angle} will
be essential for returning to unit partitions. In particular,
its positive models after conversion need not be Hilbert lattices.

\begin{theorem}\label{sup-thm:finite-analytic}
For each \(m\in\{W,R\}\) and \(X\in\{S,C\}\), the finite-table
problem \(E_m^X\) is lightface \(\Sigma^1_1\)-hard under computable
many-one reductions, even with the promise \(E_m^A\).
For \(W\) the tables may have height three and a two-valued state.
For \(R\) the reduction instead guarantees a weak embedding
into a finite Boolean algebra, without the height requirement.
\end{theorem}

\subsection{A regular language detecting forbidden vertices}
Fix a uniformly recursive family \(T_e\) of rooted trees on
\(\mathbb N\) whose infinite-branch predicate is lightface
\(\Sigma^1_1\)-hard, as in Theorem~\ref{sup-thm:analytic}. This may
use the bounded-rejection test on the diagonal with all program
indices, making no totality assumption on individual programs.
For many-one universality, hard-code the desired external input
in a program ignoring its own external argument.
Write \(H\) for the free group on \(t,u\), and code strings by
\[
        w_{\varnothing}=1,\qquad
        w_{\nu^\frown n}=t^n u w_\nu,\quad n\in\mathbb N.
\]
These positive words have unique parsing, including the case of
successive zero entries. A group element \(g\in H\) is allowed at
\(e\) exactly if \(g=w_\nu\) for \(\nu\in T_e\).

\begin{lemma}\label{sup-lem:regular}
There is a fixed finitely presented group \(G\) containing \(H\)
and fixed words \(a,b,s\) in it such that with
\(a_e=s^eas^{-e}\) the set
\[
          D_e=a_e H b H a_e^{-1} H b^{-1}
\]
intersects \(H\) exactly in the forbidden elements at \(e\).
\end{lemma}
\begin{proof}
We adapt the shift construction of \cite[Sec.~19.1]{sup-P9} and
\cite[Sec.~8.1]{sup-C2}. The displayed set is the image of a regular
word language using all words on the signed \(H\)-generators for
each \(H\) slot.
Let \(J=\mathbb Z\times H\). Use a group on generators
\(a_x,b_x\) for \(x\in J\) with precisely the defining relations
\[
       [a_x,b_y]=1\quad\text{if }x^{-1}y=(-e,g),
           \quad e\ge0,\quad g\text{ forbidden at }e.
\]
Use left translation of the subscripts to form the semidirect
product with \(J\). Take \(s=(1,1)\) in \(J\), \(a,b\) the base
generators at the identity, and view \(H\) in the second factor.
Thus \(a_e\) in the displayed formula has index \((e,1)\).
The resulting group has a recursive presentation on \(a,b,s,t,u\):
impose the two commutations of \(s\) with \(t,u\) and express
subscripted generators by conjugation in each of the listed
relations. Recovering the semidirect product presentation by
introducing those names verifies the assertion. Embed this one
fixed group by Higman's theorem \cite{sup-Higman} in a finitely
presented group \(G\), and fix the representing words.
Only \(e\) varies in the reduction.

For \(g,h,k\in H\) the word
\(a_e g b h^{-1}a_e^{-1}k b^{-1}\) is the product
of the base element
\[
       a_{(e,1)} b_{(0,g)}
       a_{(e,gh^{-1})}^{-1} b_{(0,gh^{-1}k)}^{-1}
\]
and the shift \(gh^{-1}k\). Membership in \(H\) forces the base
part to vanish. Abelianization retaining all indices requires
\(g=h=k\). The remaining commutator then vanishes exactly when
\(g\) is forbidden: if the defining edge is absent, mapping the
two indicated generators to free generators and all other base
generators to one witnesses nontriviality. In the vanishing case
the result is \(g\) itself. Embedding in \(G\) preserves this
calculation.
\end{proof}

\subsection{Two group actions and a spreading map}
We recall the projection calculation with all conventions.
In any OML let \(\pi_p x=p\wedge(p'\vee x)\).
This order-preserving map preserves every existing join and
\[
    \pi_p x\perp z\quad\Longleftrightarrow\quad x\perp\pi_p z.
\]
Indeed \(\pi_p x\le y\) is equivalent to
\(x\le p'\vee(p\wedge y)\) by the interval isomorphism
between \([0,p]\) and \([p',1]\). The orthogonality rule follows
by taking \(y=z'\). For a composition \(F\) of such maps write
\(F^\dagger\) for the reversed composition. In particular
\(F(x)\perp z\) if and only if \(x\perp F^\dagger(z)\).
Compatibility with \(p\) is equivalent to \(\pi_p x\le x\),
and projections for compatible axes commute on the whole
lattice \cite[Sec.~2]{sup-C2}. For example if \(q\) commutes
with \(p\), then \(\pi_p\) preserves \([0,q]\), and
\(\pi_p\pi_q x\le p\wedge q\). For \(z\le p\wedge q\),
orthogonality to this image means orthogonality to \(x\).
By relative complementation this identifies the image with
\(\pi_{p\wedge q}x\).

Use a finite presentation of \(G\) with inverse letters and
both cancellation equations. Following the two commuting actions of \cite{sup-Word,sup-P9} and
\cite[Sec.~8]{sup-C2}, introduce
two collections of axes and the maps
\[
    L_j=\pi_{p_L}\pi_{d_L}\pi_{q_L}\pi_{V_{L,j}},
       \qquad
    R_j=\pi_{p_R}\pi_{d_R}\pi_{q_R}\pi_{V_{R,j}}
\]
for each letter \(j\), using \(L_{vw}=L_v L_w\),
\(R_{vw}=R_w R_v\) on words. The empty word acts identically.
For \(i=L,R\) define the full collections
\[
     \mathcal A_i=\{p_i,d_i,q_i\}\cup
                \{V_{i,j}:j\text{ any letter, including inverse letters}\}.
\]
Use one more left axis \(V_*\) defining
\[
             F=\pi_{p_L}\pi_{d_L}\pi_{q_L}\pi_{V_*}.
\]
There is no new group letter associated to \(V_*\).
Require each axis of \(\mathcal A_L\cup\{V_*\}\) compatible
with each axis of \(\mathcal A_R\).
All these are finite terms, and compatibility is one equation.

For each of two starts \(y_0,y_1\) impose
\[
 L_j y_\epsilon=R_j y_\epsilon\quad(j\text{ a letter}),\qquad
 L_v y_\epsilon=L_w y_\epsilon\quad(v=w\text{ a relator}).
\]
Then \(L_v y_\epsilon=R_v y_\epsilon\) for all words by moving
right maps past left maps. Hence each relator applies on the
entire orbit, by applying a right word to the imposed equality.
With cancellations this means
\(\ell_g^\epsilon=L_g y_\epsilon\) is well defined on \(G\),
and the actions of \(L_v,R_w\) on those values are respectively
left and right multiplication. Off the orbits always use the
fixed words, without claiming independence of representatives.

Introduce \(P,G_L,G_R\) subject to the following finite constraints.
Require \(P\) compatible with \emph{every} member of
\(\mathcal A_L\cup\mathcal A_R\), \(G_L\) with every member of
\(\mathcal A_R\), and \(G_R\) with every member of
\(\mathcal A_L\). Also require
\[
\begin{gathered}
 y_0\le P,\qquad y_1\le P',\qquad G_L\wedge G_R=0,\\
 G_L\mathrel{\mathrm C}(y_0\vee\ell_t^1),\qquad
 G_R\mathrel{\mathrm C}(y_1\vee y_0).
\end{gathered}
\]
With \(S=\ell_u^0\) impose
\[
    F y_0 \ \le\ S\vee
            \pi_P\bigl(G_L\wedge(G_R\vee S)\bigr).
\]

\begin{lemma}\label{sup-lem:support}
In every countably complete OML satisfying the finite constraints
so far,
\[
             F\ell_g^0\ \le\ \bigvee_{n\in\mathbb Z}
                         \ell_{t^n u g}^0
                      \qquad(g\in G).
\]
\end{lemma}
\begin{proof}
Put
\(c=\bigvee_{n\in\mathbb Z}
(\ell_{t^n u}^0\vee\ell_{t^{n+1}u}^1)\).
Apply \(R_{t^n u}\) to the stability of
\(y_0\vee\ell_t^1\) under \(\pi_{G_L}\).
It commutes with this projection and preserves joins, so each
pair in the formula for \(c\) is stable. Similarly apply
\(L_{t^n u}\) to the stability of \(y_1\vee y_0\) under
\(\pi_{G_R}\). The resulting pairs have the same join \(c\)
by bilateral indexing. Hence \(c\) commutes with both axes.
As \(S\le c\), it commutes also with \(G_R\vee S\).
Then \(G_L\wedge(G_R\vee S)\) commutes with \(c\) and its
part under \(c'\) is zero, by \(G_L\wedge G_R=0\).
Thus it is below \(c\). Applying \(\pi_P\) fixes the flag-zero
terms of \(c\) and kills the flag-one terms, by compatibility
with the letter axes and the two start conditions.
This gives the claim at \(g=1\). Apply \(R_g\), commuting
with \(F\), to get all the assertions.
\end{proof}

\subsection{Requiring a successor}
Write \(M\) for the positive monoid on \(t,u\) including the identity.
Take a variable \(D\) with
\[
           y_0\le D,\qquad L_tD,L_uD\le D.
\]
Thus \(\ell_g^0\le D\) for \(g\in M\).
Introduce a variable \(N\) and require it to dominate all
\(\ell_g^0\) with \(g\in D_e\) by the following finite prescription.
Use three variables \(B_1,B_2,B_3\), each subject to
\(L_v B_i\le B_i\) for \(v=t,t^{-1},u,u^{-1}\).
Require
\[
  L_{b^{-1}}y_0\le B_1,\qquad
  L_{a_e^{-1}}B_1\le B_2,\qquad
  L_b B_2\le B_3,\qquad
  L_{a_e} B_3\le N .
\]
Monotonicity and the orbit identities imply the desired bounds,
reading the factors of \(D_e\) from the right.

Finally impose on \(A\)
\[
          y_0\le A,\qquad A\perp N,\qquad
          A\le\pi_D F^\dagger A .
\]
Mark \(y_0\) as nonzero. This ends the list of constraints.

Call \(g\in H\) active when \(\ell_g^0\not\perp A\).
In a countably complete realization with \(y_0\ne0\) the identity
is active and every active \(g\in H\) is allowed by
Lemma~\ref{sup-lem:regular}. In particular \(g\in M\).
If every \(t^n u g\), \(n\in\mathbb Z\), were inactive,
Lemma~\ref{sup-lem:support} would give \(F\ell_g^0\perp A\).
Reversing the projections and using \(\pi_D\ell_g^0=\ell_g^0\)
gives \(\ell_g^0\perp\pi_D F^\dagger A\), a contradiction.
So some \(t^n u g\) is active. It must have \(n\ge0\), since
a negative initial power of \(t\) cannot cancel the following
\(u\) in this word. Thus each active vertex has an active child.
Taking least such children gives an infinite branch of \(T_e\).

\subsection{A complete model from a branch}
We verify all constraints in a Hilbert lattice at the term level.
Take
\[
  \ell^2(G;\mathbb R)\otimes\mathbb R^2_L
                \otimes\mathbb R^2_R\otimes\mathbb R^2_{\rm flag}.
\]
Call the first two auxiliary factors ports and denote by
\(\mathbf e_g^\epsilon\) the group basis vector at \(g\), with
both ports zero and final flag \(\epsilon\).
Let \(\lambda_v e_g=e_{vg}\), \(\rho_v e_g=e_{gv}\).
Use the lines of \(\mathbf e_1^\epsilon\) as starts.

On port \(L\) take axes \(p_L,q_L,d_L\) to be the projections onto
the two coordinate directions indexed by \(0,1\) and the diagonal
direction \((1,1)\), respectively, and \(V_{L,j}\) the graph
of \(\lambda_j\). On port \(R\) use \(\rho_j\) in the same way.
Unmentioned factors carry identities. The graph of a unitary \(U\)
has orthogonal projector
\(\frac12\left(\begin{smallmatrix}I&U^*\\ U&I\end{smallmatrix}\right)\).
Thus all required cross compatibilities hold. On a vector in
port zero, the four successive projections through graph, port
one, diagonal and port zero return \(U/4\) times the vector
in port zero, meaning the action of \(U\) there scaled by \(1/4\).
The entire forward product has range in port zero, and its
adjoint followed by projection back onto port zero acts by
\(U^*/4\) there. Sasaki projection in the subspace lattice takes
the closed image. For a finite composition this equals taking
the closure after the operator product, by continuity.
This proves the orbit identities on the indicated lines.

Choose \(\delta=1/2\), \(r=\delta^2\), and on the flag coordinates
use \(P\) projecting to flag zero and
\[
       G_L=\{(v,\delta\lambda_t v)\},\qquad
       G_R=\{(\delta v,v)\}.
\]
Here \(v\) ranges over the tensor product of the group and
the two port factors. The spaces have zero intersection since \(r\lambda_t\) is a strict
contraction. The opposite letter compatibilities follow from
the block matrices of their projections, and the two start planes
reduce the respective graph projections.
The vector
\[
       \zeta=\sum_{n\ge0} r^n
           \bigl(\mathbf e_{t^n u}^0+\delta\mathbf e_{t^{n+1}u}^1\bigr)
\]
lies in \(G_L\) and differs from \(\mathbf e_u^0\) by a vector
of \(G_R\). Thus \(\pi_P(G_L\wedge(G_R\vee S))\) contains
the line of \(\sum_{n\ge0}r^n\mathbf e_{t^n u}^0\).

Use for \(V_*\) the left-port graph of the orthogonal operator
\[
  U=(\lambda_t-rI)(I-r\lambda_t)^{-1}\lambda_u
    =\sum_{n\ge0}\alpha_n\lambda_{t^n u},
   \qquad \alpha_0=-r,\qquad
   \alpha_n=(1-r^2)r^{n-1}\quad(n\ge1).
\]
Both factors before \(\lambda_u\) are invertible and the
numerator and denominator have equal Gram operators.
The series converges in norm and commutes with all right
translations. This proves the additional compatibility conditions.
The image of \(e_1\) under \(U\) is a linear combination of
\(e_u\) and \(\sum_{n\ge0}r^n e_{t^n u}\).
This gives the required upper bound on \(F y_0\).

For a subset \(X\) of \(G\), let \([X]\) denote the closed
span of \(\mathbf e_g^0\), \(g\in X\), in both zero ports.
Use \(D=[M]\), \(N=[D_e]\), with \(B_i\) the spaces for the three
successive suffixes starting in an \(H\) factor, from right to left.
Thus \(B_1=[H b^{-1}]\), for example. The group action on these
coordinate subspaces gives all their required inclusions.
Let \(A\) be the coordinate subspace of all coded vertices
along a fixed infinite branch, including the root.
It is orthogonal to \(N\) by Lemma~\ref{sup-lem:regular}.

For a branch edge with parent \(g\) and child \(t^n u g\),
the compression to \(D\) of the reverse product evaluated on
\(\mathbf e_{t^n u g}^0\) is
\[
      \frac14\Pi_D\sum_{j\ge0}\alpha_j
                      \mathbf e_{u^{-1}t^{n-j}u g}^0
                       =\frac{\alpha_n}{4}\mathbf e_g^0 ,
\]
where \(\Pi_D\) is ordinary orthogonal projection.
For \(j\ne n\) the initial inverse letter survives free reduction
and the term is outside \(M\). Every coefficient \(\alpha_n\)
is nonzero. Hence every individual parent line is present,
and closed span proves \(A\le\pi_D F^\dagger A\).
No lower bound on the magnitudes along the branch is needed.
This proves equivalence of branch existence with a nonzero
realization in each of the two target classes, for these finite
term systems.

\subsection{A fixed abstract realization excluded by countable joins}
For clarity we give a short term version of the finite obstruction
of \cite[Sec.~2]{sup-C2}. Its use here is to make the promise
unconditional.

\begin{lemma}\label{sup-lem:fixed}
There is a fixed finite system of OML term equations with a mark
\(m_0\) nonzero in a modular ortholattice realization and zero
in every countably complete realization.
\end{lemma}
\begin{proof}
Use \(a,b,t,g_0,g_1,r_0,r_1\) and set
\[
  T_i=\pi_{r_i}t\vee\pi_{r_i'}t,\qquad
  Y=g_0\wedge g_1,\qquad m_0=\pi_Y t .
\]
Require for both indices
\[
 \begin{gathered}
    g_1=a\oplus b,\qquad g_0\wedge b=0,\qquad t\perp a,\\
    a\mathrel{\mathrm C}r_i,\quad
    g_j\mathrel{\mathrm C}r_i,\quad
    g_i\mathrel{\mathrm C}T_i\quad(i,j=0,1).
 \end{gathered}
\]
In a countably complete OML take \(c\) the join of all finite
words in \(\pi_{r_i},\pi_{r_i'}\) applied to \(t\), including
the empty word. All letters preserve \([0,a']\) by compatibility,
so \(c\le a'\), and all send \(c\) below itself by preservation of
the join. Also \(t\le T_i\): \(T_i'\) splits along \(r_i\), and
each part is orthogonal to \(t\) by projection reciprocity.
Hence \(\pi_{g_i}t\le T_i\le c\).
Moving \(\pi_{g_i}\) through every word now gives
\(\pi_{g_i}c\le c\). Thus \(c\) commutes with \(Y\) and
\(Y\wedge c\le g_0\wedge(g_1\wedge a')=0\).
It follows that \(t\perp Y\).

For even \(m\ge4\) take \(K=\mathbb R^m\) and its square
tensor product, with coordinates \(0,\ldots,m-1\).
Let \(H_i\) be the span of \(e_j+e_{j+1}\) over all adjacent
pairs starting at parity \(i\). Use
\[
\begin{aligned}
 t&=\operatorname{span}\{e_j\otimes e_j:0\le j<m\},&
 r_i&=K\otimes H_i,\\
 a&=[e_0]\otimes K,& g_0&=H_0\otimes K,\\
 b&=(H_1\oplus[e_{m-1}])\otimes K,& g_1&=a\oplus b.
\end{aligned}
\]
Here \([e_j]\) denotes a line. Projection of diagonal vectors
to the two right parts produces every full two-by-two pair
block in \(T_i\), with the two individual diagonal endpoint lines
also present when \(i=1\). Thus \(g_i\) is compatible with \(T_i\):
the left projection preserves the row pairs and fixes both
unmatched endpoint directions for \(i=1\).
The other compatibilities hold by separate tensor factors.
The intersection \(Y\) consists of vectors with identical rows,
so \(g_0\wedge b=0\), since membership in \(b\) also forces
row zero to vanish. Projecting the diagonal onto \(Y\)
gives all of \(Y\), of dimension \(m\).

In the direct product of these subspace lattices identify sequences
at uniformly bounded distance, using
\(\dim(V+W)-\dim(V\cap W)\). This is a congruence.
Indeed the directed loss \(\dim V-\dim(V\cap W)\) satisfies
the triangle inequality by successive intersection through the
intermediate space. Intersecting both arguments with a subspace
or passing to the quotient by it cannot increase the loss,
covering meet and join. Complementation interchanges the two
directed losses whose sum is the distance. The quotient is a
modular ortholattice by the equational laws. The only requirement
not met exactly at each coordinate was \(t\perp a\).
Its loss is one, from \(e_0\otimes e_0\). Therefore all equations
hold in the quotient, and the mark is nonzero by its unbounded rank.
\end{proof}

\subsection{Transferring to promised finite inputs}
\begin{proof}[Proof of Theorem~\ref{sup-thm:finite-analytic}]
Use a disjunction at the level of terms.
Take Lemma~\ref{sup-lem:fixed} for the first system with mark \(m_0\).
Use as second system the finite system just constructed,
with mark \(m_1=y_0\).

Require the two systems separately in \([0,c]\) and \([0,c']\)
with disjoint variables, by restricting each variable to its
interval and using the relative bounds and complement. Mark
\(m_0\vee m_1\) as nonzero. Either system can be made trivial
by taking its upper bound zero. Thus a marked abstract realization
always exists, and for a countably complete realization only the
second mark can be nonzero. Conversely a branch gives a complete
realization by taking \(c=0\). This proves the promised equivalences
at the term level.

Apply Corollary~\ref{sup-cor:terms}, then Proposition~\ref{sup-prop:W}
or~\ref{sup-prop:R}. The preceding abstract realization discharges
the hypothesis of the latter on every input. The procedures on
finite lists produce finite OMPs. In the reflecting procedure the
concrete closure is computed by saturation in a finite powerset.

For the additional Boolean promise in mode \(R\), take just one
of the Boolean assignments from Lemma~\ref{sup-lem:proper} with
\(h=0\), using the extended rows, splits and occurrence copies.
Such an assignment exists independently of the original diagram.
The maps on clique sums in Proposition~\ref{sup-prop:R} still give
a weak morphism \(F_0:S_0\to 2\) when some labels take \(0,1\):
the exceptional-set argument uses only the row equations.
An event tagged zero or one retains that same value under \(F_0\).
Indeed at a nonexceptional index the tag is then witnessed by
an empty sum, a full row, or one of their complements.
Keep each first coordinate and send ordinary second coordinates
to \(F_0(E)\), the two fresh tags \(z,\bar z\) to \(1,0\).
This is injective, since only ordinary zero and one gain a
second entry and its image is the opposite bit.
The orthogonal-sum check of Proposition~\ref{sup-prop:R} still
applies: a fresh entry can add only an ordinary entry tagged
zero or the fresh mate in the second coordinate. Complements
are preserved. The resulting weak embedding is Boolean.
\end{proof}

The reduction uses one fixed choice of finite presentation and
words from Higman's theorem. This suffices for computable
many-one hardness. It does not provide numerical presentation
constants for a program to print those particular finite OMPs.
As in Theorem~\ref{sup-thm:analytic}, no lightface coanalytic
predicate can agree with these decisions on the indicated promises.

\section{Scope, witnesses and verification}
\subsection{The intermediate problem in a Hilbert lattice}
\begin{corollary}\label{sup-cor:hilbert-terms}
Consider a finite conjunction of equations of ortholattice
terms and the requirement that one term be nonzero.
Existence of an assignment of closed subspaces in some real
Hilbert space is lightface \(\Sigma^1_1\)-complete. The same
holds over \(\mathbb C\) and also if the space is fixed to
\(\ell^2(\mathbb N)\) over the specified field.
\end{corollary}
\begin{proof}
Use the system of Section~\ref{sup-sec:analytic-finite} up to the
branch realization, before adjoining any disjunction or forcing
meets by partitions. The construction there works over either
field and uses a separable infinite-dimensional space. The
converse holds in every countably complete OML.

For the upper bound start at a nonzero vector of the marked
subspace in any realization, and take the closed span of its
images under all finite words in the variable projections.
This nonzero separable subspace reduces every variable projection,
by invariance and self-adjointness. Term evaluation splits over
it and its orthogonal complement by induction, since intersections
and orthocomplements respect this decomposition. Countable
orthogonal sums of copies preserve all equations by the same
coordinatewise calculation, giving a model on the fixed space.

Code a projection for each subterm by a matrix of real or
complex numbers, using fast rational Cauchy names.
These tests are arithmetic: on rational finite vectors require
norm at most the input norm by all finite partial sums of
squared coordinates, then impose self-adjointness and
idempotence entrywise by limits. The norm test extends the
matrix to a bounded operator. Test complementation directly
and eliminate meets by duality. For a proposed join \(Z\)
of \(X,Y\), require the two inclusions and require each column
of \(Z\) approximable to every positive rational accuracy by
finite rational linear combinations of columns of \(X,Y\),
using complex rationals when needed. This tests equality of
the closed spans, because the columns span densely in the
ranges. Equations and nonvanishing are entrywise tests.
All codes fit in a single real.
\end{proof}

The complementary decision is validity of the implication
from the equations to vanishing of the mark. It is
\(\Pi^1_1\)-complete. Fritz \cite[Theorem~14 and Remark~16]{sup-Fritz}
proved undecidability for implications with orthogonal partition
premises in complex Hilbert lattices, including the fixed separable
infinite-dimensional case. Sun \cite[Corollary~9.5]{sup-Sun} gives
\(\Sigma^0_1\)-complete validity on the particular class
\(\mathcal S_3\) of finite full-table antecedents with conclusion
\(0=1\). Our result allows arbitrary finite equational premises
and a vanishing conclusion over either field. For the identity
problem without premises see \cite[Theorem~1.1]{sup-SunId}.
The terms in the corollary need not form a finite lattice table.
No lower bound on strong embeddability of finite OML tables
follows merely by naming them.

\subsection{Size and atomicity of the positive hosts}
An OML is atomic if every positive element dominates an atom.
In a complete OML this implies atomisticity by taking the join
of the atoms below an element and considering the orthogonal
difference.

\begin{corollary}\label{sup-cor:ccc}
All positive instances output in Theorems~\ref{sup-thm:analytic}
and~\ref{sup-thm:finite-analytic} have complete atomistic hosts of
cardinality at most \(2^{\aleph_0}\) in which every orthogonal
set of nonzero elements is countable. Thus the hardness results
persist with these extra target requirements.
\end{corollary}
\begin{proof}
These properties hold for a separable Hilbert lattice, since
closed subspaces are determined by countable dense sets, and
for every finite OML. They persist under intervals and finite
or countable products. For the orthogonal bound in a product,
assign each nonzero member to a coordinate where it is nonzero.
Members assigned to one coordinate have distinct nonzero
orthogonal images there. In Lemma~\ref{sup-lem:proper} take the
countable choice of Boolean coordinates specified there.
In the reflecting construction the sample set is at most countable.

In either pasting lemma, the union of the carriers preserves
the size and orthogonal bounds because the orders and complements
are induced. For atomicity, take an atom below a given positive
element in its summand. If the atom ceases to be minimal positive
it must be shared, and then its lower interval must have a
nonshared part in the other summand. An atom there strictly
below it cannot be shared, so is still an atom in the union.
This also covers the interval construction and the extension
of Theorem~\ref{sup-thm:no-angle}. In the countable union along
a branch all atoms at finite stages are preserved by
Lemma~\ref{sup-lem:paste}, and a countable union of countable sets
is countable. This covers the entire positive construction,
including the products for separating pairs and all horizontal
sums with a finite algebra.
\end{proof}

\subsection{Limits of the conclusions}
The companion study \cite[Sec.~4]{sup-C2} gives a lightface
\(\Pi^1_2\) upper bound for \(E_m^S\) by quantifying over
well-founded proof trees, and a set-theoretic L\'evy
\(\Sigma_2\) definition for \(E_m^C\). The latter is not an
analytical hierarchy bound. Two questions motivate C5 and C6.
First, for arbitrary finite or computable inputs, can the
positive side be characterized by one existential real with
arithmetic tests? Second, does \(E_m^S\) imply \(E_m^C\)
in general? The two requirements agree on the range of the
reductions in this paper. C5 rules out universal lifting on countable inputs.
The negative cases with an abstract host also show that
finitary incidence alone cannot suffice for the stronger targets.

\paragraph{Checks.}
The Lean supplement \texttt{Analytic.lean} uses the
\texttt{Problem9}, \texttt{Collision} and \texttt{Orbit}
modules of \cite{sup-P9,sup-C2}. The finite meet obstruction from its
two orientations, projection reciprocity and the countable
support estimate from the transported pairs are checked without
axioms. The child and infinite path proofs use the standard
Lean axioms of propositional extensionality, choice and quotient
soundness. They take the translation, forbidden-node and
support data specified in \texttt{TreeData} as hypotheses.
The group simulation, positive models, pasting, conversion
of tables and complexity results are mathematical proofs outside
the Lean file. Python checks cover finite lattice examples and
exact finite fragments of the formulas.

\paragraph{Status.}
This supplement extends the lower bounds in \cite{sup-C2}.
AI assisted with the research and internal checks.
No priority or external peer review is claimed.

\clearpage
\renewcommand{\runningtitle}{Completion targets for orthomodular posets}
\fancyhead[R]{\small\sffamily\color{quiet}Supplement\enspace C4.0}
\setcounter{page}{1}
\renewcommand{\thepage}{B\arabic{page}}
\setcounter{section}{0}
\setcounter{equation}{0}
\setcounter{footnote}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{sup4.\arabic{section}}
\renewcommand{\theHequation}{sup4.\arabic{equation}}
\renewcommand{\theHtable}{sup4.\arabic{table}}
\renewcommand{\theHfigure}{sup4.\arabic{figure}}
\pdfbookmark[0]{C4 - Diagrams and generators}{supplement4}

\thispagestyle{empty}
\noindent\textcolor{teal}{\sffamily\bfseries SUPPLEMENT C4}
\hfill{\sffamily 27 December 2026\quad C4.0}\par
\noindent\textcolor{teal}{\rule{\linewidth}{.7pt}}
\vspace{6pt}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{21}{25}\selectfont
Completion targets for\\
orthomodular posets\par}
\vspace{7pt}
\noindent{\sffamily\large\color{teal}Diagrams, generators and MacNeille tests\par}
\vspace{13pt}
\noindent{\sffamily\bfseries Joaquim Reizi Higuchi}\par
\noindent{\small\sffamily The Open University of Japan\ \(\cdot\)\ ORCID 0009-0006-1392-3770}\par
\vspace{12pt}
\noindent\textbf{Abstract}\par
\noindent
We compare weak and order-reflecting embeddings of orthomodular
posets in countably complete or complete orthomodular lattices.
For either target class, both problems reduce to one another
and to realizability of finitary term diagrams, with the same
transformations for the two classes. A simultaneous pasting
construction keeps an entire old lattice as an interval.
We extend the two-atom embedding method to keep the prescribed
join arity or completeness, together with any infinite cardinal
bound on nonzero pairwise orthogonal families.
A fixed sequence of three-variable terms recovers arbitrary
countable assignments in suitable extensions. For finite lists
we can preserve finiteness and take the height to be
\(\max(h,4)\) if the original height \(h\) is finite. Separately, deciding whether the MacNeille completion
of a computably presented orthomodular lattice is orthomodular
is lightface \(\Pi^1_1\)-complete, even for simple three-generated
inputs admitting other complete hosts. We also exhibit a finite
monotone term with no fixed point in some countably complete
lattices that embed in complete ones. C5 separates the two host classes on countable inputs.
\par\medskip
\noindent{\small\textbf{Keywords.} Orthomodular poset, weak embedding,
MacNeille completion, atomic extension, analytical hierarchy.}
\par\smallskip
\noindent{\small\textbf{2020 Mathematics Subject Classification.}
06C15, 03G12, 03D35, 03E15.}

\section{The two target classes}
In Problem~9 Harding and Wang \cite[Sec.~5, p.~13]{c4-HW}
ask, \textquotedblleft When can an omp be embedded into an oml?\textquotedblright{}
For arbitrary abstract orthomodular lattices (OMLs),
the incidence kernel and induced comparison relation of
\cite[Theorem~1.1]{c4-P9} give the two tests.
Here we ask for additional joins in the target.
Classical ZFC and set-sized carriers are understood.
A bounded orthomodular poset (OMP) has an antitone involution
\(x\mapsto x'\), \(x\vee x'=1\), joins
\(x\oplus y=x\vee y\) whenever \(x\perp y\), meaning
\(x\le y'\), and \(y=x\oplus(y\wedge x')\)
whenever \(x\le y\). In an OML all binary joins and meets exist.
A weak morphism preserves orthocomplement, orthogonality and
finite orthogonal joins, including zero. It preserves order
by orthogonal difference. Write \(E_m^X(P)\) for existence
of an embedding of \(P\) with mode and target as follows.
\[
\begin{array}{cl@{\qquad}cl}
 W&\text{injective weak morphism}&A&\text{any OML}\\
 R&\text{as in }W\text{ and reflecting order}&
 S&\text{countably complete OML}\\
 && C&\text{complete OML}
\end{array}
\]
No infinite joins of \(P\) need be preserved. A bounded
ortholattice embedding between OMLs additionally preserves
both binary lattice operations. An induced sub-OMP has
the inherited order, bounds, complements and orthogonal sums.
The horizontal sum identifies only the bounds of nontrivial
summands, with no further comparisons. Height counts strict
steps in chains. A two-valued state is a weak morphism to
the two-element algebra \(2\). A simple OML is nontrivial
and has only the equality and universal congruences.

\paragraph{What remains after the negative example.}
A finite OMP already separates \(E_R^A\) from \(E_W^S\)
\cite[Theorem~2.1]{c4-C2}. On the other hand \(E_m^S\) implies,
for each fixed infinite cardinal \(\kappa\), existence of a
host with all joins of size at most \(\kappa\)
\cite[Sec.~4]{c4-C2}. That argument can change the host with
\(\kappa\). We study the remaining implication
\[
   \text{for every }P,\qquad E_m^S(P)\ \Longrightarrow\ E_m^C(P).
\]
Theorem~\ref{c4-thm:equiv} gives simultaneous reductions for
the two target classes. In particular the displayed question
has the same answer in either mode, separately on each
indicated input range. On all set-sized inputs it is equivalent
to the bounded ortholattice embedding problem for countably
complete OMLs in complete ones. This last problem strengthens
the source hypothesis relative to Harding and Wang's
Problem~1 \cite{c4-HW}, whose unrestricted version has a negative
answer \cite[Theorem~4.1 and Corollary~4.2]{c4-P1}
in the bounded ortholattice signature. No full resolution of the remaining implication
is claimed.

\paragraph{What the reductions measure.}
Use full finite tables or presentations on \(\mathbb N\)
with computable equality, order, bounds, involution and
orthogonal sum on its decidable domain. For lattices include
both binary operations. A finite list has a specified end. For the computable
countably infinite regime an enumeration of requirements
suffices, using padding as in Section~3. Reductions are on
valid presentations, preserving promises on both positive
and negative outputs. We use the effective analytical hierarchy, where
\(\Sigma^1_1\) permits one existential real followed by
arithmetic tests, \(\Pi^1_1\) is dual, and \(\Pi^1_2\)
permits a universal real followed by an existential one.
Completeness and hardness use computable many-one reductions.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Question & Input & Effective bound\\
\midrule
\(E_m^S\), either mode & Finite or computable & \(\Sigma^1_1\)-hard, in \(\Pi^1_2\)\\
\(E_m^C\), either mode & Finite or computable & \(\Sigma^1_1\)-hard\\
One equation and a mark in \(S,C\) & Finite, three variables & \(\Sigma^1_1\)-hard\\
MacNeille orthomodularity & Computable OML & \(\Pi^1_1\)-complete\\
\bottomrule
\end{tabular}
\end{center}
The first two rows combine the lower bounds of
\cite[Theorems~3.5 and 5.1]{c4-C3} with the upper bound of
\cite[Proposition~4.4]{c4-C2}. The same proposition gives a
set-theoretic L\'evy \(\Sigma_2\) definition for the complete
case, outside the displayed effective scale.
The third row follows from Corollary~\ref{c4-cor:three}.
Theorem~\ref{c4-thm:MN} treats the specified completion in the
fourth row. Its hard examples admit separate complete hosts.
Sections~\ref{c4-sec:scquotient} and~\ref{c4-sec:scfix} examine
two possible obstructions to existence of such a host.

\paragraph{Conventions for the proofs.}
In an OML let \(\pi_a x=a\wedge(a'\vee x)\).
Joining \(a'\) on \([0,a]\) and meeting \(a\) on
\([a',1]\) are inverse order isomorphisms, so
\[
       \pi_a x\le y\quad\Longleftrightarrow\quad
                   x\le a'\vee(a\wedge y).
\]
In particular this projection preserves all existing joins,
and \(\pi_a x=0\) exactly when \(x\le a'\).
Compatibility \(a\mathrel{\mathrm C}x\) means \(x\) splits
as an orthogonal sum of parts below \(a,a'\).
It is symmetric. For example if \(x=u\oplus v\)
with \(u\le a,\ v\le a'\), then
\(a=u\oplus(a\wedge u')\) splits at \(x\).
A unit partition is a list of pairwise orthogonal elements
with join one. Labels in different slots may have the same
value unless properness is required. Relative systems in
\([0,c]\) use complement \(u\mapsto c\wedge u'\), with the
singleton interval allowed. We recall the two-wing equations
and the diagram interface before using them.

\section{Simultaneous extensions with a fixed old interval}

Take a fresh tuple of helper variables for each test,
as in \cite{c4-C3}. Within its equations a repeated name means
the same variable. The two orientations are local to one
test. All copies are disjoint outside the specified interfaces.
Classes
of targets here are all OMLs, countably complete OMLs, or complete
OMLs. Finite systems also allow finite OMLs.

For two old values \(F,Q\) introduce \(p\perp Q\) and
a unit triple \((a,b,p)\). Put
\((a_1,b_1)=(a,b)\), \((a_2,b_2)=(b,a)\), and for
\(i=1,2\) use the six further unit triples
\[
 \begin{array}{ccc}
 (a_i,c_i,q_i)&(b_i,d_i,r_i)&(c_i,e_i,s_i)\\
 (d_i,e_i,h_i)&(F,r_i,w_i)&(F,s_i,x_i).
 \end{array}
\]
Every other letter here is auxiliary. Use a fresh third
entry to impose \(p\perp Q\). A common lower bound \(z\)
of \(F,Q\) lies below
\[
     (b_i\oplus a_i)\wedge(b_i\oplus d_i)
               = b_i\oplus(a_i\wedge d_i).
\]

Indeed \(z\perp p,r_i\), and the displayed equality follows
by the interval isomorphism at \(b_i\).
Also \(z\le c_i\oplus e_i\) since \(z\perp s_i\).
As \(a_i\wedge d_i\) is orthogonal to both of these summands,
\(z\le b_i\) for each orientation, giving \(z=0\).
The extension below supplies a converse for any set of tests.

\paragraph{The two-piece lemma used below.}
In \cite[Lemma~4.1]{c4-C3} one identifies an induced sub-OMP
\(K\) of \(A,B\) which is a subortholattice of \(B\).
Each member has its full lower intervals or its full upper
intervals in \(K\) in both summands. Every member of \(B\)
has a least majorant in \(K\). Under these hypotheses,
keeping only the original comparisons gives an OML.
The conclusion about the two inclusions and join arities
is exactly the single-attachment case of the next lemma.
Here and below copies have no identifications beyond the
specified ones.

\begin{lemma}\label{c4-lem:multi}
Let \(A\) be an OML and \((B_i)_{i\in I}\) an indexed family
of OMLs attached along \(K_i\subseteq A\), with all the hypotheses
of the asymmetric pasting lemma \cite[Lemma~4.1]{c4-C3} for each pair
\(A,B_i\). Write \(K_i=D_i\cup U_i\) where \(D_i\) has identical
lower intervals and \(U_i\) identical upper intervals in the two
summands, entirely within \(K_i\). Suppose
\[
             x\in U_i,\ y\in D_j,\ i\ne j
                           \quad\Longrightarrow\quad x\not\le y.
\]
Then the union with the union of the orders is an OML.
It preserves \(A\) as a subortholattice and each \(B_i\) as
an induced sub-OMP. Countable completeness and completeness pass
to the union when all inputs have the indicated property, with
the corresponding joins preserved in \(A\).
\end{lemma}
\begin{proof}
A chain from a point exclusive to \(B_i\) through \(A\) to a
point exclusive to \(B_j\) with \(i\ne j\) would pass from
\(U_i\) to \(D_j\). Thus transitivity follows from the two-piece
lemma, as does consistency of the antitone involution.
No point outside \(A\) belonging to one attachment is comparable
with a point outside \(A\) in a different attachment.

A family in \(A\) retains its join of the prescribed arity by the
pairwise lemma, tested separately against every possible upper
bound. A family contained in \(A\cup B_i\) and meeting the
exclusive part of \(B_i\) has no further upper bounds, so the
pairwise conclusion holds there too. For a family meeting at
least two exclusive parts every upper bound is in \(A\).
Replace each point exclusive to \(B_i\) by its least \(K_i\)-majorant,
preserving exactly all upper bounds in \(A\). The \(A\)-join of
these replacements and the original \(A\)-members is the required
join. Duality handles meets. Every comparison is in some pairwise
union or in \(A\), so the orthomodular law follows.
\end{proof}

\begin{theorem}\label{c4-thm:multi}
Let \(L\) be a bounded OML and \((F_i,Q_i)_{i\in I}\) any set
of pairs in \(L\) with \(F_i\wedge Q_i=0\).
There exist an OML \(U\), an element \(c\in U\), and an
isomorphism \(j:L\to[0,c]_U\) such that all the finite systems
above (including the extra row for \(p\perp Q\), as in
\cite[Theorem~4.2]{c4-C3}) on \(j(F_i),j(Q_i)\) have witnesses
in \(U\) simultaneously, with their triples partitioning the
global unit. If \(L\) is countably complete or complete, \(U\)
can have the same property. For finite \(I,L\) it is finite.
\end{theorem}
\begin{proof}
Begin with \(L\times 2\), writing \(x\) for \((x,0)\).
Use \(c=(1,0)\), \(d=c'=(0,1)\), and always take global
complements in the argument below. Thus \(j(x)=(x,0)\)
and \(j(x')=c\wedge j(x)'\). Orthogonal pairs are already
handled by the Boolean fillings of \cite[Theorem~4.2]{c4-C3},
including the remainder for \(p_i\perp Q_i\). Thus ignore those
indices for both pastings. All remaining \(F_i,Q_i\) are
nonzero and strictly below \(c\).

First attach \([0,Q_i]\times 4\) along
\([0,Q_i]\cup[Q_i',1]\) for every remaining index, using
the section construction of \cite[Sec.~4]{c4-C3}. Here \(4\)
is a four-element Boolean algebra. The lower layers lie in
\([0,c]\), the upper layers are above \(d\), so the cross
condition of Lemma~\ref{c4-lem:multi} holds. Denote the result
by \(A\). Each attachment contributes an atom \(p_i\)
under \(Q_i'\) and a different atom \(\tilde p_i\) in that
interval, with sum \(Q_i'\). The proper layer of the product
has points outside the base, including these atoms.
For a base point \(x\) we have
\[
      p_i\le x\ \Longleftrightarrow\ Q_i'\le x,\qquad
      x\le p_i'\ \Longleftrightarrow\ x\le Q_i.
\]
There are no new elements below \(c\), since \(c\) belongs
to none of these interfaces. In particular \(F_i\wedge p_i'=0\),
and \(p_i\not\le F_i,F_i'\), the second exclusion following from
\(F_i\not\le Q_i\).

Next take as interfaces in \(A\)
\[
    K_i=[0,F_i]\cup[F_i',1]\cup\{p_i,p_i'\},\qquad
    D_i=[0,F_i]\cup\{p_i\},\quad U_i=[F_i',1]\cup\{p_i'\}.
\]
The horizontal-sum description of \cite[Theorem~4.2]{c4-C3}
applies to each: atomicity, \(F_i\wedge p_i'=0\) and the two
excluded comparisons give the required induced sub-OMP.
The other side \(B_i\) is the two-wing lattice of
\cite[Lemma~2.1]{c4-C3} with its atom \(f\) enlarged by the
interval \([0,F_i]\). It has the least common upper
approximations of \cite[Theorem~4.2]{c4-C3}. The lower and
upper sets just displayed have their entire corresponding
intervals in the interfaces.

No upper layer \([F_i',1]\) can lie below a point of
\([0,F_j]\), by \(d\not\le c\), or below \(p_j\),
since \(d\not\le p_j\) by atomicity and freshness.
Also \(p_i'\not\le c\), since \(p_i'\ge\tilde p_i\)
and \(\tilde p_i\not\le c\). Finally \(p_i'\not\le p_j\)
for distinct indices, since these are exclusive to different
first attachments. The hypotheses of Lemma~\ref{c4-lem:multi}
are satisfied. Once again \(c\) belongs to none of the
interfaces. Thus \([0,c]\) stays exactly \(L\).
The second pasting gives all the wing triples, and the first
supplies \(p_i\perp Q_i\). The completeness and finiteness
claims follow from the two applications of the lemma.
\end{proof}

\section{Uniform comparison of weak, reflecting and term inputs}
A term diagram will mean any set of equations of finitary bounded
ortholattice terms, with a set of inequalities \(s\not\le t\)
required at the same assignment. A nonzero mark is the special
case \(s\not\le0\). Our decision statements for diagrams require
a nontrivial target. For OMPs the singleton case admits both
embeddings into the singleton complete OML and can be sent to
a fixed positive instance.

\begin{lemma}\label{c4-lem:single}
Within any indicated class, a term diagram is realizable exactly
when a certain system of equations with one mark has a realization.
This is a uniform, size-controlled procedure and also applies to
an arbitrary set of requirements.
\end{lemma}
\begin{proof}
A requirement \(s\not\le t\) is the nonvanishing of
\(v=\pi_{t'}s\). Take one fresh mark \(z\) required nonzero
and impose \(z\wedge v'=0\) for every such requirement.
Necessity of \(v\ne0\) is immediate. Conversely extend a nontrivial
solution by a horizontal sum with a four-element Boolean algebra
and use a new atom as \(z\). Each old \(v'\) is then strictly
below the common unit, so the meet vanishes. One may also include
the redundant requirement \(1\not\le0\).
\end{proof}

\paragraph{The partition constructions.}
The input to \cite[Sec.~3]{c4-C3} consists of unit partitions
of length at least two with distinct labels within each row,
and one designated label \(y\) required nonzero. For example
\((v,d),(u,w,d)\) say \(v=u\oplus w\), and leaving \(w\)
fresh says \(u\le v\). Sharing the complementary label
in two binary rows imposes equality. Use fresh copies linked
in this way whenever needed. 

\begin{proposition}\label{c4-prop:convert}
Any term diagram is uniformly convertible to unit partitions with
one nonzero mark so that realizability agrees for abstract,
countably complete and complete targets. The same construction
works for finite hosts on finite diagrams.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{c4-lem:single} before the partition conversion.
Use a label \(c\) for the upper bound of the intended interval
and identify the constant one of the term language with \(c\).
Name all terms, including an isolated mark, and require them below \(c\). Impose the zero label
by rows \((u,v),(u,v,0)\) with private \(u,v\), and require
relative complement pairs to sum to \(c\).
Use equality, order and orthogonal sums expressed by unit
partitions. Impose \(z=x\wedge y\) by \(z\le x,y\) and
\(x=z\oplus w\) together with the two-wing test on \(w,y\).
That test always uses the global unit. The implication
\(w\wedge y=0\) yields the intended meet since
\((x\wedge y)\wedge z'=w\wedge y\).
Use De Morgan for binary joins and private equally valued
copies in rows with repeated names. A marked partition
realization now gives a nontrivial interval realizing the equations.

Conversely take all the named values, including the relative
remainders \(w\), in the original solution. Apply
Theorem~\ref{c4-thm:multi} to the set of required zero meets,
and interpret the relative equations in the preserved interval.
Choose all global remainders, complements and helper variables
in the extension. This proves sufficiency without iterating
an infinite chain of extensions.
\end{proof}

A label is proper when its value
is strictly between zero and one.
Lemma~3.1 of that work introduces two switches, requires each
old variable to commute with each switch and uses a guard
below both and the designated value. In the interval of their
common switch meet one recovers the old partitions whenever
the guard is nonzero. Extra Boolean coordinates give a proper
solution on every positive input. Replacing individual
occurrences gives decidable co-occurrence for the effective
construction. Propositions~3.2 and 3.3 there convert the
original marked partition problem to \(W\) and \(R\) tables,
respectively. The reflecting construction requires a marked
solution in some abstract OML. Both constructions preserve
the answer separately for each of \(S,C\). Below we explain
the size and effectivity details for the present inputs.

\begin{theorem}\label{c4-thm:equiv}
For each \(X=S,C\) the following three problems transform into one
another, with the same transformations for both choices of \(X\).
\begin{enumerate}
\item Realizability of term diagrams in class \(X\).
\item Weak embeddability of OMPs in class \(X\).
\item Order-reflecting weak embeddability of OMPs in class \(X\).
\end{enumerate}
The transformations apply separately to finite inputs, computable
countably infinite inputs, arbitrary countable inputs and arbitrary
set-sized inputs. In the first two cases they are effective
many-one reductions on valid presentations. For infinite inputs
the output diagram or table has size at most \(\max(\aleph_0,\lambda)\) for input size
\(\lambda\). On output of either OMP construction one may
promise an abstract host in the required mode, as well as
height three and a two-valued state for the weak construction,
or a weak Boolean embedding for the reflecting construction.
\end{theorem}
\begin{proof}
For a nonsingleton OMP, impose all old complement, bound and
orthogonal sum equations on variables \(v_x\), including
\(v_x\le v_y'\) on old orthogonal pairs.
For distinct \(x,y\) require
\[
            \pi_{v_x'}v_y\vee\pi_{v_y'}v_x\ne0.
\]
For reflection also require \(v_x\not\le v_y\) whenever
\(x\not\le y\). These are exactly the stated signatures,
expressed by finitary terms.

For the opposite transformation take the equations and single
mark of Lemma~\ref{c4-lem:single} and use the disjunction of
\cite[Sec.~5.6]{c4-C3} with the fixed abstract-positive diagram of
\cite[Lemma~5.4]{c4-C3}. This has a marked abstract realization on
every input. In class \(S\) or \(C\) it has a marked realization
exactly when the input has one in the same class. Indeed require
the two systems in complementary intervals and mark the join
of their relative marks. The fixed system can contribute nothing
in a countably complete host, and the unused interval may be
chosen trivial in either positive construction.

Apply Proposition~\ref{c4-prop:convert}, then the constructions of
\cite[Propositions~3.2 and 3.3]{c4-C3}. Their abstract hypothesis in
reflecting mode has just been ensured. In the countable case
the weak Boolean embedding for reflecting outputs also follows
from the argument in \cite[Sec.~5.6]{c4-C3}: use one Boolean
assignment with the guard \(h=0\). Retain the first coordinate
of each event \(E\) and use the morphism \(F_0(E)\) there
as its ordinary second coordinate. The two fresh tags over
the bounds receive bits opposite to the ordinary ones. The same
argument works for any cardinal.

We detail why the two constructions extend to an arbitrary
set-sized alphabet of size at most infinite \(\lambda\) with
at most \(\lambda\) many rows. Properness uses at most
\(\lambda\) extra Boolean coordinates: one can choose the
same available switch on all unfilled rows of a coordinate.
The weak compiler tests triangles and separates pairs on finite
restrictions and extends every such separating assignment using
the fixed proper realization, with independent choices for the
remaining slots. The product over all pairs and the alphabet
of the signed construction are set-sized, and the latter has
size at most \(\lambda\). The state given by the idle assignment
still exists. In reflecting mode the sample space consists of
independent sets of size at most two, 13 bits and one index.
The generated concrete OMP uses only finite expressions, so has
size at most \(\lambda\). The argument with at most four exceptional
indices for each expression uses a finite clique bound and no
enumeration of all labels. The second coordinate adds at most
two possibilities over each event. The proof of reflection and
the Boolean embedding therefore apply unchanged.

Finite lists and tables are handled by the finite algorithms.
For a computable term diagram we may use an enumerable list,
with a fresh tautology at every stage. Refer to ordinary
variables by natural numbers (shift these to reserve a separate
index for the new mark), and use stage, occurrence and
local slot codes for the auxiliary labels. Supply each variable
an extra complementary pair, thus avoiding any test for
membership in a merely enumerable support. A finite simulation
to a given stage decides validity of its syntax codes.
This yields computable partition data with decidable names.
The independent-copy step of \cite[Lemma~3.1]{c4-C3} gives the
decidable co-row graph without a degree bound. The finite
expression tests and signed edge tests of the two compilers
now give computable presentations without a model oracle.
The padding gives infinitely many labels, and therefore infinitely
many letters or distinct membership events. Conversely the
required term equations for an infinite computable OMP can
be listed using its algorithms and already involve infinitely
many labels. All reductions are uniform on the stated domains.
\end{proof}

\begin{corollary}\label{c4-cor:scope}
For each of the input ranges in Theorem~\ref{c4-thm:equiv},
the two universal implications
\[
  \forall P\ (E_W^S(P)\Rightarrow E_W^C(P)),
     \qquad
  \forall P\ (E_R^S(P)\Rightarrow E_R^C(P))
\]
are equivalent to each other and to preservation of term
diagram realizability from \(S\) to \(C\) on that range.
For arbitrary set-sized inputs these are further equivalent
to the following statement:
\emph{Every countably complete OML embeds as a bounded
ortholattice in some complete OML.}
No infinite-join preservation by this last map is required.
\end{corollary}
\begin{proof}
All reductions are simultaneous for \(S,C\). For the last
assertion take the full diagram of a nontrivial countably
complete OML with all failed comparisons. A realization in
a complete OML gives the required embedding. Conversely compose
any realization in a countably complete OML with such an embedding.
The singleton is immediate. The same proof for arbitrary
countable diagrams gives the equivalent assertion that every
countable OML already embeddable as a bounded ortholattice
in a countably complete OML embeds in a complete one. Indeed,
for sufficiency one first passes to the countable subalgebra
generated by all values in a given solution. There is no claim
that this countable subalgebra is computable or finite even
when the starting diagram has either property.
\end{proof}

This reduction leaves the general implication undecided. The
construction of the new hosts preserves a given degree of
completeness and does not lift an arbitrary countably complete
host to a complete one.

\section{Atomic extensions preserving infinite joins}\label{c4-sec:atoms}

Harding \cite[Sec.~5]{c4-Harding02} proves that every OML embeds
into an OML in which every element is a join of at most two atoms.
The successor step is the coatom extension of Bruns and Kalmbach
in the pasting form credited to Greechie there.
Atoms from the old lattice already persist in
\cite[Lemmas~5.2--5.4]{c4-Harding02}. As the section step below
shows, existing joins survive a plain union too, by testing
each upper bound in its own stage. We need the extension to
admit all joins of the prescribed arity, together with control
on its orthogonal families. A union of an increasing
sequence of countably complete OMLs need not have all countable
joins, even when they are complete Boolean algebras with
complete inclusions. For example the clopen sets in Cantor
space are the union of the finite algebras of cylinders at
bounded depth. The union has no least clopen set containing
the cylinders \(0^{2n}1\), \(n\ge0\), since adjoining the
point \(0^\infty\) gives their closure, which is not open,
and clopen complements of the missing odd cylinders still
give upper bounds.

Fix an infinite cardinal \(\kappa\). A \(\kappa\)-join OML
has all joins of at most \(\kappa\) elements. Say it has
orthogonal bound \(\mu\) when every orthogonal family of
nonzero elements has cardinal at most \(\mu\).
The cardinals used for these bounds below are infinite.
Compatibility with any given element is closed under all
existing joins. Indeed if \(u\) is the join of elements
compatible with \(v\), then \(\pi_v u\) is the join of
their projections and lies below \(u\). The equivalence
\(\pi_v u\le u\) with compatibility is the ordinary
two-summand decomposition at \(v\).

\begin{theorem}\label{c4-thm:atomic}
Every \(\kappa\)-join OML embeds as a bounded ortholattice,
preserving all its existing joins and its atoms,
in a \(\kappa\)-join OML in which each nonzero element is an
atom or a sum of two orthogonal atoms. If the original OML
has an infinite orthogonal bound \(\mu\), the extension can keep that
bound. Its cardinality can be taken at most
\(\max(2,|L|)^\kappa\) for original lattice \(L\). In particular every complete OML admits such a complete
extension preserving all its joins, with any prescribed infinite
orthogonal bound that the original lattice satisfies.
\end{theorem}

\subsection{The maps used at each stage}
For a subortholattice \(A\subseteq B\) let \(u_A x\)
denote the least element of \(A\) above \(x\),
and let \(l_A x=(u_A(x'))'\). Thus \(u_A\) is a left adjoint
to inclusion, and \(l_A\) is the right adjoint.
Use inclusions with both approximations defined everywhere and
with
\begin{equation}\label{c4-eq:ceiling}
        x\perp y \quad\Longrightarrow\quad
                         u_A x\mathrel{\mathrm C}u_A y .
\end{equation}
The right adjoint ensures preservation by inclusion of all
existing joins of \(A\). The left adjoint preserves all existing
joins in \(B\), with their images existing in \(A\).
Condition~\eqref{c4-eq:ceiling} implies the same assertion for
compatible \(x,y\) in place of orthogonal ones. Indeed they
are joins of subfamilies of three pairwise orthogonal elements.
Their upper approximations are therefore joins of subfamilies
of three pairwise compatible elements, which lie in a Boolean
subalgebra. Consequently inclusions with this property compose,
since the respective adjoints compose.

For \(0<d\) a nonatom of \(A\), paste
\([0,d']\times 4\) along the section
\([0,d']\cup[d,1]\) as in \cite[Sec.~4]{c4-C3}.
The new elements have the form \((t,i)\) with \(t\le d'\)
and \(i\) either of the two atoms of the four-element
Boolean factor. Their lower and upper approximations are
\(t\) and \(t\oplus d\). For an orthogonal pair with at most
one new entry the approximations remain orthogonal. For two
new entries their upper approximations have the form
\(t\oplus d\), \(s\oplus d\) where \(t\perp s\), so they
commute. No old atom can dominate a new element, since that
would put \(d\) under the atom. The two new points with first
coordinate zero are atoms summing to \(d\).
The lattice remains a \(\kappa\)-join OML by the section
argument of \cite[Lemma~4.1]{c4-C3}. Any orthogonal family includes
at most two new elements, since their second coordinates are
nonzero and orthogonal. Thus every infinite orthogonal bound
is preserved in this step.

\subsection{A limit with small cofinality}\label{c4-sec:small}
Let \((L_i)_{i<\delta}\) be an increasing chain of
\(\kappa\)-join OMLs, indexed by a limit ordinal, with
all inclusions as in \eqref{c4-eq:ceiling}. Assume
\(\operatorname{cf}\delta\le\kappa\).
Put \(D=\bigcup_{i<\delta}L_i\). It is an OML by finitarity.
Every point of \(D\) has both approximations at each stage,
independent of the later stage in which they are computed.
Thus each old inclusion into \(D\) preserves all existing joins.

Use the MacNeille ortholattice \(M\) of \(D\), with \(D\)
join and meet dense, preserving all its existing joins and
meets, as in \cite[Sec.~5]{c4-C2}. We do not assume
orthomodularity of \(M\). For \(X\in M\) write \(u_iX,l_iX\)
for the approximations in \(L_i\), when they exist. Put
\[
     R=\{X\in M:\text{both approximations exist in every }L_i\}.
\]
This contains \(D\) and is closed under orthocomplement.
If \(\mathcal X\subseteq R\), \(|\mathcal X|\le\kappa\)
and \(Y=\bigvee_M\mathcal X\), then
\[
          u_i Y=\bigvee_{L_i}\{u_i X:X\in\mathcal X\}.
\]
Indeed this join is preserved in \(M\), and any \(L_i\)-majorant
of \(Y\) dominates all the indicated approximations.
Choose a cofinal set \(J\subseteq\delta\) of cardinality
at most \(\kappa\). Then
\[
       Y=\bigwedge_{j\in J} u_jY,\qquad
       l_i Y=\bigwedge_{\substack{j\in J\\j\ge i}} l_i(u_jY).
\]
For the first identity every majorant of \(Y\) in \(D\)
dominates an indicated approximation, and \(D\) is meet dense.
The cofinal tail suffices as well. An element of \(L_i\)
lies below \(Y\) exactly when it lies below each member
of this tail, giving the second identity by the adjunction
inside the old chain. This proves closure of \(R\) under
all the required joins and hence by duality under meets.

For \(X\in R\),
\[
              u_iX=\bigvee_{L_i}\{u_i x:x\in D,\ x\le X\}.
\]
This join, even if large, exists by join density and the very
definition of \(u_iX\). For orthogonal \(X,Y\in R\), each
term of this formula for \(X\) is compatible with each such
term for \(Y\), by passing to a common stage. Twice applying
closure under existing joins gives \(u_iX\mathrel{\mathrm C}u_iY\).

To check orthomodularity suppose \(X<Y\) in \(R\) with
\(X'\wedge Y=0\). By density choose \(p\in D\) below \(Y\)
and outside \([0,X]\), then \(q\in D\) below \(X'\) with
\(p\not\perp q\). In a common stage \(L_i\) we have
\[
       p\perp u_i(Y'),\qquad q\perp u_iX,\qquad
       u_iX\mathrel{\mathrm C}u_i(Y'),\qquad
       u_iX\vee u_i(Y')=1 .
\]
The first two comparisons use the upper approximations against
the old bounds \(p',q'\), and the join follows from
\(X\vee Y'=1\). Compatibility gives \((u_i(Y'))'\le u_iX\),
contradicting \(p\not\perp q\).
The absence of such pairs is equivalent to the orthomodular law:
given \(X\le Y\), the element \(Z=X\vee(Y\wedge X')\)
satisfies \(Z\le Y\) and \(Z'\wedge Y=0\), so \(Z=Y\).
Thus \(R\) is the required next stage, with all earlier
inclusions satisfying \eqref{c4-eq:ceiling}. Atoms of the earlier
stages persist if all earlier steps preserve them, by join
density of \(D\) in \(R\). The first cofinal meet formula
shows \( |R|\le\max(2,|D|)^\kappa\).

\subsection{Large cofinality and bounds on orthogonal families}
At a limit of cofinality greater than \(\kappa\), use the
union itself. Every required family is bounded in stage and
its join there is preserved. Approximations and preservation
of atoms are immediate. At every limit, of either kind, the
union is join dense in the selected lattice.

We check by induction that an infinite orthogonal bound \(\mu\)
passes through every limit of this construction.
It suffices to check the union \(D\), since each member of a
nonzero orthogonal family in the selected lattice dominates
a nonzero member of \(D\).
If \(\operatorname{cf}\delta\le\mu\), cover \(D\) by at
most \(\mu\) stages. If \(\operatorname{cf}\delta>\mu^+\),
a family of size \(\mu^+\) is bounded in stage.

In the remaining case let \(\lambda=\mu^+=\operatorname{cf}\delta\).
Suppose \(D\) has an orthogonal family of nonzero elements
\((x_\alpha)_{\alpha<\lambda}\).
Choose a strictly increasing continuous cofinal sequence
\((i_\alpha)_{\alpha<\lambda}\) in \(\delta\), with
\(x_\alpha\in L_{i_{\alpha+1}}\). At a nonzero limit
\(\alpha<\lambda\), the nonzero element \(u_{i_\alpha}x_\alpha\)
dominates some
\[
       0<y_\alpha\in L_{i_{f(\alpha)}}\qquad(f(\alpha)<\alpha)
\]
by join density at \(i_\alpha\) and continuity of the sequence.
Fodor's pressing down lemma on the nonzero limit ordinals of
the regular uncountable cardinal \(\lambda\) makes \(f\)
constant, say \(\eta\), on a stationary set \(T\).
For \(\alpha<\beta\) in \(T\), \(x_\alpha\) already belongs
to \(L_{i_\beta}\). Thus \(y_\beta\perp x_\alpha\).
Since \(y_\beta\in L_{i_\eta}\subseteq L_{i_\alpha}\), it
is orthogonal also to \(u_{i_\alpha}x_\alpha\), hence to
\(y_\alpha\). We have \(\lambda\) nonzero pairwise orthogonal
elements in \(L_{i_\eta}\), a contradiction.

\begin{proof}[Proof of Theorem~\ref{c4-thm:atomic}]
Start with \(L\) and run \(\kappa^+\) rounds. In a round,
well-order the elements available at its start, and at successive
steps split each nonzero nonatom on this list by the section
construction. Use an identity step for an element already an
atom or zero. At every limit of steps use the construction just
proved, taking the entire earlier chain. Use a nonempty list
even for the trivial algebra. All inclusions preserve existing
joins and atoms, so the final union at cofinality \(\kappa^+\)
has the claimed property. With \(\theta=\max(2,|L|)^\kappa\),
each stage has size at most \(\theta\): use lists of ordinal
length at most the initial ordinal of \(\theta\), so the entire
construction has at most \(\theta\) steps. A small-cofinality
limit uses \(\theta^\kappa=\theta\), and each other step
preserves the bound.

For a complete \(L\) take \(\kappa\) equal to the prescribed
infinite orthogonal bound. A \(\kappa\)-join OML with this
bound is complete. Indeed, select a new family member not
under the join of those already chosen for as long as possible.
Running through \(\kappa^+\) steps would yield that many
nonzero pairwise orthogonal successive differences.
The join when the process stops is the required supremum.
\end{proof}

\section{Three fixed variables for the term test}
\label{c4-sec:three}

For a finite term test we can fix the number of variables,
independently of both the number of equations and the input
size. There is a distinction between embedding one free algebra
in another and extending every particular assignment while
controlling the class of hosts. Harding
\cite[Theorems~6.1--6.2]{c4-Harding02} already embeds countable
OMLs in three-generated OMLs and records Greechie's theorem
on complete generation by three elements for complete atomic
inputs with countably many atoms. Our extension specifies the
assignment to be recovered, controls simplicity and handles
finite witnesses of a prescribed height. We use Harding's terms
\cite[Secs.~2--4 and Theorem~6.4]{c4-Harding02}, with a finite
choice of the auxiliary projective data when needed.

\begin{theorem}\label{c4-thm:ternary}
There is a computable sequence \(T_i(X,Y,Z)\), \(i\ge1\),
of finitary bounded ortholattice terms with the following property.
Given a nontrivial OML \(L\) and any finite or countably infinite
list \((v_i)\) of elements of \(L\), there is an extension
\(L\subseteq N\) preserving the bounded ortholattice operations
and all existing joins, with \(x,y,z\in N\) such that
\[
                       T_i(x,y,z)=v_i
\]
for every listed index. Moreover:
\begin{enumerate}
\item If \(L\) has all joins of size at most an infinite
\(\kappa\), so can \(N\). Completeness can also be retained.
\item For a finite list and finite \(L\), \(N\) can be finite.
For a finite list and \(L\) of finite height \(h\),
\(N\) can have height \(\max(h,4)\).
\item \(N\) and every subortholattice containing \(x,y,z\)
can be made simple. The latter subortholattices all have height
at least four.
\end{enumerate}
These conclusions hold simultaneously whenever applicable.
\end{theorem}

\subsection{Choosing the atoms for an assignment}
Start with the horizontal sum of \(L\) and three further
sixteen-element Boolean algebras. Denote a rank-two element
in each of the added summands by \(h_1,h_2,h_3\), and choose
\(d_1,d_3\) in the first so that \(0<d_1<h_1<d_3<1\).
All existing joins in \(L\) are preserved. Every nonzero element
\(u\) of this sum has the following property for at least two
indices \(j\):
\begin{equation}\label{c4-eq:blocking}
                    u\vee h_j=u\vee h_j'=1 .
\end{equation}
Use the section operation of Section~\ref{c4-sec:atoms} to split
nonzero proper elements into a pair of new atoms.
For preliminary steps allow also an atomic support \(d\).
Only this atom then loses minimality, and the same
approximation formulas hold.
If \(d\) is the element being split, any index satisfying
\eqref{c4-eq:blocking} for \(d\) does so for both new atoms.
Indeed \(d\) is orthogonal to neither \(h_j\) nor \(h_j'\).
So each anchor side is outside \([0,d']\), and any upper bound
of that side and the new atom must be an old majorant of \(d\)
or a new point. The latter would have lower approximation
at most \(d'\), impossible. Thus the join is one.
Every new element contains one of the new atoms. Consequently
\eqref{c4-eq:blocking} persists for at least two indices per
positive element.

Use the list
\[
              h_1,h_2,h_3,d_1,d_3,v_1,v_2,\ldots
\]
truncated when appropriate. Represent each entry as
\[
                (b_1\wedge b_2)\vee (b_3\wedge b_4)
\]
with \(b_j\) nonzero proper nonatoms. A proper nonatom can be
repeated in all four places. For zero use \(h_1,h_2\) in
both meets. For one use \(h_1,h_1\) and \(h_1',h_1'\).
For a proper atom \(u\), split \(u'\) into two new atoms
\(s,t\) and use the pair \(u\oplus s,u\oplus t\) in both
meets. This has meet \(u\) by the interval law. The only time
this preliminary split acts on an atom is when the element being
split is both an atom and a coatom. It then creates chains of
length at most three through new points. This follows from the
product description with the other factor \([0,u]\) of height one.

Split each occurrence of each \(b_j\) separately. Record the
resulting eight fresh atoms per list entry in order as
\(q_1,q_2,\ldots\). Repeated values still get separate splits.
These recorded atoms are all distinct, remain atoms and are
never coatoms because the split elements are proper.
In particular none is affected by a later preliminary split
of an atom that is also a coatom. A split at a nonatom \(d\)
never increases a finite height: chains in the attached product
have length at most the height of \([0,d']\) plus two, already
attained in the old lattice by extending from \(d'\) to one.
No chain contains exclusive points on both sides of a section.

For a finite list stop at the last split. For an infinite list
take the countable union if only an unrestricted target is needed.
If an infinite arity is required, take the limit from
Section~\ref{c4-sec:small}. The preliminary splits satisfy the same
approximation and compatibility properties used there, also when
\(d\) is an atom. The argument for persistence of the recorded
atoms uses only that they remain atoms in every subsequent
finite stage. For complete inputs use the entire MacNeille
lattice at that limit: both approximations in each earlier
lattice exist by its completeness, and the orthomodularity
argument there applies verbatim. Property~\eqref{c4-eq:blocking}
persists by join density. Write \(M\) for the result.

\subsection{The finite part of Harding's construction}
In the subspace lattice of rational Euclidean three-space take
\[
 a=[1,0,0],\quad b=[-1,-1,1],\quad c=[0,1,0],\qquad
 p_n=[0,n+1,1]\quad(n\ge0),
\]
where brackets denote the generated line. The following are
Harding's terms \cite[Definition~2.1 and Lemma~2.2]{c4-Harding02}:
\begin{align*}
 f&=(b\vee(a'\wedge c'))\wedge(a\vee c),&
 g&=c\vee(b'\wedge c'),&
 h&=c\vee(a'\wedge c'),\\
 p_0&=a'\wedge b',&
 p_{n+1}&=(((p_n\vee f)\wedge g)\vee a)\wedge h .
\end{align*}
Indeed \(f=[1,1,0]\), \(g\) is the plane with equal first
and last coordinate, and \(h\) is the plane with first
coordinate zero. The intermediate line in \(g\) is
\([1,n+2,1]\), giving the recursion.

Use all these computations for \(1\le n\) up to the number
of recorded atoms, or for all \(n\ge1\) in the infinite case.
Here is how to use only finitely many points in the first case.
Keep every line used as a value or the complement of a plane
value in the indicated term calculations. For each required
join of distinct lines include the line perpendicular to both
and complete both orthogonality edges to rational orthogonal
triples. Include the analogous data for meets by duality.
For required line--plane incidences include the corresponding
orthogonality edges with their triples. Include an orthogonal
triple through any remaining isolated line, using a rational
perpendicular and a cross product. Take precisely the graph
edges of the selected triples. Include also the triple for
\(a,c\).

Every pair of distinct vertices has at most one common neighbour
by rational three-dimensional geometry. Use the signed OML
with these vertices as atoms, their complements as coatoms,
and \(u<v'\) just on edges. The existence of exactly one
triangle at each edge and the common-neighbour bound verify
the lattice laws and orthomodularity as in
\cite[Lemma~2.1]{c4-C3}. All required computations are preserved:
distinct lines have their prescribed common perpendicular
whenever their join is used, and omitted edges cannot turn
a nonincidence into an incidence.

Add the following triples of Harding's scaffold with new names
outside the displayed links:
\[
           (c,d,e),\qquad(e,r_n,s_n),\qquad(p_n,r_n,q_n).
\]
At this point \(q_n\) are labels to be identified with the
selected atoms of \(M\). The enlarged signed graph gives an
OML \(S\) of height three. For example it is a subgraph of
Harding's full graph \cite[Proposition~3.1]{c4-Harding02}, retaining
a triangle at each edge. The common-neighbour bound there
also follows since two distinct atoms in a height-three
lattice cannot have two different common upper coatoms.
No new vertex is adjacent to two distinct old rational
vertices. Also \(c\) is perpendicular to none of the \(p_i\)
and \(p_i\not\perp p_j\), by their coordinates. Thus in
particular \(e\) and an old rational vertex cannot have
both \(c\) and an \(r_i\) as common neighbours. Distinct \(q_i,q_j\) have graph distance greater
than three: their respective neighbours \(p_i,r_i\) and
\(p_j,r_j\) are distinct and have no edge across, since the
\(p_i,p_j\) are not perpendicular. In \(S\)
\[
            c=(a\vee e)',\qquad r_n=(p_n\vee e)',
                  \qquad q_n=(p_n\vee r_n)' .
\]
These follow from the unique common neighbours and \(a\perp c\).

\subsection{The union and the decoding}
Identify the \(q_n\) and their complements with the names
in \(M\). Take \(N\) to be the union over these points and
the bounds, with the union of the two orders, as in
\cite[Sec.~4]{c4-Harding02}. We give the checks also for selective
lists of atoms, with no atomicity requirement on all of \(M\).
The shared proper points are atoms and coatoms of the same
respective kinds in both summands. Their order in \(S\) is
contained in their order in \(M\). Thus the union is a partial
order with its natural antitone involution, since an intermediate
shared atom has only zero strictly below it and a shared coatom
has only one strictly above it.

Every existing join of \(M\) is unchanged. An upper bound in
\(S\setminus M\) can bound only shared elements of \(M\),
and at most one shared proper element by the distance bound.
Every pair in \(S\setminus M\) retains its join from \(S\),
since all comparisons directly involving these exclusive points
are in \(S\). For \(x\in S\setminus M,\ y\in M\), a proper
upper bound for \(x,y\) with \(y\ne0\) is unique if it exists.
Indeed if \(x\) is a coatom or \(y\) a shared coatom this
is immediate. Otherwise \(x\) is an atom of \(S\).
Every proper common upper bound must be a coatom \(v'\) of
\(S\). At most one such coatom can be shared by the distance
bound. An exclusive one requires \(y=q_i\), with \(q_i,v\)
adjacent. Two exclusive ones would contradict the common-neighbour
bound. If there were also a shared one \(q_j'\), the path
\(q_i,v,x,q_j\) in \(S\) would give \(i=j\), impossible
since \(q_i\not\le q_i'\). This proves existence of binary
joins. Every comparison comes from one of the two summands.
For \(x<y\) in a summand, its nonzero lower bound for
\(y,x'\) survives in the union, proving orthomodularity.

Families containing any point of \(S\setminus M\) have a join
by taking a maximal finite partial join involving that point.
Its upper interval has finite height because it lies above
an exclusive point of \(S\). The other joins were treated in
\(M\). The height of \(N\), if finite, is the height of \(M\):
a chain cannot contain exclusive points from both summands,
and the only added comparisons within \(S\) are from atoms
to coatoms.

Define the following terms with inputs \(X,Y,Z\).
Substitute \(X,Y,(X\vee Z)'\) in the expressions for \(p_n\).
Use
\[
            Q_n=(p_n\vee(p_n\vee Z)')',\quad
            B_k=Q_{2k-1}\vee Q_{2k},
\]
and
\[
  V_i=(B_{4i-3}\wedge B_{4i-2})\vee
               (B_{4i-1}\wedge B_{4i}),\qquad T_i=V_{5+i}.
\]
At \(x=a,y=b,z=e\), the calculations of the rational terms,
the recovery of \(c\), and the two joins for each \(q_n\)
have only exclusive arguments in \(S\), or bounds, so are
unchanged. Thus \(Q_n=q_n\), and joins and meets in \(M\)
recover all the listed elements, including the five fixed ones.
This defines the same terms regardless of the length of the
list.

Finally each \(u\in S\setminus M\) has at most one proper
shared upper bound, necessarily a coatom \(q_n'\).
The anchor sides \(h_j,h_j'\) are nonshared because neither
is an atom or a coatom. A failure of \eqref{c4-eq:blocking}
for \(u\) therefore requires \(q_n\) below one of
\(h_j,h_j'\), possible for at most one \(j\), since
sides from different added Boolean algebras meet at zero.
Thus each nonzero element of \(N\) satisfies
\eqref{c4-eq:blocking} for some \(j\).

In a subortholattice containing the three indicated generators,
a nonidentity congruence identifies two distinct comparable
elements by taking a join, hence identifies a nonzero orthogonal
difference \(u\) with zero. The displayed property then
identifies both \(h_j\) and \(h_j'\) with one. This is the
universal congruence. The subortholattice contains the indicated
chain through \(d_1,h_1,d_3\), finishing the proof of
Theorem~\ref{c4-thm:ternary}.
\hfill\(\square\)

\subsection{Consequences for the host question}
\begin{corollary}\label{c4-cor:three}
For either \(S\) or \(C\), the term problem in
Theorem~\ref{c4-thm:equiv} on finite or countable diagrams
can be restricted to three fixed variables, simultaneously
for both classes. On finite input one equation and one
nonzero term in those variables suffice. This restricted
satisfiability problem is lightface \(\Sigma^1_1\)-hard
and the corresponding implication validity problem is
\(\Pi^1_1\)-hard. For the reduced instances the targets may further
be required to be simple and generated by the three elements using the specified
join arity and orthocomplement. For finite tests with at
most two variables the unrestricted \(S,C\) questions
are decidable and give the same answers as finite targets.
\end{corollary}
\begin{proof}
Pass to equations with a single mark by Lemma~\ref{c4-lem:single},
substitute \(T_i\) for every variable, and for a finite
list combine equations \(r=s\) by setting the join of
all \(\pi_{s'}r\vee\pi_{r'}s\) equal to zero.
Any solution gives an original assignment by evaluating
the terms, and any old assignment extends by
Theorem~\ref{c4-thm:ternary}. Take the least subortholattice
containing the three elements and closed under the required
joins in \(N\), which remains simple and has all those joins.
The hardness assertion follows from \cite[Theorem~5.1]{c4-C3}
and Theorem~\ref{c4-thm:equiv}.

Recall the two-generator computation
\cite[Theorem~4.5]{c4-HW}. The commutant of one element is the
product of its two intervals by the component map, as
verified in Section~\ref{c4-sec:scquotient}.
For two generators \(x,y\) take the four intersections of
one of \(x,x'\) with one of \(y,y'\). They are pairwise
orthogonal, and their join commutes with both generators.
On this join their restrictions lie in the Boolean algebra
of the four cells. In the complementary interval all four
intersections vanish. The restrictions and their relative
complements there, with the bounds, form an OML of at most
six elements by De Morgan duality. Hence the generated
subortholattice has at most \(16\cdot6=96\) elements.
This familiar finiteness argument allows a bounded table search.
\end{proof}

In particular, for any nonsingleton countable OMP admitting a host of
the required kind in either mode, the images in one such
host constitute a list to which Theorem~\ref{c4-thm:ternary}
applies directly. They are all finitary terms of the three
selected elements in a simple host generated using the
specified joins. The size of an arbitrary complete host
generated in this sense is not bounded by this argument.
A singleton OMP can only embed weakly in a singleton host,
since preservation of zero and orthocomplement forces zero
to equal one. That case is separate.

\begin{corollary}\label{c4-cor:finiteword}
Even for identities on three fixed variables the following
two classes are recursively inseparable:
identities valid in every OML, and identities falsified by
a finite simple OML of height exactly four generated by the
three values of the variables.
\end{corollary}
\begin{proof}
Apply the substitution of Theorem~\ref{c4-thm:ternary} to the
sixty-variable inseparability theorem
\cite[Theorem~1.1]{c4-Word}. A universally valid identity
remains universally valid. A counterassignment in a finite
OML of height four extends to one in a finite \(N\) of height
four. Take the ordinary finitary subortholattice generated by
\(x,y,z\). It is simple, still contains a chain of length
four and retains the counterassignment to the substituted
identity. A recursive separator would therefore separate
the original classes.
\end{proof}

In particular three variables suffice for undecidability of
validity over the finite OMLs, or over the countably complete
or complete OMLs. With at most two variables the same bounded
table argument applies. For general unrestricted validity the
three-variable result is already
\cite[Corollary~11.3]{c4-Word}. The extension of finite assignments
and control of height, with a simple generated witness, are the
extra assertions used here. No such reduction to three variables
in Hilbert lattices follows from this proof.

\section{The MacNeille test on computable lattices}
\label{c4-sec:MN}

Here the input is a bounded OML \(D\), with its binary lattice
operations, and the test concerns the MacNeille completion
\(\widehat D\) of \(D\) itself. This differs from the
MacNeille completion of the address lattice \(L_P\) constructed
from the weak operation table of a poset \(P\). Even when \(P\)
is already a lattice, there is no identification of \(L_P\) with
\(P\) in the present argument.

\begin{theorem}\label{c4-thm:MN}
On computable presentations of countably infinite OMLs,
orthomodularity of the MacNeille completion is lightface
\(\Pi^1_1\)-complete. Every output of the lower-bound reduction
can be promised a bounded ortholattice embedding in a complete
OML. In addition either of the following promises can be imposed:
\begin{enumerate}
\item The input is locally finite with an order-reflecting weak
embedding in a powerset algebra.
\item The input is simple and generated by three specified
elements under the finitary operations.
\end{enumerate}
The two additional promises are separate.
\end{theorem}

To see the upper bound, recall the bipolar obstruction of
\cite[Sec.~5]{c4-C2}. Failure means that there are \(p,q\in D\)
and two subsets \(U,W\) such that
\begin{equation}\label{c4-eq:MNobs}
\begin{gathered}
 p\not\perp q,\quad p\perp U,\quad q\perp W,\quad U\perp W,\\
 \forall t\in D\quad(t\perp U\cup W\ \Longrightarrow\ t=0).
\end{gathered}
\end{equation}
Here relations to a set hold on every member.
This is existential over reals with arithmetic tests.
For completeness, if \(\widehat D\) is orthomodular,
the joins of \(U,W\) there are orthogonal with join one by
density, hence complementary, a contradiction.
Conversely take \(A<B\) there with \(A'\wedge B=0\).
Choose \(p\in D\) below \(B\) and outside \(A\), then
\(q\le A'\) in \(D\) with \(p\not\perp q\), using density.
Take \(U=D\cap[0,B']\), \(W=D\cap[0,A]\).

\subsection{A reduction with locally finite outputs}
We use the Kalmbach construction as in
\cite[Sec.~1]{c4-Harding91}. For a nontrivial bounded lattice \(P\),
\(K(P)\) has as elements the finite strictly increasing even
chains, including the empty chain. Read consecutive pairs
starting with the first two entries as closed intervals of
positive length. Order by requiring each interval of the
smaller chain to be contained in an interval of the larger.
Complement toggles the two bounds. This is an OML. If \(Q\)
is a bounded sublattice of \(P\), then \(K(Q)\) is a
subortholattice of \(K(P)\)
\cite[Eq.~(1.12)]{c4-Harding91}. By
\cite[Proposition~2.1 and Corollary~2.1]{c4-Harding91},
\(K(P)\) always has a bounded ortholattice embedding into
a complete OML, and \(\widehat {K(P)}\) is orthomodular
exactly under the following condition:
\begin{quote}
For any intersections \(X,Y\) of closed intervals in \(P\)
with \(\varnothing\ne X\subsetneq Y\), there are \(u<v\)
in \(Y\) with \(u\) an upper bound of \(X\) or \(v\) a
lower bound of \(X\).
\end{quote}
In particular this holds for a complete \(P\), where
nonempty intersections are themselves closed intervals.

Start with a computable linear ordering \(I\) on
\(\mathbb N\). Well-ordering of such inputs is the classical
lightface \(\Pi^1_1\)-complete problem, equivalently obtained
by ordering recursive trees by the Kleene--Brouwer order,
padding with a copy of \(\omega\) for infinite domain.
In that order an extension precedes its prefix, with siblings
ordered by their natural numbers. A path descends strictly.
Conversely in a strictly descending list of nodes the first
entry eventually exists and stabilizes, since it can only
decrease once present. Repeat on the tails to obtain a path.
Together with completeness of recursive tree ill-foundedness
as used in \cite[Sec.~3]{c4-C3}, this gives the stated reduction.
Form
\[
       J=\omega+\sum_{i\in I}\omega+1,\qquad
       P=J\times\{0,1\},\qquad D=K(P),
\]
using lexicographic sums and the product lattice.
If \(I\) is well-ordered then \(J\) is a well-order with
top, so \(P\) is complete.

Otherwise take a strictly decreasing sequence \(i_n\) in \(I\).
Let \(A\) consist of the first \(\omega\) and every full block
whose index is below all \(i_n\). Its complement \(B\) has
no least element since the starts of the \(i_n\) blocks are
coinitial there and strictly decrease. The nonempty initial
segment \(A\) has no greatest element. Thus the following two
subsets are intersections of closed intervals:
\[
 X=A\times\{0\}
     =\bigcap_{b\in B}[0_P,(b,0)],\qquad
 Y=A\times\{0,1\}
     =\bigcap_{b\in B}[0_P,(b,1)] .
\]
Here \(X\subsetneq Y\) and \(X\) has no upper bound in \(Y\),
while its least element is the bottom of \(P\). Harding's
condition fails.

The construction is uniform. Close any finite set of endpoints
under the bounds and lattice operations in \(P\), using the
finite product of their coordinate sets with bounds adjoined.
In this finite lattice compute the even-chain operations by table
search. They agree with the full ones by the sublattice property.
This proves local finiteness and computability. Standard increasing
enumeration of valid natural-number syntax codes, without repeats,
gives domain \(\mathbb N\).

For the powerset promise recall the two-valued states for the
Kalmbach construction \cite[Proposition~3.2(iv)]{c4-Harding91}. A monotone
bounds-preserving map \(h:P\to 2\) tests whether the chain has
a pair \([r,s]\) with \(h(r)=0,h(s)=1\). On a common chain
this is a Boolean evaluation at the unique cut of the finite
list of endpoints with both bounds included. Orthogonal
elements have their endpoints on such a common chain, with
disjoint intervals except for possible common endpoints.
Thus the test preserves the weak operations.
If one interval \([r,s]\) of a chain is contained in none
of the consecutive pairs \([a_j,b_j]\) of a second chain,
put \(h=1\) on the upset generated by \(s\) and all \(a_j\)
with \(s\le b_j\), and zero elsewhere. It excludes \(r\),
and membership of \(b_j\) implies membership of \(a_j\):
when \(a_k\le b_j\) one has \(k\le j\).
This gives the required failure of comparison. Taking these
tests as coordinates proves the first promise.

\subsection{Passing to three generators}
Apply the construction of Section~\ref{c4-sec:three} to \(D\)
with the following choice of its list. Begin with the indicated
anchors and successively arrange to list every element of every
finite stage of the construction of \(M\). Use the direct union
before attaching \(S\). For example at step \(n\) schedule the
\(k\)-th element in the enumeration of stage \(s\), where
\((s,k)\) is the \(n\)-th pair in diagonal order starting at
zero, so \(s\le n\). Stage zero here follows the anchor codes,
and one step means the finite set of splits for one entry.
For the rational part take exactly the subortholattice generated
by \(a,b,c\) in the rational three-space lattice. It contains
all \(p_n\). The proof of the decoding now gives every member
of \(M\), every rational entry and all added vertices of the
scaffold from \(a,b,e\), using also \(d=(c\vee e)'\)
and \(s_n=(e\vee r_n)'\). The union \(N\) is simple.

This step is effective. In \(J\) a cover is exactly a successor
step within a copy of \(\omega\). Covers in \(P\) therefore
have a decidable test, and the atoms of \(D\) are exactly
one-pair chains for covers. At each section step a new element
is an atom precisely when its first coordinate is zero.
An old atom loses this property just if it is itself split.
Thus every scheduling and atom test at a finite stage is
computable. Use tags for each new point, recording its stage,
support and factor coordinates. A finite-stage enumeration
without repetitions is computable by using these tags in
addition to the original elements. In the union two elements
can be compared and combined at a common finite stage.
The names of \(q_n\) and their complements can be recognized
from these tags, since each is new at its recorded split.

The rational part can be enumerated without repetitions by
closing the three lines under terms, with equality and
operations computed by rational elimination. It is infinite
by the formula for \(p_n\). The family of special lines
\(p_n\), \(n\ge1\), is decidable from rational coordinates.
Thus order, common-neighbour tests and operations in the
scaffold are computable: use the rational operations on
the rational part. For \(e\) and a rational vertex \(w\)
the only possible common neighbours are \(c\) if \(w\perp c\),
\(d\) if \(w=c\), and \(r_n\) if \(w=p_n\) for some \(n\ge1\).
All are decided by the coordinates. Every other mixed pair
of distinct vertices has at least one finite neighbour list
and membership in the other is decidable.
For an exclusive vertex of \(S\), its possible shared proper
upper bound is computable, since the only neighbours of \(q_n\)
are \(p_n,r_n\). This yields the mixed join algorithm of
Section~\ref{c4-sec:three}, testing also the original \(S\)-join
when the second member is shared. One can reindex the resulting
countable infinite list onto \(\mathbb N\) uniformly.

Here are the two preservation checks. Given any embedding of
\(D\) as a bounded ortholattice in a complete OML, carry out
the same horizontal sum and the very same sequence of section
splits on the larger base. Use the images of the designated
supports even if a support is no longer an atom there.
The old construction embeds stage by stage. Indeed a section
step adds exactly the points \((t,i)\) described above, with
lower and upper approximations \(t,t\oplus d\). The old
coordinate map on \(t,d\) preserves these and the product
operations. For an old \(w\) and a new \((t,i)\), their
join is \((w\vee t,i)\) if \(w\le d'\), and
\(w\vee t\vee d\) otherwise. This proves preservation of
the mixed joins as well.
Take the complete limit of the larger stages as in
Section~\ref{c4-sec:small}. All the designated \(q_n\) remain
atoms there. Paste the same \(S\) at those atoms. This
produces a complete OML containing \(N\) as a bounded
ortholattice, by the mixed join description. If the initial
embedding is join dense, the final one is too. At each
section a new point is a join of a new tagged atom and a
point from the previous stage. At the limit use density
of the union, and all the added scaffold points are present
on both sides. Hence if \(\widehat D\) is orthomodular we
can start with it and obtain a complete ortholattice with
\(N\) join dense, thus also meet dense. It is the MacNeille
completion of \(N\).

Conversely suppose \eqref{c4-eq:MNobs} holds in \(D\).
Every nonzero element of \(M\) has a nonzero upper
approximation in \(D\), by composing finitely many
approximations. In the initial horizontal sum round new
proper elements up to one. A common orthogonal in \(M\)
would therefore give one in \(D\) by rounding up against the
old complementary bounds. An exclusive nonzero element of
\(S\) cannot be orthogonal to a nonzero element of \(D\):
no proper element of \(D\) is shared with \(S\), and
orthogonality to one is impossible. Since \(U\cup W\)
contains a positive member, the obstruction persists in
\(N\). This proves the converse and Theorem~\ref{c4-thm:MN}.
\hfill\(\square\)

The examples can thus be highly constrained algebraically
while admitting a separate complete extension on both sides
of the complexity test. They do not settle orthomodularity
of the MacNeille completion of an infinite-rank free OML.

\section{Lifting small diagrams through a join-preserving quotient}
\label{c4-sec:scquotient}
We use the projection orbit of \cite[Sec.~3.3]{c4-P1} to
restrict lifted values to a common interval.
\begin{proposition}\label{c4-prop:scquotient}
Let \(\kappa\) be an infinite cardinal. Suppose that \(C\) has
all joins of size at most \(\kappa\), and \(q:C\to S\) is a
surjective bounded ortholattice homomorphism of OMLs preserving
those joins. For every finitary subortholattice \(A\) of \(S\)
generated by at most \(\kappa\) elements, there exists \(e\in C\)
with \(q(e)=0\) and a bounded ortholattice embedding
\[
             j:A\longrightarrow[0,e']_C,\qquad q\circ j=\iota_{A,S}
\]
where \(\iota_{A,S}\) denotes the inclusion of \(A\) in \(S\).
In particular every assignment to at most \(\kappa\) variables
in \(S\) lifts to the interval with all its finitary equations
and failed comparisons intact.
\end{proposition}
\begin{proof}
Choose lifts \(c_i\) of a generating list for \(A\). There are
at most \(\kappa\) pairs of finitary terms over this list.
For every pair \(s,t\) equal on the given generators in \(S\)
evaluate terms at the lifts and form the element of \(C\) given by
\[
                   \pi_{t'}s\vee\pi_{s'}t .
\]
Its \(q\)-image is zero. Let \(d\) be the join of all these
elements. Let \(e\) be the join of \(w(d)\) over all finite
words \(w\) in the projections \(\pi_{c_i}\), including the
empty word. Both joins have at most \(\kappa\) entries, so
\(q(e)=q(d)=0\). Adjoining a letter on the left gives
\(\pi_{c_i}e\le e\), by preservation of joins. Consequently
all the \(c_i\) commute with \(e\).

The commutant of \(e\) decomposes as
\([0,e]\times[0,e']\) under the two meets with \(e,e'\).
Indeed each element of the commutant is the orthogonal sum
of these two components. The interval law recovers them from
such a sum, joins are componentwise by associativity, and
componentwise relative complementation gives the global
orthocomplement by orthogonality and unit sum. Hence the terms
at the lifts still commute with \(e\), and taking the \(e'\)
component respects all finitary operations with relative bounds.
Every displayed difference is at most \(e\). Its \(e'\) component
is zero, proving equality of the corresponding term values there.
The resulting map on \(A\) is well defined and a homomorphism.
Since \(q(e')=1\), applying \(q\) recovers every original value.
\end{proof}

For \(\kappa=\aleph_0\) and complete \(C\), the interval is
complete. Thus a countable term diagram realized in such a
countable-join-preserving quotient already has a complete target.
This use of the quotient hypothesis gives no representation
of an arbitrary countably complete OML as such a quotient.

\section{Relations and unbounded fixed-point iterations in OMLs}
\label{c4-sec:scfix}
We give an explicit construction for the distinction between a
fixed point inside a prescribed host and one in a larger complete
host. We use the standard monotone iteration from the bounds.
The point here is its realization by one fixed finitary OML
term. All constructions use set-sized carriers.

\subsection{Simultaneous horizontal alternatives on orthogonal intervals}
\begin{lemma}\label{c4-lem:scalternatives}
Let \(L\) be a complete OML, and let \((d_i)_{i\in I}\) be a
partition of its unit into nonzero orthogonal elements.
Write \(D_J=\bigvee_{i\in J}d_i\) for \(J\subseteq I\).
There is a complete OML \(E\) containing \(L\) as a complete
subortholattice and an element \(p\in E\) such that for every
old \(y\in L\),
\begin{equation}\label{c4-eq:alternative}
         \pi_p y\vee\pi_{p'} y
                =D_{\{i\in I:y\not\perp d_i\}}.                 
\end{equation}
If \(L\) is atomistic and no \(d_i\) is an atom, then \(E\) is
atomistic. If \(L\) and \(I\) are finite then \(E\) is finite.
\end{lemma}
\begin{proof}
Use triples \((x,S,\epsilon)\) with \(S\subseteq I\),
\(x\in L\), \(x\le D_S'\), and
\(\epsilon:S\to\{+,-\}\). Identify \(L\) with the triples
having empty \(S\). Set
\[
\begin{split}
 (x,S,\epsilon)\le (y,T,\eta)\quad\Longleftrightarrow\quad&
 x\le y,\quad \epsilon|_{S\cap T}=\eta|_{S\cap T},\\
 &D_{S\setminus T}\le y .
\end{split}
\]
An index on the left must survive with its sign on the right
or be covered by the old component there. Once covered, it
stays covered under any further comparison and cannot reappear
with a sign, since the \(d_i\) are nonzero. These observations
give transitivity and antisymmetry. The bounds are the old ones.
Use the involution
\[
 (x,S,\epsilon)'=((x\vee D_S)',S,-\epsilon).
\]
It squares to the identity by the interval law at \(D_S\).
For the comparison in the order display,
\(x\vee D_S\le y\vee D_T\) and
\(D_{T\setminus S}\le (x\vee D_S)'\). These give antitonicity.

For an arbitrary family of triples let \(X\) be the join of
its old components. For each index collect all signs occurring
at that index. Let \(K\) be the indices carrying both signs,
together with the indices carrying a sign and satisfying
\(d_i\not\perp X\). Keep the unique sign on each remaining
index with a sign, say on \(U\) with sign function \(\rho\).
The join is
\[
                         (X\vee D_K,U,\rho).
\]
The old component is orthogonal to \(D_U\), and the triple
is an upper bound. Any upper bound has old component at least
\(X\), so cannot retain a sign at an index in \(K\). It must
cover all of \(D_K\) in that component. This also proves
leastness at every index in \(U\), by the displayed order.
Thus arbitrary joins exist and all old joins are preserved.
The involution supplies meets. The join of a triple and its
mate is one, giving the ortholattice laws.

For comparable triples as above put
\(A=S\setminus T,\ B=T\setminus S\) and
\(h=y\wedge(x\vee D_A)'\).
The old orthomodular law gives
\(y=x\oplus D_A\oplus h\).
The triple with old component \(h\), index set \(A\cup B\),
and signs \(-\epsilon\) on \(A\) and \(\eta\) on \(B\)
is defined since \(h\perp D_A,D_B\). It lies below
\((x,S,\epsilon)'\), using \(D_B\le (x\vee D_S)'\) and
\(h\perp D_{S\cap T}\). Its join with \((x,S,\epsilon)\)
is \((y,T,\eta)\) by the join formula. This proves
orthomodularity.

Take \(p=(0,I,+)\) with constant positive sign.
For \(y\in L\) put \(J=\{i:y\not\perp d_i\}\), so that
\(y\le D_J\) by \(D_{I\setminus J}'=D_J\).
Then \(p'\vee y=(D_J,I\setminus J,-)\). Meeting with \(p\)
gives exactly \((0,J,+)\) by the order. Interchanging signs
gives the other component of \eqref{c4-eq:alternative}, and the join formula proves \eqref{c4-eq:alternative}.
The triples \((0,\{i\},\pm)\) are atoms. If no \(d_i\) is an
atom, no such triple lies below an old atom, so all old atoms
remain atoms. Every triple is the join of its old component
and the indicated new atoms. This proves the atomistic claim.
Finiteness follows directly from the description of the carrier.
\end{proof}

\subsection{One finite term for relational images}
\begin{theorem}\label{c4-thm:screlation}
For any family of binary relations \((R_h)_{h\in J}\) on a
nonempty set \(I\), there is a complete atomistic OML \(E\)
containing a copy \(X\mapsto D_X\) of the powerset of \(I\)
as a complete Boolean subortholattice. It has parameters
\(p,a_h,b_h,g_h\) with the following property. The same term
for each \(h\),
\[
  T_h(x)=\pi_p z_h(x)\vee\pi_{p'}z_h(x),\qquad
  z_h(x)=\pi_{b_h}\pi_{g_h}\pi_{a_h}x ,
\]
takes every input in \(E\) into this Boolean copy, and
\[
              T_h(D_X)=D_{\{v:\exists u\in X,\ uR_hv\}} .
\]
Each \(T_h\) preserves arbitrary joins. For finite \(I,J\)
one obtains a finite OML.
\end{theorem}
\begin{proof}
Take the edge set \(W=\{(u,h,v):uR_hv\}\).
For each edge use a copy of the six-element height-two OML
\(M=\{0,1,r,s,g,g'\}\), with \(r'=s\) and with distinct
proper elements incomparable. In particular \(\pi_g r=g\)
and \(\pi_s g=s\). For each vertex also use a four-element
Boolean algebra \(B\). Begin with the complete atomistic OML
\[
                         L=B^I\times M^W .
\]
For a vertex \(i\), let \(d_i\) have unit in its own Boolean
coordinate and zero in all other Boolean coordinates.
At edge \((u,h,v)\) give it the join of \(r\) if \(u=i\)
and \(s\) if \(v=i\), taking zero if neither applies.
A loop therefore contributes one to its vertex.
These \(d_i\) form an orthogonal unit partition and none is an
atom because of the Boolean coordinate. Their sums \(D_X\)
give the claimed complete Boolean copy, by componentwise
operations on the two coordinate directions of each edge.
Apply Lemma~\ref{c4-lem:scalternatives} to obtain \(E,p\).

Use old elements \(a_h,b_h,g_h\) which have respective values
\(r,s,g\) at edges of colour \(h\), and zero everywhere else.
Every element of \(E\) below \(b_h\) is old, since a signed
index there would require \(d_i\le b_h\), impossible at the
Boolean coordinate of \(i\). Hence \(z_h(x)\) is old even for
new inputs, and \eqref{c4-eq:alternative} proves the range assertion. For \(D_X\)
the three projections have successive values \(r,g,s\)
at precisely those edges of colour \(h\) with source in \(X\).
All other final coordinates are zero. The resulting element
is nonorthogonal to \(d_v\) precisely when a selected edge
ends at \(v\). This proves the formula. Preservation of joins
follows from the projection adjunction and the fact that
pointwise joins of join-preserving maps preserve joins.
\end{proof}

\subsection{Exact lengths of both transfinite iterations}
Take a single relation, write \(T\) for its term, and use an
additional parameter \(u\). The fixed finitary term
\begin{equation}\label{c4-eq:H}
             H(x)=\bigl(u\wedge T(x')'\bigr)
                    \vee\bigl(u'\wedge T(x)\bigr)               
\end{equation}
is monotone in every OML as a function of \(x\).
When \(u=D_U\), its values in the preceding construction are
in the Boolean copy. On that copy, a vertex in \(U\) belongs
to the output exactly when all its predecessors belong to
the input. At a vertex outside \(U\) at least one predecessor
must belong to the input.

\begin{theorem}\label{c4-thm:scrank}
For every nonzero ordinal \(\lambda\), the term \eqref{c4-eq:H} has a
realization in a complete atomistic OML with a unique fixed
point. Both iteration from zero by joins at limits and
iteration from one by meets at limits first stabilize at
\(\lambda\). For \(\lambda>\omega\) this map fails to preserve
both the join of a countable increasing chain and the meet of
a countable decreasing chain.
\end{theorem}
\begin{proof}
Use two disjoint copies \(U,V\) of \(\lambda\), with the
strict order in each copy as the only directed edges.
On the Boolean copy denote sets by the pair of their index
sets in \(U,V\). For \(\xi\le\lambda\) the lower and upper
iterates at \(\xi\) are, respectively,
\[
               (\xi,\varnothing),\qquad
               (\lambda,\lambda\setminus\xi).
\]
Here ordinals denote their sets of predecessors. The first
component of the lower iterate adds exactly the next available
ordinal by the universal test, and the second component of
the upper iterate deletes exactly the least remaining ordinal
by the existential test. The other two components stay fixed.
Unions and intersections give the limit formulas.
The iterates agree at \(\lambda\) and no earlier step on
either side is stationary. Every fixed point lies between
the two iterates at every stage, by monotonicity.
When \(\omega<\lambda\), applying \(H\) to the limit at
\(\omega\) gives the distinct iterate at \(\omega+1\),
whereas taking the limit of the images of the finite stages
still gives the iterate at \(\omega\), on each side.
\end{proof}

\subsection{No internal fixed point at any prescribed join arity}
\begin{theorem}\label{c4-thm:scnofix}
For every infinite cardinal \(\kappa\) there is a
\(\kappa\)-join OML \(S\) and an interpretation of the finite
parameter list of \eqref{c4-eq:H} in \(S\) such that \(H\) has no fixed
point in \(S\). Yet \(S\) embeds as a bounded ortholattice
in a complete atomistic OML, preserving all joins of size at
most \(\kappa\). There \(H\) has a unique fixed point. One may
take \(S\) generated by the parameters under orthocomplement,
the bounds and joins of size at most \(\kappa\).
\end{theorem}
\begin{proof}
Let \(\Lambda\) be the initial ordinal of \(\kappa^+\).
Use two layers \(U,V\), with vertices
\(U_i^+,U_i^-,V_i^+,V_i^-\) at each \(i<\Lambda\).
Use exactly the following edges, with \(\pm\) denoting both
target choices in the display.
\[
\begin{array}{lll}
 V_j^+\longrightarrow U_i^\pm & (j<i), &
 V_i^-\longrightarrow U_i^-,\\
 U_j^-\longrightarrow V_i^\pm & (j<i), &
 U_i^+\longrightarrow V_i^+ .
\end{array}
\]
Use Theorem~\ref{c4-thm:screlation} with this one relation and
\(u=D_U\). A fixed point in the complete \(E\) is in the
Boolean copy. It must contain precisely all vertices with a
plus superscript. Indeed suppose this is known below \(i\).
Every predecessor of \(U_i^+\) belongs, and no predecessor
of \(V_i^-\) belongs. These two decisions respectively
include \(V_i^+\) and exclude \(U_i^-\) via the two edges
at the same index. This proves necessity by induction
and the indicated set satisfies both tests.

We construct a subortholattice of \(E\) omitting this point.
For \(\beta<\Lambda\) give each vertex of index less than
\(\beta\) its own type. For the remaining vertices use just
two types, recording the layer \(U\) or \(V\).
An element \((x,S_0,\epsilon)\) in the construction of
Lemma~\ref{c4-lem:scalternatives} satisfies the condition at
\(\beta\) if
\begin{itemize}
\item its Boolean coordinate at a vertex and its auxiliary
symbol there (absent, positive or negative, according to
\(S_0,\epsilon\)) depend only on the vertex type,
\item its \(M\)-coordinate at an edge depends only on the
ordered pair of source and target types.
\end{itemize}
The auxiliary symbol here is independent of the superscript
used in naming a vertex. The condition persists at larger
cutoffs. Let \(S_*\) consist of all elements satisfying this
condition at some \(\beta<\Lambda\).
All parameters of \eqref{c4-eq:H}, including the three edge parameters
and \(p\), satisfy the condition at zero, as do the bounds.
The complement formula in the lemma preserves the condition
at the same cutoff, since \(D_{S_0}\) is computed from the
membership of each vertex, or of the two ends of an edge,
in \(S_0\).

For a family of size at most \(\kappa\) in \(S_*\), choose
a common cutoff \(\beta<\Lambda\) using
\(\mathrm{cf}(\Lambda)>\kappa\). In the join calculation of
Lemma~\ref{c4-lem:scalternatives}, the old join \(X\) satisfies
the coordinate conditions at \(\beta\) and the sets of
occurring auxiliary signs depend only on types there.
We claim that the truth of \(X\perp d_v\) depends only
on the type at \(\beta+1\).
This test uses the Boolean coordinate of \(v\), orthogonality
to \(r\) at all outgoing edges, and orthogonality to \(s\) at
all incoming edges. For vertices of a fixed layer with
index \(i>\beta\), the sets of neighbour types at cutoff
\(\beta\), separately for outgoing and incoming edges, are
identical. Outgoing edges reach only the high type in the
opposite layer and there is always such an edge.
Incoming edges to \(U\) include exactly the low vertices
\(V_j^+\) for \(j<\beta\) and at least one high vertex in
\(V\), using \(j=\beta<i\). For \(V\) the low vertices
are exactly \(U_j^-\) for \(j<\beta\), again with a high
predecessor. This proves the claim.

Consequently the set \(K\) of indices promoted to full
\(d_v\)'s and the remaining signs in the join formula
are determined at \(\beta+1\). The old component
\(X\vee D_K\) satisfies both coordinate conditions there.
As \(\beta+1<\Lambda\), the join in \(E\) belongs to \(S_*\).
Thus \(S_*\) is a \(\kappa\)-join subortholattice with these
joins preserved. The unique fixed point of \(E\) distinguishes
the plus and minus vertices of each layer arbitrarily far
out in the Boolean coordinates. It fails the condition at
every cutoff. This excludes a fixed point in \(S_*\).
Taking the subalgebra generated by the parameters under the
indicated operations inside \(S_*\) gives the last assertion.
\end{proof}

In fact the lower and upper iterations in \(E\) for this last
example both first stabilize at \(\Lambda\).
All earlier iterates belong to \(S_*\), since every ordinal
below \(\Lambda\) has cardinality at most \(\kappa\).
For each \(i<\Lambda\) the four decisions at \(i\) have
settled on both sides before \(\Lambda\). Take the supremum
of the earlier settling stages and apply the two successive
tests in the induction above. That supremum and the next
two stages are still below \(\Lambda\). The Boolean copy
computes the limits, proving the assertion.

The examples exclude a uniform ordinal bound on the two
iterations of this finite term, even for complete atomistic
hosts. The last example obstructs only an argument requiring
an internal fixed point. For a separation via this term
one would need the following stronger property. A
finitary parameter diagram realizable in a countably complete
OML would have to exclude a solution of \(H(x)=x\) in
\emph{every} complete realization of that diagram.
In the construction the ambient \(E\) already supplies such
a solution while preserving the entire finitary diagram of
the smaller algebra.

\section{Remaining questions and verification}
The target question for abstract hosts has a negative
answer in the direction \(A\) to \(S\) by \cite{c4-C2}, hence
also in the direction \(A\) to \(C\). The extra step from
\(S\) to \(C\) fails on countable inputs by C5. On finite inputs the first
unproved implication can be written with fixed variables as
follows. For all finitary terms \(a,b\) on three letters,
does a countably complete realization of \(a=0,\ b\ne0\)
always give some complete realization of those same tests?
The reductions prove its equivalence to the finite lifting
question. C5 sharpens the bounds of Section~1 for countable inputs.

For individual MacNeille completions the exact result in
Section~\ref{c4-sec:MN} does not decide the completion of the
finitary incidence host from \cite{c4-P9}. In Theorem~\ref{c4-thm:MN} it is \(D\) that has another
complete host as a bounded ortholattice even on the negative
instances. In \cite[Theorem~6.1]{c4-C2} it is a finite \(P\)
that has an order-reflecting weak embedding in a finite
Boolean algebra. The associated \(L_P\) has no bounded
ortholattice embedding even in a countably complete OML,
so its own MacNeille completion fails orthomodularity.

\paragraph{Checks and limitations.}
The Lean~4 file \texttt{Transfer.lean} checks the
pair mark, meet recovery from an orthogonal remainder and a
zero meet, compatibility at joins, exclusion of a pair at
such a limit, and simplicity in the form of injectivity of
homomorphisms to nontrivial OMLs under an explicit anchor
hypothesis. The five reported declarations use no axioms.
The constructions providing their hypotheses, the complexity
arguments, and the fixed-point examples are mathematical
proofs outside that file. The Python supplement checks actual
finite orders for the decoder, the Kalmbach construction
and the relational term.

\paragraph{Status.}
AI assisted with the proofs and checks. No claim of priority or external peer review is made.

\clearpage
\renewcommand{\runningtitle}{Countable completeness versus completeness}
\fancyhead[R]{\small\sffamily\color{quiet}Supplement\enspace C5.0}
\setcounter{page}{1}
\renewcommand{\thepage}{D\arabic{page}}
\setcounter{section}{0}
\setcounter{equation}{0}
\setcounter{footnote}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{sup5.\arabic{section}}
\renewcommand{\theHequation}{sup5.\arabic{equation}}
\renewcommand{\theHtable}{sup5.\arabic{table}}
\renewcommand{\theHfigure}{sup5.\arabic{figure}}
\pdfbookmark[0]{C5 - Countable completeness versus completeness}{supplement5}

\thispagestyle{empty}
\noindent\textcolor{teal}{\sffamily\bfseries SUPPLEMENT C5}
\hfill{\sffamily 27 December 2026\quad C5.0}\par
\noindent\textcolor{teal}{\rule{\linewidth}{.7pt}}
\vspace{6pt}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{18.8}{23}\selectfont
Countable completeness versus completeness\\
in orthomodular embedding problems\par}
\vspace{7pt}
\noindent{\sffamily\large\color{teal}Branch selection and the complexity of weak embeddings\par}
\vspace{13pt}
\noindent{\sffamily\bfseries Joaquim Reizi Higuchi}\par
\noindent{\small\sffamily The Open University of Japan\ \(\cdot\)\ ORCID 0009-0006-1392-3770}\par
\vspace{12pt}
\noindent\textbf{Abstract}\par
\noindent
There is a computable countably infinite orthomodular poset
which embeds weakly in a countably complete orthomodular
lattice but in no complete one. Another computable example
gives the same separation for order-reflecting weak embeddings.
The maps preserve complements and finite orthogonal sums.
For every infinite cardinal \(\kappa\) there is even a simple
orthomodular lattice with all joins of size at most \(\kappa\)
which has no weak embedding in a complete one.
We prove these assertions using a marked diagram associated to
a closed relation. Complete realizability means that some
section is empty. Countably complete realizability means
that there is no total Borel selector. In the latter case
we construct a host from Borel sections of countable
lattices, modulo the sets on which a selector exists.
On computable countably infinite inputs the countably
complete problem is lightface \(\Pi^1_2\)-complete, and
the complete problem is lightface \(\Sigma^1_2\)-hard,
in both modes. The separation between these two targets
on finite inputs remains open here.
\par\medskip
\noindent{\small\textbf{Keywords.} Orthomodular poset, weak embedding,
countable completeness, Borel uniformization, analytical hierarchy.}
\par\smallskip
\noindent{\small\textbf{2020 Mathematics Subject Classification.}
06C15, 03G12, 03D35, 03E15.}
\section{The two target classes}
In Problem~9 Harding and Wang \cite[Sec.~5, p.~13]{c5-HW}
ask, \textquotedblleft When can an omp be embedded into an oml?\textquotedblright{}
For arbitrary abstract orthomodular lattices (OMLs),
the incidence kernel and induced comparison relation of
\cite[Theorem~1.1]{c5-P9} give the two tests.
Here we ask for additional joins in the target.
Classical ZFC and set-sized carriers are understood.
A bounded orthomodular poset (OMP) has an antitone involution
\(x\mapsto x'\), \(x\vee x'=1\), joins
\(x\oplus y=x\vee y\) whenever \(x\perp y\), meaning
\(x\le y'\), and \(y=x\oplus(y\wedge x')\)
whenever \(x\le y\). In an OML all binary joins and meets exist.
A weak morphism preserves orthocomplement, orthogonality and
finite orthogonal joins, including zero. It preserves order
by orthogonal difference. Write \(E_m^X(P)\) for existence
of an embedding of \(P\) with mode and target as follows.
\[
\begin{array}{cl@{\qquad}cl}
 W&\text{injective weak morphism}&A&\text{any OML}\\
 R&\text{as in }W\text{ and reflecting order}&
 S&\text{countably complete OML}\\
 && C&\text{complete OML}
\end{array}
\]
No infinite joins of \(P\) need be preserved. A bounded
ortholattice embedding between OMLs additionally preserves
both binary lattice operations. Height counts strict
steps in chains. A two-valued state is a weak morphism to
the two-element Boolean algebra \(2\). A simple OML is
nontrivial with just the equality and universal congruences.

\paragraph{Which implications fail.}
Already on finite inputs there is a separation
\(E_R^A(P)\land\neg E_W^S(P)\) by
\cite[Theorem~2.1]{c5-C2}. This leaves a question about
an intermediate target. For any given source, if some
countably complete host works, must some complete one work?
Here we prove the following.
\begin{theorem}\label{c5-thm:first}
For each mode \(m\) there is a computably presented
countably infinite \(P_m\) such that
\[
       E_m^S(P_m)\quad\text{and}\quad\neg E_m^C(P_m).
\]
In mode \(W\) the source may have height three and admit
a two-valued state. In mode \(R\) the source may admit a
weak embedding into a Boolean algebra.
\end{theorem}
Theorem~\ref{c5-thm:separate} proves this by an effective
diagonal argument. Section~\ref{c5-sec:eval} gives a direct
example with an explicit countably complete model.
The two sources serve different purposes. In particular
\(P_R\) has a weak complete host, since any Boolean algebra
embeds in a powerset. Neither conclusion requires a failure
of one particular completion. The negative statements
exclude \emph{all} hosts of the indicated type.

The construction also yields countably complete OMLs which
as OMPs have no weak embedding into a complete OML, a fortiori
no bounded ortholattice embedding. These sources are uncountable.
For the stronger signature the unrestricted source question
is Harding and Wang's Problem~1 \cite{c5-HW}, with a negative answer
in \cite[Theorem~4.1 and Corollary~4.2]{c5-P1}. The additional
hypothesis of countable completeness of the source changes the
issue. Every countable countably complete OML is complete.

\subsection{The two tests on a closed relation}
Fix a rooted tree \(T\) of finite strings of pairs in
\(2\times\mathbb N\). Write \([T]\) for the pairs of infinite
strings whose every common-length prefix lies in \(T\).
The diagram \(\mathcal D_T\) of Section~\ref{c5-sec:centre}
uses countably many finitary equations and a single nonzero
test. Write \(S(T)\) and \(C(T)\) for marked realizability
in the respective classes. In terms of the closed set
\([T]\) the answers are
\[
\begin{aligned}
 C(T)&\ \Longleftrightarrow\
  \exists X\in2^\omega\quad [T]_X=\varnothing,\\
 S(T)&\ \Longleftrightarrow\
  \text{no Borel }f:2^\omega\to\mathbb N^\omega
                   \text{ has graph contained in }[T].
\end{aligned}
\]
The first equivalence uses transfinite deletion in a complete
Boolean centre. The second uses countable operations on
Borel sets and a quotient of sections by local selectability.
A familiar source of the gap is the impossibility of uniformly
evaluating every well-founded Borel expression by one Borel
function. Section~\ref{c5-sec:eval} uses this fact in a form
that follows by direct diagonalization.

\begin{center}
\small
\begin{tabularx}{.98\linewidth}{@{}Xcc@{}}
\toprule
Closed relation on \(2^\omega\times\mathbb N^\omega\)
     & \(S(T)\) & \(C(T)\)\\
\midrule
Some section is empty & Yes & Yes\\
All sections nonempty, no total Borel selector & Yes & No\\
Total Borel selector & No & No\\
\bottomrule
\end{tabularx}
\end{center}
For a fixed \(X\), the section is the branch space of a
rooted tree on the natural numbers. The underlying mechanism
of both tests is Theorem~\ref{c5-thm:wf}. An infinite branch
prevents a marked realization of the unguarded diagram for
that section already in a countably complete lattice. In the absence of such a branch even a countable
complete lattice of finite histories suffices.

\subsection{Inputs and previous reductions}
We use full finite tables, or computable presentations on
\(\mathbb N\) with decidable equality and order, specified
bounds, computable involution and computable orthogonal sum
on its decidable domain. Terms use the bounded ortholattice
signature. Diagrams allow lists of equations with marks
\(t\ne0\). A realization is a single assignment satisfying
all requirements in one nontrivial OML, as in \cite[Sec.~3]{c5-C4}. A prescribed nonzero mark already forces nontriviality.
A countable effective list
may be computably enumerable. Hardness uses computable
many-one reductions, with all outputs valid and satisfying
the indicated promises. The upper predicates on promised
inputs must agree there. We use the lightface analytical
hierarchy. For example \(\Sigma^1_2\) permits existential
then universal real quantification over an arithmetic
predicate, and \(\Pi^1_2\) is its dual.

We specify the imports from the companion papers.
\begin{itemize}
\item By \cite[Theorem~3.3]{c5-C4}, term diagrams, weak
embeddings and reflecting weak embeddings transform
into one another, with the \emph{same} transformations
for targets \(S,C\). For the two effective input regimes
these are computable reductions within the regime. On
the outputs for OMPs one may promise an abstract host in
the indicated mode as well as the respective extra promises
of Theorem~\ref{c5-thm:first}. The reduction introduces
auxiliary points to force meets via finite orthogonal sums.
It never assumes that a weak morphism preserves arbitrary
old binary meets. The countable decoder in
\cite[Theorem~5.1 and Corollary~5.2]{c5-C4} allows a fixed
triple of variables in the diagram version.
\item By \cite[Theorem~4.1]{c5-C2}, for each infinite cardinal
\(\kappa\), a host of class \(S\) exists exactly when a host
with all joins of size at most \(\kappa\) exists.
We call this a \(\kappa\)-join host. It can depend on \(\kappa\).
The well-founded countable derivation test gives a
\(\Pi^1_2\) upper predicate for \(E_m^S\)
\cite[Proposition~4.4]{c5-C2}.
\item Both \(S\) and \(C\) problems are \(\Sigma^1_1\)-hard
even for finite inputs by \cite[Theorem~5.1]{c5-C3}.
The new \(\Pi^1_2\)-completeness and
\(\Sigma^1_2\)-hardness results below concern computable
\emph{infinite} inputs. No conversion of a countable list
into a finite diagram is assumed.
\end{itemize}

\section{Cuts with orthogonal projections}
\label{c5-sec:c5dg}

For an orthomodular lattice write \(a\oplus b\) for the join of
orthogonal elements and \(d\setminus f=d\wedge f'\) as a term, called a difference when \(f\le d\).
Use \(\pi_d q=d\wedge(d'\vee q)\).
By the interval isomorphism below, \(\pi_a x\le y\) if and
only if \(x\le a'\vee(a\wedge y)\). Thus \(\pi_a\) preserves
all existing joins and \(\pi_a x=0\) exactly when \(x\le a'\).
For fixed \(p,q\), consider the family
\[
  {\cal J}=\{d:\pi_d q\perp p\}.
\]
It need not contain \(1\). The interval maps
\(x\mapsto d'\vee x\) on \([0,d]\) and \(y\mapsto d\wedge y\)
on \([d',1]\) are inverse order isomorphisms. Indeed the
orthomodular law gives the identity on \([d',1]\), and its dual
gives the identity on \([0,d]\). Consequently
\[
\begin{aligned}
 d\in{\cal J}
 &\ \Longleftrightarrow\
       q\le d'\vee a\ \text{ for some }a\le d\wedge p'\\
 &\ \Longleftrightarrow\
       d=a\oplus b\ \text{ for some }a\le p',\ b\le q'.
\end{aligned}
\]
For the second equivalence take \(b=d\wedge a'\), so
\(b'=d'\vee a\), and use uniqueness of the orthogonal
difference in the reverse direction.
This is also the condition \(\pi_d q\perp\pi_d p\), since
\(d\wedge(\pi_d p)'=d\wedge p'\).

\begin{lemma}\label{c5-lem:c5dg}
In every OML the family \({\cal J}\) is closed under differences
of nested members. In a countably complete OML it is closed
under countable orthogonal sums and under meets of decreasing
sequences.
\end{lemma}
\begin{proof}
Let \(f\le d\) both belong to \({\cal J}\) and put
\(e=d\setminus f\). Choose \(a\le d\wedge p'\) and
\(c\le f\wedge p'\) with
\[
                q\le d'\vee a,\qquad q\le f'\vee c .
\]
As \(d=f\oplus e\), one has \(f'=d'\oplus e\).
The isomorphism \(x\mapsto d'\vee x\) from
\([0,d]\) to \([d',1]\) preserves meets. Hence
\[
 q\le (d'\vee a)\wedge(d'\vee e\vee c)
       = d'\vee a_0,\qquad a_0=a\wedge(e\vee c).
\]
Set \(h=(a_0\vee c)\wedge c'\). Then
\(h\le(e\vee c)\wedge c'=e\) and \(h\le p'\), since both
\(a_0,c\le p'\). By orthomodularity \(a_0\vee c=c\oplus h\).
This gives
\[
            q\le d'\vee c\vee h\le e'\vee h,
\]
so \(e\in{\cal J}\).

Now assume countable completeness. For mutually orthogonal
\(d_i\in{\cal J}\) choose \(d_i=a_i\oplus b_i\) as above.
All \(a_i\) are orthogonal to all \(b_j\), including \(i=j\).
Consequently
\[
     \bigvee_i d_i=\Big(\bigvee_i a_i\Big)\oplus
                    \Big(\bigvee_i b_i\Big)
\]
has its two parts below \(p'\) and \(q'\), respectively.
For any decreasing sequence \(u_n\), \(n\ge0\), put
\(u=\bigwedge_n u_n\) and \(g_n=u_n\setminus u_{n+1}\).
The \(g_n\) are mutually orthogonal and
\[
                 u_0=u\oplus\bigoplus_{n\ge0}g_n .
\]
Indeed \(u_{n+1}'=u_n'\oplus g_n\), so taking joins gives
\(u'=u_0'\oplus\bigoplus_n g_n\). Taking the orthogonal
difference of \(u_0'\) in \(u'\) yields the formula.
If all \(u_n\in{\cal J}\), each \(g_n\) is in \({\cal J}\),
their orthogonal sum is in \({\cal J}\), and its difference
from \(u_0\) gives \(u\in{\cal J}\).
\end{proof}

\section{A countable diagram detecting well-foundedness}
\label{c5-sec:wf}
Retain \({\cal J}={\cal J}(p,q)\) and the closure properties of
Lemma~\ref{c5-lem:c5dg}. Write \(S,C\) for countably complete
and complete OMLs, respectively. A condition \(d\in{\cal J}\)
is the finitary equation \(\pi_p\pi_d q=0\).

\begin{theorem}\label{c5-thm:wf}
To a rooted tree \(T\subseteq\mathbb N^{<\omega}\) one can
assign a countable finitary term diagram with a single nonzero
mark such that the following statements are equivalent.
\begin{enumerate}
\item The tree is well founded.
\item The diagram has a marked realization in an \(S\) host.
\item The diagram has a marked realization in a \(C\) host.
\end{enumerate}
For a well-founded tree the complete host can be countable,
atomistic and have no infinite strictly increasing chain.
The assignment is computable on recursive trees. Every output
admits an abstract marked realization. Every finite subsystem
has a marked realization in a real finite-dimensional
subspace lattice.
\end{theorem}

Use the variables \(p,q\), one \(C_s\) per vertex, and one
\(H_{s,i}\) per edge \(s\to si\). The requirements are
\begin{equation}\label{c5-eq:WFT}
\begin{gathered}
 C_\epsilon=1,\qquad \pi_p q\ne0,\\
 C_{si}\le H_{s,i}\le C_s,\qquad H_{s,i}\in{\cal J},\qquad
                   C_s\setminus C_{si}\in{\cal J}.
\end{gathered}
\end{equation}
An inclusion is an equation using meet. Missing edges have
no clauses. In particular we impose no comparison or
orthogonality between siblings.

\subsection{The infinite branch obstruction}
If there is an infinite branch in \(T\), the \(C_s\) along it
form a decreasing sequence \(A_n\) with \(A_0=1\). The indicated
\(H_{s,i}\) on that path give a decreasing sequence in \({\cal J}\)
sandwiched between \(A_n\) and \(A_{n+1}\). Their meet in an
\(S\) host is \(\bigwedge_n A_n\), which therefore belongs
to \({\cal J}\). All successive differences of the \(A_n\) also
belong to \({\cal J}\). By the orthogonal sum decomposition used
in Lemma~\ref{c5-lem:c5dg}, \(1\in{\cal J}\). This contradicts
the mark, since \(\pi_1 q=q\).

\subsection{Compatible finite histories}
Use the countable ordered field \(K=\mathbb Q(t)\), with positive
sign given by positivity for all sufficiently large real \(t\)
in a rational function. For \(n\ge0\) let \(V_n\) have the
ordered basis
\[
          P,Q,E_0,F_0,\ldots,E_{n-1},F_{n-1}.
\]
The \(E_j,F_j\) form an orthonormal list. Complete the specification of the symmetric bilinear form by
\[
\begin{aligned}
 (P,P)&=(Q,Q)=t,& (P,Q)&=1,\\
 (P,E_j)&=(Q,E_j)=1,& (P,F_j)&=-1,\qquad (Q,F_j)=1 .
\end{aligned}
\]
The form is positive definite. Subtracting the orthogonal
components on all the listed \(E_j,F_j\) leaves two vectors
with diagonal entries \(t-2n\) and common off-diagonal entry
\(1\). Their sum and difference are orthogonal, with strictly
positive squared lengths \(2(t-2n\pm1)\).
The inclusions \(V_n\subset V_{n+1}\) preserve the form.

The full subspace lattice \(B_n\) of \(V_n\) is a complete
atomistic OML, of finite height and countable cardinality.
Indeed every subspace is nondegenerate, and linear orthogonal
projection is defined by solving its finite Gram system.
The Sasaki projection of a line onto a subspace is the linear
image under that projection, allowing zero, since it is the
intersection with the sum of the line and the orthogonal
complement of the subspace.

Let \(p,q\) be the lines through \(P,Q\). In \(B_n\) write
\(D_j\) for the span of \(E_j,F_j\), \(e_j\) for the first of
these two lines, and
\[
 \begin{aligned}
 U_j&=\bigoplus_{\ell<j}D_\ell,\qquad
 A_j=U_j' &&(0\le j\le n),\\
 H_j&=(U_j\oplus e_j)' && (0\le j<n).
\end{aligned}
\]
Then
\[
    A_j\setminus A_{j+1}=D_j,\qquad
    A_{j+1}\le H_j\le A_j,\qquad D_j,H_j\in{\cal J}.
\]
In fact the scalar product of the projections of \(P,Q\)
on \(D_j\) is \(1-1=0\). On \(H_j\) it is the original
scalar product minus those on the earlier planes and on
\(e_j\), namely \(1-0-1=0\). The mark holds by \((P,Q)=1\).
This realizes all tests down to depth \(n\), using only
the depths of vertices and edges. For this finite bound
one could instead use a positive real number \(t>2n+1\)
and the same Gram data over \(\mathbb R\). This proves the
finite subsystem assertion. An abstract OML realization follows
by a product of these finite-dimensional models modulo eventual
equality, filling labels beyond each depth by zero. Each required equation holds eventually and the orthomodular identity holds coordinatewise, hence in the quotient. The same mark is
nonzero at every coordinate.

\subsection{Pasting along the accumulated history}
We record the particular gluing used here, related to
\cite[Lemma~4.1]{c5-C3} and \cite[Lemma~2.1]{c5-C4}. Suppose each member
\(L_i\) of a nonempty family of complete OMLs has an element
\(0<h_i<1\) with \([0,h_i]\) identified isomorphically,
using relative orthocomplement, with the same complete OML
\(B\). Identify the two layers
\[
              [0,h_i]\ \cup\ [h_i',1]\ \simeq\ B\times 2
\]
in all copies. Thus \(x\) and \(x\oplus h_i'\) correspond to
the two values at each \(x\in B\). Otherwise keep the copies
disjoint and use the union of the orders. The result is a
complete OML containing all copies as complete subortholattices,
and the glued lower interval stays exactly \(B\).

Here are the details. The layers form a complete subortholattice
by the interval isomorphism and the decomposition along \(h_i\).
No point in the upper layer lies below one in the lower layer.
There can be no chain through the interface from one exclusive
part to a different exclusive part, since leaving an exclusive
part upwards requires an upper-layer point and entering another
requires a lower-layer point. This gives transitivity and
antisymmetry, and the complements agree. Each copy retains its
joins since an exclusive upper bound from another copy is possible
only for a set entirely in the common subortholattice. For any
set meeting distinct exclusive parts, all its upper bounds
are common. Their meet in the common subortholattice is still
an upper bound by meet preservation there in every copy.
Complementation supplies the meets. Each comparison occurs in a
copy, giving orthomodularity. The lower layer retains all
lower intervals by the definition of the order. A strictly
increasing chain is contained in a single copy since two points
exclusive to different copies are incomparable. A countable
family of countable copies stays countable.

For a well-founded tree construct a complete model \(L_s\)
by recursion from the descendants of each \(s\). At depth
\(n=|s|\) the inductive requirement is a model of the subtree
at \(s\) together with its path from the root. It contains
\(B_n\) as a full lower interval. All labels on that path
are the values above using this interval, with \emph{global}
complements for \(A_j,H_j\) and the old lines for \(p,q\).
It is countable and has no infinite strictly increasing chain.

At a leaf take \(B_n\) itself. At a nonleaf each \(L_{si}\)
contains \(B_{n+1}\) as an interval, so has \(B_n\) as the
full interval below the copy of \(V_n\subsetneq V_{n+1}\).
This is a nonzero proper element in every such lattice.
Apply the preceding gluing over \(B_n\). The realizations agree
on the common prefix. Indeed every label of that prefix is
either in the shared lower layer or is a global complement of
one such element, and all old orthogonal sums there are unchanged.
Each remaining requirement occurs in one child model. Every
child model stays a bounded ortholattice subalgebra, so the
merged assignment has all the desired properties. The assertion
about chains and countability follows at the same step.
Absence of an infinite ascending
chain also excludes an infinite descending chain by duality,
giving atomicity, hence atomisticity by completeness.
The model at the root proves the positive direction. All
requirements are enumerated effectively from a recursive tree.
This completes the proof of Theorem~\ref{c5-thm:wf}.
\hfill\(\square\)

\begin{corollary}\label{c5-cor:wf}
On computable countably infinite OMPs, for each of \(W,R\)
and each target class \(S,C\), existence of the indicated host
is lightface \(\Pi^1_1\)-hard. With the result of
\cite[Theorem~3.5]{c5-C3}, none of the four problems is lightface analytic
or lightface coanalytic. This holds even with an abstract host promised
in the corresponding mode, and with height three and a
two-valued state in mode \(W\), or a weak embedding in a Boolean
algebra in mode \(R\).
\end{corollary}
\begin{proof}
Well-foundedness on uniformly recursive rooted trees on the
natural numbers is lightface \(\Pi^1_1\)-complete. Apply
Theorem~\ref{c5-thm:wf} followed by the common computable
transformations of \cite[Theorem~3.3]{c5-C4}, using fresh
tautologies for padding. This gives the first hardness
statement on valid infinite presentations with the given
promises. For the opposite lower bound start with
\cite[Theorem~3.5]{c5-C3}, passing through term diagrams and
back by \cite[Theorem~3.3]{c5-C4} for all the stated promises,
in particular the weak Boolean embedding on reflecting outputs. Analytic and coanalytic sets are each
closed under effective preimages, and the two lightface
classes are distinct. The arguments also exclude a defining
predicate in either class merely agreeing on the promise.
\end{proof}
These are lower bounds on computable infinite inputs.
There is no finite input conclusion from the corollary alone.

\section{Central bits and a complete host}
\label{c5-sec:centre}
We work in ZFC with set-sized structures. An \(S\) host
has all countable joins and a \(C\) host has all joins.
The syntax of diagrams is finitary, even when countably many
equations are listed. We first need a selection fact stated
entirely in complete Boolean algebras.

\subsection{An ordinal calculation}
Let \(T\) be a prefix-closed rooted tree of pairs
\((u,v)\in 2^{<\omega}\times\mathbb N^{<\omega}\)
of equal length. For \(X\in 2^\omega\) define
\(T_X=\{v:(X|{|v|},v)\in T\}\), where \(X|n\) denotes
the prefix of length \(n\). In a nontrivial complete Boolean
algebra \(B\) take any elements \(b_j\), \(j\in\mathbb N\).
Put
\[
 b_u=\bigwedge_{j<|u|} b_j^{\,u(j)},\qquad
 b_j^{\,1}=b_j,\quad b_j^{\,0}=b_j',\qquad
 M_v=\bigvee_{u:(u,v)\in T} b_u .
\]
The two subscripts on \(b\) have distinct types. In particular
\(b_\epsilon=M_\epsilon=1\), and \(M_{vi}\le M_v\).

\begin{lemma}\label{c5-lem:boolbranch}
Suppose every \(T_X\) has an infinite branch.
There exist \(d_v\in B\) with \(d_\epsilon=1\),
\(d_v\le M_v\) and
\[
                       d_v=\bigoplus_{i\in\mathbb N}d_{vi}
\]
for each \(v\).
\end{lemma}
\begin{proof}
In \(B^{\mathbb N^{<\omega}}\) form a decreasing sequence by
\[
 R^0_v=M_v,\qquad R^{\alpha+1}_v=M_v\wedge
                 \bigvee_i R^\alpha_{vi},\qquad
 R^\lambda_v=\bigwedge_{\alpha<\lambda}R^\alpha_v
       \quad(\lambda\text{ a nonzero limit}).
\]
Decrease follows by transfinite induction from monotonicity
and \(R^1\le R^0\). Some pair of consecutive stages agrees,
as strict decrease through the successor of the cardinality of
this product set is impossible. Write \(R^*=R^\gamma=R^{\gamma+1}\)
for such a stage. For any \(v\), we have the partition (allowing zero entries)
\[
 M_v',\qquad R^*_v,\qquad
     R^\alpha_v\wedge(R^{\alpha+1}_v)' \quad(\alpha<\gamma).
\]
Indeed differences are disjoint. Their join together with
\(R^*_v\) is \(M_v\), since a part of \(M_v\) disjoint from
every difference stays below every \(R^\alpha_v\) by induction.

Suppose \(R^*_\epsilon\ne1\). Starting with its nonzero
complement, construct a descending sequence of nonzero
elements. Decide each bit and select one cell in the displayed
partition for each finite \(v\), by a fixed enumeration of
these countably many decisions. At each step replace the
current element by a nonzero intersection with one cell of
the next partition. This is possible even for its ordinally
indexed entries, since in a complete Boolean algebra meet
with a fixed element distributes over arbitrary joins.
All finitely many decisions are jointly nonzero. There is no
requirement on their infinite meet.

The bit decisions give an actual \(X\in2^\omega\).
Whether the outside cell \(M_v'\) was selected is precisely
whether \(v\notin T_X\), by the finitely many relevant bit
decisions. At the root we have selected a difference, say
with index \(\alpha\). Whenever we selected a difference of
index \(\alpha\) at \(v\), the selected part is disjoint
from every \(R^\alpha_{vi}\), by the successor equation.
Hence every \(vi\in T_X\) has selected a difference with a
strictly smaller index, since the other alternatives inside
\(M_{vi}\) lie below \(R^\alpha_{vi}\). Induction on length
therefore assigns strictly descending ordinals along every
branch of \(T_X\). This contradicts the hypothesis.

Thus \(R^*_\epsilon=1\). Starting with \(d_\epsilon=1\),
split each \(d_v\le R^*_v\) into the pieces of
\(d_v\wedge R^*_{vi}\) left after removing all earlier
indices \(j<i\). They have join \(d_v\) by the fixed-point
equation. This gives the required elements.
\end{proof}

\subsection{Local equations}
Use the variables \(p,q,C_v,H_{v,i}\) for all natural-number
strings \(v\) and all \(i\), and add the bits \(b_j\).
Require each bit compatible with every variable, including
all the bits. Here compatibility with \(b\) is the equation
\(x=(x\wedge b)\vee(x\wedge b')\).
Keep the two root requirements of \eqref{c5-eq:WFT}.
On the edge from \(v\) to \(vi\) write the equations in
\eqref{c5-eq:WFT} only under the guard \(M_{vi}\). That is,
replace each edge equation \(r=s\) by
\(M_{vi}\wedge r=M_{vi}\wedge s\).
Each \(M_{vi}\) is a finite term, including the empty join
zero when appropriate. Denote the diagram by \(\mathcal D_T\).

\begin{theorem}\label{c5-thm:central}
A marked realization of \(\mathcal D_T\) exists in some
complete OML if and only if
\[
                 \exists X\in 2^\omega\quad T_X
                         \text{ is well founded}.
\]
The diagram is computably enumerable uniformly for recursive \(T\).
\end{theorem}
\begin{proof}
For the forward construction from \(X\) with \(T_X\)
well founded, interpret the bits by the corresponding bounds.
Use the complete realization of Theorem~\ref{c5-thm:wf}
on this tree. Assign zero to unused variables.
The active guards pick exactly its edges.

Conversely suppose all sections have branches and there is a
complete realization. By the nonzero mark its host is nontrivial.
Replace the host by the least subset containing the values
and closed under complement and all joins computed there.
This is a complete subortholattice by De Morgan duality.
The bits are central in this subortholattice. Indeed the
commutant of any element is closed under complement and
all existing joins. To recall the argument, \(x\) is
compatible with \(b\) precisely when \(\pi_b x\le x\).
For the reverse implication put \(u=b\wedge x\). Then
\(x\le b'\vee u\) by adjunction, so
\(x=u\oplus(x\wedge u')\) with
\(x\wedge u'\le(b'\vee u)\wedge u'=b'\).
The forward implication follows by adjunction from the
split. The inequality passes to joins by join preservation.
Splitting \(b\) at \(u\) and \(b'\) at \(b'\wedge x\)
gives four orthogonal pieces with join one, showing
symmetry and closure under complement. See also
\cite[proof of Proposition~7.1]{c5-C4} for the product
decomposition. Consequently
the centre \(B\) is a complete Boolean subortholattice since
it is the intersection of the commutants and any finite
set of its members lies in a Boolean algebra. We recall
that restriction to a central \(d\), by \(x\mapsto x\wedge d\),
is a bounded ortholattice homomorphism into the interval
\([0,d]\) with its relative complement. It preserves all
joins by the product decomposition at \(d\).

Apply Lemma~\ref{c5-lem:boolbranch} in \(B\).
For each \(n\) the \(d_v\) of length \(n\) are a unit
partition, by induction using associativity of arbitrary joins.
In the host put
\[
 A_n=\bigvee_{|v|=n}(d_v\wedge C_v),\qquad
 K_n=\bigvee_{\substack{|v|=n\\i\in\mathbb N}}
                    (d_{vi}\wedge H_{v,i}).
\]
On each \(d_{vi}\) the restrictions of
\(A_n,K_n,A_{n+1}\) are those of \(C_v,H_{v,i},C_{vi}\)
respectively, by centrality and the partition property.
Since \(d_{vi}\le M_{vi}\), all edge equations hold there.
Equality on the whole partition implies equality in the
host. In detail, any \(x\) is the join of its restrictions
there, because \(\pi_x\) preserves that join of the central
pieces and takes each of them to its meet with \(x\).
It follows that the sequence \(A_0,K_0,A_1,K_1,\ldots\)
satisfies the infinite branch conditions of
Theorem~\ref{c5-thm:wf}, with \(A_0=1\) and the same \(p,q\).
This is impossible. The list of compatibility equations
and the finite guards are effective as claimed.
\end{proof}

The transfinite sequence in the Boolean algebra is the step
that uses full completeness. There is no assertion that an
arbitrary countably complete centre contains its stages.

\section{A computable separation of the two targets}
\label{c5-sec:diagonal}
Use standard effective codes. The lightface class
\(\Sigma^1_2\) has the normal form
\(\exists X\in 2^\omega\ \forall Y\in\mathbb N^\omega\
\theta(n,X,Y)\), with arithmetic matrix.
Fix a universal family \(T^e(n)\) of uniformly recursive
rooted trees of pairs as in the preceding section such that
every lightface \(\Sigma^1_2\) predicate on \(n\) has,
for some \(e\), the form
\begin{equation}\label{c5-eq:U}
       \exists X\in 2^\omega\quad T^e(n)_X
                                  \text{ is well founded}.
\end{equation}
For precision, the family can use a numbering of oracle
programs for the \emph{negated} inner universal statement.
Express \(\exists Y\,\neg\theta\) by existence of one
sequence encoding \(Y\) and witnesses for its existential
number quantifiers as functions of earlier universal number
variables. The remaining universal number tuples are
enumerable, and each finite check is an oracle computation
on \(X\) and this combined sequence. Use program \(e\)
with number input \(n\) to search for a failed check.
A pair of prefixes of length \(k\) belongs when no rejection
has been seen in \(k\) steps using only these prefixes,
stopping simulation on an out-of-range query. Guarantee the
root by doing no work at \(k=0\).
Every rejection on infinite oracles uses finitely many
queries and is eventually detected. The section has an
infinite branch exactly when the negated statement holds.
This gives the normal form by an effective syntactic
transformation, and even a program outside this intended
syntax always yields a recursive tree. No membership test
for valid program indices is required.

\begin{theorem}\label{c5-thm:C-hard}
On computable countably infinite OMPs, complete-host
existence is lightface \(\Sigma^1_2\)-hard in each mode.
For \(W\) the promise of an abstract host, height three and
a two-valued state may be required. For \(R\) the promises
of a reflecting abstract host and a weak Boolean host may
be required. The same hardness holds for computable finitary
term diagrams, even with one mark on three fixed variables.
\end{theorem}
\begin{proof}
Use \(\mathcal D_{T^e(n)}\) and Theorem~\ref{c5-thm:central},
then \cite[Theorem~3.3 and Corollary~5.2]{c5-C4} for the
respective outputs. For the three-variable effective claim
the enumerated variables can be mapped to positive integer
indices by their syntax codes and each occurrence replaced
by the computable term at that index. The complete
realization assertion of the decoder applies to the entire
list at once.
\end{proof}

\begin{theorem}\label{c5-thm:separate}
There is a single computably specified countable diagram
of finitary equations with one nonzero mark, having a
countably complete realization and no complete realization.
Consequently for each mode \(m=W,R\) there is a computably
presented countably infinite OMP \(P_m\) with
\[
                   E_m^S(P_m),\qquad \neg E_m^C(P_m).
\]
The same promises as in Theorem~\ref{c5-thm:C-hard} apply.
No assertion that the two sources coincide is intended.
\end{theorem}
\begin{proof}
Fix the effective maps of \cite[Theorem~3.3]{c5-C4}, using any
one fixed padding and variable convention throughout.
Write
\[
       D(e,n)=\mathcal D_{T^e(n)},\qquad
       J(n)=[\,D(n,n)\text{ has no marked }S\text{ realization}\,].
\]
By the \(W\) translation and \cite[Proposition~4.4]{c5-C2},
\(J\) is lightface \(\Sigma^1_2\). Indeed in that syntax
one existential real specifies two distinct points of the
computed table and two derivations of their mutual comparison.
All arithmetic local clauses are required and a universal
real excludes infinite paths in any derivation or address
tree in this record. Every input \(n\) yields a valid
presentation, so this predicate requires no oracle.

Apply the preceding program transformation to this
particular formula for \(J\), and call the resulting
program index \(e_0\). This is a syntactic recipe for an
index. There is no instruction to search for a witness of
\(J\) or to decide which of two trees is well founded.
Apply the complete-target characterization at the diagonal
input. For \(D_*=D(e_0,e_0)\) we obtain
\[
  D_*\text{ has a marked }C\text{ realization}
       \ \Longleftrightarrow\ J(e_0)
       \ \Longleftrightarrow\
  D_*\text{ has no marked }S\text{ realization}.
\]
Since every complete OML is countably complete, the left side
is false and there must be a marked \(S\) realization.
Apply the two simultaneous transformations of
\cite[Theorem~3.3]{c5-C4} to \(D_*\), giving the stated \(P_m\).
\end{proof}

In particular the existence implication from \(S\) to \(C\)
fails on computably presented countably infinite inputs, hence
on all set-sized inputs as a universal assertion. The
construction does not settle it on finite tables.
The two OMPs may each be embedded in the appropriate mode
into some \(\kappa\)-join OML for every separately prescribed
infinite \(\kappa\), by \cite[Theorem~4.1]{c5-C2}.

\begin{corollary}\label{c5-cor:kappasep}
For every infinite cardinal \(\kappa\) there is a
\(\kappa\)-join OML of cardinality at most \(2^\kappa\)
which, even as an OMP, has no weak embedding into any
complete OML. It can be chosen simple and generated by three
elements under the bounds, complement and joins of at most
\(\kappa\) elements.
\end{corollary}
\begin{proof}
Take any \(\kappa\)-join host for \(P_W\).
Apply \cite[Theorem~5.1]{c5-C4} to the sequence of all old
images and pass to the subortholattice generated by the
three chosen elements using the stated operations within
the extension. It is simple, it is a \(\kappa\)-join OML
and it contains the weak image of \(P_W\). Its cardinality
is at most \(2^\kappa\), either by well-founded term counting
or by closing for \(\kappa^+\) stages and using regularity
and \((2^\kappa)^\kappa=2^\kappa\).
A weak embedding of this OML as an OMP into any complete
OML would compose with the old weak embedding and contradict
Theorem~\ref{c5-thm:separate}.
\end{proof}
In particular even a countably complete source need not
embed into a complete OML by a bounded ortholattice
embedding. No agreement on infinite joins was used.

\section{Borel selection and a countably complete host}
\label{c5-sec:sel}
For a rooted tree \(T\) of pairs as in Section~\ref{c5-sec:centre},
a \emph{selector} on a Borel \(D\subseteq 2^\omega\) means a
Borel function \(f:D\to\mathbb N^\omega\) with
\(f(X)|n\in T_X\) for every \(X\in D\) and every \(n\).
It is total if \(D=2^\omega\).
In particular the absence of a total selector allows a section
with no branch.

\begin{theorem}\label{c5-thm:selector}
The diagram \(\mathcal D_T\) has a marked realization in
a countably complete OML if and only if \(T\) has no
total selector.
\end{theorem}

\subsection{Interpreting the selector}
Suppose a total selector exists and there is a marked
realization. Close the variable values under countable joins and
complement in the host. As in Theorem~\ref{c5-thm:central} the
bits lie in the centre of this subortholattice. Its centre
is a nontrivial countably complete Boolean algebra \(B\).

There is a Boolean homomorphism preserving countable joins
from the Borel sets of \(2^\omega\) to \(B\) carrying
\(\{X:X(j)=1\}\) to \(b_j\). For a direct proof evaluate
well-founded countable Borel expressions in the given bits
using complements, countable unions and the constants.
Suppose two expressions for the same set have different
values. Begin with their nonzero Boolean symmetric difference.
Decide all bits and all subexpression values by successive
refinement to a nonzero part, a countable list of tasks.
For a union with value \(a=\bigvee_i a_i\), use the partition
\(a'\) and \(a_i\wedge(\bigvee_{j<i}a_j)'\) for all \(i\).
Countable distribution of a single meet over a join ensures
that the refinement is possible. Thus at the real specified
by the bits, induction on the syntax gives the decided truth
values. In the union case a positive choice already specifies
a positive child, and a negative one excludes all children,
by finite consistency of the decisions. The two root truths
would disagree, a contradiction. Well-defined evaluation
preserves the operations by construction.

Apply this homomorphism to
\(\{X:v\text{ is a prefix of } f(X)\}\) for each \(v\).
The values \(d_v\) meet all requirements of
Lemma~\ref{c5-lem:boolbranch}, since inclusion under \(M_v\)
involves only finite bit cylinders. The mixing part of the
proof of Theorem~\ref{c5-thm:central} now uses just countable
partitions and countable joins. It gives the same contradiction.

\subsection{A field of countable finitary models}
We give the converse by constructing a countably complete
host. The first step uses only finitary OMLs. For every rooted
tree \(U\subseteq\mathbb N^{<\omega}\) we construct a countable
OML \(L(U)\) realizing \eqref{c5-eq:WFT} for \(U\). The code and
operations will depend in a Borel way on \(U\), and any
increasing sequence in \(L(U)\) which does not stabilize will
give a branch of \(U\) by a Borel rule.

Use \(B_n,V_n\) of Section~\ref{c5-sec:wf}, and let \(K_n=B_n
\times 2\). At depth \(n\) use a copy of \(K_n\) for each
node, including every leaf. At a child inclusion use
\[
 (x,0)\longmapsto(x,0),\qquad
 (x,1)\longmapsto\bigl(x\oplus(V_{n+1}\ominus V_n),1\bigr).
\]
Here \(\ominus\) denotes the orthogonal difference in \(V_{n+1}\),
which need not equal the newly listed plane \(D_n\).
This is exactly the two-layer inclusion over the lower
interval ending at \((V_n,0)\). In particular global
complements of lower-layer elements agree throughout.

On each finite prefix-closed nonempty subtree glue the
children's models using these two layers at the parent, as
in Section~\ref{c5-sec:wf}. The lower interval of the parent
is full by that proof. Elements have unique representatives
\((s,x)\) where \(x\in K_{|s|}\) is outside the image of
the predecessor if \(s\ne\epsilon\). Call \(s\) the support.
Indeed each gluing identifies only the common two layers,
and these are exactly the parent's copy. Two elements are
comparable only if their supports are comparable by prefix.
For comparable supports one tests the order in the deeper
copy after applying the inclusions. Both assertions follow
inductively from the union order.

For clarity the models of finite subtrees embed as bounded
ortholattice subalgebras when the finite subtree grows.
Comparable supports already lie in one copy so all their
operations are retained. For incomparable supports the
join lies in the copy at their longest common prefix,
since the two elements are exclusive to distinct child
models there. It is the least common upper bound in this
copy, determined entirely by the two inclusions along the
two paths. The copy and these tests are unchanged in a
larger finite subtree, and the whole model at that prefix
retains its operations at all ancestors. Meets follow by
duality. We can therefore take the directed union over
finite subtrees. This defines \(L(U)\).

Give the two lines at the root their lower-layer values.
At node \(s\) take \(C_s\) to be the global complement of
\((U_{|s|},0)\) in that copy, where \(U_j\) is the sum
of the first \(j\) planes from Section~\ref{c5-sec:wf}.
For the edge \(s\to si\) take the global complement of
\((U_{|s|}\oplus e_{|s|},0)\) at \(si\) for \(H_{s,i}\).
In the copy at the child all the tests hold in the first
coordinate by the Gram calculation and in the second since
\(p=q=0\) there and the tail values are one. Nonvanishing
of the mark follows in the first coordinate.

All copies and inclusions form fixed countable data, with
labels by natural numbers, before specifying \(U\).
Validity of \((s,x)\) includes just the tree test \(s\in U\)
besides fixed tests. The order is Borel by the two-path
description. The complement is computed in a single copy
and then reduced to minimal support. Meet and join are Borel
also by the countable tests for greatest lower and least
upper bounds among all valid codes. No topology on the
individual lattices other than the discrete one is needed.

Along an increasing sequence the supports are pairwise
prefix-comparable. If bounded in length, they are all
prefixes of one of them and the sequence lies in one
finite-height copy. Thus a nonstabilizing increasing
sequence gives supports of unbounded length. Their union
is a branch. Its \(j\)-th entry is read from the first
support of length greater than \(j\), a Borel rule. This
establishes all the required properties of \(L(U)\).

\subsection{Local choice as a null ideal}
Put
\[
 \mathcal I=\{D\subseteq 2^\omega:D\text{ is Borel and }
                             T\text{ has a selector on }D\}.
\]
This is an ideal of Borel sets, closed under countable unions
by choosing one selector on each set and using the first
applicable one on the union. Suppose \(2^\omega\notin\mathcal I\).
Use Borel sections \(a\) with \(a(X)\in L(T_X)\) for all
\(X\), by the codes just described. Take pointwise operations
and identify sections precisely when their disagreement set
belongs to \(\mathcal I\). This gives an OML, since the
pointwise algebra is an OML and the relation is a congruence
for the finitary operations. Its order is pointwise inequality
outside a member of \(\mathcal I\), by the meet equation.

For sections \(a_j\), take their successive nonempty finite
partial joins \(c_n\). The set of \(X\) on which \(c_n(X)\)
does not stabilize is Borel and belongs to \(\mathcal I\)
by the branch rule. Form the section of eventual values,
using zero on this exceptional set. It is Borel and its
class bounds the given classes. For any upper bound with
representative \(b\), remove the exceptional set and the
countable union of the sets where \(a_j\le b\) fails.
Off this member of \(\mathcal I\), every \(c_n\le b\),
so the eventual value also lies below \(b\).
This proves countable completeness.

Interpret \(b_j\) pointwise by the bound specified by \(X(j)\).
Use the preceding node and edge values on the section
\(T_X\), assigning zero to unused labels. These are Borel
sections. Every equation holds everywhere and the mark is
nonzero everywhere. Properness of \(\mathcal I\) keeps it
nonzero in the quotient. This proves Theorem~\ref{c5-thm:selector}.
\hfill\(\square\)

The construction needs only a failure of global Borel choice.
If in addition every section admits a branch, then every
singleton belongs to \(\mathcal I\), yet no point supplies
a countably complete model for its own unguarded tree.

\section{Effective selection and a direct separating example}
\label{c5-sec:eval}

The boldface \(\boldsymbol{\Sigma}^1_2\)-completeness of full
Borel uniformization on trees on \(\mathbb N\times\mathbb N\)
is classical. Adams and Kechris \cite[p.~933, Lemma~5.3]{c5-AK}
credit John Steel for the first proof and give another.
See also \cite[p.~871]{c5-Gao} and \cite[Corollary~3.2]{c5-TV}.
We give the coding details for our lightface
integer reductions, with a binary first coordinate and total
projection of every tree produced by this reduction. The
gap between full projection and full Borel uniformization
is itself known \cite[p.~935, following Lemma~5.4]{c5-AK}.
Here it will separate the two OML target classes.

\subsection{Truth or descent}
Fix a recursive bijection between \(\mathbb N^{<\omega}\)
and \(\mathbb N\). Regard \(X\in2^\omega\) as assigning a
tag to each address \(s\), by two bits in the corresponding
disjoint pair of positions. The four tags are false, test,
complement and union. The root is present. A complement
has its child of index zero, a union has all children and
the other tags have none. This gives a syntax tree \(A_X\).
A test at \(si\) reads bit \(i\) of the argument \(Z\in2^\omega\),
and a test at the root reads bit zero. For well-founded
\(A_X\) the tags specify a Borel set \(B_X\), the arguments
for which the root evaluates to true. Every Borel set occurs.
Indeed a union with only child \(i\) tagged test and all
others false tests bit \(i\), regardless of the address of
the union. Expressions built from these blocks and the false
constant by union and complement can be placed at arbitrary
addresses and give the whole Borel algebra. Inactive tags
are arbitrary.

Order \(A_X\) by the Kleene--Brouwer order \(I_X\), with
proper extensions smaller and the usual order of children.
For any tree on the naturals this order is a well-order if
and only if the tree is well founded. One direction uses
the prefixes on a branch. For the other, a well-founded
node has below it in its subtree the ordinal sum of the
child subtree orders followed by the node itself, by
well-founded induction.

At \(X\) let a legal output be either
\begin{enumerate}
\item a strictly descending sequence in \(I_X\), or
\item a Boolean truth assignment to all nodes of \(A_X\)
      satisfying the local evaluation rules on argument
      \(Z=X\), with the root bit given explicitly.
\end{enumerate}
These conditions are arithmetic on the input and the
output coded as a sequence of naturals, with a tag for the
chosen alternative. Every input has a legal output. No
total Borel choice is possible. Otherwise read a Borel
bit \(g(X)\), the supplied root truth in the second case
and zero in the first. Take a well-founded code \(X_0\) for
\(\{X:g(X)=0\}\). At \(X_0\) only the truth alternative can
occur and its truth is uniquely determined, giving
\(g(X_0)=1\) if and only if \(g(X_0)=0\).

\paragraph{Closed coding.}
For any arithmetic relation on these input and output
sequences, keep the original output and add the functions
witnessing existential number quantifiers as in the
construction of \eqref{c5-eq:U}. Use the same bounded rejection
test. This gives a recursive rooted tree of pairs, uniformly
from the syntax. Each branch over \(X\) yields a legal output
by projection and every legal output can be extended to a
branch. Moreover the extension can be chosen Borel in the
input and legal output. In prenex order choose the least
number witnessing the remaining arithmetic suffix given
the preceding choices and universal tuple. The tests are
Borel since number quantification uses countable operations.
This constructs each witness function coordinate by
coordinate, padding unused positions by zero. Thus total
Borel choice is equivalent before and after closed coding.

Apply this to truth or descent and denote the resulting
recursive tree by \(T_{\rm ev}\). All its sections have
branches but there is no total selector. By
Theorems~\ref{c5-thm:central} and~\ref{c5-thm:selector}, the diagram
\(\mathcal D_{T_{\rm ev}}\) has the explicit countably complete
host just constructed and no complete host. This supplies
a second proof of Theorem~\ref{c5-thm:separate} after the same
OMP translations. It needs no upper bound on realizability.

For an explicit tree predicate the supplement uses the root
code zero and child code \(1+\langle n,i\rangle\) for
child \(i\) of \(n\), with Cantor pairing
\(\langle n,i\rangle=(n+i)(n+i+1)/2+i\).
In the truth alternative give a bit for every address,
checking local rules on present nodes only. Supply a true
child index at each true union. A false union is checked
at all its children. In the descent alternative supply
successive address codes. The respective tests read finite
data. On prefixes, reject any violation already seen and
defer tests with a missing queried entry. Each violation
on a full input is detected on a finite prefix.

\subsection{An effective hardness reduction}
Fix any recursive rooted tree \(F\) of pairs in the
convention of \eqref{c5-eq:U}. Allow the following additional output in the truth-or-descent problem.
\begin{enumerate}
\setcounter{enumi}{2}
\item a real \(Z\in2^\omega\) and a strictly order
preserving map from the Kleene--Brouwer order of \(F_Z\)
into \(I_X\).
\end{enumerate}
This too is arithmetic in the indicated codes. Call
the resulting tree after closed coding \(T(F)\).

\begin{lemma}\label{c5-lem:selhard}
\(T(F)\) has a total selector if and only if some \(F_Z\)
is well founded.
\end{lemma}
\begin{proof}
If every \(F_Z\) has a branch, the third option is impossible
whenever \(A_X\) is well founded. The same diagonal argument
works with \(g=0\) also in the third case. Hence no total
selector exists.

Suppose instead that some fixed \(F_Z\) is well founded,
and write \(\beta\) for its countable order type in the
indicated order. Fix an enumeration in that order indexed
by \(\beta\). On input \(X\) successively remove the least
remaining element of \(I_X\) at each stage \(\xi<\beta\),
stopping if it is empty or has no least element. This is a
Borel procedure in \(X\) for this fixed countable ordinal.
At any stage the remaining set is given by the countably
many earlier choices, and membership and the least-element
test quantify only over a countable list of addresses.

If all \(\beta\) removals succeed, use them in order to
give the third option. If some stage first leaves a
nonempty remainder with no least element before all
removals succeed, choose the first element in a fixed
natural numbering of that remainder, and repeatedly
choose the first smaller one in the same numbering. This
gives the first option by Borel operations. Finally if
the order runs out early, use the second option. Truth
at every removed node can be recorded at its removal,
since all children are earlier and the only infinitary
test is a countable union. On exhaustion these Borel
values give the full assignment. The stage cases form
a countable Borel partition, and the resulting Borel
choice yields a selector by closed coding.
\end{proof}

\begin{theorem}\label{c5-thm:S-complete}
On computable countably infinite OMPs, existence of a
countably complete host is lightface \(\Pi^1_2\)-complete
for each of \(W,R\), even with the respective promises
of Theorem~\ref{c5-thm:C-hard}. The same classification holds
for computably enumerable finitary term diagrams with a
single mark on three fixed variables.
\end{theorem}
\begin{proof}
For any lightface \(\Pi^1_2\) predicate represent its
negation by \eqref{c5-eq:U}, with \(F=T^e(n)\).
Lemma~\ref{c5-lem:selhard} and Theorem~\ref{c5-thm:selector}
give the original predicate exactly as marked \(S\)
realizability of \(\mathcal D_{T(F)}\). Apply
\cite[Theorem~3.3 and Corollary~5.2]{c5-C4} for the OMP
and three-variable forms. For the upper bound use
\cite[Proposition~4.4]{c5-C2}, applying the \(W\) translation
also for diagrams. The promises concern the reduction
images, and the upper predicate is required to agree on
promised inputs. In fact all diagrams just used in the
lower bound have no marked \(C\) realization, since the
truth-or-descent options still give total projection.
The corresponding no-\(C\) promise in the chosen mode
may therefore be added to this hardness statement.
\end{proof}

\section{How large must the incomplete hosts be?}
\label{c5-sec:bounds}

\begin{proposition}\label{c5-prop:sharp}
Let \(m\in\{W,R\}\). For any at most countable \(P\)
satisfying \(E_m^S(P)\land\neg E_m^C(P)\), and any infinite
cardinal \(\kappa\), the minimum cardinality of a
\(\kappa\)-join host in mode \(m\) is exactly \(2^\kappa\).
Every such host has more than \(\kappa\) mutually
orthogonal nonzero elements. In particular the simple lattice
in Corollary~\ref{c5-cor:kappasep} has size exactly \(2^\kappa\).
\end{proposition}
\begin{proof}
Any such host is incomplete. If every pairwise orthogonal
family of nonzero elements had size at most \(\kappa\),
then every subset would have a join. Indeed successively
choose from the subset a member outside the lower set
of the join of the previous choices, while possible.
At stages below \(\kappa^+\) the indicated join exists,
and each successor increase gives a nonzero difference
orthogonal to all earlier differences. Thus the process
stops with the required join
\cite[proof of Theorem~4.3]{c5-C2}. This proves the assertion
on orthogonal families. Taking any \(\kappa\) of their
members and all subjoins gives \(2^\kappa\) distinct
elements, since an omitted member is orthogonal to the
subjoin. The upper bound is
\(\max(2,|P|)^\kappa=2^\kappa\) by
\cite[Theorem~4.1]{c5-C2}. Apply the lower bound to the weak
image from the corollary for the last assertion.
\end{proof}

In the direct diagram example more can be said.
Suppose \([T]\) has full projection. In any marked
\(\kappa\)-join realization of \(\mathcal D_T\), close
the bit values under complements and joins of size at
most \(\kappa\) to obtain a Boolean algebra \(B_0\).
It is central in the similarly generated subortholattice
on all variables, by the same commutant argument as before.
It cannot be complete, even internally. Otherwise apply
Lemma~\ref{c5-lem:boolbranch} inside \(B_0\). Its countable
joins are inherited, so the mixing contradiction applies.
Thus the orthogonal family of size greater than \(\kappa\)
already occurs among Boolean combinations of the bits using
the indicated arity. In fact \(|B_0|=2^\kappa\), using
the subjoin lower bound and the \(\kappa^+\)-stage upper
bound from Corollary~\ref{c5-cor:kappasep} on the countably
many bits. In the direct quotient at \(\kappa=\aleph_0\)
this Boolean algebra is precisely
\(\operatorname{Borel}(2^\omega)/\mathcal I\). Indeed each
Borel set gives its indicator section with values in the
bounds. Countable unions give joins since the corresponding
finite partial joins stabilize pointwise. The cylinder bits
generate all the indicators, and equality in the quotient
is exactly symmetric difference in \(\mathcal I\).

In particular the countably complete
host provided by Theorem~\ref{c5-thm:selector} for the direct
example has exactly continuum size. Its sections are Borel
functions from Cantor space to a fixed countable set of codes,
so there are at most continuum many even before taking the
quotient.

\subsection{Limits of the conclusions}
The distinction between the two target classes now has
a negative instance on computably presented countably
infinite sources, hence also on unrestricted countable
and on general set-sized sources. For finite sources it
remains to decide the following implication, equivalent by
\cite[Corollaries~3.4 and 5.2]{c5-C4} to the question in
either mode. For every pair \(a,b\) of finitary terms on
three variables, does a realization in class \(S\) of
\[
                           a=0,\qquad b\ne0
\]
imply some realization in class \(C\)?
A finite \emph{target} is automatically complete.
Neither a finite generating set nor a nonzero witness
term turns the countable list used here into a finite
list.

\begin{center}\small
\begin{tabularx}{.99\linewidth}{@{}lXX@{}}
\toprule
Input, either mode & Countably complete & Complete\\
\midrule
Finite OMP & \(\Sigma^1_1\)-hard, in \(\Pi^1_2\) & \(\Sigma^1_1\)-hard\\
Computable infinite OMP & \(\Pi^1_2\)-complete & \(\Sigma^1_2\)-hard\\
\bottomrule
\end{tabularx}
\end{center}
The countably complete upper bounds for both rows are given
by \cite[Proposition~4.4]{c5-C2}. For complete hosts we retain only
the general set-theoretic L\'evy \(\Sigma_2\) definition
of \cite[Proposition~4.4]{c5-C2} as an upper bound.
This is distinct from a lightface \(\Sigma^1_2\) upper
bound. For the family \(\mathcal D_T\) from the uniformly recursive
trees in \eqref{c5-eq:U} the complete problem is precisely
\(\Sigma^1_2\)-complete by Theorem~\ref{c5-thm:central} and
the normal form itself. The family alone gives no general
upper bound of that kind.

\paragraph{Verification boundary.}
The accompanying Lean~4 file \texttt{Branch.lean} proves
Lemma~\ref{c5-lem:c5dg} in the form of closure under differences,
sequence sums and decreasing infima. It checks the decomposition
argument and the contradiction under the exact nonzero
branch hypotheses. The six reported declarations depend on
no axioms. The model constructions, full diagram translations,
Boolean and descriptive set theoretic arguments, and
cardinal estimates are outside this formalization.
The accompanying Python checks concern finite instances of
the pasting construction, projections and the syntax
of the separating example. They establish no infinite
complexity assertion.

AI assisted with the proofs and checks. No claim of priority or external peer review is made.

\appendix
\section{Why a binary splitting variant fails}
\label{c5-sec:binary}
The absence of constraints between siblings in
\eqref{c5-eq:WFT} matters. Here is an instructive variant
with a separate system of equations.
Let \(T\subseteq 2^{<\omega}\) be a prefix-closed tree containing
the empty string \(\epsilon\). The specified system uses
\(p,C_s,Z_s\) and \(W_{si}\) with one \(W_{si}\) per edge.
It reads
\[
\begin{aligned}
 C_\epsilon&=1, & p&\not\perp Z_\epsilon, & Z_s&\le C_s,\\
 C_{si}&\le C_s, & W_{si}&\le C_s\wedge C_{si}',&
 W_{si}&\perp p,\\
 Z_s&\le Z_{si}\vee W_{si}, &&
 C_{s0}&\perp C_{s1}.
\end{aligned}
\]
An edge constraint is imposed at every existing edge, and the
last orthogonality at each vertex with both children.
Call such a vertex a split.

\begin{theorem}\label{c5-thm:c5dg}
The full binary system has no realization in any countably
complete OML. More precisely, for the restriction to \(T\) the
following are equivalent.
\begin{enumerate}
\item There is a countably complete OML realization.
\item There is a complete OML realization.
\item The set of splits of \(T\) is finite.
\end{enumerate}
\end{theorem}
\begin{proof}
For necessity take \(q=Z_\epsilon\) and form \({\cal J}\)
as in Lemma~\ref{c5-lem:c5dg}. Then \(1\notin{\cal J}\).
Induction gives \(q\le C_s'\vee Z_s\) at every vertex.
At the root this holds by definition. For an edge, the
induction hypothesis gives
\[
            q\le C_s'\vee Z_{si}\vee W_{si}
                 \le C_{si}'\vee Z_{si}.
\]
Writing \(D_{si}=C_s\setminus C_{si}\), the same middle term
is below \(D_{si}'\vee W_{si}\), since
\(D_{si}'=C_s'\vee C_{si}\).
Thus every \(D_{si}\) is in \({\cal J}\) by the witness
\(W_{si}\le D_{si}\wedge p'\).

Suppose a branch \(x\) passes through infinitely many splits,
at depths \(n_0<n_1<\cdots\). Write \(A_n=C_{x|n}\) for the
prefix of length \(n\). For \(s=x|n_k\), let \(si\) be the
child off the branch and put \(H_k=D_{si}\).
The orthogonality of siblings gives
\[
             A_{n_k+1}\le H_k\le A_{n_k}.
\]
Thus \(H_k\) decreases, and the two bounding subsequences are
cofinal along the decreasing chain \(A_n\). In particular
\[
            X=\bigwedge_n A_n=\bigwedge_k H_k\in{\cal J}.
\]
All on-branch differences \(A_n\setminus A_{n+1}\) also
belong to \({\cal J}\). The decomposition in the lemma yields
\[
       1=A_0=X\oplus\bigoplus_{n\ge0}
                      (A_n\setminus A_{n+1})\in{\cal J},
\]
a contradiction. On the full tree the single branch \(0^\omega\)
and just the edges to its immediate siblings suffice.
In fact the argument already excludes the shell conditions
\(\pi_{D_{si}}q\perp\pi_{D_{si}}p\) with \(p\not\perp q\)
on both the path edges and the edges to the immediate
siblings, retaining the root value, nesting and sibling
orthogonality but omitting the auxiliary \(Z,W\).

If \(T\) has infinitely many splits, start at the root and at
each step choose a child whose subtree still has infinitely many
splits. Such a child exists by finite branching. This branch
must pass through infinitely many splits, since a tail with no
split has only one child per vertex and no split anywhere in
that tail's subtree. This proves necessity.

Conversely suppose there are finitely many splits.
Use a finite set of coordinates with one symbol for each split
and a different symbol for each maximal path from the root.
A maximal path is either a finite path ending at a leaf or an
infinite branch. There are only finitely many maximal paths,
since any two differing paths must diverge at a split and the
finitely many split choices determine a path. Each vertex lies
on at least one maximal path, obtained by extending until a
leaf is reached or indefinitely.
Let \(I_s\) consist of the splits at or below \(s\) in the tree
and the maximal paths through \(s\). Give a split coordinate
weight \(-1\) and a path coordinate weight \(+1\).
Then the sum of weights on \(I_s\) is \(1\).
To see this, if no split lies in the subtree, its unique
continuation gives exactly one path symbol. Otherwise follow
the unique children to the first split \(r\), which exists
at finite depth because some split occurs below \(s\).
One has \(I_s=I_r\), a disjoint union of the symbol for \(r\)
and the two child sets. Induction on the number of subtree
splits gives the sum \(-1+1+1=1\).

In the real Euclidean space on these coordinates take \(C_s\)
to be the coordinate subspace supported on \(I_s\). Take
\(p\) to be the line spanned by the weight vector, \(Z_s\) the
line spanned by the indicator of \(I_s\), and \(W_{si}\) the
span of the indicator of \(I_s\setminus I_{si}\), allowing zero.
The subspace lattice is complete, with arbitrary joins given by
spans of unions, and orthomodular by orthogonal decomposition
inside a larger subspace. The child supports are nested in
their parent and siblings are disjoint. The difference support
has total weight zero, so \(W_{si}\perp p\), while the full
support has total weight one, so \(Z_\epsilon\not\perp p\).
The identity between the indicator of the parent and the sum
of the child and difference indicators gives the remaining
inclusion. This constructs a complete model, which is also
countably complete.
\end{proof}

\paragraph{Boundary at unrestricted hosts.}
The full infinite system does have an abstract OML realization.
For each \(m\) take the complete realization just constructed
on the tree of depth \(m\), filling all missing labels with zero.
In the product of these lattices identify sequences agreeing
at all but finitely many indices. This equivalence is a
congruence for every finitary lattice operation and for
orthocomplement. The quotient is an OML because all bounded
ortholattice equations and the orthomodular identity
\(u\vee((u\vee v)\wedge u')=u\vee v\) hold coordinatewise.
Each fixed marker equation or comparison holds eventually.
The root nonorthogonality survives because the equation
\(p\wedge Z_\epsilon'=p\) fails at every coordinate.
Thus even this single diagram separates unrestricted from
countably complete term realizability. The obstruction concerns
this mechanism for forcing many paths. It supplies
no upper bound on the general decision problem and does not
exclude other ways to force large orthogonal families.

\clearpage
\renewcommand{\runningtitle}{Computable three-generated orthomodular lattices}
\fancyhead[R]{\small\sffamily\color{quiet}Supplement\enspace C6.0}
\setcounter{page}{1}
\renewcommand{\thepage}{E\arabic{page}}
\setcounter{section}{0}
\setcounter{equation}{0}
\setcounter{footnote}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{sup6.\arabic{section}}
\renewcommand{\theHequation}{sup6.\arabic{equation}}
\renewcommand{\theHtable}{sup6.\arabic{table}}
\renewcommand{\theHfigure}{sup6.\arabic{figure}}
\pdfbookmark[0]{C6 - Computable separation}{supplement6}

\thispagestyle{empty}
\noindent\textcolor{teal}{\sffamily\bfseries SUPPLEMENT C6}
\hfill{\sffamily 27 December 2026\quad C6.0}\par
\noindent\textcolor{teal}{\rule{\linewidth}{.7pt}}
\vspace{6pt}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{18.8}{23}\selectfont
Computable three-generated orthomodular\\
lattices separating completion targets\par}
\vspace{7pt}
\noindent{\sffamily\large\color{teal}Simultaneous tests for weak and lattice embeddings\par}
\vspace{13pt}
\noindent{\sffamily\bfseries Joaquim Reizi Higuchi}\par
\noindent{\small\sffamily The Open University of Japan\ \(\cdot\)\ ORCID 0009-0006-1392-3770}\par
\vspace{12pt}
\noindent\textbf{Abstract}\par
\noindent
A computable countably infinite simple orthomodular lattice
generated by three elements embeds as a bounded ortholattice
in a countably complete orthomodular lattice, but has no
weak embedding into a complete one. The stronger positive
map preserves both binary lattice operations. The weaker
map need preserve only orthocomplement and finite orthogonal
sums in addition to being injective. More generally, for any
disjoint lightface \(\Sigma^1_2\) sets \(P,N\) we construct
a uniformly computable sequence of simple countably infinite
OMLs with three specified finitary generators.
The complete-host predicate is \(P\), and the countably
complete predicate is the complement of \(N\), simultaneously
for weak, order-reflecting weak and bounded ortholattice
embeddings. We construct a computable lattice of locally
constant sections, force preservation of all its binary meets
under restriction, and make the three-generator extension
effective along embeddings. In a separate version before
the last step, every finitely generated subortholattice
embeds in a countable complete OML of finite height.
\par\medskip
\noindent{\small\textbf{Keywords.} Orthomodular lattice, weak embedding,
computable presentation, countable completeness, Borel uniformization.}
\par\smallskip
\noindent{\small\textbf{2020 Mathematics Subject Classification.}
06C15, 03G12, 03D35, 03E15.}

\section{A common source for three signatures}
\label{c6-sec:intro}
An orthomodular lattice (OML) is a bounded lattice with
an order-reversing involution \(x\mapsto x'\), \(x\vee x'=1\)
and \(y=x\vee(y\wedge x')\) for \(x\le y\).
Write \(x\perp y\) for \(x\le y'\) and \(x\oplus y\) for
their join in that case. A unit triple is a list of three
pairwise orthogonal elements with sum one, allowing zero.
The interval \([0,d]\) has the relative complement
\(x\mapsto d\wedge x'\). The maps joining \(d'\) and
meeting \(d\) are inverse order isomorphisms between
\([0,d]\) and \([d',1]\) by the orthomodular law and its dual.

We work in classical ZFC with set-sized structures.
A weak morphism preserves orthocomplement and finite
orthogonal sums, including zero and the orthogonality
of their summands. It preserves order by orthogonal
difference. The source and target here are both OMLs.
For \(m=W,R,B\), let \(E_m^X(A)\) mean existence of a
map of the indicated kind into an OML in class \(X\).
\begin{center}\small
\begin{tabular}{@{}cl@{\hspace{15pt}}cl@{}}
\toprule
\(W\)&injective weak morphism&
 \(S\)&all countable joins\\
\(R\)&as in \(W\), reflecting order&
 \(C\)&arbitrary joins\\
\(B\)&bounded ortholattice embedding&&\\
\bottomrule
\end{tabular}
\end{center}
Even in mode \(B\) only the finitary operations are
required to be preserved.

\begin{theorem}\label{c6-thm:separation}
There is a computably presented countably infinite simple
OML \(M\), generated by three specified elements under
the finitary operations, with
\[
                         E_B^S(M)\ \land\ \neg E_W^C(M).
\]
Three is the minimum possible number of generators.
\end{theorem}

Here simple means nontrivial with no proper nonidentity
congruence. By a computable presentation we mean a table
on \(\mathbb N\) with computable constants, complement and
both lattice operations. Equality is literal, and the order
test is computable. Generation uses no infinite joins.
Height is the number of strict steps when bounded.
Countable orthogonal bound means that every pairwise
orthogonal family of nonzero points is at most countable.

\paragraph{Relation with prior results.}
Harding and Wang \cite[Sec.~5]{c6-HW} formulate Problem~9
for orthomodular posets and weak embeddings into arbitrary
OMLs. The finitary incidence criterion for this question
is given in \cite[Theorem~1.1]{c6-P9}. Every OML as a source
passes that abstract test by the identity. The complete
embedding question for OMLs in Problem~1 uses the
stronger finitary lattice signature. A countable
three-generated OML with no bounded ortholattice embedding
even into a countably complete OML is given in
\cite[Theorem~4.1]{c6-P1}. The positive side of
Theorem~\ref{c6-thm:separation} is essential to its distinction
from such examples. For related finite-source separations
from unrestricted to countably complete hosts see
\cite[Theorem~2.1]{c6-C2}. The constructions below use the
two-wing tests of \cite{c6-C3}, their simultaneous extension
and the three-variable terms of \cite{c6-C4}.

For computable countably infinite orthomodular posets,
\cite[Theorem~1.1]{c6-C5} gives distinct separating inputs
for \(W\) and \(R\), and its Corollary~5.3 gives
uncountable examples generated by three elements under
operations allowing infinite joins. Already the proof of that
corollary for countable joins, with \cite[Theorem~5.1]{c6-C4},
gives the existence assertion of Theorem~\ref{c6-thm:separation}
without effectivity. Take the finitary subortholattice
generated by the triple in the positive host for the weak
example. It is simple and contains the OMP images by finitary
terms, so a weak embedding in a complete host would contradict
the negative assertion. This argument gives no procedure
to decide equality in the subortholattice. A formal substitution
of terms in a computable list of equations would not
ensure a decidable word problem for the resulting
generated algebra. Here we compute a common source with
decidable equality even on the negative inputs.

\paragraph{Two properties of trees.}
A rooted tree \(T\) on \(2\times\mathbb N\) consists of
pairs of equal-length strings, contains the empty pair and
is closed under simultaneous prefixes. Put
\[
 T_X=\{v:(X|{|v|},v)\in T\},\quad
 [T]_X=\{Y:\forall n\ Y|n\in T_X\},\quad
 [T]=\{(X,Y):Y\in[T]_X\},
\]
with \(X\in2^\omega,\ Y\in\mathbb N^\omega\) and \(X|n\)
denoting the length-\(n\) prefix.
A Borel selector on a Borel domain sends each \(X\) there
to a member of \([T]_X\) by a Borel function. A total one
has domain \(2^\omega\). The distinction between full
projection and total Borel selection is classical
\cite[Lemma~5.3 and the paragraph following Lemma~5.4]{c6-AK}.
We use the marked diagrams of \cite[Secs.~3--7]{c6-C5} to
translate both properties at once, then obtain the
uniform characterization of Corollary~\ref{c6-cor:table},
which implies Theorem~\ref{c6-thm:separation}.

The final reduction uses lightface \(\Sigma^1_2\) predicates,
which quantify existentially and then universally over reals
before an arithmetic matrix. Their complements are
\(\Pi^1_2\) predicates. We use computable many-one reductions
on valid presentations, respecting all indicated promises.
An upper predicate need only agree on the promised inputs.
In particular the two problems remain respectively
\(\Pi^1_2\)-complete for \(S\) and \(\Sigma^1_2\)-hard for
\(C\) on the simpler input format of a table with three
specified generators. There is no claim about
a finite \emph{presentation by equations}.
\section{A computable lattice of sections}
\label{c6-sec:computable}
All OMLs in the constructions are nontrivial. Write \(E_B^X(A)\)
for existence of a bounded ortholattice embedding of an OML \(A\)
into a host of class \(X\). The letter \(B\) refers to this
stronger signature. Such an embedding need not preserve any
infinite join. The weak signatures will be recovered separately.

\begin{theorem}\label{c6-thm:clopen}
Uniformly from a recursive rooted tree \(T\) on \(2\times\mathbb N\)
one can compute a presentation of a countably infinite OML
\(A(T)\) with computable lattice operations and complement
such that
\[
\begin{aligned}
 E_B^S(A(T))&\quad\Longleftrightarrow\quad
             [T]\text{ has no total Borel selector},\\
 E_B^C(A(T))&\quad\Longleftrightarrow\quad
             \exists X\in2^\omega\quad [T]_X=\varnothing .
\end{aligned}
\]
Every finite set of elements is contained in a subortholattice
that has a bounded ortholattice embedding into a countable
complete OML of finite height.
\end{theorem}

\subsection{Unused columns}
Fix a computable bijective pairing function \(\langle i,j\rangle\) from
\(\mathbb N^2\) onto \(\mathbb N\), strictly increasing in
\(j\) for fixed \(i\). Write \(X_i(j)=X(\langle i,j\rangle)\),
and likewise for \(\mathbb N\)-valued sequences. Make a
recursive rooted tree \(U\) by imposing the tests of \(T\)
in every column. For finite strings test the finitely many
nonempty columns at their available lengths. This gives
\[
           (X,Y)\in[U]\quad\Longleftrightarrow\quad
           \forall i\quad (X_i,Y_i)\in [T].
\]
A total Borel selector for \([T]\) gives one for \([U]\)
coordinate by coordinate. Conversely a Borel selector for
\([U]\) even on one nonempty basic cylinder gives a total
Borel selector for \([T]\). Fix a column unused in specifying
the cylinder and hold all other coordinates constant within it.
Vary that column over all inputs and take the same output column.
Thus when \([T]\) has no total Borel selector, no nonempty
clopen set belongs to the local selection ideal
\[
   \mathcal I_U=\{D\subseteq2^\omega:D\text{ is Borel and }
                            [U]\text{ has a Borel selector on }D\}.
\]
Similarly, if some section of \([T]\) is empty, the inputs
giving empty sections of \([U]\) are dense. Use the same
unused column with that particular input. If all sections
of \([T]\) are nonempty then all sections of \([U]\)
are nonempty by countable choice.

\subsection{A uniform table}
Use the countable finitary history lattice \(L(U_X)\) from
\cite[Sec.~6.2]{c6-C5}, where
\(U_X=\{v:(X|{|v|},v)\in U\}\). Recall its codes. At a node
\(s\) of length \(n\) the copy \(K_n\) is a product of
the subspace lattice of a fixed \(2n+2\)-dimensional
inner product space \(V_n\) over \(\mathbb Q(t)\)
with Gram form as in \cite[Sec.~3.2]{c6-C5}
and the two-element Boolean algebra. Here
\(V_{n+1}\ominus V_n=V_{n+1}\cap V_n^\perp\) uses that form.
The two new coordinate directions span the next plane
in the ordered list, which need not be this orthogonal difference.
The child inclusion
keeps \((x,0)\) and maps \((x,1)\) to
\((x\oplus(V_{n+1}\ominus V_n),1)\). The minimal code of
an element consists of its support \(s\) and its value in
\(K_n\) outside the predecessor image when \(n>0\).
This is a fixed countable set of possible codes whose
availability in the fibre depends only on \(s\in U_X\).

All operations on available codes are computable without
knowing any additional nodes of \(U_X\). Use reduced rational
functions, row-reduced subspace bases and finite linear algebra
in the fixed Gram matrices of \cite[Sec.~3.2]{c6-C5}. Each
inclusion is effective and membership in its image is decidable.
At a child the lower layer consists of the \((x,0)\) with
\(x\le V_n\), and the upper layer of the \((x,1)\) with
\(V_{n+1}\ominus V_n\le x\). The inverse on the upper layer
uses \(x\cap V_n\). In particular minimal support is computable
by reducing to the predecessor as long as possible.

For comparable supports use the deeper copy. For incomparable
supports find their longest common prefix. To compute their
join, successively replace each by its least majorant one
level upwards until reaching this prefix. At an inclusion
from level \(n\) to \(n+1\), the least majorant in the parent
of a child value \((x,b)\) is \((x,0)\) for a lower-layer
value and otherwise
\[
                       (\operatorname{proj}_{V_n}x,1).
\]
Indeed in the second case only the upper layer can dominate
it. The inclusion \(x\subseteq y\oplus(V_{n+1}\ominus V_n)\)
for \(y\subseteq V_n\) says exactly that the projected subspace
lies in \(y\). Take the join of the resulting two values at
the prefix. This is the join in the whole fibre by the
two-path rule of \cite[Sec.~6.2]{c6-C5}. Meets follow by
complementation. This also verifies that the calculation on
any finite list takes place in the subortholattice on the
finite union of its prefix paths.

Define \(A(T)\) to be the lattice of \emph{locally constant}
sections \(a(X)\in L(U_X)\) on \(2^\omega\), using the discrete
code space. No quotient is taken in defining \(A(T)\).
Every such section can be described on a finite partition
into cylinders of one length by compactness.
For each assigned value refine the domain cylinders, if
necessary, to the length of its support and check its
availability by the recursive predicate for \(U\).
Equality and all operations reduce to the finite common
refinement and the computations just described. The table
is independent of any choice oracle. To present it on
\(\mathbb N\) enumerate descriptions and keep the first
of each value using equality. There are infinitely many
values, for example the indicator sections of cylinders.
The index of a computed result is found by the same enumeration.
Pointwise operations make this an OML.

For a finite set of sections use a common finite partition.
On a cell, the operations on these input values stay in
the model on the finite subtree of their prefix paths.
This model is countable, complete and of finite height
by the finite gluing construction. The evaluation of any
term in the sections is constant as a code on each cell.
Thus the subortholattice they generate embeds into a finite
product of such models, proving the last assertion.

\subsection{Embedding without identifying any sections}
For clarity, in the notation of \cite[Sec.~4.2]{c6-C5}
put \(\pi_d q=d\wedge(d'\vee q)\). The variables of
\(\mathcal D_U\) are \(p,q\), bits \(b_j\), node labels
\(C_s\) and edge labels \(H_{s,i}\) on the full tree of
natural strings. Require \(C_\epsilon=1,\ \pi_p q\ne0\)
and compatibility of the bits with all variables, meaning
\(x=(x\wedge b_j)\vee(x\wedge b_j')\) for each variable
\(x\) and bit \(b_j\). For an
edge from \(s\) to \(si\), impose
\[
      C_{si}\le H_{s,i}\le C_s,\qquad
      \pi_p\pi_{H_{s,i}}q=0,\qquad
      \pi_p\pi_{C_s\wedge C_{si}'}q=0
\]
on the part selected by \(si\in U_X\). This means meeting
each side with the finite Boolean expression in the bits
representing that cylinder union. In the fibres the two
line labels are the lines through \(P,Q\) with second
coordinate zero in \(K_0\). A bit has value one on the
inputs with \(X(j)=1\) and zero elsewhere. For depth \(n\), \(C_s\) is the global
complement of the sum of the first \(n\) planes in its
copy. At the child, \(H_{s,i}\) removes also the first
line of the next plane.

The values of the marked diagram \(\mathcal D_U\) of
\cite[Sec.~4.2]{c6-C5} are present in \(A(T)\). Use for
nodes and edges the
values from \cite[Sec.~6.2]{c6-C5}, with zero off the relevant
cylinder unions. For each fixed variable the required
information on \(X\) is finite. The equations hold everywhere
and the mark is everywhere nonzero. Therefore a bounded
ortholattice embedding of \(A(T)\) in an \(S\) or \(C\)
host yields marked realizability there. The necessary
conditions in Theorem~\ref{c6-thm:clopen} follow respectively
from \cite[Theorems~6.1 and 4.2]{c6-C5} and the column argument.

If \([T]\) has no total Borel selector, use the countably
complete OML of Borel sections modulo \(\mathcal I_U\)
from \cite[Sec.~6.3]{c6-C5}. Its natural map on \(A(T)\)
preserves the bounded ortholattice operations. A disagreement
set of two different locally constant sections is a nonempty
clopen set. It is outside \(\mathcal I_U\) by the unused
column. Hence this map is injective.

If some section of \([T]\) is empty, choose a countable dense
set \(D\) of \(X\)'s with \([U]_X=\varnothing\). Each
\(L(U_X)\) there has no infinite strictly increasing chain,
since such a chain would give a branch by
\cite[Sec.~6.2]{c6-C5}. It is therefore complete. Indeed the
finite partial joins of a family, including the empty join,
form a directed set with a maximal element, necessarily
the join. The product \(\prod_{X\in D} L(U_X)\) is complete,
and the restriction map is an embedding by the same
nonempty clopen disagreement test. This finishes the
proof of Theorem~\ref{c6-thm:clopen}.\hfill\(\square\)

The last product has countable orthogonal bound, since
each factor is countable and each nonzero tuple has a
nonzero coordinate. The construction requires no effective
choice of \(D\). Effectivity applies to the common source.

\section{Forcing meets inside a computable lattice}
\label{c6-sec:weak}
A bounded ortholattice embedding into an interval uses its
relative complement. To prevent a merely weak map from losing
the equations of Section~\ref{c6-sec:computable} we add witnesses
inside the \emph{source}.

\begin{theorem}\label{c6-thm:upgrade}
For a nontrivial OML \(A\) one can form an OML \(U(A)\)
with an isomorphism \(j:A\to[0,c]_{U(A)}\) such that
\begin{enumerate}
\item for any weak morphism \(h:U(A)\to L\) to an OML,
      \(hj:A\to[0,h(c)]_L\) is a bounded ortholattice
      homomorphism,
\item if \(A\) embeds as a bounded ortholattice in a member
      of class \(S\) or \(C\), then so does \(U(A)\) in the
      corresponding class,
\item \(U(A)\) has cardinality at most \(\max(|A|,\aleph_0)\).
      It can be constructed effectively from a finite or
      computably countably infinite table with binary lattice
      operations, with finite output on finite input.
\end{enumerate}
If \(A\) is at most countable and the host in part 2 has
countable orthogonal bound, this bound can be retained.
\end{theorem}

\subsection{A simultaneous extension}
Take every ordered pair \((F_i,Q_i)\) in \(A\) with
\(F_i\wedge Q_i=0\) and \(F_i\not\perp Q_i\).
Use the specific construction of \cite[Theorem~2.2]{c6-C4},
where the indices are exactly these pairs. Recall the
following finite witness at a pair \(F,Q\), now written
for their images in the old interval. There is a \(p\perp Q\)
and a unit triple \((a,b,p)\). For each orientation
\((a_i,b_i)\) of \(a,b\) there are six unit triples
\[
\begin{array}{ccc}
 (a_i,c_i,q_i)&(b_i,d_i,r_i)&(c_i,e_i,s_i)\\
 (d_i,e_i,k_i)&(F,r_i,w_i)&(F,s_i,x_i).
\end{array}
\]
An orientation index is local to one witness.
All this data passes through a weak morphism. In any OML,
a common lower bound of \(F,Q\) is below both \(b_i\oplus a_i\)
and \(b_i\oplus d_i\), since it is orthogonal to \(p,r_i\).
Their meet is \(b_i\oplus(a_i\wedge d_i)\) by the interval law.
The same lower bound lies below \(c_i\oplus e_i\) and hence
is orthogonal to \(a_i\wedge d_i\). It is therefore below
\(b_i\) in both orientations and must be zero.

It follows that \(hj\) preserves every zero meet, including
the orthogonal pairs. It preserves order and orthogonal sums,
and hence takes relative complements to relative complements
by uniqueness of orthogonal difference. For \(z=x\wedge y\)
in \(A\), write \(x=z\oplus r\). Then \(r\wedge y=0\).
The meet of the images of \(x,y\) is above the image of \(z\).
Its orthogonal remainder over this image is below both the
image of \(r\) and the image of \(y\), so vanishes.
Thus \(hj\) preserves all binary meets. De Morgan duality
in the target interval gives joins. This proves part 1,
allowing even a zero interval.

\subsection{Preserving the extension along a larger base}
We supply the details that a mere existence theorem for
witnesses would not give. Suppose \(A\) embeds as a bounded
ortholattice in \(L\). Identify \(A\) with its image.
Perform the construction of \cite[Theorem~2.2]{c6-C4} over both
bases, using the very same list indexed by pairs from \(A\).
Their zero meets and failed orthogonalities persist in \(L\).
The extension over \(L\) belongs to the same one of
\(S,C\) whenever \(L\) has that property. We claim that
the former construction embeds as a bounded ortholattice
in the latter.

Use this join algorithm for the simultaneous pasting of
\cite[Lemma~2.1]{c6-C4}. Write \(M\) for the base and
\(N_i\) for each attachment, with interface \(K_i\).
Outside points are those in \(N_i\setminus K_i\).
\begin{enumerate}
\item For two base points use the base join.
\item If both arguments are in one \(N_i\) and at least
      one is outside, use the \(N_i\) join.
\item Otherwise replace the outside arguments by their
      least \(K_i\)-majorants and use the base join.
\end{enumerate}
In particular two points of one interface are handled
by the base, even when the attachment join would differ.
In the last case all common upper bounds must belong to
the base, and the replacements preserve precisely those.
The first two cases are the retention properties in the
proof of the lemma and \cite[Lemma~4.1]{c6-C3}. Thus if the
summand embeddings along a change of base preserve exactly
the interface memberships on old points, agree there, and
preserve the indicated majorants, the resulting injection
preserves joins. It also preserves complements since they
are computed in the summands.

Start with \(M=A\times2\) or \(L\times2\), putting
\(c=(1,0)\) and writing old elements as \((x,0)\).
All complements outside the old interval are global.
First attach \([0,Q_i]\times4\) along the two layers
\([0,Q_i]\cup[Q_i',1]\), with \(4\) a four-element
Boolean algebra. Under the base embedding these layer
tests are preserved and reflected. The new product
inclusions use the old interval embeddings on the first
factor. For the upward approximation an outside point
rounds its four-element coordinate to one. This description
commutes with the inclusions, so the join algorithm applies.
In particular the named fresh atom \(p_i\) under \(Q_i'\)
is carried to its counterpart.

The next attachments use the interfaces
\[
          [0,F_i]\cup[F_i',1]\cup\{p_i,p_i'\}
\]
in this first result. Membership is again preserved and
reflected by the indicated order and equality tests.
The \(i\)-th attachment is the fixed finite signed lattice
\(G\) of \cite[Lemma~2.1]{c6-C3} with its atom \(f\) enlarged by
\(J=[0,F_i]\), as in \cite[Theorem~4.2]{c6-C3}.
This enlargement attaches \([0,f']_G\times J\) along
the layers with second coordinate zero and one of \(J\).
Replacing \(J\) by the larger interval over \(L\) preserves
these layer tests, and the upward approximation again
rounds a nonzero second coordinate to its top. The join
algorithm for this single attachment therefore supplies
a bounded ortholattice embedding between the two enlarged
copies of \(G\).

Within an enlarged copy the final interface consists of
\(\{0,f'\}\times J\) and the two distinguished points
\(p,p'\) of \(G\). It is identified with the base interface
using \(f=F_i,\ p=p_i\) and the two layers as above.
This description gives exact membership reflection on
this side as well. The least common majorant of a product
point rounds its nonzero first coordinate to \(f'\), keeping
its second coordinate. For a point of \(G\) outside the
product the candidates lie in the fixed finite set
\(0,1,f,f',p,p'\), by \cite[Theorem~4.2]{c6-C3}. Both
calculations commute with enlargement of \(J\).
The embeddings agree on the two layers including their
relative complements and on \(p,p'\). Thus the join algorithm
applies once more. It yields the claimed embedding of
\(U(A)\) in the extension over \(L\), proving part 2.

\subsection{Effective tables}
For a computable input table, membership of a given ordered
pair in the index set is decidable. Use tagged summand
codes, always representing an interface point on the base
side of a pasting. All tests and conversions just given
are finite calculations in the supplied and fixed tables.
For example membership of a base point in the interface
of a \emph{given} attachment uses two comparisons and,
at the second step, two equality tests. In a layer above
\(F_i'\), meeting with \(F_i\) recovers the interval
coordinate. Lower layers use the point itself. Thus the
algorithm does not search for all attachments containing
a base point. The countable set of valid codes can be
enumerated without repetitions. On infinite input it is
infinite by the old interval. Finite input uses finite
products, lists and attachments. This proves part 3.

For the last assertion each base, interval and product
with a finite lattice has countable orthogonal bound
when the old host does. At any attachment stage, points
in an orthogonal family belonging to one summand are
orthogonal there, by order reflection and preservation
of complement in that summand. There are only countably
many summands in the construction using pairs from \(A\).
The union bound therefore proves the assertion.
\hfill\(\square\)

\begin{corollary}\label{c6-cor:wedges}
For \(X=S,C\) one has
\[
 E_B^X(A)\quad\Longleftrightarrow\quad
 E_B^X(U(A))\quad\Longleftrightarrow\quad
 E_R^X(U(A))\quad\Longleftrightarrow\quad E_W^X(U(A)).
\]
\end{corollary}
\begin{proof}
Read the implications from left to right by the extension
and the signatures, and from the last to the first using
part 1 and injectivity. A principal interval has the
requisite countable or arbitrary joins.
\end{proof}

\section{Effective generation by three elements}
\label{c6-sec:gen}
Harding's embedding theorem \cite[Theorem~6.1]{c6-Harding02}
and the assignment decoder of \cite[Theorem~5.1]{c6-C4} provide
the algebraic constructions used here. For special inputs with
decidable atomhood, \cite[Sec.~6.2]{c6-C4} already computes such
a pasting and transports it to a complete host. Here we avoid
any atomhood oracle. We need the new
finitary source itself to be computably presented, independently
of what complete extensions may exist.

\begin{theorem}\label{c6-thm:effective}
For each computably presented countably infinite OML \(M\)
one can uniformly compute a simple countably infinite OML
\(G(M)\), three specified finitary generators for it, and a
computable bounded ortholattice embedding \(M\hookrightarrow G(M)\).
Every bounded ortholattice embedding of \(M\) in an OML \(L\)
of class \(S\) or \(C\) extends to an embedding of \(G(M)\) in
a suitable bounded ortholattice extension of \(L\) in that class.
If \(L\) has countable orthogonal bound, the new host can
retain it.
\end{theorem}

\subsection{A choice independent of atomhood}
We specify a common construction for \(M\) and any larger
\(L\), identifying \(M\) with its image. List the points of
\(M\) in their given numbering \(v_1,v_2,\ldots\). Use this
list also on the larger side. First take the horizontal sum
with three new sixteen-element Boolean algebras. In each
choose a rank-two element \(h_j\), and in the first choose
\(0<d_1<h_1<d_3<1\). Prepend the five entries
\(h_1,h_2,h_3,d_1,d_3\) to the list.

Use the operation of splitting a nonzero proper element
\(d\) by attaching \([0,d']\times4\) along
\([0,d']\cup[d,1]\), with global complements.
The two new atoms under \(d\) have sum \(d\).
The section rule of \cite[Sec.~4]{c6-C4} retains every old
operation. It works for atomic \(d\) also, with only
that possible old atom ceasing to be an atom.
For clarity we make no atomhood test. Represent every
list entry \(u\) as
\[
                 (b_1\wedge b_2)\vee(b_3\wedge b_4)
\]
using nonzero proper nonatoms, as follows.
For zero use \(h_1,h_2\) in each meet and for the unit use
the repeated pairs \(h_1,h_1\) and \(h_1',h_1'\).
For \emph{every} other entry split \(u'\) with fresh atoms
\(s,t\), and use \(u\oplus s,u\oplus t\) in both meets.
These two are proper because the other atom is missing,
and are nonatoms because \(u>0\). Their meet is \(u\) by
the interval isomorphism.

Split each occurrence of each of these four \(b\)'s
separately and record the resulting eight atoms per entry
as \(q_1,q_2,\ldots\). These stay atoms. A later preliminary
split, even if at an atom, is at an original point and
cannot be at a recorded fresh point. The other splits
are at nonatoms. The anchor property used in the simplicity
proof of \cite[Sec.~5]{c6-C4}, that for every nonzero \(z\)
one has \(z\vee h_j=z\vee h_j'=1\) for at least two indices
before the final pasting, is unchanged. At a split, any such
index for \(d\) works for each new atom, since each anchor
side is outside \([0,d']\). A common upper bound with the
new atom must then be old and dominate \(d\).
Every new point dominates one new atom.

All finite stages over \(M\) are computable uniformly by the
section join algorithm in Section~\ref{c6-sec:weak}. Their
inclusions in the same stages over \(L\) preserve the
bounded ortholattice operations. This follows inductively
from the same algorithm since the split elements are chosen
compatibly and the new coordinates are identified in order.

Over \(M\) take the plain union \(D\), computing any finite
operation in a common finite stage. Use tagged codes with
the least stage of appearance. In particular membership in
the list of \(q_n\) and their complements is decidable
by checking the recorded points at that stage. The
complement of a fresh point is fresh at the same stage,
since the previous stage is closed under complement. Over \(L\)
take the class-preserving limit \(D^*\) of
\cite[Secs.~4 and 5.1]{c6-C4}. For class \(S\) use its
countable-cofinality limit with \(\kappa=\aleph_0\).
For class \(C\) the entire MacNeille lattice at this limit
works, since all approximations in prior complete stages
exist. The section approximation formulas hold even for
an atomic split, so the compatibility condition of that
limit proof holds. The recorded atoms persist by join density,
which also transfers the anchor property by taking a nonzero
point of the union below any new nonzero element. We have
a bounded ortholattice embedding \(D\hookrightarrow D^*\)
without any need to compute \(D^*\). When the original \(L\)
has countable orthogonal bound the larger stages have this
bound by the finite-factor construction. The countable
union keeps it, as does the limit by join density.

\subsection{Computing the last pasting}
We use the infinite scaffold of \cite[Secs.~2--4]{c6-Harding02}
as in \cite[Sec.~5]{c6-C4}. More explicitly take the rational
lines of Euclidean three-space with perpendicularity, the
four families of atom labels specified by
\[
 a=[1,0,0],\quad b=[-1,-1,1],\quad c=[0,1,0],\quad
 p_n=[0,n+1,1]\quad(n\ge0),
\]
and the additional triples
\[
            (c,d,e),\qquad(e,r_n,s_n),\qquad(p_n,r_n,q_n)
                      \quad(n\ge1)
\]
with fresh points off the indicated overlaps.
Use atoms and their complementary coatoms with \(x<y'\)
exactly on the edges, with bounds. Denote this lattice
by \(H\). The \(q_n\)'s have graph distances greater than three.

The table of \(H\) is computable. Orthogonality of rational
lines is decidable, as is equality to some \(p_n\), recovering
the index. For two different rational lines their unique
common neighbour is computed by a cross product.
The nonrational labels (those added by triples) other than
\(e\) have finite explicitly known neighbourhoods. For \(e\)
paired with a rational line, test \(c,d\) directly. A candidate \(r_n\)
is available precisely when the line is \(p_n\) for \(n\ge1\),
and no \(s_n\) has a rational neighbour. This decides
existence and the value of a common neighbour for every
pair of distinct atoms. Such a neighbour gives the
complement of their join, with join one in its absence.
Other pairs use the order and duality.

Paste \(H\) to \(D\) or \(D^*\), identifying \(q_n,q_n'\)
and the bounds, taking the union of the orders. The pasting
theorem and simplicity argument of \cite[Sec.~5.3]{c6-C4} apply
with the recorded atoms, as does the retention of the host
class on the larger side. We check computability and
preservation of joins across the two pastings.
For two points of \(D\) all operations are retained.
Two points exclusive to \(H\) retain their join in \(H\).
For \(x\) exclusive to \(H\) and \(y\in D\), use the following
list of tests for proper common upper bounds, with the case
\(y=0\) immediate.
\begin{itemize}
\item If \(x\) is a coatom, only \(x\) need be tested.
It is above a nonzero \(y\in D\) precisely when \(y=q_i\)
for a shared atom adjacent to \(x'\).
\item If \(x\) is an atom, a shared upper bound must
be \(q_n'\) where \(x=p_n\) or \(x=r_n\), \(n\ge1\).
Test \(y\le q_n'\) in \(D\).
\item A proper upper bound exclusive to \(H\) for this atom
and a nonzero \(y\) is possible only for \(y=q_i\).
Look for a common neighbour of \(x,q_i\) in \(H\)
whose coatom is exclusive.
\end{itemize}
In the atom case \(x\) itself cannot dominate nonzero \(y\)
since \(x\) is exclusive. When a proper bound exists it is
unique by \cite[Sec.~5.3]{c6-C4}. These tests work on \(D^*\)
for the same pair with exactly the same outcomes. Indeed
shared membership of an old \(y\) is unchanged by injectivity
and the list is unchanged, and each comparison in \(D\) is
preserved and reflected. Thus the smaller pasting embeds as
a bounded ortholattice in the larger one. The countable
orthogonal bound on the larger side, when assumed for \(L\),
survives the addition of countably many points.

Finally take \(G(M)\) to be the finitary subortholattice
generated by \(a,b,e\) in the smaller pasting. By
\cite[Sec.~5.3]{c6-C4} the terms \(T_i(a,b,e)\) recover
the enumerated \(v_i\), and the anchor proof gives simplicity.
Consequently this subortholattice is infinite. To give its
table on \(\mathbb N\), enumerate all terms in the triple
and keep the first occurrence of each distinct value using
the computed operations. Finding the index of any term value
is effective, including those of \(T_i\). Restriction of
the pasting embedding gives the asserted extension into
the larger host. This proves Theorem~\ref{c6-thm:effective}.
\hfill\(\square\)

\section{Simultaneous hardness for the two targets}
\label{c6-sec:pair}
Our three modes for OML sources are the weak embedding
\(W\), its order-reflecting version \(R\), and the bounded
ortholattice embedding \(B\). In the rest of this section
the following two truth tables hold simultaneously for
the \emph{same} input, even across all three modes.

\begin{corollary}\label{c6-cor:table}
For every recursive rooted \(T\) on \(2\times\mathbb N\)
there is a uniformly computable simple three-generated
countably infinite OML \(M(T)\) such that for each
\(m\in\{W,R,B\}\)
\[
\begin{aligned}
 E_m^S(M(T))&\quad\Longleftrightarrow\quad
                [T]\text{ has no total Borel selector},\\
 E_m^C(M(T))&\quad\Longleftrightarrow\quad
                [T]\text{ has an empty section}.
\end{aligned}
\]
Whenever the second condition holds, a complete host with
countable orthogonal bound is possible in all three modes.
\end{corollary}
\begin{proof}
Take
\[
                          M(T)=G(U(A(T))).
\]
By Theorem~\ref{c6-thm:clopen}, Corollary~\ref{c6-cor:wedges}
and Theorem~\ref{c6-thm:effective}, a positive answer on the
right gives a bounded ortholattice embedding of \(M(T)\)
in the required class, and preserves the indicated orthogonal
bound for the complete case. Conversely a weak embedding
of \(M(T)\) restricts along the given bounded ortholattice
embedding of \(U(A(T))\). The same corollary and
Theorem~\ref{c6-thm:clopen} recover the right side.
\end{proof}

\paragraph{Proof of Theorem~\ref{c6-thm:separation}.}
The explicit tree of \cite[Sec.~7.1]{c6-C5}
gives one computable simple three-generated OML with
a bounded ortholattice embedding into a countably complete
OML and no weak embedding into any complete OML.
This is a countable \emph{source} with an uncountable
countably complete host. Indeed every countable member of
class \(S\) belongs to \(C\). Two generators
could not suffice, since every two-generated OML is finite
\cite[Theorem~4.5]{c6-HW}.\hfill\(\square\)

\subsection{A reduction for pairs of predicates}
We give a joint form that includes both promise results.
For any \emph{disjoint} pair \(P,N\) of lightface
\(\Sigma^1_2\) predicates on the natural numbers there
is a uniform recursive family of rooted trees \(T(n)\)
of pairs such that
\begin{equation}\label{c6-eq:joint}
\begin{aligned}
 [T(n)]\text{ has an empty section}
                    &\quad\Longleftrightarrow\quad P(n),\\
 [T(n)]\text{ has a total Borel selector}
                    &\quad\Longleftrightarrow\quad N(n).
\end{aligned}
\end{equation}
The disjointness assumption is necessary. We give the proof
to specify the joint uniformity. No priority is claimed for
the descriptive set theoretic coding.

Use the normal form of \cite[Sec.~5]{c6-C5} and suppress \(n\).
Take recursive rooted trees \(F,D\) of pairs with
\[
       P(n)\ \Longleftrightarrow\ \exists X\ F_X
                        \text{ well founded},\qquad
       N(n)\ \Longleftrightarrow\ \exists Z\ D_Z
                        \text{ well founded}.
\]
Define a first relation on input \(X\) by requiring as output
a real \(Z\) and a map of trees \(D_Z\to F_X\) sending root
to root and each child to a child of its parent's image.
Different children can have the same image. Encode the map
on the fixed countable set of possible nodes, unconstrained
off \(D_Z\). The test is arithmetic and can be put in
recursive closed form preserving sections' nonemptiness and
the existence of a total Borel selector as in
\cite[Sec.~7.1]{c6-C5}.

If \(P(n)\) holds, every \(D_Z\) has a branch by disjointness.
Choose \(X\) with \(F_X\) well founded. A map as stated
would carry a branch to a branch, so this section is empty.
If \(P(n)\) fails, every \(F_X\) has a branch. At a fixed
\(X\) any such branch supplies the image of each level of
any \(D_Z\), giving full projection.

Suppose \(N(n)\) holds. Fix \(Z\) with \(D_Z\) well founded
and assign to each of its nodes \(s\) its countable rank
\(\rho(s)=\sup\{\rho(si)+1:si\in D_Z\}\).
We construct a Borel choice of maps into the trees \(F_X\)
without selecting branches through them. In each \(F_X\)
iterate deletion of terminal nodes through \(\rho(\epsilon)\)
stages, taking intersections at limits. For every particular
node, survival at each of these fixed countable stages is a
Borel condition on \(X\) by induction. The root survives
all these stages since each \(F_X\) has a branch by
disjointness. Map it to itself. If \(s\) has been mapped to
a node surviving stage \(\rho(s)\), send \(si\in D_Z\) to
the child of that image with least index surviving stage
\(\rho(si)\). Such a child exists since the parent survived
at least stage \(\rho(si)+1\). All choices are Borel by
induction on the lengths, so the first relation has a total
Borel selector when \(N(n)\) holds.

As second relation use the tree \(T(D)\) of
\cite[Lemma~7.1]{c6-C5}. This has full projection on every
input instance and has a total Borel selector exactly when
\(N(n)\) holds. Take the product of the two closed relations
on \emph{independent} inputs, requesting both outputs.
Interleave bits and pair the output entries, using all
available tests on prefixes. More explicitly, on prefixes of
length \(k\) check each factor up to the length of its
available input prefix, using equally many of its output
entries. These lengths tend to infinity, giving a recursive
rooted tree of pairs for the product. A product selector
would in particular give a selector of the second relation
by fixing the first input. Conversely if \(N(n)\) holds,
the two selectors combine. An empty section is equivalent
to one for the first factor since the second has full
projection. This proves \eqref{c6-eq:joint}.

\begin{theorem}\label{c6-thm:pair}
Given disjoint lightface \(\Sigma^1_2\) predicates \(P,N\),
one can compute a sequence \(M_n\) of presentations of
simple three-generated countably infinite OMLs with
\[
\begin{aligned}
    E_m^C(M_n)&\quad\Longleftrightarrow\quad P(n),\\
    E_m^S(M_n)&\quad\Longleftrightarrow\quad\neg N(n)
\end{aligned}
\]
simultaneously for \(m=W,R,B\). Hence on computable
countably infinite OMLs in each mode
\begin{enumerate}
\item the \(S\)-host problem is lightface
      \(\Pi^1_2\)-complete, even under the promise of
      no weak embedding into a complete OML,
\item the \(C\)-host problem is lightface
      \(\Sigma^1_2\)-hard, even under the promise of a
      bounded ortholattice embedding into a countably
      complete OML.
\end{enumerate}
Both statements allow the simple three-generator promise,
and in the second statement one may ask for a complete
host with countable orthogonal bound.
\end{theorem}
\begin{proof}
Take \(M_n=M(T(n))\) using Corollary~\ref{c6-cor:table} and
\eqref{c6-eq:joint}. For the first hardness result set
\(P=\varnothing\), and for the second set \(N=\varnothing\).
The \(S\)-upper predicates for \(W,R\) are those of
\cite[Proposition~4.4]{c6-C2}. For \(B\) use
\(E_B^S(A)\Longleftrightarrow E_W^S(U(A))\)
by Corollary~\ref{c6-cor:wedges}, the uniform construction
of Theorem~\ref{c6-thm:upgrade} and the unconditional upper
predicate on the resulting tables.
Every reduction used is uniform on the indicated valid
presentations. The complete positive witnesses in
Corollary~\ref{c6-cor:table} have the claimed bound.
\end{proof}

Thus even though the output lattice has a fixed triple
of generators, there is no reduction
here to \emph{finite} OMLs or finite input diagrams.
No sharp general upper bound for \(C\) is inferred.

\subsection{A separate version with local complete embeddings}
Before applying the three-generator construction one obtains
another useful feature. Take the same explicit separating
tree \(T\) and let \(V=U(A(T))\). It has a bounded
ortholattice embedding into an \(S\) host and no weak
embedding in a \(C\) host, by Theorem~\ref{c6-thm:clopen}
and Corollary~\ref{c6-cor:wedges}. Nevertheless every finitely
generated subortholattice of \(V\) embeds as a bounded
ortholattice in a countable complete OML of finite height.

To see this, a finite tuple in \(V\) uses finitely many
of the two-stage attachments in Section~\ref{c6-sec:weak}.
Trace their codes down to the base, retaining their pairs
and all coordinates occurring in the tuple. This produces
only finitely many elements of \(A(T)\). Take the
subortholattice generated by these elements and use just
the retained pairs in both stages of the construction.
Its result embeds in \(V\). Indeed the proof of part 2 of
Theorem~\ref{c6-thm:upgrade} applies to that fixed list, and
adding further attachments preserves the old computations.
For this last assertion use the join algorithm stage by
stage. With one retained outside argument the tests for
its own interface are unchanged, and with two outside
arguments in distinct attachments the same approximations
apply. Old base joins stay old base joins. At the second
stage the first-stage inclusion still preserves and reflects
the two comparisons and two equalities with the retained
parameters. This proves the assertion and places the given
tuple in this smaller construction.

By Theorem~\ref{c6-thm:clopen} the smaller old subortholattice
embeds in a countable complete OML of finite height.
Apply the same finite list of attachments there. The same
embedding proof works and this target is countable,
complete and of finite height. Indeed all constituent
intervals and products have finite height, and at a
pasting stage a chain lies in the base or in one attachment
because distinct exclusive parts are incomparable.
The number of attachments here is finite.
Restrict the embedding to the subortholattice generated
by the original tuple. This proves the asserted local
property. It is deliberately outside the three-generated
conclusion, where taking the full generating triple would
contradict the absence of a weak complete embedding.

\section{Verification and open cases}
The step from a countably complete host to a complete host
therefore fails already for one computable OML in all three
signatures. It remains to decide here whether a finite
orthomodular poset admitting a weak embedding in a
countably complete OML always admits one in a complete
OML. On finite \emph{lattice} sources with an orthocomplement
satisfying the orthomodular law, the identity always suffices.
The joint lower bound in Theorem~\ref{c6-thm:pair} does not
give a matching upper bound for the general complete problem.

\paragraph{Verification boundary.}
The Lean~4 file \texttt{ForcedMeets.lean} checks the
two-wing transport and the relative restriction in
Theorem~\ref{c6-thm:upgrade} under the specified witness
hypothesis. This includes both binary operations, the
relative complement and the injectivity implication.
Seven reported declarations use no axioms. The existence
of the witnesses by pasting, the section and generation
constructions, and the descriptive set theoretic reductions
are mathematical proofs outside this formalization.
The Python supplement evaluates sample prefix and section
operations exactly over \(\mathbb Q(t)\), and checks all
joins under a finite example of enlargement of the two-stage
extension. A term evaluator for the explicit example
recovers the first 21 list entries from the generators
and matches an independently constructed finite order on
all \(328^2\) ordered pairs in a test of the extension.
These finite checks do not decide an infinite branch problem.

AI assisted with the proofs and checks. No claim of priority or external peer review is made.

\clearpage
\end{document}